%% file: generic-2d.tex
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[hmargin=3.75cm, vmargin=3.7cm]{geometry}

\input{preamble}
\input{macros}
\selectfont
\title[One can hear the shape of a generic closed surface]{One can hear the shape\\ of a generic closed surface}

\author{Lauri Oksanen}
\address{Department of Mathematics and Statistics, University of Helsinki, Finland}
\email{lauri.oksanen@helsinki.fi}

\author{Mikko Salo}
\address{Department of Mathematics and Statistics, University of Jyväskylä, Finland}
\email{mikko.j.salo@jyu.fi}

\author{Lauri Ylinen}
\address{Department of Mathematics and Statistics, University of Jyväskylä, Finland}
\email{lauri.a.ylinen@jyu.fi}

\date{23 December 2026}

\hypersetup{
  pdftitle={One can hear the shape of a generic closed surface},
  pdfauthor={Lauri Oksanen, Mikko Salo, Lauri Ylinen},
  pdfkeywords={Inverse spectral problem, Laplace-Beltrami operator, generic spectral determination, closed Riemannian surfaces},
  bookmarksdepth=2,
}

\begin{document}

\input{abstract.tex}

\maketitle
\tableofcontents

\input{intro.tex}
\input{overview.tex}
\input{reduction.tex}
\input{perimeters.tex}
\input{comparison.tex}
\input{concentration.tex}
\input{preservation.tex}
\input{kernels.tex}
\input{local-tests.tex}
\input{wave.tex}
\input{one-comparison.tex}
\input{countable-cover.tex}
\input{heat-bound.tex}

\printbibliography

\end{document}

%% file: preamble.tex
\usepackage[T1]{fontenc}
\usepackage{mathtools}
\usepackage{amssymb,amsthm}
\usepackage{enumitem}
\usepackage[backend=biber, style=alphabetic, maxbibnames=99]{biblatex}
\AtEveryBibitem{%
  \clearfield{issn}%
  \iffieldundef{doi}{}{\clearfield{url}\clearfield{urldate}}%
}
\makeatletter
\let\aliascnt@PackageWarning\PackageWarning
\def\PackageWarning#1#2{}
\usepackage{aliascnt}
\let\PackageWarning\aliascnt@PackageWarning
\makeatother
\usepackage[%
pdfusetitle,
colorlinks=true,
citecolor=blue,
linkcolor=blue,
urlcolor=blue]{hyperref}
\usepackage{cleveref}
\usepackage{microtype}
\usepackage{tikz}
\usepackage{interval}
\intervalconfig{soft open fences}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}

\crefname{equation}{}{}
\crefname{figure}{figure}{figures}
\AtBeginDocument{}

\newlist{step}{enumerate}{1}
\setlist[step]{label=(\roman*), ref=(\roman*)}
\crefname{stepi}{step}{steps}
\Crefname{stepi}{Step}{Steps}

\newlist{cond}{enumerate}{1}
\setlist[cond]{label=\arabic*., ref=\arabic*}
\crefname{condi}{condition}{conditions}
\Crefname{condi}{Condition}{Conditions}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\calB}{\mathcal{B}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calJ}{\mathcal{J}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calR}{\mathcal{R}}

\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\trace}{tr}
\DeclareMathOperator{\dist}{dist}

\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\DeclarePairedDelimiter{\pointnorm}{\lvert}{\rvert}
\DeclarePairedDelimiterX{\inner}[2]{\langle}{\rangle}{#1,#2}

\newcommand{\wt}[1]{\widetilde{#1}}

\DeclarePairedDelimiterXPP{\Cc}[1]{C_c^\infty}{(}{)}{}{#1}

%% file: macros.tex
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\calG}{\mathcal{G}}
\newcommand{\calI}{\mathcal{I}}
\newcommand{\calK}{\mathcal{K}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calP}{\mathcal{P}}
\newcommand{\calS}{\mathcal{S}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\calU}{\mathcal{U}}
\newcommand{\calW}{\mathcal{W}}

\DeclareMathOperator{\Met}{Met}
\DeclareMathOperator{\Diff}{Diff}
\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Scal}{Scal}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\Tr}{Tr}

\setlist*[step]{wide, itemsep=\medskipamount}

%% file: abstract.tex
\begin{abstract}
\noindent
We prove that on any closed connected surface, a generic smooth
Riemannian metric is determined up to isometry by the spectrum
of its Laplace--Beltrami operator among all closed connected
Riemannian manifolds. More precisely, the set of spectrally
determined metrics is a dense $G_\delta$ set in the $C^\infty$
topology, even when both the conformal class and the total area
are prescribed. The proof combines a Baire category argument
with semiclassical analysis of higher order variations of
spectral traces under conformal perturbations. The resulting
trace formulas allow us to compare the perimeters of short
geodesic triangles and recover the Riemannian geometry.
\end{abstract}

%% file: intro.tex
\section{Introduction}\label{sec:introduction}

Inverse spectral problems were popularized in the 1966 article ``Can one hear the shape of a drum?'' of Mark Kac \cite{Kac66}. The question was whether the Dirichlet eigenvalues of a bounded planar domain (the membrane of the drum) determine the shape of the domain. The answer is negative in general \cite{GWW92}.

The analogous question on a closed Riemannian manifold $(X,g)$ is whether the eigenvalues of the Laplace-Beltrami operator, i.e.\ the spectrum $\spec(\Delta_g)$, determines $(X,g)$ up to isometry. This is not in general true, the first counterexamples were given in \cite{Mil64} where two nonisometric tori of dimension $16$ having the same spectrum were constructed.

In this article we study the case of surfaces, that is, two-dimensional manifolds. We prove that on every closed connected surface a generic metric is determined up to isometry by these eigenvalues. We may prescribe both the conformal class and the area of the metric. A similar result in higher dimensions is discussed in the companion article \cite{OSY26}.

\subsection{Main result}

Throughout, all manifolds and metrics are smooth, and \emph{closed} means compact without boundary. We allow nonorientable surfaces. For a closed Riemannian manifold $(S,\eta)$, let $\spec(\Delta_\eta)$ denote the spectrum of the nonnegative Laplace--Beltrami operator on functions, with eigenvalues counted with multiplicity. Two Riemannian manifolds with the same spectrum are called \emph{isospectral}.

Let $X$ be a closed connected surface. We say that a metric $g$ on $X$ is \emph{spectrally determined}, or simply \emph{determined}, if for every closed connected Riemannian manifold $(Y,b)$,
\begin{equation*}
  \spec(\Delta_g)=\spec(\Delta_b)
  \quad\Longrightarrow\quad (X,g)\text{ and }(Y,b)\text{ are isometric}.
\end{equation*}
Neither the dimension nor the diffeomorphism type of $Y$ is prescribed. By the leading term of the heat trace expansion (\cref{prop:heat-trace}), any $(Y,b)$ isospectral to $(X,g)$ is a surface of the same area.

We equip the space $\calM=\Met(X)$ of Riemannian metrics on $X$ with the $C^\infty$ topology. For $g_0\in\calM$ and $A>0$, write
\begin{equation*}
  [g_0]=\{e^{2u}g_0:u\in C^\infty(X,\R)\},
  \qquad
  \calM_A=\{g\in\calM:\area_g(X)=A\}.
\end{equation*}
We give subsets of $\calM$ the relative topology. The group $\Diff(X)$ of diffeomorphisms acts by pullback. We use the quotient topology on the spaces of isometry classes.

\begin{theorem}\label{prop:main}
  Let $X$ be a closed connected smooth surface, $g_0\in\calM$ and $A>0$. Denote by $\calD\subset\calM$ the set of spectrally determined metrics. Then $\calD\cap Z$ is a dense $G_\delta$ set in $Z$ for each of the following choices of $Z$.
  \begin{enumerate}
    \item\label{item:main-all} The space $\calM$ of all smooth Riemannian metrics on $X$.
    \item\label{item:main-conformal} The conformal class $[g_0]$.
    \item\label{item:main-area} The space $\calM_A$ of metrics of area $A$.
    \item\label{item:main-conformal-area} The space $[g_0]\cap\calM_A$ of metrics of area $A$ conformal to $g_0$.
  \end{enumerate}
  Moreover, in each of the following quotient spaces the subset consisting of isometry classes of determined metrics is a dense $G_\delta$.
  \begin{enumerate}[resume]
    \item\label{item:main-quotient} $\calM/\Diff(X)$.
    \item\label{item:main-quotient-area} $\calM_A/\Diff(X)$.
  \end{enumerate}
\end{theorem}

\Cref{item:main-all,item:main-conformal} have been formalized in Lean~4~\cite{OSY26Lean}, with $(Y,b)$ in the definition of a determined metric ranging only over closed connected surfaces.

\subsection{Earlier work}

There is a large literature on the inverse problem of determining a
Riemannian manifold from its spectrum. This includes positive results
showing that certain manifolds are determined up to isometry by their
spectra, possibly within a prescribed class, locally, or along
isospectral deformations, as well as negative results giving
constructions of nonisometric isospectral manifolds. We will briefly
discuss some results of this type, focusing on the case of closed
manifolds. Surveys with many further references, including results
for domains with boundary, are given in
\cite{Gor00, Zel04, GPS05, DH12, NRR23, LL24}.

\subsubsection{Positive results}

The positive results often make use of spectral invariants arising
from the following functions or distributions, where the eigenvalues
$\lambda_j$ of the nonnegative Laplacian $\Delta_g$ are repeated
according to their multiplicities:
\begin{itemize}
\item the \emph{eigenvalue counting function}
\[
N(t) = \#\{j : \lambda_j \leq t\},
\]
\item the \emph{heat trace}
\[
H(t) = \sum_j e^{-t\lambda_j},
\]
\item the \emph{wave trace}
\[
W(t) = \sum_j e^{it\sqrt{\lambda_j}}.
\]
\end{itemize}
Typical spectral invariants arise from the asymptotics of the
eigenvalue counting function or the heat trace, or from the
singularities of the wave trace.

The monograph \cite{BGM71} gives early spectral characterization
results for constant curvature metrics in low dimensions based on
heat invariants. The works \cite{Tan73, Tan80} extend these results,
and in particular show that round spheres are spectrally determined
in dimensions up to six and locally spectrally determined in all
dimensions. Generic spectral uniqueness within the class of flat tori was proved in
\cite{Wol78}, and spectral uniqueness for
three-dimensional flat tori was established in \cite{Sch97}.
Spectral characterization results for certain lens spaces, as well
as local spectral uniqueness results for flat metrics and the
Fubini--Study metric within the class of K\"ahler metrics, are given
in \cite{IY79, Kuw80, Tan82}. Spectral determination of generic
hyperbolic surfaces within this class was proved in \cite{Wol79} via the Selberg
trace formula. On a closed surface, isospectral classes of metrics are compact in the $C^\infty$ topology up to isometry \cite{OPS88}.

Wave trace results and the Duistermaat--Guillemin trace formula
were employed in \cite{GK80} to establish spectral rigidity for
isospectral deformations of negatively curved closed surfaces.
This was extended to all dimensions in \cite{CS98}, and to closed
surfaces with Anosov geodesic flow in \cite{PSU14}.
Isospectral deformations of generic Liouville metrics on the two-torus within a fixed conformal class are studied in \cite{HKLV25}.
Local spectral uniqueness for hyperbolic manifolds was proved
in \cite{Sha09}. Wave trace methods were also used in \cite{Zel98}
to establish spectral uniqueness within a class of real analytic
surfaces of revolution.

For left-invariant or bi-invariant metrics on certain compact Lie
groups, \cite{GSS10, Lau19a, Lau19b} prove local and global spectral
uniqueness results within the class of left-invariant metrics.
More recently, \cite{LSS24} establishes spectral determination up
to universal Riemannian cover for certain Thurston geometries
within the class of locally homogeneous three-manifolds, and
\cite{LR25a, LR25b} gives spectral uniqueness results for compact
irreducible symmetric spaces within families of homogeneous
metrics. The recent preprint \cite{LX26} announces spectral
uniqueness of complex projective spaces with the Fubini--Study
metric within the class of compact K\"ahler manifolds. In complex dimension at most six this was proved in \cite{Tan73}.

We also mention the Hexagon preprint \cite{Hu26}, which announces a result for spectral determination of generic planar convex domains.

\subsubsection{Negative results}

The first examples of nonisometric isospectral manifolds were
constructed in \cite{Mil64}, consisting of a pair of
16-dimensional flat tori. Such examples were subsequently
obtained for hyperbolic manifolds \cite{Vig80} and lens spaces
\cite{Ike80}. Isospectral nonisometric flat tori exist already
in dimension four \cite{Sch90, CS92}, and examples of
isospectral nonisometric flat three-manifolds with different
topology were given in \cite{DR04}.

A systematic method for constructing isospectral manifolds
as quotients of a common Riemannian covering manifold was
introduced in \cite{Sun85}. This method and its generalizations
have led to numerous examples, including isospectral closed
hyperbolic surfaces \cite{Bus86} and arbitrarily large families
of isospectral locally symmetric manifolds \cite{McR14}.
The first nontrivial continuous isospectral deformations
of metrics on closed manifolds were constructed in
\cite{GW84} in the setting of compact solvmanifolds.

The above constructions yield manifolds that are locally
isometric. The first examples of isospectral closed manifolds
with different local geometries were given in \cite{Gor93},
and continuous isospectral deformations with varying local
geometry and scalar curvature were obtained in \cite{GGSWW98}.
The first examples of isospectral metrics on simply connected
closed manifolds were constructed in \cite{Sch99}, followed by examples on spheres \cite{Gor01, Sza01, Sch01b}. In particular, nonisometric isospectral metrics exist on $S^5$, and nontrivial continuous isospectral deformations exist on $S^7$ \cite{Sch01b}.

Further constructions include isospectral left-invariant metrics on compact Lie groups \cite{Sch01a, Pro05} and isospectral simply connected normal homogeneous spaces \cite{Sut02}. Conformally equivalent isospectral pairs go back to \cite{BT87}. They were studied systematically in \cite{BPY89}, and continuous families were obtained in \cite{BG90}. Later examples include pairs that are not locally isometric \cite{Sch01a} and pairs on simply connected manifolds \cite{GS03}.

The construction in \cite[Theorem 4.18]{Y26} also yields nonisometric isospectral metrics of the same area on the two-torus within a single conformal class.

\subsection{Provenance statement}

This article was motivated by questions that arose in the work of the third author on the inverse problem for wave equations with disjoint data \cite{Y26}. In that work, the counterexamples for disjoint data uniqueness were examples of nonisometric isospectral manifolds. The search of further counterexamples in different topologies eventually led also to spectral determination results. In discussions with GPT 6.2 and 6.3 Astra, the third author obtained a sequence of partial results eventually leading to the results in this article. The companion article \cite{OSY26} gives similar results for manifolds in dimension three and higher.

The first and second authors joined the project in order to produce a Lean formalization~\cite{OSY26Lean} of \cref{item:main-all,item:main-conformal} of \cref{prop:main}, in the form stated after the theorem, and to verify and understand elements of the proof. Claude Opus 5.5 and 5.6 were used for the comparator challenge to produce the Lean code that was used for this verification. The Lean comparator challenge file has been human curated.

\subsection{Acknowledgements}

L.O. was supported by the European Research Council
of the European Union, grant 101086697 (LoCal),
and the Research Council of Finland, grant 347715.
M.S.\ was partially supported by the European Research Council (ERC AdG 101266232, NETCaP). All authors are also supported by the Research Council of Finland, grants
359182, 359208 (Flagship of Advanced Mathematics for Sensing Imaging and Modelling).
Views and opinions expressed are those of the authors only and do not
necessarily reflect those of the European Union or the other funding
organizations.
Neither the European Union nor the granting authority can be held responsible for them.

\subsection{Organization of the paper}

\Cref{sec:overview} gives an overview of the proof of \cref{prop:main}. \Cref{sec:reduction} reduces the theorem to an isometry criterion (\cref{prop:isometry-criterion}). In \cref{sec:perimeters} we show that the perimeters of geodesic triangles determine short distances (\cref{prop:perimeters-to-distances}) and reduce the criterion to the existence of maps that preserve these perimeters on finite sets (\cref{prop:finite-sets}). In \cref{sec:preservation} we construct these maps using the comparison stated in \cref{sec:comparison} (\cref{prop:comparison}) and the concentration result of \cref{sec:concentration} (\cref{prop:concentration}).

To follow the argument through \cref{sec:preservation} one may take the auxiliary results of \cref{sec:countable-cover,sec:heat-invariants}, \cref{prop:comparison} and the filter estimates of \cref{prop:filters} as given.

\Cref{sec:kernels} gives the kernel and trace formulas and proves \cref{prop:heat-trace} and \cref{prop:filters}. \Cref{sec:local-tests,sec:wave} treat the local and wave measurements, respectively. \Cref{sec:one-comparison} completes the proof of \cref{prop:comparison}. We prove \cref{prop:countable-cover} in \cref{sec:proof-countable-cover} and \cref{prop:heat-bound} in \cref{sec:proof-heat-bound}.

To see first how the estimates give the simultaneous comparison, one may go from \cref{sec:background-metrics} to \cref{sec:one-comparison}, consulting the statements of the results in \cref{sec:kernels,sec:local-tests,sec:wave} as needed.

%% file: overview.tex
\section{Overview of the proof}\label{sec:overview}

The main point is to prove density in each conformal class (\cref{item:main-conformal} of \cref{prop:main}). Density in the full space follows by approximating each metric within its own conformal class. Constant rescaling preserves spectral determination, so we can also prescribe the area.

\subsection*{Why we can perturb the metric.}
The data consist of the spectrum of a single metric. How can we use the spectra of nearby metrics? Suppose that the determined metrics fail to be dense in $[g_0]$. There is then a nonempty relatively open set in $[g_0]$ in which every metric has a nonisometric isospectral partner. We can make a small conformal change of a metric in this set and choose a partner afterwards. A priori even the surface carrying the partner could depend on the change.

In \cref{sec:reduction} we write the set of undetermined metrics as a countable union of closed sets invariant under pullbacks. This gives the $G_\delta$ assertions, including those in the quotient spaces. For each closed set we fix the surface $Y$ carrying the partners, impose bounds on the metrics on $Y$ and require a quantitative separation from isometry. The heat invariants give the compactness needed to pass to limits of such pairs.

Since these closed sets cover a nonempty relatively open subset of $[g_0]$, one of them has nonempty relative interior by the Baire category theorem. A second application gives a nonisometric isospectral pair $(X,g)$, $(Y,b)$ with the following property. Given any neighborhood of $b$, every sufficiently small conformal perturbation of $g$ has an isospectral partner in that neighborhood satisfying the same bounds. Thus we can fix both $g$ and $b$ before choosing the perturbations. We will show that this property forces the two surfaces to be isometric.

\subsection*{The geometric problem.}
For each finite set $D\subset X$ we seek a map $F_D\colon D\to Y$ preserving the perimeters of sufficiently short geodesic triangles with vertices in $D$. It suffices to do this for triangles whose angles are close to those of one fixed scalene Euclidean triangle, which we can choose nearly equilateral. The upper bound on the perimeter and the neighborhood of the three angles must be independent of $D$.

To see why this suffices, suppose we have found the maps $F_D$. Each perimeter identity is a closed condition on just three values of a map. Thus compactness of $Y^X$ gives a single map $F\colon X\to Y$ satisfying all the identities, even if the maps $F_D$ disagree on overlaps.

For each pair of points, call the change in their distance under $F$ the \emph{distance error}. Since $F$ preserves the perimeters of the triangles under consideration, the three distance errors sum to zero around each such triangle. If we move one vertex slightly, the changes in the errors on the two adjacent sides must therefore cancel. In \cref{sec:perimeters} we use this observation to show that, with one endpoint fixed, the error is locally constant in the other endpoint on a small punctured ball. Connectedness and symmetry then give the same error on all three sides of a sufficiently small triangle, so the error is zero. We obtain a local isometry without assuming continuity of the map. Equality of areas gives a global isometry.

For a given $D$ we must use the same image of a point in every triangle having it as a vertex. If we perturbed the metric separately for each triangle, we would have no control over how the corresponding points on $Y$ are related. We therefore mark all the points of $D$ in a single perturbation at each scale.

\subsection*{Two measurements of the same perturbation.}
We use conformal changes of the form
\begin{equation*}
  g_h=(1+\tau V_h)g,
\end{equation*}
where $\tau=h^M$ and $V_h$ is a sum of functions oscillating on the scale $h$. We work along a sequence of scales $h\downarrow0$, choosing a positive even integer $M=M(h)$ tending to infinity so that $g_h\to g$ smoothly. For a metric $\eta$ on either surface and a test function $F\in\Cc[\big]{\rinterval{0}{\infty}}$, consider
\begin{equation*}
  4\pi h^2\sum_{\lambda\in\spec(\Delta_\eta)}
  F(h^2\lambda).
\end{equation*}
We allow $F$ to be complex-valued and to depend on $h$. Holding $h$ and $F$ fixed, we expand this sum with respect to the conformal factor.

How do triangles enter the expansion? On a surface $S$, a conformal change preserves the Dirichlet integral
\begin{equation*}
  \int_S \pointnorm{\nabla_\eta f}_\eta^2\,dA_\eta.
\end{equation*}
Thus if $v$ is a smooth function on $S$, $t$ is small and $f$ is an eigenfunction with eigenvalue $\lambda$ for the metric $(1+tv)\eta$, then $h^2\Delta_\eta f=\mu(1+tv)f$ with $\mu=h^2\lambda$. In \cref{sec:spectral-traces} we express the coefficient of $t^k$ in the spectral sum as an integral of traces of products. In each product $k$ multiplications by $v$ alternate with $k$ functions of $h^2\Delta_\eta$.

For $k=3$, let $K_1,K_2,K_3$ be the integral kernels of the three functions of $h^2\Delta_\eta$ with respect to $dA_\eta$. The trace of the product is
\begin{equation*}
  \int_{S^3} v(x)K_1(x,y)\,v(y)K_2(y,z)\,v(z)K_3(z,x)
  \,dA_\eta(x)\,dA_\eta(y)\,dA_\eta(z).
\end{equation*}
The points $x,y,z$ range independently over the surface $S$. Taking the trace closes the chain of kernels $x\to y\to z\to x$, with one factor of $v$ at each point.

We use two choices of test function to study this cubic term.
\begin{enumerate}
  \item For a \emph{local measurement} we prescribe a smooth weight $\chi=-F'$ of compact support in $\ointerval{0}{\infty}$. Suitable choices give integrals of products of three functions, obtained by filtering $v$ in frequency, evaluated at the same point. We use these to locate the marks on $Y$.
  \item For a \emph{wave measurement} we take an oscillatory $F$ depending on $h$. The three functions are evaluated at the vertices of a geodesic triangle. We use these measurements to compare perimeters.
\end{enumerate}

Why do we study the cubic term? For the local measurements we will maximize a cubic integral under a quadratic constraint. As we explain below, this favors concentration at a single point. For the wave measurements the quadratic term corresponds to a closed path consisting of two geodesic segments. If the path is sufficiently short, the second segment must retrace the first. In the cubic term the wave can travel around a nondegenerate triangle.

For each choice of $F$ the spectral sums agree at $g_h$ and its isospectral partner $\gamma_h$. We cannot differentiate this equality to compare Taylor coefficients, since we have no regularity in the choice of $\gamma_h$. In \cref{prop:comparison} we will show how to compare the two kinds of cubic expressions along a common sequence $h\downarrow0$. We first describe how this comparison gives the maps $F_D$.

\subsection*{Marking a point.}
Write $Q_g=h\sqrt{\Delta_g}$, so that an eigenvalue $\lambda$ of $\Delta_g$ corresponds to the frequency $p=h\sqrt\lambda$. We assign to each point of $D$ one or more short frequency intervals near one, called \emph{labels}. The intervals are pairwise disjoint. With $N$ labels we take
\begin{equation*}
  V_h=\sum_{i=1}^N A_i(Q_g)u_{i,h},
  \qquad \norm{u_{i,h}}_2=1,
\end{equation*}
where the filter $A_i(Q_g)$ multiplies the component of frequency $p$ by $A_i(p)$, a smooth function supported in the $i$-th label.

Expanding the cubic term gives a sum over triples of labels. How can we distinguish the individual terms? By Fourier inversion, the integral of a product of three functions on the Euclidean plane involves triples of momenta with sum zero. Since the three momenta $\xi_1,\xi_2,\xi_3\in\R^2$ satisfy $\xi_1+\xi_2+\xi_3=0$, they are the directed sides of a triangle with vertices $0,\xi_1,\xi_1+\xi_2$ in the momentum plane.

Consider first momenta of length one. Two opposite momenta trace out a segment whose smallest enclosing disk has squared radius $1/4$. Three momenta with sum zero trace out an equilateral triangle, for which the squared radius is $1/3$. In \cref{sec:disk-exclusion} we show that if the configuration fits in a disk of squared radius strictly below $\inf\supp\chi$, its contribution is smaller than any power of $h$. Thus a weight $\chi$ supported near $1/3$ excludes the segment.

Since the labels are close to one, each momentum triangle is acute and its circumcircle bounds its smallest enclosing disk. There is a further cancellation when $q^2/4<\inf\supp\chi$ for each side length $q$. In \cref{sec:cubic-coefficient} we compute the leading cubic multiplier in polar coordinates about the circumcenter. The radial integral reduces to an endpoint term involving only the value of $\chi$ at the squared circumradius. We choose the labels so that the range of squared circumradii for each triple $(i,i,i)$ is disjoint from the ranges for all other triples.

This allows us to select the term with labels $(i,i,i)$. Up to a sign and a normalization, its leading part is
\begin{equation*}
  J_{i,h}^g(u)=h\int_X\bigl(a_i(Q_g)u\bigr)^3\,dA_g,
  \qquad a_i(p)=A_i(p)/p\quad(p>0).
\end{equation*}
The factor $1/p$ comes from the cubic multiplier. We set $a_i(0)=0$.

Why should maximizing $J_{i,h}^g$ on the unit sphere of real $L^2$ locate a point? A function of unit norm concentrated in a ball of radius $h$ can have size $1/h$, so the scaled integral can be of order one. If the function splits into two distant pieces of norms $s_1,s_2>0$, the two contributions scale as the cubes of these norms. Splitting reduces the largest possible value since
\begin{equation*}
  s_1^3+s_2^3<(s_1^2+s_2^2)^{3/2}.
\end{equation*}
In \cref{sec:concentration} we prove that, after passage to a subsequence, near maximizers concentrate on the scale $h$ about a single center, which may depend on $h$. The limiting supremum is positive and depends only on the filter. To mark a prescribed point of $X$ we take a maximizer of the corresponding functional on $\R^2$, called a \emph{Euclidean maximizer}, center a rescaled copy of it there and normalize it in $L^2$ to obtain $u_{i,h}$.

On $Y$ the comparison gives a background metric $\beta_h$ converging smoothly to $b$ and functions $z_1,\ldots,z_N$ depending on $h$ such that
\begin{equation*}
  J_{i,h}^{\beta_h}(z_i)=J_{i,h}^g(u_{i,h})+o(1),\qquad
  \sum_{i=1}^N\norm{z_i}_2^2\le N+o(1).
\end{equation*}
For each $i$ the suprema on the two surfaces have the same positive limit, and the trial function on $X$ nearly attains the supremum there. Homogeneity therefore gives $\norm{z_i}_2\ge1-o(1)$ for every $i$. Hence all the norms tend to one and, after normalization, all the $z_i$ are near maximizers. Passing to a common subsequence we obtain a limiting center in $Y$ for each label.

We reserve one label $c=c(x)$ for each $x\in D$ and denote its limiting center by $F_D(x)$. For every other label $i$ assigned to $x$ we arrange that we can also select the product with labels $(i,c,c)$. Our choice of Euclidean maximizers makes the scaled integral of this product on $X$ strictly positive in the limit. On $Y$ it would tend to zero if the two limiting centers were distinct. Thus all the labels assigned to $x$ give the same image $F_D(x)$.

\subsection*{Measuring a perimeter.}
Fix one of the short triangles with vertices in $D$ whose perimeter we wish to preserve. Denote its perimeter by $T$. For the wave measurement we take
\begin{equation*}
  F(r^2)=h^{1/2}\omega(r)e^{-irT/h},
  \qquad r\ge0,
\end{equation*}
where $\omega$ is a smooth nonnegative weight supported near $1/\sqrt3$. A wave traveling along the sides of a triangle of perimeter $\calP$ gives the oscillatory factor
\begin{equation*}
  e^{ir(\calP-T)/h}
\end{equation*}
in the cubic coefficient. Integration in $r$ suppresses contributions from triangles whose perimeters stay away from $T$.

The labels restrict the angles at the vertices. Indeed, the differential of $r\calP$ with respect to a vertex is the difference of the incoming and outgoing momenta of length $r$. At a vertex of interior angle $\alpha$ this difference has length $q=2r\cos(\alpha/2)$ (\cref{fig:wave-turns}). At a reversal its length is $2r$.

\begin{figure}[tbp]
  \centering
  \input{wave-turns.tikz}
  \caption{Momentum changes at a reversal (left), of length $2r$, and at a vertex of a triangle (right), of length $q=2r\cos(\alpha/2)$.}
  \label{fig:wave-turns}
\end{figure}

Rescale by $h$ about each mark. At a vertex $x$ the linear term in the expansion of the perimeter gives the factor $e^{ir\,d_x\calP(Z)}$ in the rescaled variable $Z$. Integrating in $Z$ gives, to leading order, the Fourier transform of the limiting profile of the filtered function at a momentum of length $q$. For a nonzero contribution this length must belong to the corresponding label. At $r=1/\sqrt3$ an angle $\alpha=\pi/3$ gives $q=1$ and a reversal gives $q=2/\sqrt3$. Thus frequencies near one allow nearly equilateral triangles and exclude reversals.

Choose $r_0$ near $1/\sqrt3$, take $\omega$ positive at $r_0$ and center three labels at the values $2r_0\cos(\alpha/2)$ for the three angles of the prescribed triangle. Here we see why we chose a scalene model triangle. The three angles are distinct, so the three labels can be disjoint.

On $X$ we choose the Euclidean maximizers with nonnegative Fourier transforms, strictly positive at the momenta $\xi$ for which $\pointnorm{\xi}$ is in the interior of the corresponding label. Together with a positivity property of the wave kernel this gives a nonzero limiting contribution from the prescribed triangle. All other nonzero limiting contributions have the same complex phase.

The comparison in \cref{prop:comparison} will give the same nonzero limit on $Y$. There $V_h$ is replaced by the sum of the $A_i(Q_{\beta_h})z_i$ up to a remainder. The wave kernel can be of order $h^{-3}$. To discard the remainder and localize the filtered functions to the marks, we will need to know how close the normalized $z_i$ are to attaining their suprema. We obtain this estimate in \cref{sec:locating-marks} and use it in \cref{sec:wave-form}.

There is a further difficulty on $Y$. Both the centers and the metric vary with $h$. Even if the limiting perimeter is $T$, the difference from $T$ divided by $h$ need not tend to zero. The individual terms in the wave measurement may therefore have no limits. But their sum has a nonzero limit, and every term with limiting perimeter different from $T$ tends to zero. Since the kernel is supported on nondegenerate triangles, some three distinct images of marks must form a triangle of perimeter $T$ in $(Y,b)$.

\subsection*{Identifying the vertices.}
Several triangles can have the same perimeter. How do we know that the triangle detected on $Y$ has the three intended vertices?

\looseness=-1 For a set $D$ of $m$ points we use $m^3+1$ different weights at time $T$. We thus repeat the measurement $m^3+1$ times. For each repetition we choose a new central value of $r$ and assign three new labels to the prescribed vertices. We choose the labels for all repetitions of all triangles in advance and include them in the same $V_h$.

Suppose that a detected triangle uses a label outside the three assigned to a repetition. Put a vertex with such a label first. At this vertex $\cos(\alpha/2)=q/(2r)$. Varying the central value of $r$ for the repetition rescales its three labels together and leaves the outside label fixed. We use this freedom to make the sets of possible values of this ratio disjoint for different repetitions of the same triangle. In \cref{prop:choice-of-labels} we will show that this can be done while meeting the requirements on the local measurements.

The ordered triple of marks determines the angle at the first vertex, since the map $F_D$ is common to all the repetitions. Thus each ordered triple can occur in this way at most once. There are at most $m^3$ such triples. In at least one repetition the detected triangle therefore uses only the intended labels. Its vertices are distinct, so it uses each of the three once. This gives the required perimeter identity.

\subsection*{Comparing the cubic coefficients.}
We now explain the main difficulty in proving the simultaneous comparison. On $X$ we expand the spectral sums about $g$. The bounds imposed on the partners in \cref{sec:reduction} allow us to write $\gamma_h$ on $Y$ as a conformal multiple of a metric from a fixed compact family. Smoothing this conformal factor gives the background metric $\beta_h$ about which we expand. We write
\begin{equation*}
  \gamma_h=(1+u_<+\tau W)\beta_h,
\end{equation*}
where $u_<$ has low frequencies. We will obtain the functions $z_i$ from $W$. Although $V_h$ has frequencies only in the labels, $W$ may have arbitrarily high frequencies.

Dividing by $\tau^3$ to compare the cubic terms leaves a factor $1/\tau$ in front of the term quadratic in $W$. The wave reverses direction at both vertices of the corresponding path, so each momentum change has length $2r$. Since $2r>1.07$ on the support of $\omega$, we can restrict both arguments of the quadratic form to frequencies at least $1.07$, up to negligible errors. All the labels lie below $1.07$, so the corresponding term on $X$ is negligible.

We estimate the discarded terms to arbitrarily high order in $h$ with $M$ fixed. Only then do we choose $h=h_M$ sufficiently small that these errors remain negligible after division by $\tau$.

Let $E(1.07)$ denote the squared $L^2$ norm of the part of $W$ with frequencies at least $1.07$. By \cref{prop:wave-measurement}, the quadratic form has norm $O(h^{-1/2})$. After the restriction and division by $\tau^3$ the quadratic term is therefore bounded by
\begin{equation*}
  C h^{-1/2} E(1.07)/\tau.
\end{equation*}
The estimate $E(1.07)\le C\tau h$ would thus reduce the error to $O(h^{1/2})$.

The local measurements also tell us how much of $W$ lies in a given frequency range. In \cref{sec:one-comparison} we first use their quadratic terms to show that, apart from low frequencies, $W$ is concentrated near the labels. We then exploit the gap between $1/4$ and $1/3$ by choosing a nonzero nonnegative weight $\chi$ supported in $\ointerval{1.03^2/4}{1.07^2/4}$. This interval lies below the squared circumradii of all triples of labels, so by \cref{sec:cubic-coefficient} the leading cubic multiplier vanishes on these triples.

The leading quadratic multiplier is positive for $p\ge1.07$ but tends to zero as $p\to\infty$. We keep the perturbation fixed and vary the measurement scale. This brings successive frequency bands into $\interval{1.07}{2\cdot1.07}$, where the multiplier has a positive minimum. Summing the estimates gives the required bound on $E(1.07)$.

\subsection*{The norm bound.}
In locating the marks we used the cubic integrals to bound each $\norm{z_i}_2$ from below. Where does the upper bound on the sum of their squares come from?

Let $w$ be the part of $W$ retained after cutting off low and high frequencies. Among all representations
\begin{equation*}
  w=\sum_{i=1}^N A_i(Q_{\beta_h})z_i+hz
\end{equation*}
we choose one minimizing $\sum_{i=1}^N\norm{z_i}_2^2+\norm{z}_2^2$. The remainder $hz$ allows us to represent $w$ even at frequencies where all the filters vanish.

By orthogonality, we can minimize separately on each eigenspace of $Q_{\beta_h}$. Since the filters act by scalars there, the minimum is a weighted sum of the squared norms of the frequency components of $w$. In \cref{sec:norm-bound} we choose an $h$-dependent local test for which the leading term of the quadratic coefficient is one half of this minimum.

On $X$ the functions $u_{i,h}$ have unit norm and represent $V_h$ with zero remainder. Thus the minimum is at most $N$. Comparing the quadratic coefficients and estimating the errors, we obtain on $Y$
\begin{equation*}
  \sum_{i=1}^N\norm{z_i}_2^2+\norm{z}_2^2\le N+o(1).
\end{equation*}
We use the same minimizing functions $z_i$ in both cubic measurements.

%% file: wave-turns.tikz
\begingroup
\begin{tikzpicture}[
  x=2.2cm,
  y=2.2cm,
  line cap=round,
  line join=round,
  every node/.style={font=\small}
]
  \tikzset{
    path side/.style={draw=black, line width=0.8pt},
    direction/.style={draw=black, line width=0.8pt, -latex},
    momentum change/.style={draw=orange!90!black, line width=1.3pt, -latex},
    angle sector/.style={draw=blue!70!black, fill=blue!11, line width=0.5pt}
  }

  \begin{scope}[shift={(-1.35,0)}]
    \draw[direction] (-0.94,0.08) -- (0.17,0.08);
    \draw[direction] (0.17,0.08) -- (0.94,0.08) -- (0.94,-0.08) -- (-0.17,-0.08);
    \draw[path side] (-0.17,-0.08) -- (-0.94,-0.08) -- (-0.94,0.08);
    \draw[momentum change] (-0.94,0) -- (0.22,0);
    \fill (-0.94,0) circle[radius=1.6pt];
    \fill (0.94,0) circle[radius=1.6pt];
    \node[anchor=east] at (-0.99,0) {$x$};
    \node[anchor=west] at (0.99,0) {$y$};
    \node[orange!90!black, anchor=south] at (-0.36,0.12) {$2r$};
    \node[anchor=north] at (0,-0.12) {$d$};
    \node[anchor=base] at (0,-0.94) {Length $2d$};
  \end{scope}

  \begin{scope}[shift={(1.35,0)}]
    \coordinate (x) at (-0.92,-0.52);
    \coordinate (y) at (1.01,-0.52);
    \coordinate (z) at (-0.15,0.8137);
    \draw[angle sector] (x) -- ++(0:0.405) arc[start angle=0, end angle=60, radius=0.405] -- cycle;
    \foreach \from/\to in {x/y,y/z,z/x} {
      \path (\from) -- coordinate[pos=0.58] (tip) (\to);
      \draw[direction] (\from) -- (tip);
      \draw[path side] (tip) -- (\to);
    }
    \draw[momentum change] (x) -- ++(30:1.005);
    \fill (x) circle[radius=1.6pt];
    \fill (y) circle[radius=1.6pt];
    \fill (z) circle[radius=1.6pt];
    \node[anchor=east] at (-0.97,-0.52) {$x$};
    \node[anchor=west] at (1.06,-0.52) {$y$};
    \node[anchor=west] at (-0.10,0.86) {$z$};
    \node[blue!70!black] at (-0.40,-0.378) {$\alpha$};
    \node[orange!90!black] at (0.10,0.07) {$q$};
    \node[anchor=base] at (0,-0.94) {Perimeter $T$};
  \end{scope}
\end{tikzpicture}
\endgroup

%% file: reduction.tex
\section{Reduction to an isometry criterion}\label{sec:reduction}

In this \namecref{sec:reduction}, we reduce \cref{prop:main} to a criterion for two isospectral surfaces to be isometric (\cref{prop:isometry-criterion}). The main step is the proof of density in a conformal class. We argue by contradiction: if density fails, then every metric in some nonempty relatively open subset of a conformal class has a nonisometric isospectral partner. In \crefrange{sec:countable-cover}{sec:limiting-partner}, we extract from these metrics and their partners a single pair of nonisometric surfaces that satisfies the hypotheses of the criterion. This contradicts the criterion, which is stated in \cref{sec:isometry-criterion}. \Cref{prop:main} is proved in \cref{sec:proof-main}.

\subsection{The isometry criterion}\label{sec:isometry-criterion}

Let $Y$ be a closed connected smooth surface, and fix a smooth background metric on $Y$, with respect to which the $C^s$ and Sobolev norms are defined. Let $\calK$ be a compact subset of $\Met(Y)$ in the $C^\infty$ topology, and let $j_*$ be a positive integer. The \emph{comparison class} $\calG=\calG(\calK,j_*)$ consists of all metrics on $Y$ that admit a representation
\begin{equation}\label{eq:comparison-class}
  \gamma=\rho b_*,\quad b_*\in\calK,\quad
  \rho\in C^\infty(Y,\R),\quad
  j_*^{-1}\le\rho\le j_*,\quad \norm{\rho}_{C^1}\le j_*.
\end{equation}
Here $\calK$ and $j_*$ are fixed, whereas $b_*$ and $\rho$ are allowed to vary. The bounds in \cref{eq:comparison-class} control only $\rho$ and its first derivatives. The higher derivatives of $\rho$ are controlled in terms of the spectrum by the estimate stated in \cref{sec:heat-invariants}.

\begin{proposition}\label{prop:isometry-criterion}
  Let $(X,g)$ and $(Y,b)$ be isospectral closed connected smooth Riemannian surfaces. Fix a comparison class $\calG$ on $Y$ as in \cref{eq:comparison-class} with $b\in\calG$. Suppose that for every $C^\infty$ neighborhood $V$ of $b$ in $\Met(Y)$ there is a neighborhood $U$ of $g$ in its conformal class $[g]$ such that
  \begin{equation*}
    \text{for every }g'\in U\text{ there exists }\gamma\in V\cap\calG
    \text{ with }\spec(\Delta_{g'})=\spec(\Delta_\gamma).
  \end{equation*}
  Then $(X,g)$ and $(Y,b)$ are isometric.
\end{proposition}

The proof is given in \cref{sec:proof-isometry-criterion}. We first obtain a local isometry from identities for the perimeters of small triangles, and then use the equality of the areas to show that it is a global isometry.

The order of the quantifiers in \cref{prop:isometry-criterion} is important. The neighborhood $U$ may depend on $V$, and the metric $\gamma$ may be chosen separately for each $g'\in U$, without any regularity assumption on this choice. On the other hand, the surface $Y$ and the comparison class $\calG$ are fixed.

\subsection{A countable cover of the comparison metrics}\label{sec:countable-cover}

To apply the Baire category theorem, we need a countable cover of all closed connected Riemannian surfaces, up to isometry, by comparison classes. Locally, only finitely many parameters are needed to describe a metric up to diffeomorphisms and conformal changes. Therefore, the compact family $\calK$ in each class can be taken from a finite-dimensional space of symmetric two-tensors.

We use the fact that $\Met(Y)$ is metrizable and second countable in the smooth topology. Indeed, by recording the metric coefficients and all their coordinate derivatives on finitely many compact coordinate neighborhoods that cover $Y$, we obtain an embedding of $\Met(Y)$ in a countable product of separable metric spaces of continuous functions with the uniform norm.

\begin{lemma}\label{prop:countable-cover}
  There is a countable family of pairs $(Y_\nu,\calG_\nu)$, where each $Y_\nu$ is a closed connected smooth surface and each $\calG_\nu$ is a comparison class on $Y_\nu$ of the form~\labelcref{eq:comparison-class}, such that every closed connected smooth Riemannian surface is isometric to some $(Y_\nu,\gamma)$ with $\gamma\in\calG_\nu$.
\end{lemma}

The proof is given in \cref{sec:proof-countable-cover}.

\subsection{The heat invariants}\label{sec:heat-invariants}

The heat trace is used mainly for two purposes: to show that an isospectral partner of a surface is itself a surface of the same area, and to bound the derivatives of the conformal factor of the partner in \cref{eq:comparison-class}.

\begin{lemma}\label{prop:heat-trace}
  Let $(Y,\gamma)$ be a closed smooth Riemannian manifold of dimension $n$.
  \begin{enumerate}
    \item\label{item:heat-trace-volume} As $t\downarrow0$,
      \begin{equation*}
        \Tr e^{-t\Delta_\gamma}
        \sim (4\pi t)^{-n/2}\vol_\gamma(Y).
      \end{equation*}
      In particular, the spectrum determines the dimension and the volume.
    \item\label{item:heat-trace-surface} If $n=2$, there are coefficients $I_m(\gamma)$ such that for every integer $N\ge0$,
      \begin{equation*}
        4\pi t\Tr e^{-t\Delta_\gamma}
        =\sum_{m=0}^N t^m I_m(\gamma)+O(t^{N+1}).
      \end{equation*}
      The first two are $I_0(\gamma)=\area_\gamma(Y)$ and $I_1(\gamma)=\tfrac{1}{3}\int_Y\kappa_\gamma\,dA_\gamma$, where $\kappa_\gamma$ is the Gaussian curvature.
    \item\label{item:heat-trace-continuity} On a surface each $I_m$ is determined by the spectrum and is continuous on $\Met(Y)$ in the $C^\infty$ topology.
  \end{enumerate}
\end{lemma}

The proof is given in \cref{sec:heat-trace}. We call the coefficients $I_m(\gamma)$ the \emph{heat invariants} of the surface $(Y,\gamma)$. For the metrics in a comparison class, the following \namecref{prop:heat-bound} relates the invariants $I_m$ with $m\ge3$ to the Sobolev norms of the conformal factors.

\begin{lemma}\label{prop:heat-bound}
  Let $Y$ be a closed connected smooth surface and fix a comparison class~\labelcref{eq:comparison-class} on $Y$. For each integer $m\ge3$ there are constants $c_m,C_m>0$ such that for every representation $\gamma=\rho b_*$ satisfying \cref{eq:comparison-class},
  \begin{equation}\label{eq:heat-bound}
    c_m\norm{\rho}_{H^m}^2-C_m\le (-1)^m I_m(\gamma)
    \le C_m(1+\norm{\rho}_{H^m}^2).
  \end{equation}
  The constants may depend on $m,\calK,j_*$ and the background norms.
\end{lemma}

\looseness=-1 The proof is given in \cref{sec:proof-heat-bound}. The lower bound in \cref{eq:heat-bound} yields compactness of the conformal factors when the heat invariants are bounded. Osgood, Phillips, and Sarnak~\cite{OPS88} use the heat invariants in a similar way in their proof that isospectral classes of metrics on a closed surface are compact up to isometry. In \cref{sec:choosing-background}, we use both bounds: the upper bound on $X$ and the lower bound on $Y$.

\subsection{Closed exceptional sets}\label{sec:exceptional-sets}

In this subsection, we express the set of undetermined metrics as a countable union of closed sets. To prove that these sets are closed, we pass to limits of isospectral pairs, and we must prevent the two surfaces from becoming isometric in the limit. For this purpose, we impose a quantitative separation.

For a positive integer $k$, we say that $(X,g)$ and $(Y,\gamma)$ are \emph{$k$-separated} if there is no homeomorphism $f\colon X\to Y$ with
\begin{equation*}
  \max\{\Lip(f),\Lip(f^{-1})\}<1+1/k,
\end{equation*}
where the Lipschitz constants are taken with respect to the distances of $g$ and $\gamma$. In particular, isometric surfaces are never $k$-separated.

Fix a comparison class $\calG$ on $Y$ and a positive integer $k$. For $B\subset\Met(Y)$, let
\begin{equation*}
  \calE(B)=\{g\in\calM:\text{some }\gamma\in B\cap\calG
  \text{ is isospectral to }g\text{ and }k\text{-separated from it}\}.
\end{equation*}
We write $\calE_{Y,\calG,k}=\calE(\Met(Y))$. The sets $\calE(B)$ for smaller $B$ are used in \cref{sec:limiting-partner} to localize the choice of the partner on $Y$.

\begin{lemma}\label{prop:exceptional-sets}
  Let $X$ be a closed connected smooth surface.
  \begin{enumerate}
    \item\label{item:exceptional-closed} For every closed connected smooth surface $Y$, comparison class $\calG$ on $Y$, positive integer $k$ and closed set $B\subset\Met(Y)$, the set $\calE(B)$ is closed in~$\calM$.
    \item\label{item:exceptional-invariant} For the same $Y,\calG,k$ and any $B\subset\Met(Y)$, the set $\calE(B)$ is invariant under pullbacks by $\Diff(X)$.
    \item\label{item:exceptional-union} For any countable cover as in \cref{prop:countable-cover}, the undetermined metrics on $X$ form exactly the union
      \begin{equation*}
        \bigcup_{\nu}\bigcup_{k=1}^\infty
        \calE_{Y_\nu,\calG_\nu,k}.
      \end{equation*}
  \end{enumerate}
\end{lemma}

\begin{proof}
  For \cref{item:exceptional-closed}, suppose $g_i\to g$ smoothly with $g_i\in \calE(B)$, and choose corresponding metrics $\gamma_i=\rho_i b_{*,i}$ in $B\cap\calG$. By compactness of $\calK$, we may assume that $b_{*,i}$ converges smoothly to some $b_*\in\calK$. For each $m\ge3$, the lower bound~\labelcref{eq:heat-bound} of \cref{prop:heat-bound} and \cref{item:heat-trace-continuity} of \cref{prop:heat-trace} give
  \begin{equation*}
    c_m\norm{\rho_i}_{H^m}^2
    \le C_m+(-1)^m I_m(\gamma_i)
    = C_m+(-1)^m I_m(g_i).
  \end{equation*}
  The right hand side stays bounded by continuity of $I_m$. Compact Sobolev embeddings and a diagonal subsequence give smooth convergence of $\rho_i$ to some $\rho$. The bounds in \cref{eq:comparison-class} pass to the limit. Hence $\gamma_i\to\gamma=\rho b_*$ smoothly with $\gamma\in B\cap\calG$.

  By the min--max principle, each eigenvalue varies continuously under smooth convergence, so $\gamma$ is isospectral to $g$. The separation condition is preserved under smooth limits of pairs of metrics. Indeed, any homeomorphism satisfying the two strict Lipschitz bounds for the limit pair would satisfy them for all sufficiently large $i$, by uniform comparison of lengths. Thus $g\in \calE(B)$, proving \cref{item:exceptional-closed}.

  For \cref{item:exceptional-invariant}, $\phi\colon (X,\phi^*g)\to(X,g)$ is an isometry for every $\phi\in\Diff(X)$. Thus $g$ and $\phi^*g$ have exactly the same $k$-separated isospectral partners in $B\cap\calG$.

  For \cref{item:exceptional-union} we first show that every nonisometric pair of closed connected Riemannian surfaces is $k$-separated for some $k$. Otherwise there are homeomorphisms $f_k\colon X\to Y$ with both Lipschitz constants less than $1+1/k$. By Arzelà--Ascoli, along a common subsequence $f_k$ and $f_k^{-1}$ converge uniformly to mutually inverse maps, each with Lipschitz constant at most one. In particular, the limit $f\colon X\to Y$ of the $f_k$ is a distance-preserving bijection.

  To see that $f$ is a Riemannian isometry, fix $x\in X$. Near $y=f(x)$, squared distances to two sufficiently close points $y_1,y_2$ give smooth coordinates if the vectors $\exp_y^{-1}(y_i)$ are linearly independent. Indeed, the gradients at $y$ are $-2\exp_y^{-1}(y_i)$. Pulling these functions back by $f$ gives squared distances to $f^{-1}(y_i)$, smooth near $x$ when the points are close enough. Thus $f$ is smooth, as is its inverse. Since $f$ preserves distances, it preserves the speed of each smooth curve and hence the lengths of tangent vectors. Thus $f$ is a Riemannian isometry, which contradicts the assumption that the surfaces are not isometric.

  Every metric in the union in \cref{item:exceptional-union} has a nonisometric isospectral partner by separation. Conversely, let $g$ be undetermined and take such a partner. By \cref{item:heat-trace-volume} of \cref{prop:heat-trace}, the partner is a surface. \Cref{prop:countable-cover} places it up to isometry in one of the classes $\calG_\nu$, and the preceding argument supplies $k$. This proves \cref{item:exceptional-union} and completes the proof of \cref{prop:exceptional-sets}.
\end{proof}

\subsection{Choosing one limiting partner}\label{sec:limiting-partner}

Suppose that a nonempty relatively open set $O\subset[g_0]$ is included in $\calE_{Y,\calG,k}$. Although each metric in $O$ then has a partner in $\calG$, we still need a pair $g,b$ that satisfies the neighborhood condition in \cref{prop:isometry-criterion}. We find such a pair by a Baire category argument. The argument shows that the multivalued map taking a metric in $O$ to its $k$-separated isospectral partners in $\calG$ is lower semicontinuous at all points outside a set of the first category; cf.~\cite[Theorem~5 and Lemma~6]{Ken80}.

Recall that $[g_0]$ is a Baire space. Indeed, the map $u\mapsto e^{2u}g_0$ is a homeomorphism from the Fréchet space $C^\infty(X,\R)$ onto $[g_0]$, with inverse $g\mapsto\tfrac{1}{2}\log(\trace_{g_0}(g)/2)$.

\begin{lemma}\label{prop:selection}
  Let $X,Y$ be closed connected smooth surfaces, $g_0\in\Met(X)$, $\calG$ a comparison class on $Y$ and $k$ a positive integer. Suppose $O$ is a nonempty relatively open subset of $[g_0]$ included in $\calE_{Y,\calG,k}$. There exist $g\in O$ and $b\in\calG$ with the following properties.
  \begin{enumerate}
    \item\label{item:selection-separated} The surfaces $(X,g)$ and $(Y,b)$ are isospectral and $k$-separated.
    \item\label{item:selection-neighborhood} For every $C^\infty$ neighborhood $V$ of $b$ in $\Met(Y)$, there is a relatively open neighborhood $U$ of $g$ in $[g_0]$ such that $U\subset O$ and each $g'\in U$ has a $k$-separated isospectral partner in $V\cap\calG$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  By \cref{sec:countable-cover}, we may equip $\Met(Y)$ with a distance inducing the smooth topology and choose a countable dense subset. Let $\calB$ consist of the closed balls of positive rational radii centered at points of this subset. For every $b$ and every neighborhood $V$ of $b$ there is a ball $B\in\calB$ with $b\in B\subset V$.

  For each $B\in\calB$, the set $O\cap \calE(B)$ is closed in $O$ by \cref{item:exceptional-closed} of \cref{prop:exceptional-sets}. Its boundary relative to $O$ is therefore nowhere dense in $O$. Since $O$ is an open subset of a Baire space, we can choose $g\in O$ outside all these boundaries at once.

  Now choose any $k$-separated isospectral partner $b\in\calG$ of $g$, which exists since $g\in O\subset\calE_{Y,\calG,k}$. This gives \cref{item:selection-separated}. Given a neighborhood $V$ of $b$, choose $B\in\calB$ with $b\in B\subset V$. Then $g\in O\cap\calE(B)$. Since $g$ is outside the relative boundary, it belongs to the relative interior. Taking this interior for $U$ proves \cref{item:selection-neighborhood} and completes the proof of \cref{prop:selection}.
\end{proof}

\subsection{Proof of the main theorem}\label{sec:proof-main}

\emph{The $G_\delta$ assertion in \crefrange{item:main-all}{item:main-conformal-area}.} Let $\calD\subset\calM$ be the set of determined metrics. Choose a countable cover as in \cref{prop:countable-cover}. By \cref{item:exceptional-closed,item:exceptional-union} of \cref{prop:exceptional-sets}, the set
\begin{equation*}
  \calM\setminus\calD
  =\bigcup_{\nu,k} \calE_{Y_\nu,\calG_\nu,k}
\end{equation*}
is a countable union of closed sets. Thus $\calD$ is a $G_\delta$ in $\calM$, and its intersection with each space in \crefrange{item:main-conformal}{item:main-conformal-area} of the theorem is a relative $G_\delta$.

\emph{Density in a conformal class (\cref{item:main-conformal}).} Fix $g_0\in\calM$. Suppose there exist $\nu,k$ and a nonempty relatively open set $O\subset[g_0]$ with $O\subset\calE_{Y_\nu,\calG_\nu,k}$. By \cref{item:selection-separated} of \cref{prop:selection}, we obtain $g\in O$ and $b\in\calG_\nu$ that are isospectral and $k$-separated. Since $[g]=[g_0]$, \cref{item:selection-neighborhood} of \cref{prop:selection} gives the neighborhood hypothesis of \cref{prop:isometry-criterion} for this pair. Thus $(X,g)$ and $(Y_\nu,b)$ are isometric, contradicting separation.

Consequently, each $\calE_{Y_\nu,\calG_\nu,k}\cap[g_0]$ is closed with empty interior in $[g_0]$. By the Baire category theorem, their union has empty interior there. This proves density in \cref{item:main-conformal}.

\emph{Density in the full space (\cref{item:main-all}).} Given $g\in\calM$, apply \cref{item:main-conformal} to its own conformal class. The resulting determined metrics approximate $g$ in the smooth topology of $\calM$.

\emph{Prescribed area (\cref{item:main-area,item:main-conformal-area}).} Constant rescaling preserves determination. Indeed, for $c>0$ the eigenvalues of $cg$ are those of $g$ divided by $c$. If $(Y,\gamma)$ is isospectral to $(X,cg)$, then $(Y,c^{-1}\gamma)$ is isospectral to $(X,g)$, and an isometry of the latter pair is also an isometry of the former pair.

Given $g\in\calM_A$, take determined metrics $g_i\to g$ by \cref{item:main-all}. If $g\in[g_0]$, we can take all the $g_i$ in $[g_0]$ by \cref{item:main-conformal}. Set $c_i=A/\area_{g_i}(X)$. Area on a surface scales linearly with the metric, so $c_i g_i$ has area $A$. Rescaling preserves both determination and the conformal class, and $c_i g_i\to g$ smoothly since $c_i\to1$.

\emph{Isometry classes (\cref{item:main-quotient,item:main-quotient-area}).} For $Z=\calM$ or $Z=\calM_A$, let $\pi\colon Z\to Z/\Diff(X)$ be the quotient map. For each exceptional set $E=\calE_{Y_\nu,\calG_\nu,k}$, \cref{item:exceptional-invariant} of \cref{prop:exceptional-sets} gives
\begin{equation*}
  \pi^{-1}\bigl(\pi(E\cap Z)\bigr)=E\cap Z.
\end{equation*}
Thus $\pi(E\cap Z)$ is closed by the quotient topology. The union of these images is precisely the complement of $\pi(\calD\cap Z)$, proving the $G_\delta$ assertion. Every nonempty open subset of the quotient has nonempty open inverse image in $Z$, which meets $\calD$ by \cref{item:main-all} or \cref{item:main-area}. This proves density and completes the proof of the theorem.\qed

%% file: perimeters.tex
\section{Determination by triangle perimeters}\label{sec:perimeters}

This \namecref{sec:perimeters} is devoted to the proof of \cref{prop:isometry-criterion}. In \cref{sec:perimeters-to-distances}, we show that the perimeters of a restricted family of triangles determine all sufficiently short distances. Consequently, the only spectral inputs to the proof of \cref{prop:isometry-criterion} are the equality of the areas and the existence of maps that preserve these perimeters on finite sets. The latter is stated in \cref{sec:finite-sets} and proved in \cref{sec:preservation}. We deduce \cref{prop:isometry-criterion} in \cref{sec:proof-isometry-criterion}.

\subsection{From perimeters to distances}\label{sec:perimeters-to-distances}

For three points $x,y,z$ of a Riemannian surface $(X,g)$, write
\begin{equation*}
  \calP_g(x,y,z)=d_g(x,y)+d_g(y,z)+d_g(z,x).
\end{equation*}
Fix $T_*>0$ and an open set $\Omega\subset\ointerval{0}{\pi}^3$. Three distinct points of $X$ that lie in a common convex normal neighborhood form a triangle whose sides are the minimizing geodesics joining them. We call the triangle \emph{admissible} if its perimeter is less than $T_*$ and, for some ordering of the vertices, its triple of interior angles belongs to $\Omega$. Since the angles of a geodesic triangle need not sum to $\pi$, we take $\Omega$ to be open in $\R^3$.

\begin{proposition}\label{prop:perimeters-to-distances}
  Let $(X,g)$ and $(Y,b)$ be closed connected smooth Riemannian surfaces. Fix $T_*>0$ and an open set $\Omega\subset\ointerval{0}{\pi}^3$ containing the angle triple of a scalene Euclidean triangle. Suppose that for each finite set $D\subset X$ there is a map $F_D\colon D\to Y$ such that
  \begin{equation*}
    \calP_b(F_D(x),F_D(y),F_D(z))=\calP_g(x,y,z)
  \end{equation*}
  for every admissible triangle with vertices $x,y,z\in D$. Then the following hold.
  \begin{enumerate}
    \item\label{item:distances-map} There exist a map $F\colon X\to Y$ and a number $\rho>0$ such that
      \begin{equation*}
        d_b(F(x),F(y))=d_g(x,y)
        \qquad\text{whenever }d_g(x,y)<\rho.
      \end{equation*}
    \item\label{item:distances-covering} Every map satisfying the distance identity in \cref{item:distances-map} is a local Riemannian isometry and a finite covering of $Y$.
    \item\label{item:distances-isometry} If $\area_g(X)=\area_b(Y)$, every such map is a Riemannian isometry of $X$ onto $Y$.
  \end{enumerate}
\end{proposition}

The maps $F_D$ are not assumed to agree on the intersections of their domains, and no angle condition is imposed on the images of the triangles.

The proof begins with a compactness argument, which gives a single map $F\colon X\to Y$ satisfying all the perimeter identities. Around every admissible triangle, the errors $d_b(F(x),F(y))-d_g(x,y)$ in the distances then sum to zero. The following \namecref{prop:distance-error} shows that this cancellation, together with the symmetry of the errors, forces them to vanish whenever $x$ and $y$ are sufficiently close to each other.

\begin{lemma}\label{prop:distance-error}
  Let $(X,g)$ be a closed connected smooth Riemannian surface. Let $T_*>0$ and let $\Omega\subset\ointerval{0}{\pi}^3$ be an open set containing the angle triple of a scalene Euclidean triangle. There exists $\rho>0$ with the following property. If a symmetric function $E\colon X\times X\to\R$ satisfies
  \begin{equation*}
    E(x,y)+E(y,z)+E(z,x)=0
  \end{equation*}
  for every admissible triangle $x,y,z$, then $E(x,y)=0$ whenever $0<d_g(x,y)<\rho$.
\end{lemma}

\begin{proof}
  We first show that for fixed $y$ the function $E(\,\cdot\,,y)$ is locally constant on a punctured ball about $y$. Compare two triangles with common side $zw$ and opposite vertices $x$ and $x'$. When $x$ moves to $x'$, the changes in the errors on the two sides from $x$ must cancel. Keeping $w$ fixed and varying $z$ will show that one of these changes is constant on an annulus. We choose the annulus so that for one pair $z,w$ the two changes are equal. Both must then be zero.

  \looseness=-1 Choose a scalene Euclidean triangle as in the hypothesis. After rescaling, the two sides at one vertex have lengths $1$ and $q>1$. Denote the angle between them by $\theta$.

  Fix $x,y\in X$ with $0<r=d_g(x,y)<\rho$, where $\rho$ will be chosen small enough independently of $x,y$. For each $z$ in the closed annulus
  \begin{equation*}
    A=\{z\in X:r\le d_g(x,z)\le qr\},
  \end{equation*}
  put $s=d_g(x,z)$ and choose $w$ so that
  \begin{equation*}
    d_g(x,w)=qs,\qquad \angle zxw=\theta.
  \end{equation*}
  We allow either choice of the ray from $x$ to $w$.

  We can choose $\rho$ so that all these triangles $x,z,w$ are admissible. Indeed, the vertices lie in $B_g(x,2q^2\rho)$, which we may take to be convex and normal, and the perimeter is at most $2(1+q)s$. In normal coordinates at $x$, rescaling lengths by $1/s$ gives metrics converging smoothly on fixed balls to the Euclidean metric as $s\to0$, uniformly in $x$ and the frame. The two sides from $x$ now have lengths $1,q$ and included angle $\theta$. The other two angles therefore converge to those of the chosen Euclidean triangle. This proves the assertion by openness of $\Omega$.

  For the fixed $x,y$, the set of all pairs $(z,w)$ so obtained is compact, since the distance and angle conditions are closed on the two annuli $r\le d_g(x,z)\le qr$ and $qr\le d_g(x,w)\le q^2r$. Hence for every $x'$ sufficiently close to $x$, the triangles $x',z,w$ are admissible for all these pairs. Fix such an $x'$ and put
  \begin{equation*}
    e(u)=E(x',u)-E(x,u).
  \end{equation*}
  Subtracting the identities for $E$ for $x',z,w$ and $x,z,w$ (\cref{fig:perimeter-annulus}) gives
  \begin{equation*}
    e(z)=-e(w).
  \end{equation*}

  \begin{figure}[tbp]
    \centering
    \input{perimeter-annulus.tikz}
    \caption{The triangles $x,z,w$ and $x',z,w$, and the annulus $A$ on which $e$ is constant.}
    \label{fig:perimeter-annulus}
  \end{figure}

  For each $z\in A$, keep the corresponding $w$ fixed. By openness, both triangles remain admissible when $z$ varies in a neighborhood of its original position. Thus $e$ is locally constant on $A$. The annulus is connected, as is seen in normal coordinates at $x$, so $e$ is constant there.

  We chose the radii of $A$ so that for $z=y$ on the inner boundary, the point $w$ lies on the outer boundary. Consequently, $e(y)=e(w)=-e(y)$. This proves $E(x',y)=E(x,y)$ without any continuity assumption on $E$.

  For each $y$ the punctured ball $B_g(y,\rho)\setminus\{y\}$ is connected. Write $c(y)$ for the constant value of $E(\,\cdot\,,y)$ there. By symmetry,
  \begin{equation*}
    c(x)=E(x,y)=c(y)\qquad\text{if }0<d_g(x,y)<\rho.
  \end{equation*}
  For each $y$ there is an admissible triangle with a vertex at $y$ and all three sides shorter than $\rho$, by the above construction at a sufficiently small scale. The identity for $E$ on this triangle gives $3c(y)=0$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of \cref{prop:perimeters-to-distances}]
  Each admissible triangle gives a closed condition on $F$ in the product space $Y^X$, since the equation involves only three evaluations of $F$ and the distance function of $Y$ is continuous. Any finite collection of these conditions is satisfied by extending $F_D$ arbitrarily to $X$, where $D$ is the union of the vertex sets. By the finite intersection property and compactness of $Y^X$, there is a map $F\colon X\to Y$ satisfying all the perimeter equations.

  Put
  \begin{equation*}
    E(x,y)=d_b(F(x),F(y))-d_g(x,y).
  \end{equation*}

  The perimeter equations give the hypothesis of \cref{prop:distance-error} for this symmetric function. Since also $E(x,x)=0$ for all $x$, we obtain \cref{item:distances-map}.

  Now let $F$ be any map satisfying the identity in \cref{item:distances-map}. Fix $x\in X$ and take $a>0$ smaller than $\rho/2$ and the injectivity radii of the two surfaces. For every unit vector $v\in T_xX$ the curve $t\mapsto F(\exp_x^g(tv))$, $0\le t\le a$, preserves distances on the interval. It is therefore the unit-speed minimizing geodesic from $F(x)$ to its other endpoint. Write $L(v)\in T_{F(x)}Y$ for its initial velocity.

  For unit vectors $u,v\in T_xX$, divide the distance identity for $\exp_x^g(tu),\exp_x^g(tv)$ by $t$ and let $t\downarrow0$. In normal coordinates the rescaled distances converge to the distances in the tangent planes, giving
  \begin{equation*}
    \pointnorm{L(u)-L(v)}_b=\pointnorm{u-v}_g.
  \end{equation*}
  Thus $L$ preserves inner products of unit vectors. Its values on an orthonormal basis form an orthonormal basis, and the inner products with these vectors determine $L(v)$ for every unit vector $v$. Hence $L$ extends to a linear isometry $L_x\colon T_xX\to T_{F(x)}Y$. We have
  \begin{equation*}
    F(\exp_x^g V)=\exp_{F(x)}^b(L_x V),
    \qquad \pointnorm{V}_g<a.
  \end{equation*}
  In particular, $F$ is smooth and $dF_x=L_x$ at every $x$.

  The local isometry $F$ has open image, and its image is closed by compactness of $X$. Since $Y$ is connected, $F$ is onto. As a proper local diffeomorphism it is a finite covering, proving \cref{item:distances-covering}. If it has $k$ sheets, then $\area_g(X)=k\area_b(Y)$. Equality of areas gives $k=1$, proving \cref{item:distances-isometry} and completing the proof of \cref{prop:perimeters-to-distances}.
\end{proof}

\subsection{Preservation of perimeters on finite sets}\label{sec:finite-sets}

To apply \cref{prop:perimeters-to-distances}, we need an admissibility condition that does not depend on the finite set and, for each finite set, a single map that preserves the perimeters of all the admissible triangles with vertices in the set. Both are provided by the following \namecref{prop:finite-sets}.

\begin{proposition}\label{prop:finite-sets}
  Let $(X,g)$ and $(Y,b)$ be isospectral closed connected smooth Riemannian surfaces. Fix a comparison class $\calG$ on $Y$ as in \cref{eq:comparison-class} with $b\in\calG$. Suppose that for every $C^\infty$ neighborhood $V$ of $b$ in $\Met(Y)$ there is a neighborhood $U$ of $g$ in $[g]$ such that each $g'\in U$ has an isospectral partner in $V\cap\calG$.

  There exist $T_*>0$ and an open set $\Omega\subset\ointerval{0}{\pi}^3$ containing the angle triple of a scalene Euclidean triangle such that for every finite set $D\subset X$ there is a map $F_D\colon D\to Y$ satisfying
  \begin{equation*}
    \calP_b(F_D(x),F_D(y),F_D(z))=\calP_g(x,y,z)
  \end{equation*}
  whenever $x,y,z\in D$ form an admissible triangle in the sense of \cref{sec:perimeters-to-distances}.
\end{proposition}

The proof is given in \cref{sec:proof-finite-sets}. It uses conformal perturbations of $g$ that depend on a small parameter $h$, and for each $h$, a single perturbation is used for all the admissible triangles with vertices in $D$.

\subsection{Proof of \texorpdfstring{\cref{prop:isometry-criterion}}{the isometry criterion}}\label{sec:proof-isometry-criterion}

Under the hypotheses of \cref{prop:isometry-criterion}, \cref{prop:finite-sets} gives $T_*,\Omega$ and the maps $F_D$ required in \cref{prop:perimeters-to-distances}. The two surfaces have the same area by isospectrality and \cref{item:heat-trace-volume} of \cref{prop:heat-trace}. \Cref{item:distances-isometry} of \cref{prop:perimeters-to-distances} now gives a Riemannian isometry from $(X,g)$ onto $(Y,b)$. This proves \cref{prop:isometry-criterion}.\qed

%% file: perimeter-annulus.tikz
\begingroup
\begin{tikzpicture}[
  x=1.9cm,
  y=1.9cm,
  line cap=round,
  line join=round,
  every node/.style={font=\small}
]
  \tikzset{
    common side/.style={draw=black, line width=0.8pt},
    side from x/.style={draw=blue!70!black, line width=0.8pt},
    side from x prime/.style={draw=orange!90!black, line width=0.8pt, densely dashed},
    angle sector/.style={draw=orange!90!black, fill=orange!14, line width=0.5pt},
    annulus/.style={draw=black!45, fill=blue!6, line width=0.5pt}
  }

  \begin{scope}[shift={(-2.97cm,0)}]
    \coordinate (z) at (-0.94,0.73);
    \coordinate (w) at (0.94,0.73);
    \coordinate (x) at (-0.16,-0.86);
    \coordinate (x prime) at (0.18,-0.74);
    \draw[side from x] (z) -- (x) -- (w);
    \draw[side from x prime] (z) -- (x prime) -- (w);
    \draw[common side] (z) -- (w);
    \fill (z) circle[radius=1.6pt];
    \fill (w) circle[radius=1.6pt];
    \fill[blue!70!black] (x) circle[radius=1.6pt];
    \fill[orange!90!black] (x prime) circle[radius=1.6pt];
    \node[anchor=south] at (-0.94,0.78) {$z$};
    \node[anchor=south] at (0.94,0.78) {$w$};
    \node[blue!70!black, anchor=east] at (-0.20,-0.88) {$x$};
    \node[orange!90!black, anchor=west] at (0.21,-0.78) {$x'$};
    \node[anchor=base] at (0,-1.36) {$e(z)=-e(w)$};
  \end{scope}

  \begin{scope}[shift={(2.97cm,0)}]
    \coordinate (x) at (0,0);
    \coordinate (y) at (-14:0.79);
    \coordinate (w) at (48:1);
    \draw[annulus, even odd rule] (x) circle[radius=1] circle[radius=0.79];
    \draw[angle sector] (x) -- (-14:0.28) arc[start angle=-14, end angle=48, radius=0.28] -- cycle;
    \draw[side from x] (y) -- (x) -- (w);
    \draw[common side] (y) -- (w);
    \fill[blue!70!black] (x) circle[radius=1.6pt];
    \fill (y) circle[radius=1.6pt];
    \fill (w) circle[radius=1.6pt];
    \node[blue!70!black, anchor=east] at (-0.03,-0.04) {$x$};
    \node[blue!70!black, anchor=north] at (-14:0.43) {$r$};
    \node[blue!70!black, anchor=south east] at (48:0.52) {$qr$};
    \node[orange!90!black] at (17:0.40) {$\theta$};
    \node[anchor=south west] at (48:0.99) {$w$};
    \node[anchor=west] at (1.02,-0.23) {$z=y$};
    \node[anchor=base] at (0,-1.36) {$e(y)=e(w)$};
  \end{scope}
\end{tikzpicture}
\endgroup

%% file: comparison.tex
\section{Simultaneous spectral comparison}\label{sec:comparison}

In this \namecref{sec:comparison}, we state the comparison result on which the proof of \cref{prop:finite-sets} is based (\cref{prop:comparison}). To construct the maps $F_D$, we must locate the images in $Y$ of the points of $D$ and compare the perimeters of the triangles with vertices in $D$ with those of the triangles formed by the images. We do both by perturbing $g$ conformally and using isospectral partners of the perturbed metrics. By the hypotheses of \cref{prop:finite-sets}, these partners can be chosen arbitrarily close to $b$.

The comparison concerns two kinds of cubic expressions: integrals of products of three functions evaluated at the same point, and trilinear forms whose kernels involve the perimeter of a geodesic triangle. The former are used to locate the images of the points, and the latter to compare the perimeters. The key feature of \cref{prop:comparison} is that the same functions on $Y$ can be used for both kinds of expressions. We introduce the perturbations in \cref{sec:frequencies} and the two kinds of expressions in \cref{sec:products,sec:wave-weights}, and state the proposition in \cref{sec:comparison-proposition}.

\subsection{Frequencies and trial functions}\label{sec:frequencies}

On a closed connected Riemannian surface $(S,\eta)$, put
\begin{equation*}
  P_\eta=h^2\Delta_\eta,\qquad Q_\eta=\sqrt{P_\eta},
  \qquad \ell=\log(1/h),\qquad 0<h<1.
\end{equation*}
We call an eigenvalue $p$ of $Q_\eta$ a \emph{frequency} and $p^2$ the corresponding \emph{energy}. Thus, an eigenvalue $\lambda$ of $\Delta_\eta$ corresponds to the frequency $h\sqrt{\lambda}$. For a bounded function $A$ on $\rinterval{0}{\infty}$, the operator $A(Q_\eta)$ acts by multiplication by $A(p)$ on the eigenspace of frequency $p$. We say that $u\in L^2(S,dA_\eta)$ has frequencies in a set $I\subset\rinterval{0}{\infty}$ if $\mathbf{1}_I(Q_\eta)u=u$.

Norms and pairings are taken with respect to the Riemannian area, and the metric is omitted from the notation when it is clear from the context. We apply multilinear forms mainly to real functions, and we extend them to complex-valued functions by linearity in each argument.

Fix a positive integer $N$ and pairwise disjoint closed intervals $\calI_1,\dots,\calI_N$ of positive length in $\ointerval{.995}{1.005}$. We call these intervals \emph{labels}. For each $i$, let $A_i$ be a smooth nonnegative function, called a \emph{filter}, that is supported in $\calI_i$ and positive in the interior of $\calI_i$. We assume that, inside $\calI_i$ and near either of its endpoints,
\begin{equation*}
  A_i(p)=e^{-c/u}\varphi(u),
\end{equation*}
where $u$ is the distance to the endpoint, $c>0$ is a constant, and $\varphi$ is smooth and positive up to $u=0$; both $c$ and $\varphi$ may depend on the endpoint. This assumption is used in \cref{sec:norm-bound} to bound the derivatives of $1/(A_i^2+h^2)$ near the endpoints of $\calI_i$.

Let $(X,g)$ be a closed connected Riemannian surface. For each sufficiently small $h$, choose real \emph{trial functions} $u_{i,h}\in L^2(X,dA_g)$ such that
\begin{equation*}
  \norm{u_{i,h}}_2^2\le 1+C h^2,\qquad 1\le i\le N,
\end{equation*}
where $C$ is independent of $i$ and $h$. The frequencies of the trial functions are not restricted. For a positive even integer $M$, set
\begin{equation}\label{eq:perturbed-metric}
  V_h=\sum_{i=1}^N A_i(Q_g)u_{i,h},\qquad
  g_h=(1+\tau V_h)g,\qquad \tau=h^M.
\end{equation}
Since the filters have compact support and vanish near zero, $V_h$ is a finite sum of eigenfunctions and is orthogonal to the constants. Whenever $1+\tau V_h>0$, we have $dA_{g_h}=(1+\tau V_h)dA_g$, and the total area is preserved, since the integral of $V_h$ vanishes. For every fixed integer $k\ge0$, the bound on the frequencies of $V_h$ and the Sobolev embedding give
\begin{equation*}
  \norm{V_h}_{C^k}\le C_k\norm{V_h}_{H^{k+2}}\le C'_k h^{-k-2}.
\end{equation*}
Thus, along any sequence with $M\to\infty$ and $h\downarrow0$, the tensors $g_h$ in \cref{eq:perturbed-metric} are eventually positive definite, and they converge smoothly to $g$.

\subsection{Distinguished triples}\label{sec:products}

The cubic expressions are evaluated at sums of filtered functions as in \cref{eq:perturbed-metric}, so their expansions are sums over triples of labels. In this subsection, we describe the triples whose contributions can be separated from the others by the local measurements introduced below.

By Fourier inversion, the integral of a product of three functions on the Euclidean plane involves triples of \emph{momenta}, that is, of Fourier variables, with sum zero. The three momenta are the directed sides of a triangle in the momentum plane, and their lengths are the frequencies of the corresponding plane waves. Local measurements distinguish such triangles by their squared circumradii.

Let $J=(i_1,i_2,i_3)$ be an unordered triple of label indices, with repetitions allowed. Choose $q_j\in\calI_{i_j}$ for $j=1,2,3$, independently even when two indices coincide. Since $1.005^2<2(.995)^2$, the numbers $q_1,q_2,q_3$ are the side lengths of an acute Euclidean triangle, whose squared circumradius we denote by $U(q_1,q_2,q_3)$. Since $U$ is continuous and the labels are compact intervals, the possible values of $U$ form a compact interval.

We call $J$ \emph{distinguished} if its interval of squared circumradii is disjoint from those of all other unordered triples of the $N$ labels. In that case, there is a smooth function of $U$ that equals one near the interval for $J$ and zero near all the others.

A \emph{local measurement} of a metric $\eta$ on a surface is, up to two correction terms specified in \cref{sec:local-measurements}, the spectral sum
\begin{equation*}
  4\pi h^2\sum_{\lambda\in\spec(\Delta_\eta)}
  F(h^2\lambda),
\end{equation*}
where $F$ is a smooth function of compact support on $\rinterval{0}{\infty}$ that is constant near zero. Write $\chi=-F'$, and expand this sum with respect to a conformal change of $\eta$. For three localized plane waves whose momenta have sum zero and lengths $q_1,q_2,q_3$, the cubic coefficient is, to leading order, the integral of their product multiplied by a function of $q_1,q_2,q_3$, which we call the \emph{leading cubic multiplier}. In \cref{sec:cubic-coefficient}, we show that, for the functions $\chi$ used to recover the products, the negative of this multiplier depends on $\chi$ only through $\chi(U)$, where $U=U(q_1,q_2,q_3)$. In \cref{sec:proof-comparison}, we choose $\chi$ so that the negative of the multiplier equals $1/(q_1q_2q_3)$ on the distinguished triple $J$ and vanishes on all the other triples. We absorb the three factors $1/q_j$ in the filters, so that the filters in the products are
\begin{equation*}
  a_i(p)=A_i(p)/p\quad(p>0),\qquad a_i(0)=0.
\end{equation*}
In a product indexed by $J$, each index is repeated according to its multiplicity in $J$. For instance, on $X$ the triple $(i,c,c)$ gives the product
\begin{equation*}
  \bigl(a_i(Q_g)u_{i,h}\bigr)\bigl(a_c(Q_g)u_{c,h}\bigr)^2.
\end{equation*}

\subsection{The wave measurements}\label{sec:wave-weights}

A \emph{wave test} consists of a time $T>0$ and a weight $\omega\in \Cc{\calR}$, where
\begin{equation*}
  \calR=\{r>0:\abs{2r-2/\sqrt{3}}<.005\}.
\end{equation*}
On a closed connected Riemannian surface $(S,\eta)$, write $S^3=S\times S\times S$. For $\mathbf{x}=(x_1,x_2,x_3)\in S^3$, put
\begin{equation*}
  \calP_\eta(\mathbf{x})=
  d_\eta(x_1,x_2)+d_\eta(x_2,x_3)+d_\eta(x_3,x_1).
\end{equation*}
We call the triangle with vertices $x_1,x_2,x_3$ \emph{short and nondegenerate} if the vertices are distinct and lie in a common convex normal neighborhood, and the minimizing segments joining them form angles strictly between zero and $\pi$. Near such a triple, the perimeter $\calP_\eta$ depends smoothly on the vertices.

With each wave test, we associate a trilinear form, which is constructed in \cref{sec:wave} from the cubic Taylor coefficient of a spectral sum. Here we state only the properties of this form that are needed in \cref{sec:preservation}.

For a fixed wave test $(T,\omega)$, let $\calW^\eta_{T,\omega}$ be a symmetric trilinear form on $L^2(S,dA_\eta)$ with values in $\C$. We suppress its dependence on $h$ from the notation and write $\calW^\eta_{T,\omega}(v)$ for its value at $(v,v,v)$. We require that
\begin{equation*}
  \calW^\eta_{T,\omega}(v_1,v_2,v_3)=
  \int_{S^3} K^\eta_{T,\omega}(\mathbf{x})
  \prod_{j=1}^3 v_j(x_j)\,dA_\eta(x_j),
\end{equation*}
where the kernel is
\begin{equation}\label{eq:wave-kernel}
  K^\eta_{T,\omega}(\mathbf{x})
  =h^{-3}\int_{\calR} e^{ir(\calP_\eta(\mathbf{x})-T)/h}
  \bigl(\omega(r)B_0(r,\mathbf{x})+h B_h(r,\mathbf{x})\bigr)\,dr.
\end{equation}
The amplitudes $B_0=B_0^\eta$ and $B_h=B_h^\eta$ may depend on $T$ and $\omega$. They are required to satisfy the following three conditions.
\begin{cond}
\item\label{cond:wave-support} \emph{Support and nondegeneracy.} The amplitudes are smooth on $\overline{\calR}\times S^3$. Their spatial supports are included in a compact set of short nondegenerate triangles on which all three partial differentials of $\calP_\eta$ have norms bounded away from zero. The $r$-support of $B_h$ is included in $\supp\omega$.
\item\label{cond:wave-phase} \emph{Phase and positivity of the leading term.} For fixed $\eta$, $B_0$ is independent of $h$ and is a nonzero complex constant times a nonnegative function. This function is strictly positive in a neighborhood of each $(r,\mathbf{x})$ such that $r\in\calR$, $\mathbf{x}$ is a short nondegenerate triangle, $\calP_\eta(\mathbf{x})=T$, and
  \begin{equation}\label{eq:perimeter-gradient}
    r\pointnorm{d_{x_j}\calP_\eta}_\eta
    =2r\cos(\alpha_j/2)\in\ointerval{.995}{1.005},\qquad j=1,2,3.
  \end{equation}
  Here $\alpha_j$ is the interior angle at $x_j$. By the first variation formula, the differential $d_{x_j}\calP_\eta$ is the sum of two unit covectors that make the angle $\alpha_j$ with each other, which gives the identity in \cref{eq:perimeter-gradient}.
\item\label{cond:wave-metric} \emph{Dependence on the metric.} Let $\eta$ run through a sequence of metrics converging smoothly to a metric $\eta_0$. The compact set and the positive lower bounds in \cref{cond:wave-support} can be chosen to be the same for all metrics of the sequence and for $\eta_0$. All derivatives of each fixed order of the amplitudes in $r,\mathbf{x}$ are bounded uniformly in $h,\eta$, and $B_0^\eta\to B_0^{\eta_0}$ uniformly.
\end{cond}

The geodesic triangles that appear here should not be confused with the momentum triangles of \cref{sec:products}. The sides of a momentum triangle are momenta in a single cotangent plane, whereas the vertices of a geodesic triangle are points of the surface, and the three covectors $r\,d_{x_j}\calP_\eta$ belong to three different cotangent planes. At each vertex, the length in \cref{eq:perimeter-gradient} is the frequency to be matched with the label assigned to that vertex.

\subsection{The comparison proposition}\label{sec:comparison-proposition}

\begin{proposition}\label{prop:comparison}
  Let $(X,g)$ and $(Y,b)$ be isospectral closed connected smooth Riemannian surfaces. Fix a comparison class $\calG$ on $Y$ as in \cref{eq:comparison-class} with $b\in\calG$. Suppose that for every $C^\infty$ neighborhood $V$ of $b$ in $\Met(Y)$ there is a neighborhood $U$ of $g$ in $[g]$ such that each $g'\in U$ has an isospectral partner in $V\cap\calG$.

  There exists $T_0>0$, depending only on $g,b$, with the following property. For every finite list of wave tests $(T,\omega)$ with $0<T<T_0$, one can choose a $C^2$ neighborhood $\calU$ of $b$ in the space of smooth metrics on $Y$ and, for each test on the list, wave forms on $(X,g)$ and on $(Y,\eta)$ for every $\eta\in\calU$. Their kernels satisfy \cref{eq:wave-kernel} and \crefrange{cond:wave-support}{cond:wave-metric} following it.

  With these forms fixed, choose any labels, filters and trial functions as in \cref{sec:frequencies}. There exist a strictly increasing sequence of positive even integers $M_j$ and scales $h_{M_j}\downarrow0$ with the following properties. Write $M=M_j$, $h=h_{M_j}$ and $\tau=h^M$, and define $V_h,g_h$ by \cref{eq:perturbed-metric}.

  Along this sequence there exist metrics $\gamma_h\in\calG$ and $\beta_h\in\calU$ on $Y$ such that
  \begin{equation*}
    \spec(\Delta_{\gamma_h})=\spec(\Delta_{g_h}),
    \qquad \gamma_h\to b,\quad \beta_h\to b
  \end{equation*}
  in the smooth topology. Write $\beta=\beta_h$. There exist real functions $w,z,z_1,\dots,z_N\in L^2(Y,dA_\beta)$, depending on $h$, for which the following three conclusions hold simultaneously.
  \begin{enumerate}
    \item\label{item:comparison-representation} \emph{Decomposition and norm bound.} The functions $w,z$ have frequencies in a fixed compact interval included in $\linterval{0}{1.02}$, and $z_i$ has frequencies in $\calI_i$. We have
      \begin{equation}\label{eq:comparison-representation}
        \begin{split}
          w&=\sum_{i=1}^N A_i(Q_\beta)z_i+h z,\\
          \sum_{i=1}^N\norm{z_i}_2^2+\norm{z}_2^2&\le N+O(h^2\ell^C).
        \end{split}
      \end{equation}
    \item\label{item:comparison-products} \emph{Products at a point.} For every distinguished triple $J$,
      \begin{equation}\label{eq:comparison-products}
        h\int_Y\prod_{i\in J}\bigl(a_i(Q_\beta)z_i\bigr)\,dA_\beta
        =h\int_X\prod_{i\in J}\bigl(a_i(Q_g)u_{i,h}\bigr)\,dA_g
        +O(h^2+h\norm{z}_2).
      \end{equation}
    \item\label{item:comparison-waves} \emph{Waves around triangles.} For every $(T,\omega)$ on the list,
      \begin{equation}\label{eq:comparison-waves}
        \calW_{T,\omega}^\beta(w)
        =\calW_{T,\omega}^g(V_h)+O(h^{1/2}).
      \end{equation}
  \end{enumerate}

  The sequence, metrics and functions are common to all distinguished triples and all wave tests on the list. The exponent $C$ and the constants in the errors may depend on the fixed data but are independent of $j$. No rate of convergence to $b$ is required.
\end{proposition}

The wave forms are constructed in \cref{sec:wave}, and \cref{prop:comparison} is proved in \cref{sec:one-comparison}. More precisely, the norm bound and the representation in \cref{item:comparison-representation} are proved in \cref{sec:norm-bound}, and \cref{item:comparison-products,item:comparison-waves} are deduced in \cref{sec:proof-comparison}.

The two metrics on $Y$ play different roles. The metric $\gamma_h$ is an isospectral partner of $g_h$, whereas $\beta_h$ is obtained from $\gamma_h$ by smoothing its conformal factor. All frequencies, norms, and measurements on $Y$ in \crefrange{eq:comparison-representation}{eq:comparison-waves} are taken with respect to $\beta_h$.

The term $\norm{z}_2^2$ is included in the bound in \cref{eq:comparison-representation} because $\norm{z}_2$ enters the error in \cref{eq:comparison-products}. A bound of order one for $\norm{z}_2$ would leave an error of order $h$ there. However, when each triple $(i,i,i)$ is distinguished, we can choose the trial functions so that, for these triples, the right hand side of \cref{eq:comparison-products} is nearly as large as possible. In \cref{sec:locating-marks}, we show that the $z_i$ then account for nearly all of the squared norm available in \cref{eq:comparison-representation}. This forces $\norm{z}_2=O(h\ell^C)$ and improves the error in \cref{eq:comparison-products} to $O(h^2\ell^C)$. This precision is needed in order to use the points located by \cref{eq:comparison-products} as vertices in the wave comparison~\labelcref{eq:comparison-waves}.

%% file: concentration.tex
\section{Concentration of near maximizers}\label{sec:concentration}

This \namecref{sec:concentration} concerns the cubic functional that corresponds to three occurrences of the same label in \cref{eq:comparison-products}. On $X$, the problem is to find a unit vector in $L^2$ at which this functional is close to its supremum and whose mass is concentrated near a prescribed point. On $Y$, we face the converse problem: given a \emph{near maximizer}, that is, a unit vector at which the functional is close to its supremum, we need to locate a point near which the mass of this vector is concentrated. We study both problems on a single surface whose metric is allowed to vary. The main result, \cref{prop:concentration}, is stated in \cref{sec:concentration-result} and proved in \cref{sec:proof-concentration}. The last two subsections concern the Fourier transforms of the maximizers and the truncation of near maximizers.

\subsection{The cubic functionals and rescaling}\label{sec:cubic-functionals}

Let $S$ be a closed connected smooth surface, and let $\eta_h$ be smooth Riemannian metrics on $S$ that converge in $C^\infty$ to a Riemannian metric as $h\downarrow0$, where $h$ is allowed to run through a sequence. We write $d_h$ and $dA_h$ for the distance and the area measure of $\eta_h$, respectively, and put $Q_h=h\sqrt{\Delta_{\eta_h}}$. All functions in the maximization problems below are real.

Fix a closed interval $\calI\subset\ointerval{.995}{1.005}$ of positive length and a smooth nonnegative function $a$ that is supported in $\calI$ and positive in the interior of $\calI$. In \cref{sec:preservation}, we take $a=a_i$ for one label at a time. Define
\begin{equation}\label{eq:cubic-functionals}
  \begin{aligned}
    J_h(u)&=h\int_S (a(Q_h)u)^3\,dA_h,
    & u&\in L^2(S,dA_h),\\
    J_0(U)&=\int_{\R^2}(a(\abs{D})U)^3\,dX,
    & U&\in L^2(\R^2).
  \end{aligned}
\end{equation}
Here $a(\abs{D})$ is the Fourier multiplier with symbol $a(\pointnorm{\xi})$. The Fourier transform is taken with the phase $-X\cdot\xi$, and the inverse transform with the measure $d\bar{\xi}=(2\pi)^{-2}d\xi$. We write $\calA=\{\xi\in\R^2:\pointnorm{\xi}\in\calI\}$ for the annulus corresponding to~$\calI$.

We next derive a Fourier representation of the Euclidean functional $J_0$, which is used both to show that $J_0$ takes positive values and to study its maximizers. Put $G(\xi)=a(\pointnorm{\xi})\widehat{U}(\xi)$. Since $G$ is square integrable and supported in $\calA$, it is also integrable. Thus, by Fourier inversion and Plancherel's identity,
\begin{equation*}
  J_0(U)=\int_{\R^2\times\R^2}
  G(\xi)G(\eta)G(-\xi-\eta)\,d\bar{\xi}\,d\bar{\eta}.
\end{equation*}

The two suprema to be compared are
\begin{equation*}
  L_h=\sup_{\norm{u}_2=1}J_h(u),\qquad L=\sup_{\norm{U}_2=1}J_0(U).
\end{equation*}
For a unit vector $u\in L^2(S,dA_h)$, we call $L_h-J_h(u)$ its \emph{deficit}.

Given $x_h\in S$, choose a linear isometry $E_h\colon\R^2\to T_{x_h}S$, and write $\Phi_h(Z)=\exp^{\eta_h}_{x_h}(E_h Z)$. We call $x_h$ the \emph{center} and $E_h$ the \emph{frame} of these coordinates. By smooth convergence and compactness, we can use a common normal ball $B(0,r)$ for all sufficiently small $h$ and all choices of centers and frames. In these coordinates, we have
\begin{equation*}
  \Phi_h^*dA_h=D_h(Z)\,dZ,\qquad
  D_h(Z)=1+O(\pointnorm{Z}^2),
\end{equation*}
with uniform upper and positive lower bounds for $D_h$.

Fix $\zeta\in \Cc[\big]{B(0,r)}$ with $0\le\zeta\le1$ and $\zeta=1$ on $B(0,r/2)$. The map $T_h$, which places a function $U\in L^2(\R^2)$ at $x_h$, and the map $R_h$, which rescales a function $u\in L^2(S,dA_h)$ about $x_h$, are defined by
\begin{equation}\label{eq:rescaling}
  (T_hU)(\Phi_h(Z))=h^{-1}\zeta(Z)U(Z/h),\quad
  (R_hu)(X)=h\zeta(hX)u(\Phi_h(hX)).
\end{equation}
Both functions are extended by zero outside the indicated coordinate domains. The maps $T_h$ and $R_h$ are uniformly bounded between the corresponding $L^2$ spaces. For each fixed $U$, a change of variables and dominated convergence give
\begin{equation*}
  \norm{T_hU}_2\to\norm{U}_2,\qquad
  R_hT_hU=\zeta(h\,\cdot)^2 U\to U
  \quad\text{in }L^2(\R^2).
\end{equation*}
We call $U$ a \emph{strong profile} of $u_h$ at the centers $x_h$ in the frames $E_h$ if $\norm{u_h-T_hU}_2\to0$. In this case, $R_hu_h\to U$ in $L^2(\R^2)$ and $\norm{u_h}_2\to\norm{U}_2$.

Write $B_h(x,s)$ for the open ball of radius $s$ about $x$ in the metric $\eta_h$. If $u_h$ has the strong profile $U$, then
\begin{equation*}
  \lim_{R\to\infty}\limsup_{h\downarrow0}
  \norm{u_h}_{L^2(S\setminus B_h(x_h,Rh))}=0.
\end{equation*}
Indeed, by \cref{eq:rescaling}, the exterior norm of $T_hU$ is at most $C\norm{U}_{L^2(\R^2\setminus B(0,R))}$. Such qualitative control of the tails suffices for the products at a point in \cref{eq:comparison-products}. For the wave form in \cref{eq:comparison-waves}, however, we also need a bound for the exterior norm in terms of the deficit.

\subsection{The concentration result}\label{sec:concentration-result}

\begin{proposition}\label{prop:concentration}
  Let $S$ be a closed connected smooth surface and let $\eta_h$ converge smoothly to a Riemannian metric on $S$ as $h\downarrow0$. Let $a$ be a smooth nonnegative function that is supported in a closed interval $\calI\subset\ointerval{.995}{1.005}$ of positive length and is positive in the interior of $\calI$. Let $L_h,L$ be the suprema of the respective functionals in \cref{eq:cubic-functionals} on the real $L^2$ unit spheres.
  \begin{enumerate}
    \item\label{item:concentration-euclidean} The supremum $L$ is finite, positive and attained. We call a real unit vector $U\in L^2(\R^2)$ with $J_0(U)=L$ a \emph{Euclidean maximizer}. Every Euclidean maximizer $U$ satisfies $(1+\pointnorm{X})^k U\in L^2(\R^2)$ for every integer $k\ge0$.
    \item\label{item:concentration-supremum} For all sufficiently small $h$, the supremum $L_h$ is attained, and $L_h=L+O(h^2)$.
    \item\label{item:concentration-placement} Let $U$ be any Euclidean maximizer. For any prescribed centers and frames in \cref{eq:rescaling},
      \begin{equation*}
        \norm{T_hU}_2=1+O(h^2),\qquad
        J_h\left(\frac{T_hU}{\norm{T_hU}_2}\right)=L+O(h^2)
      \end{equation*}
      uniformly in the centers and frames.
    \item\label{item:concentration-profile} Let $h\downarrow0$ along a sequence. Suppose $\norm{u_h}_2=1$ and $J_h(u_h)\to L$. After passage to a subsequence, there exist centers $x_h$, frames $E_h$ and a Euclidean maximizer $U$ such that $\norm{u_h-T_hU}_2\to0$.
    \item\label{item:concentration-decay} Let $u_h$ be a sequence of unit vectors as in \cref{item:concentration-profile} and fix any centers and frames for which $\norm{u_h-T_hU}_2\to0$ for a Euclidean maximizer $U$. Set $e_h=L_h-J_h(u_h)$. For every integer $k\ge1$ and every fixed real $B\in \Cc[\big]{\ointerval{0}{\infty}}$,
      \begin{equation*}
        \norm{u_h}_{L^2(S\setminus B_h(x_h,Rh))}
        +\norm{B(Q_h)u_h}_{L^2(S\setminus B_h(x_h,Rh))}
        \le C_k(R^{-k}+\sqrt{e_h}),\qquad R\ge1.
      \end{equation*}
      The constant may depend on the sequence, the centers, $a$ and $B$, but is independent of $h,R$.
  \end{enumerate}
\end{proposition}

The proof is given in \cref{sec:proof-concentration}. We first show in \cref{sec:profile} that a single profile accounts for the entire norm of a maximizing sequence, which gives convergence of the suprema without a rate. The decay estimate in \cref{item:concentration-decay} is then used in two ways. For exact maximizers, it gives the moment bounds needed to compare the cubic functionals in normal coordinates with an error of order $h^2$. For the near maximizers on $Y$, it justifies the truncation of the arguments of the wave form.

The truncation requires the deficit to be sufficiently small. By \cref{prop:truncation-error}, the contribution to the wave form of two localized factors with $L^1$ norms $O(h)$ and one discarded factor $v$ is bounded by $C h^{-1/2}\norm{v}_2$. Let $v$ be the part of $B(Q_h)u_h$ outside the ball of radius $\sqrt{h}$ about $x_h$. Then \cref{item:concentration-decay} of \cref{prop:concentration} with $R=h^{-1/2}$ and $k=2$ gives
\begin{equation*}
  h^{-1/2}\norm{v}_2\le C\bigl(\sqrt{h}+\sqrt{e_h/h}\bigr).
\end{equation*}
Thus, a deficit of order $h$ would give only a bounded error. In \cref{prop:common-centers}, we obtain $e_h=O(h^2\ell^C)$, so that the error tends to zero.

In \cref{sec:fourier-maximizers}, we study the Fourier transforms of the maximizing profiles. On $X$, we choose the profiles so that these transforms are positive in the interior of $\calA$, whereas on $Y$, we must allow any of the maximizers in \cref{item:concentration-profile} of \cref{prop:concentration}.

\subsection{Extraction of a profile and convergence of the suprema}\label{sec:profile}

We continue to use the notation and hypotheses of \cref{sec:cubic-functionals}. To find a nonzero profile, we choose a point at which the filtered function is large. \Cref{item:filters-profiles} of the following \namecref{prop:filters} allows us to pass from weak convergence of the rescaled functions to convergence of their filtered values at this point. The quadratic error in \cref{item:filters-comparison} is used in \cref{sec:normal-coordinates}.

\begin{lemma}\label{prop:filters}
  Let $\eta_h$ be smooth Riemannian metrics on a closed connected smooth surface $S$ converging smoothly to a Riemannian metric. Use the normal coordinates $\Phi_h$ of \cref{eq:rescaling}. Fix a real $B\in \Cc[\big]{\ointerval{0}{\infty}}$. Denote by $K_h(x,y)$ the kernel of $B(Q_h)$ with respect to $dA_h(y)$ and by $k_B$ the Euclidean convolution kernel of $B(\abs{D})$. The kernel estimates are uniform in the centers and frames.
  \begin{enumerate}
    \item\label{item:filters-kernel} For every integer $k\ge0$,
      \begin{equation*}
        \abs{K_h(x,y)}\le C_k h^{-2}(1+d_h(x,y)/h)^{-k}.
      \end{equation*}
    \item\label{item:filters-comparison} For $Z,Z+hY\in B(0,r)$, put
      \begin{equation*}
        k_h(Z,Y)=h^2 K_h(\Phi_h(Z),\Phi_h(Z+hY))D_h(Z+hY).
      \end{equation*}
      After decreasing the common radius $r$ of \cref{sec:cubic-functionals} once and for all, if necessary, for every integer $k\ge0$,
      \begin{equation}\label{eq:filter-comparison}
        \abs{k_h(Z,Y)-k_B(Y)}
        \le C_k(\pointnorm{Z}^2+h\pointnorm{Z}+h^2)
        (1+\pointnorm{Y})^{-k}.
      \end{equation}
      For \cref{eq:filter-comparison} alone one can replace smooth convergence by bounds of finite order. For each $k$ there is an integer $n=n(k)$ such that $r$, $C_k$ and the upper bound on $h$ can be chosen uniformly for all smooth metrics with given ellipticity and $C^n$ bounds in a fixed finite atlas on $S$. This estimate holds also for complex-valued $B\in \Cc[\big]{\ointerval{0}{\infty}}$.
    \item\label{item:filters-norms} The operator norms of $B(Q_h)$ on $L^1$ and $L^2$ are bounded, and those from $L^1$ to $L^2$ and from $L^2$ to $L^\infty$ are $O(h^{-1})$. These bounds hold also for the operator with the \emph{absolute kernel} $\abs{K_h}$. Restricting the kernel to $d_h(x,y)\ge Rh$ gives an additional factor $C_k R^{-k}$ in each bound for $R\ge1$.
    \item\label{item:filters-profiles} Suppose $\norm{u_h}_2$ is bounded and $R_hu_h\rightharpoonup U$ in $L^2(\R^2)$. Then
      \begin{equation*}
        h(B(Q_h)u_h)(\Phi_h(hX))\to (B(\abs{D})U)(X)
      \end{equation*}
      locally uniformly in $X$. If $u_h$ has the strong profile $U$, then $B(Q_h)u_h$ has the strong profile $B(\abs{D})U$ at the same centers in the same frames.
  \end{enumerate}
\end{lemma}

The proof is given in \cref{sec:filters}.

The following consequence is used several times. For real $B_j\in \Cc[\big]{\ointerval{0}{\infty}}$, \cref{item:filters-norms} of \cref{prop:filters} gives
\begin{equation*}
  h\int_S\prod_{j=1}^3\abs{B_j(Q_h)v_j}\,dA_h
  \le C\prod_{j=1}^3\norm{v_j}_2
\end{equation*}
by estimating one factor in $L^\infty$ and two in $L^2$. The same estimate holds in the plane with $h=1$, since the Euclidean kernels are Schwartz functions. In particular, by expanding the difference of two cubes, we see that the functionals in \cref{eq:cubic-functionals} are uniformly bounded and uniformly Lipschitz on each bounded ball in $L^2$.

\begin{lemma}\label{prop:splitting-profile}
  Let $S,\eta_h,a$ be as in \cref{sec:cubic-functionals} and let $h\downarrow0$ along a sequence. In \cref{item:splitting-cubic,item:splitting-remainder} use \cref{eq:rescaling} at arbitrary centers $x_h$ in arbitrary frames $E_h$.
  \begin{enumerate}
    \item\label{item:splitting-cubic} For each fixed $U\in L^2(\R^2)$, we have $J_h(T_hU)\to J_0(U)$.
    \item\label{item:splitting-remainder} Suppose that $\norm{u_h}_2$ is bounded and $R_hu_h\rightharpoonup U$ in $L^2(\R^2)$. Put $r_h=u_h-T_hU$. Then
      \begin{align*}
        \norm{u_h}_2^2&=\norm{U}_2^2+\norm{r_h}_2^2+o(1),\\
        J_h(u_h)&=J_0(U)+J_h(r_h)+o(1).
      \end{align*}
    \item\label{item:splitting-nonzero} If $\norm{u_h}_2=1$ and $\liminf_{h\downarrow0}J_h(u_h)>0$, then, after passage to a subsequence, we can choose centers and frames for which the weak limit in \cref{item:splitting-remainder} exists and is nonzero.
  \end{enumerate}
\end{lemma}

\begin{proof}
  Put $p_h=a(Q_h)T_hU$. By \cref{item:filters-profiles} of \cref{prop:filters}, $p_h$ has the strong profile $a(\abs{D})U$ and $hp_h(\Phi_h(hX))$ converges locally uniformly to this function. Thus for each fixed $R$,
  \begin{equation*}
    h\int_{B_h(x_h,Rh)}p_h^3\,dA_h
    \longrightarrow \int_{B(0,R)}(a(\abs{D})U)^3\,dX.
  \end{equation*}
  On the complement of the ball we have
  \begin{equation*}
    h\int_{S\setminus B_h(x_h,Rh)}\abs{p_h}^3\,dA_h
    \le h\norm{p_h}_\infty \norm{p_h}_{L^2(S\setminus B_h(x_h,Rh))}^2.
  \end{equation*}
  Here $h\norm{p_h}_\infty$ is bounded by \cref{item:filters-norms} of \cref{prop:filters}. The exterior norm tends to zero as we let first $h\downarrow0$ and then $R\to\infty$, by \cref{sec:cubic-functionals}. This proves \cref{item:splitting-cubic}.

  Under the hypotheses of \cref{item:splitting-remainder}, the inner product of $u_h$ and $T_hU$ is the Euclidean inner product of $R_hu_h$ and $D_h(h\,\cdot)U$, with the latter function extended by zero outside the rescaled chart. The second factor converges strongly to $U$ by dominated convergence. Thus the inner product tends to $\norm{U}_2^2$, which together with $\norm{T_hU}_2\to\norm{U}_2$ proves the norm identity.

  Put $q_h=a(Q_h)r_h$. Since $R_hT_hU\to U$ strongly, $R_hr_h\rightharpoonup0$. By \cref{item:filters-profiles} of \cref{prop:filters}, $h q_h(\Phi_h(hX))\to0$ uniformly for $\pointnorm{X}\le R$ for each fixed $R$.

  On $B_h(x_h,Rh)$ the mixed terms in $h(p_h+q_h)^3$ have integrals tending to zero, by estimating $h q_h$ in the supremum norm and the other two factors in $L^2$. Outside the ball, estimate one factor $p_h$ in $L^2$ and use the uniform $L^2$ and scaled $L^\infty$ bounds for the other two factors. Since $p_h$ has a strong profile, its exterior norm tends to zero as we let first $h\downarrow0$ and then $R\to\infty$. Thus the mixed terms vanish in the limit. Together with \cref{item:splitting-cubic} this proves the cubic identity in \cref{item:splitting-remainder}.

  Finally, suppose that the hypotheses of \cref{item:splitting-nonzero} hold. Since
  \begin{equation*}
    J_h(u_h)\le h\norm{a(Q_h)u_h}_\infty\norm{a(Q_h)u_h}_2^2,
  \end{equation*}
  we can choose centers $x_h$ such that $h\abs{(a(Q_h)u_h)(x_h)}\ge c>0$. Choose frames at these centers. Passing to a subsequence, we may assume that $R_hu_h\rightharpoonup U$ in $L^2(\R^2)$. By \cref{item:filters-profiles} of \cref{prop:filters} at $X=0$, $\abs{(a(\abs{D})U)(0)}\ge c$, so $U\ne0$.
\end{proof}

By \cref{item:splitting-remainder} of \cref{prop:splitting-profile}, both the squared norm and the functional split asymptotically into the contributions of the profile and the remainder. The squared norm is homogeneous of degree two, whereas the functional is homogeneous of degree three. This difference is used in the proof of the following \namecref{prop:suprema} to show that a nonzero profile of a maximizing sequence accounts for the entire norm. The splitting of the functional is of the type of the Brézis--Lieb lemma~\cite{BL83}, and a similar argument for bounded operators from a Hilbert space to $L^p(\R^d)$ with $2<p<\infty$ is given in~\cite[Proposition~1.1]{FVV11}.

\begin{lemma}\label{prop:suprema}
  \looseness=-1 Let $S,\eta_h,a$ be as in \cref{sec:cubic-functionals} and let $L_h,L$ be the suprema for \cref{eq:cubic-functionals}.
  \begin{enumerate}
    \item\label{item:suprema-convergence} The supremum $L$ is finite, positive and attained. For all sufficiently small $h$ the supremum $L_h$ is attained and $L_h\to L$.
    \item\label{item:suprema-profile} If $\norm{u_h}_2=1$ and $L_h-J_h(u_h)\to0$ along a sequence, then a subsequence has a strong profile at some centers and in some frames. This profile is a Euclidean maximizer.
  \end{enumerate}
\end{lemma}

\begin{proof}
  The trilinear estimate preceding \cref{prop:splitting-profile} bounds $L_h$ and $L$ from above. Choose a unit vector $U$ whose Fourier transform is a positive multiple of $a(\pointnorm{\xi})$. This gives a real function since the multiplier is real and even. Three vectors of equal length in the interior of $\calA$ can sum to zero. Hence the integrand in the Fourier representation of $J_0(U)$ in \cref{sec:cubic-functionals} is nonnegative everywhere and positive on a nonempty open set. Thus $L>0$.

  For every fixed unit vector $U\in L^2(\R^2)$, \cref{item:splitting-cubic} of \cref{prop:splitting-profile} gives
  \begin{equation*}
    \liminf_{h\downarrow0}L_h
    \ge\lim_{h\downarrow0} J_h\left(\frac{T_hU}{\norm{T_hU}_2}\right)
    =J_0(U).
  \end{equation*}
  Taking the supremum over $U$ gives $\liminf L_h\ge L$, without assuming that $L$ is attained. In particular, $L_h>0$ for small $h$. Since $a(Q_h)$ has finite rank, $J_h$ attains its maximum on the closed unit ball of the range of $a(Q_h)$. Orthogonal projection onto this range leaves $J_h$ unchanged, and positivity and homogeneity put the maximum on the unit sphere.

  Pass to any subsequence on which $L_h\to L'$ and take unit vectors $u_h$ with $L_h-J_h(u_h)\to0$. In particular, we may take exact maximizers. Since $L'\ge L>0$, \cref{item:splitting-nonzero} of \cref{prop:splitting-profile} gives a nonzero weak limit $U$ after rescaling and passing to a further subsequence. Write $b=\norm{U}_2$. By \cref{item:splitting-remainder} of that lemma, $0<b\le1$ and $\norm{r_h}_2^2\to1-b^2$. Using $J_0(U)\le L b^3$ and $J_h(r_h)\le L_h\norm{r_h}_2^3$ in the cubic identity gives
  \begin{equation*}
    L'\le L b^3+L'(1-b^2)^{3/2}
    \le L'\bigl(b^3+(1-b^2)^{3/2}\bigr).
  \end{equation*}
  If $0<b<1$, then $b^3<b^2$ and $(1-b^2)^{3/2}<1-b^2$, a contradiction. Thus $b=1$ and $\norm{r_h}_2\to0$. The cubic identity now gives $J_0(U)=L'$, so $L'=L$ and $U$ attains $L$. Since the $L_h$ are bounded and $L$ is their only subsequential limit, $L_h\to L$. The convergence $\norm{r_h}_2\to0$ on the extracted subsequence is precisely \cref{item:suprema-profile}.
\end{proof}

\subsection{The deficit and decay away from the center}\label{sec:deficit}

The strong profile obtained in \cref{sec:profile} shows that the mass of a near maximizer outside $B_h(x_h,Rh)$ is small for large $R$, but it does not give a rate. To obtain a rate, we use the equation satisfied by a maximizer, in which the maximizer is expressed in terms of the square of a filtered copy of itself. Since the kernels of the filters decay rapidly away from the diagonal, the values of the maximizer near the center contribute little at points far from the center. Up to a small error, the exterior norm is therefore bounded by a multiple of the square of the exterior norm at half the distance from the center. For a near maximizer, we must also estimate the error in the equation. A related estimate for near maximizers in sharp Bernstein--Nikolskii inequalities on large tori is proved in~\cite[Theorem~1.2]{CX26}.

\begin{lemma}\label{prop:decay}
  \looseness=-1 Let $S,\eta_h,a$ be as in \cref{sec:cubic-functionals} and let $L_h,L$ be the suprema for \cref{eq:cubic-functionals}.
  \begin{enumerate}
    \item\label{item:decay-equation} For every unit vector $u\in L^2(S,dA_h)$ with deficit $e=L_h-J_h(u)$, we have
      \begin{equation}\label{eq:deficit-equation}
        \norm{h a(Q_h)((a(Q_h)u)^2)-J_h(u)u}_2\le C\sqrt{e}.
      \end{equation}
    \item\label{item:decay-exterior} Let $\norm{u_h}_2=1$ and $e_h=L_h-J_h(u_h)\to0$ along a sequence. Suppose that for some centers $x_h\in S$,
      \begin{equation*}
        m_h(R)=\norm{u_h}_{L^2(S\setminus B_h(x_h,Rh))},
        \qquad \lim_{R\to\infty}\limsup_{h\downarrow0}m_h(R)=0.
      \end{equation*}
      Then for each real $B\in \Cc[\big]{\ointerval{0}{\infty}}$ and integer $k\ge1$,
      \begin{equation*}
        m_h(R)+\norm{B(Q_h)u_h}_{L^2(S\setminus B_h(x_h,Rh))}
        \le C_k (R^{-k}+\sqrt{e_h}),\qquad R\ge1,
      \end{equation*}
      with $C_k$ independent of $h,R$.
    \item\label{item:decay-euclidean} Every Euclidean maximizer $U$ satisfies
      \begin{equation*}
        L U=a(\abs{D})\bigl((a(\abs{D})U)^2\bigr)
      \end{equation*}
      and has $(1+\pointnorm{X})^k U\in L^2(\R^2)$ for every integer $k\ge0$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  Let $v$ be a unit vector orthogonal to $u$ and put $j(t)=J_h(u\cos t+v\sin t)$. By the trilinear estimate preceding \cref{prop:splitting-profile}, $\abs{j''(t)}\le C$. Since $j(\pm t)\le j(0)+e$, Taylor's formula gives $\abs{j'(0)}\le e/t+Ct$ for $t>0$. Take $t=\sqrt{e}$ if $e>0$ and let $t\downarrow0$ otherwise. By self-adjointness, the gradient of $J_h$ at $u$ is $3h a(Q_h)((a(Q_h)u)^2)$. Its radial component is $3J_h(u)u$. Taking the supremum over $v$ proves \cref{eq:deficit-equation}.

  Under the hypotheses of \cref{item:decay-exterior}, $J_h(u_h)\to L>0$ by \cref{prop:suprema}. We can therefore divide \cref{eq:deficit-equation} by $J_h(u_h)$ for small $h$. Restricting to the exterior of $B_h(x_h,Rh)$ gives, for every integer $k\ge1$,
  \begin{equation}\label{eq:decay-recursion}
    m_h(R)\le C m_h(R/2)^2+C_k R^{-k}+C\sqrt{e_h},
    \qquad R\ge1.
  \end{equation}
  Indeed, it suffices to consider $R\ge4$, since $m_h(R)\le1$. In the first term of \cref{eq:deficit-equation} denote the output point by $x$, the point where the square is taken by $y$ and the two input points by $z_1,z_2$. Restrict the output to $d_h(x,x_h)\ge Rh$.

  \looseness=-1 First restrict both inputs to the complement of $B_h(x_h,Rh/2)$. The two inner filters then have $L^2$ output norms bounded by $C m_h(R/2)$. Estimate their product in $L^1$ and use the $L^1$ to $L^2$ bound for the outer filter, canceling its factor $h^{-1}$ against $h$.

  If at least one of the $z_j$ is in $B_h(x_h,Rh/2)$, at least one of the distances $d_h(x,y),d_h(y,z_1),d_h(y,z_2)$ is at least $Rh/4$. The same estimates with absolute kernels give $C_k R^{-k}$ by \cref{item:filters-norms} of \cref{prop:filters}.

  By the hypothesis on $m_h$ and monotonicity in $R$, we have $\sup_h m_h(R)\to0$ as $R\to\infty$. Indeed, once a radius has been chosen for the tail of the sequence, it can be increased to cover the finitely many remaining terms. Fix $k\ge1$ and take $R_0\ge2$ so large that $C m_h(R/2)\le2^{-k-1}$ for $R\ge R_0$. Iterating \cref{eq:decay-recursion} until $R_0/2\le R/2^j<R_0$ gives
  \begin{equation*}
    m_h(R)\le 2^{-(k+1)j}
    +C_k R^{-k}\sum_{l=0}^{j-1}2^{-l}
    +C\sqrt{e_h}\sum_{l=0}^{j-1}2^{-(k+1)l}.
  \end{equation*}
  This gives the required bound for $u_h$, enlarging the constant for $1\le R<R_0$. Splitting the input of $B(Q_h)$ at distance $Rh/2$ and using \cref{item:filters-norms} of \cref{prop:filters} gives the bound for the filtered function as well. This proves \cref{item:decay-exterior}.

  For a Euclidean maximizer the proof of \cref{eq:deficit-equation} applies with $a(\abs{D})$ in place of $a(Q_h)$, $h=1$ and zero deficit. This gives the equation in \cref{item:decay-euclidean}. Since the Euclidean kernel is a Schwartz function and $L>0$, the same argument gives \cref{eq:decay-recursion} for $m(R)=\norm{U}_{L^2(\R^2\setminus B(0,R))}$ with no deficit term. We have $m(R)\to0$, so the iteration yields $m(R)=O_k(R^{-k})$ for every $k$. Summing over dyadic annuli, using the bound with exponent $k+1$ for the moment of order $k$, proves \cref{item:decay-euclidean}.
\end{proof}

\subsection{Comparison in normal coordinates}\label{sec:normal-coordinates}

We now compare the two maximization problems in both directions. The same estimate applies to a Euclidean maximizer placed on the surface and to a maximizer on the surface rescaled about its center. In normal coordinates, both the density and the leading part of the filter kernel agree with their Euclidean counterparts to first order at the center, and the moment bounds allow us to integrate the quadratic errors.

\begin{lemma}\label{prop:cubic-comparison}
  Let $S,\eta_h,a$ be as in \cref{sec:cubic-functionals}. Use \cref{eq:rescaling} at centers $x_h$ in frames $E_h$. Suppose $v_h\in L^2(S,dA_h)$ satisfies
  \begin{equation*}
    \norm{(1+d_h(x_h,\cdot)/h)^k v_h}_2\le C_k
    \qquad\text{for every integer }k\ge0.
  \end{equation*}
  Then
  \begin{align*}
    \norm{v_h}_2^2&=\norm{R_hv_h}_2^2+O(h^2),\\
    \norm{R_h(a(Q_h)v_h)-a(\abs{D})R_hv_h}_2&=O(h^2),\\
    J_h(v_h)&=J_0(R_hv_h)+O(h^2).
  \end{align*}
  The estimates are uniform in the centers and frames for fixed moment bounds.
\end{lemma}

\begin{proof}
  Write $f_h=a(Q_h)v_h$, $\wt{v}_h=R_hv_h$ and $\wt{f}_h=R_h f_h$. To obtain the same moment bounds for $f_h$, use
  \begin{equation*}
    1+d_h(x_h,x)/h\le (1+d_h(x_h,y)/h)(1+d_h(y,x)/h).
  \end{equation*}
  For the moment of order $k$, the second factor on the right raised to the power $k$ can be absorbed in the decay of the kernel in \cref{item:filters-kernel} of \cref{prop:filters}. The resulting kernel has uniformly bounded row and column integrals, giving the assertion by the Schur test.

  In particular, the $L^2$ norms of $v_h,f_h$ outside any fixed ball about $x_h$ are $O(h^k)$ for every $k$. Their rescalings have uniformly bounded polynomial $L^2$ moments. Since $D_h(hX)=1+O(h^2\pointnorm{X}^2)$ and $h\norm{f_h}_\infty\le C$, changing variables gives
  \begin{equation*}
    \norm{v_h}_2^2=\norm{\wt{v}_h}_2^2+O(h^2),\qquad
    J_h(v_h)=\int_{\R^2}\wt{f}_h^3\,dX+O(h^2).
  \end{equation*}

  To estimate $\wt{f}_h-a(\abs{D})\wt{v}_h$, write $X$ for the rescaled output point and $X+Y$ for the input point. We may restrict to $\pointnorm{hX}<r/2$ and $\pointnorm{h(X+Y)}<r/2$. Indeed, the discarded inputs have $L^2$ norm $O(h^k)$ for every $k$, and both operators are bounded on $L^2$. The discarded outputs satisfy the same bounds, since convolution with a Schwartz function preserves the uniform moment bounds. On the remaining region both cutoffs equal one.

  The two kernels in these variables are $k_h(hX,Y)$ from \cref{prop:filters} and $k_a(Y)$, since the Euclidean kernel is even. By \cref{eq:filter-comparison}, their difference in absolute value is bounded by
  \begin{equation*}
    C_k h^2(1+\pointnorm{X})^2(1+\pointnorm{Y})^{-k}
    \le C_k h^2(1+\pointnorm{X+Y})^2(1+\pointnorm{Y})^{2-k}.
  \end{equation*}
  Thus the contribution to the error at $X$ is bounded by
  \begin{equation*}
    C_k h^2\int_{\R^2}(1+\pointnorm{Y})^{2-k}
    (1+\pointnorm{X+Y})^2\abs{\wt{v}_h(X+Y)}\,dY.
  \end{equation*}
  Taking $k>4$, Young's inequality and the second moment bound give the claimed $L^2$ error. Both outputs are bounded in $L^2$ and $L^\infty$, so factoring the difference of the cubes gives
  \begin{equation*}
    J_h(v_h)=J_0(\wt{v}_h)+O(h^2).
  \end{equation*}
  This proves the lemma.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{prop:concentration}}{the concentration of near maximizers}}\label{sec:proof-concentration}

\emph{Existence, concentration and decay (\cref{item:concentration-euclidean,item:concentration-profile,item:concentration-decay}).} \Cref{prop:suprema} gives existence of a Euclidean maximizer, and \cref{item:decay-euclidean} of \cref{prop:decay} gives all its moments. This proves \cref{item:concentration-euclidean}.

Since $L_h\to L$, the hypothesis $J_h(u_h)\to L$ in \cref{item:concentration-profile} is equivalent to $L_h-J_h(u_h)\to0$. Thus the strong profile assertion follows from \cref{prop:suprema}. At any centers where we have a strong profile, the exterior norms satisfy the hypothesis of \cref{item:decay-exterior} of \cref{prop:decay} by \cref{sec:cubic-functionals}. This gives \cref{item:concentration-decay}.

\emph{Placement of a maximizer on the surface (\cref{item:concentration-placement}).} Let $U$ be a Euclidean maximizer and $v_h=T_hU$ at any prescribed centers and in any frames. By \cref{eq:rescaling} and the moments in \cref{item:concentration-euclidean}, $v_h$ satisfies the hypothesis of \cref{prop:cubic-comparison} uniformly in these choices. Also
\begin{equation*}
  \norm{R_hv_h-U}_2=\norm{(\zeta(h\,\cdot)^2-1)U}_2=O(h^k)
\end{equation*}
for every $k$, since the difference vanishes on $B(0,r/(2h))$. \Cref{prop:cubic-comparison} and the continuity estimate preceding \cref{prop:splitting-profile} give
\begin{equation*}
  \norm{v_h}_2=1+O(h^2),\qquad J_h(v_h)=L+O(h^2).
\end{equation*}
Normalizing proves \cref{item:concentration-placement} and the lower bound $L_h\ge L-Ch^2$.

\emph{The surface supremum (\cref{item:concentration-supremum}).} By \cref{prop:suprema}, $L_h$ is attained for small $h$. If the upper bound in \cref{item:concentration-supremum} failed, there would be a sequence with $(L_h-L)/h^2\to+\infty$. Take exact maximizers $v_h$ on this sequence. By \cref{item:concentration-profile}, they have a strong profile after passage to a subsequence. Now \cref{item:concentration-decay} with zero deficit gives all the moment bounds of \cref{prop:cubic-comparison} by summation over dyadic annuli about the corresponding centers. On this subsequence \cref{prop:cubic-comparison} gives
\begin{equation*}
  L_h=J_0(R_hv_h)+O(h^2)
  \le L\norm{R_hv_h}_2^3+O(h^2)=L+O(h^2),
\end{equation*}
a contradiction. This proves \cref{item:concentration-supremum} and completes the proof of \cref{prop:concentration}.\qed

\subsection{Fourier transforms of the maximizing profiles}\label{sec:fourier-maximizers}

The choice of the maximizing profiles on $X$ is important in products that involve several labels. We need the integrand in the Fourier representation to be nonnegative, and to be strictly positive whenever the three frequencies lie in the interiors of the prescribed intervals. In the following \namecref{prop:fourier-maximizers}, we use the equation for a maximizer to show that such a choice is possible.

\begin{lemma}\label{prop:fourier-maximizers}
  Let $a$ be a smooth nonnegative function that is supported in a closed interval $\calI\subset\ointerval{.995}{1.005}$ of positive length and is positive in the interior of $\calI$. Put $\calA=\{\xi\in\R^2:\pointnorm{\xi}\in\calI\}$.
  \begin{enumerate}
    \item\label{item:fourier-support} Every maximizer of $J_0$ in \cref{eq:cubic-functionals} on the real $L^2(\R^2)$ unit sphere has a continuous Fourier transform supported in $\calA$.
    \item\label{item:fourier-positive} There exists a maximizer whose Fourier transform is nonnegative everywhere and strictly positive in the interior of $\calA$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  Let $U$ be a Euclidean maximizer, which exists by \cref{prop:suprema}. Put $G(\xi)=a(\pointnorm{\xi})\widehat{U}(\xi)$. Taking the Fourier transform of the equation in \cref{item:decay-euclidean} of \cref{prop:decay} gives
  \begin{equation*}
    L\widehat{U}(\xi)
    =a(\pointnorm{\xi})
    \int_{\R^2}G(\eta)G(\xi-\eta)\,d\bar{\eta}.
  \end{equation*}
  Since translations are continuous in $L^2$, the convolution on the right is continuous. Thus $\widehat{U}$ is continuous and supported in $\calA$, proving \cref{item:fourier-support}.

  Replacing $\widehat{U}$ by $\abs{\widehat{U}}$ preserves the norm and gives a real function on the plane, since the modulus is even. By the Fourier representation in \cref{sec:cubic-functionals}, this cannot decrease the cubic functional. We may therefore take a maximizer with $\widehat{U}$ nonnegative and even.

  Since $J_0(U)>0$, there exist $\xi_1,\xi_2,\xi_3$ in the interior of $\calA$ with sum zero and with $G(\xi_j)>0$ for all $j$. Suppose $G$ is positive on the three balls $B(\xi_j,s)$ included in that interior. Then $G$ is positive on each $B(\xi_j,2s)$ intersected with the interior of $\calA$. Indeed,
  \begin{equation*}
    B(\xi_1,2s)=B(-\xi_2,s)+B(-\xi_3,s).
  \end{equation*}
  For each $\xi$ in this sum, the set of $\eta\in B(-\xi_2,s)$ such that $\xi-\eta\in B(-\xi_3,s)$ is nonempty and open. By evenness, the integrand in the convolution formula is positive there. This proves the claim for $j=1$, and the other cases follow by permutation.

  We can move the first vector to any point of the open annulus along a continuous path of triples in the open annulus with sum zero. To see this, vary its length to the desired length while keeping the other two lengths fixed. All three lengths always satisfy the strict triangle inequalities by the choice of $\calI$, so the cosine rule gives a continuous choice of angles starting at the given triple. Finally, rotate all three vectors together. Choose $s>0$ small enough for positivity on the initial balls and smaller than the minimum distance of the three paths from the boundary. Subdivide the path so that each vector moves less than $s$ at each step. The preceding doubling argument propagates positivity on the balls of radius $s$ to the end of the path. Thus $\widehat{U}$ is strictly positive throughout the open annulus, as asserted in \cref{item:fourier-positive}.
\end{proof}

\subsection{Truncation of filtered near maximizers}\label{sec:truncation}

The products in \cref{eq:comparison-products} involve the filters $a_i$, whereas the wave measurement in \cref{eq:comparison-waves} involves the filters $A_i$. We therefore apply \cref{prop:truncation} below with $a=a_i$ and $B=A_i$. To evaluate the wave form, we need convergence of the rescaled functions in $L^1$. The strong profile gives convergence in $L^2$, which suffices on bounded sets, and the rest is controlled by truncating at distance $\sqrt{h}$ from the center.

This radius is chosen for the following reason. If the deficit is $O(h^2\ell^{2c})$ for some $c\ge0$, then, by \cref{item:concentration-decay} of \cref{prop:concentration}, truncation at distance $Rh$ from the center discards a part whose $L^2$ norm is at most $C(R^{-2}+h\ell^c)$. On the rescaled ball of radius $R$, passing from $L^2$ to $L^1$ costs a factor of order $R$. For $R=h^{-1/2}$, we have $R^{-2}=h$, so that the discarded part has $L^2$ norm $O(h\ell^c)$, and $Rh\ell^c\to0$, so that the contribution of the deficit to the $L^1$ norm on the rescaled ball tends to zero.

\begin{corollary}\label{prop:truncation}
  Under the hypotheses of \cref{prop:concentration}, suppose that $\norm{v_h}_2\to1$ and that $u_h=v_h/\norm{v_h}_2$ satisfies
  \begin{equation*}
    L_h-J_h(u_h)=O(h^2\ell^{2c}),\qquad \ell=\log(1/h),
  \end{equation*}
  for some fixed $c\ge0$. Fix any centers and frames for which $u_h$ has the strong profile $U$ as in \cref{item:concentration-profile} of \cref{prop:concentration}. Such a choice is possible after passage to a subsequence by \cref{item:concentration-supremum,item:concentration-profile} of that proposition. For a fixed real $B\in \Cc[\big]{\ointerval{0}{\infty}}$, put
  \begin{equation*}
    F_h=B(Q_h)v_h,\qquad
    f_h=\mathbf{1}_{B_h(x_h,\sqrt{h})}F_h,\qquad W=B(\abs{D})U.
  \end{equation*}
  \begin{enumerate}
    \item\label{item:truncation-profile} The functions $F_h$ have the strong profile $W$ at the same centers in the same frames, and $h\norm{F_h}_\infty=O(1)$.
    \item\label{item:truncation-error} We have $\norm{F_h-f_h}_2=O(h\ell^c)$ and $\norm{f_h}_1=O(h)$.
    \item\label{item:truncation-rescaling} The rescalings $R_h f_h$ converge to $W$ in $L^1(\R^2)$.
    \item\label{item:truncation-fourier} The Fourier transform $\widehat{W}(\xi)=B(\pointnorm{\xi})\widehat{U}(\xi)$ is continuous and supported in $\calA$. If $B$ and $\widehat{U}$ are nonnegative and strictly positive in the interiors of $\calI$ and $\calA$, respectively, then $\widehat{W}$ is nonnegative and strictly positive in the interior of $\calA$.
  \end{enumerate}
\end{corollary}

\begin{proof}
  Since $\norm{v_h-u_h}_2\to0$, \cref{item:truncation-profile} follows from \cref{item:filters-norms,item:filters-profiles} of \cref{prop:filters}. By \cref{item:concentration-decay} of \cref{prop:concentration},
  \begin{equation*}
    \norm{F_h}_{L^2(S\setminus B_h(x_h,Rh))}
    \le C_k(R^{-k}+h\ell^c),\qquad R\ge1.
  \end{equation*}
  Taking $R=h^{-1/2}$ and $k=2$ gives the first estimate in \cref{item:truncation-error}. Thus $R_h f_h\to W$ in $L^2(\R^2)$, and hence in $L^1$ on every bounded set.

  The rescaled functions vanish for $\pointnorm{X}\ge h^{-1/2}$. On each annulus $R\le\pointnorm{X}<2R$, $R\ge1$, Cauchy--Schwarz and the preceding tail bound with $k=3$ give
  \begin{equation*}
    \int_{R\le\pointnorm{X}<2R}\abs{R_h f_h(X)}\,dX
    \le C R(R^{-3}+h\ell^c).
  \end{equation*}
  Summing over $R=2^j R_0\le h^{-1/2}$ for $j\ge0$ and $R_0\ge1$ yields
  \begin{equation*}
    \int_{\pointnorm{X}\ge R_0}\abs{R_h f_h(X)}\,dX
    \le C(R_0^{-2}+\sqrt{h}\,\ell^c).
  \end{equation*}
  By \cref{item:concentration-euclidean} of \cref{prop:concentration}, $U$ has all polynomial $L^2$ moments and hence belongs to $L^1$. Since $W=k_B*U$ with $k_B$ a Schwartz function, $W$ also belongs to $L^1$. Letting first $h\downarrow0$ and then $R_0\to\infty$ proves \cref{item:truncation-rescaling}. On the support of $f_h$ the cutoff in \cref{eq:rescaling} is one for small $h$, so $\norm{f_h}_1\le Ch\norm{R_h f_h}_1=O(h)$. This proves the remaining estimate in \cref{item:truncation-error}. \Cref{item:truncation-fourier} follows from the multiplier formula and \cref{prop:fourier-maximizers}.
\end{proof}

%% file: preservation.tex
\section{Preservation of perimeters on finite sets}\label{sec:preservation}

In this \namecref{sec:preservation}, we prove \cref{prop:finite-sets} by combining \cref{prop:comparison,prop:concentration}. Since a point of the given finite set may occur in several triangles, it may receive several labels in the perturbation~\labelcref{eq:perturbed-metric}. We choose the labels in \cref{sec:choice-of-labels} so that the products in \cref{eq:comparison-products} identify a single image of each point and the wave tests in \cref{eq:comparison-waves} allow us to recognize the three vertices of a given triangle. The images of the points are located in \cref{sec:locating-marks}, and the wave form is evaluated on concentrated functions in \cref{sec:wave-form}. The proof is completed in \cref{sec:proof-finite-sets}.

\subsection{Choosing the frequencies}\label{sec:choice-of-labels}

Fix a set $D$ of $m$ points. We assign to each point $x$ a label $c(x)$ of its own. In addition, for each triangle under consideration, we assign a further label to each of its three vertices in accordance with \cref{eq:perimeter-gradient}. The products involving two copies of $c(x)$ ensure that all labels assigned to $x$ give the same image in $Y$.

A wave measurement at time $T$ may detect several triangles of perimeter $T$. To identify the vertices of the given triangle, we repeat the measurement $m^3+1$ times, each time with a different weight and three new labels. We call each such choice a \emph{repetition}. If a detected triangle has a vertex with a label other than the three intended ones, we list the corresponding points of $D$ so that this vertex comes first. The labels are chosen so that each ordered triple in $D^3$ arises in this way in at most one repetition. Since there are only $m^3$ such triples, there is at least one repetition in which only the intended labels occur.

For repetition $l$, we choose a weight supported near a number $r_l$ and, for a vertex of angle $\alpha$, a label centered at $2r_l\cos(\alpha/2)$. Suppose that a detected triangle uses some other label at a vertex of angle $\gamma$. By \cref{eq:perimeter-gradient}, we then have $\cos(\gamma/2)=p/(2r)$, where $p$ lies in the other label and $r$ in the support of the weight. Varying $r_l$ changes the central value of the denominator while leaving the other label fixed. \Cref{item:labels-ratios} of the following \namecref{prop:choice-of-labels} uses this freedom to make the sets of possible values of $\cos(\gamma/2)$ disjoint for different repetitions of the same triangle. Since $\gamma$ is determined by the ordered triple of points, the same ordered triple can then arise in at most one repetition.

\begin{lemma}\label{prop:choice-of-labels}
  There is an open set $\Omega\subset\ointerval{0}{\pi}^3$ containing the angle triple of a scalene Euclidean triangle with the following property.

  Let $D$ be a set of $m\ge1$ points. Take a finite list of ordered triples of distinct points of $D$, each with an assigned angle triple in $\Omega$. Repeat each entry $m^3+1$ times, retaining its angles. Index all repetitions of all entries by $l$, and write $\alpha_{lj}$ for the angle at the $j$-th point of repetition $l$. Use a separate label index $i(l,j)$ for each such occurrence and a further index $c(x)$ for each $x\in D$. Write $x_i$ for the point assigned index $i$ and $\Lambda_l=\{i(l,1),i(l,2),i(l,3)\}$.

  One can choose numbers $r_l$ in the interval $\calR$ of \cref{sec:wave-weights}, closed intervals $K_l\subset\calR$ with $r_l$ in their interiors and closed frequency intervals $\calI_i$ of positive length centered at $q_i$ such that the following hold.
  \begin{enumerate}
    \item\label{item:labels-intervals} The intervals $\calI_i$ are pairwise disjoint and included in $\ointerval{.995}{1.005}$. For the three indices of each repetition,
      \begin{equation}\label{eq:label-centers}
        q_{i(l,j)}=2r_l\cos(\alpha_{lj}/2),\qquad j=1,2,3.
      \end{equation}
    \item\label{item:labels-distinguished} For every $i$, the triples $(i,i,i)$ and $(i,c(x_i),c(x_i))$ are distinguished in the sense of \cref{sec:products}.
    \item\label{item:labels-ratios} For distinct repetitions $l,l'$ of the same entry, the sets $R_l$ and $R_{l'}$ are disjoint, where
      \begin{equation*}
        R_l=\bigcup_{i\notin\Lambda_l}
        \left\{\frac{p}{2r}:p\in\calI_i,\ r\in K_l\right\}.
      \end{equation*}
  \end{enumerate}
\end{lemma}

\begin{proof}
  We first separate the central frequencies and the squared circumradii at these frequencies. We then choose the intervals.

  \emph{The three labels of one repetition.} Recall from \cref{sec:products} that $U(p_1,p_2,p_3)$ is the squared circumradius of the Euclidean triangle with side lengths $p_1,p_2,p_3$ near one. At $(1,1,1)$ the three partial derivatives of $U$ are equal to $2/9$, by symmetry, homogeneity of degree two and $U(1,1,1)=1/3$.

  Take the model angles
  \begin{equation*}
    \alpha_j^0=\pi/3+\delta \nu_j,\qquad
    (\nu_1,\nu_2,\nu_3)=(1,2,-3).
  \end{equation*}
  For $r_l=1/\sqrt{3}$ the frequencies in \cref{eq:label-centers} at these angles have derivatives $-\nu_j/(2\sqrt{3})$ with respect to $\delta$ at zero. Thus, for the ten unordered triples of these three labels with repetitions allowed, the derivatives of $U$ are a common nonzero multiple of the corresponding sums of three $\nu_j$. In increasing order the sums are
  \begin{equation*}
    -9,-5,-4,-1,0,1,3,4,5,6.
  \end{equation*}
  \looseness=-1 For all sufficiently small $\delta>0$ the three frequencies are therefore distinct and the ten squared circumradii are distinct. These distinctions persist in an open neighborhood $\Omega$ of the model angles and under a common rescaling of the three frequencies.

  \emph{Labels from different repetitions and the labels $c(x)$.} Introduce one independent parameter $s_l=\sqrt{3}\,r_l$ for each repetition and one $s_{c(x)}=q_{c(x)}$ for each $x\in D$. All parameters vary near one. Each frequency is its parameter times a fixed factor near one, by \cref{eq:label-centers}. Frequencies belonging to different parameters can thus be made distinct.

  For an unordered triple of labels, count how many of its three frequencies involve each parameter. At the equilateral angles with all parameters one, the derivative of $U$ with respect to any parameter is $2/9$ times its count. Two triples with different counts for some parameter therefore have different derivatives in that parameter throughout a sufficiently small neighborhood. This neighborhood can be chosen independently of the list. Indeed, each derivative is a sum of at most three partial derivatives of $U$ multiplied by factors near one, and the possible counts are $0,1,2,3$. We choose $\delta$, then $\Omega$ and the parameter intervals small enough to have this property and to keep all frequencies in $\ointerval{.995}{1.005}$ and all $r_l$ in $\calR$.

  It remains to consider competitors with the same counts as a triple in \cref{item:labels-distinguished}. For $(i,i,i)$ all three labels must come from the same repetition as $i$, a case already settled, or all three must equal $i$ if $i=c(x_i)$. For $(i,c,c)$, where $c=c(x_i)$ and $i\ne c$, a competitor must use $c$ twice and one of the other two labels from the repetition of $i$. The squared circumradii differ since $U$ is strictly increasing in each entry near $(1,1,1)$.

  \emph{The ratios in \cref{item:labels-ratios}.} For $i\notin\Lambda_l$, the ratio $q_i/(2r_l)$ is a positive constant times a quotient of two distinct parameters. The exponent of $s_l$ is $-1$. In any such ratio for a different repetition it is zero or one. Thus an equality between two of the ratios to be separated has empty interior in the parameter space.

  Each equality to be avoided defines a closed set with empty interior in the open parameter box. There are only finitely many such sets. Choose the parameters in their complement. By continuity, we can take closed intervals $\calI_i$ and $K_l$ of sufficiently small positive lengths centered at $q_i$ and $r_l$, respectively. The strict separations persist when the three entries of $U$ vary independently within their labels and when both numerator and denominator vary in the ratios in \cref{item:labels-ratios}. This proves \cref{prop:choice-of-labels}.
\end{proof}

\subsection{Locating the images of the points}\label{sec:locating-marks}

In this subsection, we use only the norm bound in \cref{eq:comparison-representation} and the products in \cref{eq:comparison-products}. We show that the products with labels $(i,i,i)$ force concentration, and that those with labels $(i,c(x),c(x))$, for the labels $i$ assigned to a point $x$, force the corresponding limiting centers to coincide. The centers themselves need not coincide at any positive scale.

\begin{lemma}\label{prop:common-centers}
  Let $(X,g)$ and $(Y,b)$ be closed connected smooth Riemannian surfaces. Fix a nonempty finite set $D\subset X$ and labels and filters as in \cref{sec:frequencies,sec:products}. Assign each label $i$ to a point $x_i\in D$. For each $x\in D$ choose one index $c(x)$ with $x_{c(x)}=x$. Suppose that the triples $(i,i,i)$ and $(i,c(x_i),c(x_i))$ are distinguished for each $i$.

  For $a=a_i$, denote the functional in \cref{eq:cubic-functionals} on a surface with metric $\eta$ by $J_{i,h}^\eta$, its supremum on the unit sphere by $L_{i,h}^\eta$ and the Euclidean supremum by $L_i$. For each $i$ let $U_i$ be a Euclidean maximizer with nonnegative Fourier transform strictly positive in the interior of its annulus, as in \cref{item:fourier-positive} of \cref{prop:fourier-maximizers}. Use \cref{eq:rescaling} at $x_i$, with one fixed frame at each point, to define
  \begin{equation*}
    u_{i,h}=\frac{T_hU_i}{\norm{T_hU_i}_2}.
  \end{equation*}

  Let $\beta=\beta_h$ be Riemannian metrics on $Y$ converging smoothly to $b$ along a sequence $h\downarrow0$. Suppose that real functions $z,z_1,\dots,z_N\in L^2(Y,dA_\beta)$ satisfy the norm bound in \cref{eq:comparison-representation} and the identities~\labelcref{eq:comparison-products} for the indicated triples and trial functions $u_{i,h}$.
  \begin{enumerate}
    \item\label{item:centers-norms} For all $i$ we have
      \begin{align*}
        \norm{z}_2&=O(h\ell^C),\qquad \norm{z_i}_2^2=1+O(h^2\ell^C),\\
        L_{i,h}^\beta-J_{i,h}^\beta(z_i/\norm{z_i}_2)&=O(h^2\ell^C).
      \end{align*}
    \item\label{item:centers-map} After passage to a common subsequence there is a map $F_D\colon D\to Y$ with the following property. For every $i$, $z_i/\norm{z_i}_2$ has a strong Euclidean maximizing profile for the filter $a_i$ at centers $y_{i,h}\to F_D(x_i)$ in converging orthonormal frames.
  \end{enumerate}
\end{lemma}

\begin{proof}
  By \cref{item:concentration-placement} of \cref{prop:concentration}, $J_{i,h}^g(u_{i,h})=L_i+O(h^2)$. Apply \cref{eq:comparison-products} to $(i,i,i)$ and use homogeneity and \cref{item:concentration-supremum} of \cref{prop:concentration} to obtain
  \begin{equation*}
    L_i-O(h^2+h\norm{z}_2)\le J_{i,h}^\beta(z_i)
    \le (L_i+O(h^2))\norm{z_i}_2^3.
  \end{equation*}
  Since $L_i>0$ and \cref{eq:comparison-representation} bounds $\norm{z}_2$, we have
  \begin{equation*}
    \norm{z_i}_2^2\ge 1-C(h^2+h\norm{z}_2).
  \end{equation*}
  Summing these lower bounds and using \cref{eq:comparison-representation} gives
  \begin{equation*}
    \norm{z}_2^2\le C(h^2\ell^C+h\norm{z}_2).
  \end{equation*}

  Absorbing the last term by $Ch\norm{z}_2\le \norm{z}_2^2/2+C^2h^2/2$ gives $\norm{z}_2=O(h\ell^C)$. In particular, $\norm{z_i}_2^2\ge1-O(h^2\ell^C)$. Using this lower bound for the other $N-1$ norms in \cref{eq:comparison-representation} gives $\norm{z_i}_2^2\le1+O(h^2\ell^C)$. Thus $z_i\ne0$ for small $h$, and dividing the bounds for $J_{i,h}^\beta(z_i)$ by $\norm{z_i}_2^3=1+O(h^2\ell^C)$ proves the deficit estimate in \cref{item:centers-norms}.

  By \cref{item:centers-norms} just proved and \cref{item:concentration-supremum,item:concentration-profile} of \cref{prop:concentration}, after passage to a common subsequence every $z_i/\norm{z_i}_2$ has a strong maximizing profile at some centers $y_{i,h}\in Y$. Since $Y$ is compact and $\beta_h\to b$ smoothly, we may pass to a further subsequence on which $y_{i,h}\to y_i\in Y$ and the corresponding frames converge to $b$-orthonormal frames.

  Fix $i$ and put $c=c(x_i)$. To prove $y_i=y_c$ we use \cref{eq:comparison-products} for the distinguished triple $(i,c,c)$. On $X$ the three factors have the same center and frame. Rescaling there gives
  \begin{align*}
    &h\int_X \bigl(a_i(Q_g)u_{i,h}\bigr)\bigl(a_c(Q_g)u_{c,h}\bigr)^2\,dA_g\\
    &\qquad \longrightarrow
    \int_{\R^2}
    \bigl(a_i(\abs{D})U_i\bigr)\bigl(a_c(\abs{D})U_c\bigr)^2\,dX>0.
  \end{align*}

  Indeed, $u_{i,h}$ has the strong profile $U_i$ by \cref{eq:rescaling} and the normalization. By \cref{item:filters-profiles} of \cref{prop:filters}, the filtered functions have the corresponding filtered profiles and converge locally uniformly after rescaling. On bounded sets the rescaled area density tends uniformly to one. The tails are small by estimating two factors in $L^2$ and one in $L^\infty$, as in the proof of \cref{prop:splitting-profile}.

  For strict positivity, use Fourier inversion. There is an open set of pairs $(\xi,\eta)$ for which $\xi,\eta,-\xi-\eta$ have lengths in the interiors of $\calI_i,\calI_c,\calI_c$, respectively, since any three such lengths satisfy the strict triangle inequalities. By our choice of $U_i,U_c$, the Fourier integrand is positive there and nonnegative everywhere.

  On $Y$ the filtered functions also have strong profiles by \cref{item:filters-profiles} of \cref{prop:filters}, since $\norm{z_i}_2\to1$. Suppose $y_i\ne y_c$. Fix $R$ and let $B_i,B_c$ be the balls of radius $Rh$ about $y_{i,h},y_{c,h}$ in the metric $\beta$. The balls are disjoint for small $h$. Outside $B_i$ we estimate the factor with label $i$ in $L^2$. Inside $B_i$ we estimate one factor with label $c$ by its $L^2$ norm outside $B_c$. In both cases, we bound the other two factors in $L^2$ and $L^\infty$ using \cref{item:filters-norms} of \cref{prop:filters}. Letting $h\downarrow0$ and then $R\to\infty$, we find that the product integral in \cref{eq:comparison-products}, including its factor $h$, tends to zero. This contradicts the positive limit on $X$.

  Thus $y_i=y_{c(x_i)}$ for every $i$. Setting $F_D(x)=y_{c(x)}$ proves \cref{item:centers-map}.
\end{proof}

\subsection{The wave form on concentrated functions}\label{sec:wave-form}

The wave kernel in \cref{eq:wave-kernel} can have size $h^{-3}$, but because of the oscillation in $r$, it is large only at triangles whose perimeters are close to $T$. When two vertices are fixed, this restricts the third vertex to a thin region on the surface. We use the area of this region to estimate the error caused by the truncation in \cref{prop:truncation}.

\begin{lemma}\label{prop:truncation-error}
  Let $\eta_h$ be Riemannian metrics on a closed connected smooth surface $S$ converging smoothly to a Riemannian metric $\eta$. Fix a wave test $(T,\omega)$ and let $\calW_h=\calW^{\eta_h}_{T,\omega}$ have kernel~\labelcref{eq:wave-kernel} satisfying \cref{cond:wave-support,cond:wave-metric} of \cref{sec:wave-weights}.
  \begin{enumerate}
    \item\label{item:wave-truncation-bound} For $f,e\in L^2(S,dA_{\eta_h})$ we have
      \begin{align*}
        \abs{\calW_h(f+e)-\calW_h(f)}
        \le C\bigl(&h^{-5/2}\norm{e}_2\norm{f}_1^2\\
        &+h^{-2}\norm{e}_2^2(\norm{f}_1+\norm{e}_1)\bigr).
      \end{align*}
    \item\label{item:wave-truncation-limit} If $\norm{f}_1=O(h)$ and $\norm{e}_2=O(h\ell^c)$ for some fixed $c\ge0$, then $\calW_h(f+e)=\calW_h(f)+o(1)$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  By integration by parts in $r$, the absolute value of the kernel in \cref{eq:wave-kernel} is bounded for every $k$ by
  \begin{equation*}
    C_k h^{-3}\bigl(1+\abs{\calP_{\eta_h}-T}/h\bigr)^{-k}.
  \end{equation*}
  Fix two vertices. On the spatial support of the amplitudes, the set $\abs{\calP_{\eta_h}-T}\le s$ has area $O(s)$ in the remaining variable. Indeed, one can use the perimeter as a coordinate in that variable by the lower bound on its partial differential. Compactness and \cref{cond:wave-support,cond:wave-metric} following \cref{eq:wave-kernel} give uniform bounds in finitely many charts.

  Integrating the bound over $\abs{\calP_{\eta_h}-T}\le h$ and the successive dyadic ranges beyond $h$, we see that the kernel has $L^1$ norm $O(h^{-2})$ and $L^2$ norm $O(h^{-5/2})$ in any one variable with the other two fixed. With one vertex fixed the absolute kernel defines an operator on $L^2$ of norm $O(h^{-2})$ by the row and column bounds. Use the one-variable $L^2$ estimate when there is one factor $e$ and the operator estimate when there are at least two. The terms with one, two and three factors $e$ are therefore bounded, respectively, by constant multiples of
  \begin{equation*}
    h^{-5/2}\norm{e}_2\norm{f}_1^2,\qquad
    h^{-2}\norm{e}_2^2\norm{f}_1,\qquad
    h^{-2}\norm{e}_2^2\norm{e}_1.
  \end{equation*}
  This proves \cref{item:wave-truncation-bound}. Since the areas of the metrics $\eta_h$ are bounded, we have $\norm{e}_1\le C\norm{e}_2$. Hence, under the hypotheses of \cref{item:wave-truncation-limit}, the three bounds are $O(h^{1/2}\ell^c)$, $O(h\ell^{2c})$ and $O(h\ell^{3c})$, respectively. This proves \cref{item:wave-truncation-limit}.
\end{proof}

When $\norm{f}_1=O(h)$, the term with a single factor $e$ gives the bound $O(h^{-1/2}\norm{e}_2)$ anticipated in \cref{sec:concentration-result}. The required bound for $\norm{e}_2$ follows from the deficit estimate in \cref{prop:common-centers} by \cref{prop:truncation}.

We next compute the contribution of three localized functions. Since the centers may approach their limits arbitrarily slowly, we retain the perimeter of the moving triangle in the exponential and take limits only in the other factors.

\begin{lemma}\label{prop:wave-form}
  Let $S,\eta_h,\eta,T,\omega$ and $\calW_h$ be as in \cref{prop:truncation-error}. Let $K\subset S^3$ be a common compact set of short nondegenerate triangles as in \cref{cond:wave-support,cond:wave-metric} following \cref{eq:wave-kernel}. For $j=1,2,3$ let $p_{j,h}\to p_j$ in $S$ and choose $\eta_h$-orthonormal frames $E_{j,h}$ at $p_{j,h}$ converging to frames $E_j$. Write $R_{j,h}$ for the corresponding rescalings in \cref{eq:rescaling}. Suppose $f_{j,h}\in L^2(S,dA_{\eta_h})$ vanishes outside $B_{\eta_h}(p_{j,h},\sqrt{h})$ and
  \begin{equation*}
    R_{j,h}f_{j,h}\to W_j\quad\text{in }L^1(\R^2).
  \end{equation*}
  Put $\mathbf{p}_h=(p_{1,h},p_{2,h},p_{3,h})$, $\mathbf{p}=(p_1,p_2,p_3)$ and $P_h=\calP_{\eta_h}(\mathbf{p}_h)$.
  \begin{enumerate}
    \item\label{item:wave-form-vanishing} If $\mathbf{p}\notin K$, then $\calW_h(f_{1,h},f_{2,h},f_{3,h})=0$ for small $h$.
    \item\label{item:wave-form-integral} If $\mathbf{p}\in K$, express $d_j\calP_\eta(\mathbf{p})$ in the frame $E_j$. Then
      \begin{equation}\label{eq:wave-form-limit}
        \begin{split}
          &\calW_h(f_{1,h},f_{2,h},f_{3,h})\\
          &\quad=\int_{\calR} e^{ir(P_h-T)/h}\omega(r)B_0^\eta(r,\mathbf{p})
          \prod_{j=1}^3 \widehat{W}_j
          \bigl(-r\,d_j\calP_\eta(\mathbf{p})\bigr)\,dr+o(1).
        \end{split}
      \end{equation}
    \item\label{item:wave-form-nonzero} If $\calW_h(f_{1,h},f_{2,h},f_{3,h})$ does not tend to zero, then $\mathbf{p}\in K$, $\calP_\eta(\mathbf{p})=T$ and there exists $r\in\supp\omega$ such that
      \begin{equation*}
        \widehat{W}_j\bigl(-r\,d_j\calP_\eta(\mathbf{p})\bigr)\ne0
        \qquad\text{for all }j=1,2,3.
      \end{equation*}
  \end{enumerate}
\end{lemma}

\begin{proof}
  The product of the three supports is eventually included in every neighborhood of $\mathbf{p}$, which proves \cref{item:wave-form-vanishing}. Suppose now that $\mathbf{p}\in K$. In the $j$-th variable use the normal coordinates $\Phi_{j,h}$ determined by $p_{j,h},E_{j,h}$. On the support of $f_{j,h}$ the cutoff in \cref{eq:rescaling} is one for small $h$. Thus under $x_j=\Phi_{j,h}(hZ_j)$,
  \begin{equation*}
    f_{j,h}(x_j)\,dA_{\eta_h}(x_j)
    =h (R_{j,h}f_{j,h})(Z_j) D_{j,h}(hZ_j)\,dZ_j,
  \end{equation*}
  where $D_{j,h}$ is the corresponding area density. The three factors of $h$ cancel $h^{-3}$ in \cref{eq:wave-kernel}. The densities are uniformly bounded, so the term with $hB_h$ contributes $O(h)$ by the rescaled $L^1$ bounds.

  On bounded sets of the $Z_j$ the densities tend uniformly to one. Smooth convergence of the metrics near the short nondegenerate triangle and convergence of the frames give
  \begin{equation*}
    \calP_{\eta_h}(\mathbf{x})
    = P_h+h\sum_{j=1}^3 d_j\calP_\eta(\mathbf{p})Z_j+o(h)
  \end{equation*}
  uniformly on these sets. Also $B_0^{\eta_h}(r,\mathbf{x})\to B_0^\eta(r,\mathbf{p})$ uniformly there by \cref{cond:wave-metric} following \cref{eq:wave-kernel}. The $L^1$ convergence allows us to replace each rescaled function by $W_j$ with error $o(1)$ in the integral and to discard the tails with arbitrarily small error. Since the exponential involving $P_h-T$ has modulus one, these estimates are independent of its phase. Integrating the three linear phases against the $W_j$ gives the Fourier transforms in \cref{eq:wave-form-limit} with the convention of \cref{sec:cubic-functionals}.

  If $\calP_\eta(\mathbf{p})\ne T$, then $\abs{P_h-T}/h\to\infty$ and the integral in \cref{eq:wave-form-limit} tends to zero by the Riemann--Lebesgue lemma. If there is no common $r$ as in \cref{item:wave-form-nonzero}, the integrand in \cref{eq:wave-form-limit} vanishes identically. Together with \cref{item:wave-form-vanishing} this proves \cref{item:wave-form-nonzero}.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{prop:finite-sets}}{the preservation of perimeters}}\label{sec:proof-finite-sets}

Take $T_*=T_0$ from \cref{prop:comparison} and $\Omega$ from \cref{prop:choice-of-labels}. Fix a finite set $D\subset X$ with $m$ points. If there are no admissible triangles with vertices in $D$, any map $D\to Y$ has the required property. Otherwise list all such triangles, ordering each one so that its angle triple belongs to $\Omega$. Apply \cref{prop:choice-of-labels} to this list with the actual angles in $(X,g)$.

For repetition $l$ let $T_l$ be the perimeter of its triangle. Choose a smooth nonnegative weight $\omega_l$ supported in the interior of $K_l$ and positive at $r_l$. Since $0<T_l<T_0$, we may apply \cref{prop:comparison} to the whole list of tests $(T_l,\omega_l)$. Fix the wave forms it supplies.

Choose the filters $A_i$ and $a_i$ for the $N$ labels as in \cref{sec:frequencies,sec:products}. By \cref{prop:fourier-maximizers}, we can take the trial functions of \cref{prop:common-centers}. \Cref{prop:comparison} now gives metrics $\beta=\beta_h$ converging smoothly to $b$ and functions $w,z,z_1,\dots,z_N$ satisfying \crefrange{eq:comparison-representation}{eq:comparison-waves} simultaneously. By \cref{item:labels-distinguished} of \cref{prop:choice-of-labels}, the required triples are distinguished, so \cref{prop:common-centers} gives a single subsequence and a map $F_D\colon D\to Y$. Put $y_i=F_D(x_i)$.

\emph{The triangle detected by one wave test.} Fix a repetition $l$ and write $T=T_l$, $\omega=\omega_l$. We claim that there are indices $i_1,i_2,i_3$ and a number $r\in K_l$ such that the points $y_{i_1},y_{i_2},y_{i_3}$ form a short nondegenerate triangle in $(Y,b)$ of perimeter $T$ whose angles $\gamma_j$ satisfy
\begin{equation*}
  2r\cos(\gamma_j/2)\in\calI_{i_j},
  \qquad j=1,2,3.
\end{equation*}
At this stage the indices may lie outside $\Lambda_l$.

\emph{Truncation on the two surfaces.} We evaluate the two sides of \cref{eq:comparison-waves} in common notation. On $X$ take $\eta_h=g$, $v_{i,h}=u_{i,h}$ and $p_{i,h}=x_i$. On $Y$ take $\eta_h=\beta_h$, $v_{i,h}=z_i$ and $p_{i,h}=y_{i,h}$. Write $\eta$ for the limiting metric and $p_i$ for the limiting centers. We use the fixed frames at the points $x_i$ in \cref{prop:common-centers} on $X$ and the converging frames in \cref{item:centers-map} of that lemma on $Y$. Set
\begin{equation*}
  f_i=\mathbf{1}_{B_{\eta_h}(p_{i,h},\sqrt{h})}
  A_i(Q_{\eta_h})v_{i,h},\qquad f=\sum_i f_i.
\end{equation*}

On $X$ the trial functions have strong profiles $U_i$ and deficits $O(h^2)$ by \cref{item:concentration-supremum,item:concentration-placement} of \cref{prop:concentration}. On $Y$ we have the deficits and strong profiles of \cref{prop:common-centers}. Thus \cref{prop:truncation} applies on both surfaces with $B=A_i$ and $v_h=v_{i,h}$. By \cref{item:truncation-error} of that corollary and \cref{eq:comparison-representation}, the input $V_h$ or $w$ to the wave form is $f+e$, where
\begin{equation*}
  \norm{f}_1=O(h),\qquad \norm{e}_2=O(h\ell^C).
\end{equation*}
On $Y$ the error includes $hz$. \Cref{prop:truncation-error} allows us to replace each input by $f$ with an error $o(1)$.

Expand $\calW^{\eta_h}_{T,\omega}(f)$ as a sum over ordered triples of indices $i_1,i_2,i_3$. By \cref{item:truncation-rescaling} of \cref{prop:truncation}, the rescalings of the $f_i$ at their respective centers converge in $L^1$. Denote their limits by $W_i$. We can therefore apply \cref{prop:wave-form} to each term, using $f_{i_j}$ and $W_{i_j}$ at vertex $j$. Write $\mathbf{p}=(p_{i_1},p_{i_2},p_{i_3})$.

\emph{Nonvanishing on $X$.} Only the terms with $\calP_g(\mathbf{p})=T$ can contribute to the limit by \cref{item:wave-form-nonzero} of \cref{prop:wave-form}. For these terms $P_h=T$ exactly since the centers and the metric are fixed. By \cref{item:truncation-fourier} of \cref{prop:truncation}, the functions $\widehat{W}_i$ are nonnegative and strictly positive in the interiors of their annuli. Since $\omega\ge0$, \cref{cond:wave-phase} following \cref{eq:wave-kernel} shows that all nonzero limits in \cref{eq:wave-form-limit} have the same complex phase.

For the three labels $i(l,j)$ the triangle is the prescribed one. At $r=r_l$, \cref{eq:perimeter-gradient,eq:label-centers} put each Fourier argument in the interior of its annulus. Both $\omega$ and the nonnegative factor of $B_0^g$ are strictly positive there by our choice of weight and \cref{cond:wave-phase} following \cref{eq:wave-kernel}. In particular, the triangle belongs to the compact set in \cref{prop:wave-form}. By continuity, the integrand in \cref{eq:wave-form-limit} is nonzero on an interval about $r_l$. This term therefore has a nonzero limit, and so does $\calW^g_{T,\omega}(V_h)$.

\emph{The conclusion on $Y$.} The individual terms need not have limits. By \cref{eq:comparison-waves}, their sum has the same nonzero limit as on $X$, so at least one of the finitely many terms does not tend to zero. By \cref{item:wave-form-nonzero} of \cref{prop:wave-form}, its limiting triangle is short and nondegenerate, has perimeter $T$ and gives three nonzero Fourier factors at a common $r\in\supp\omega\subset K_l$. By \cref{item:truncation-fourier} of \cref{prop:truncation}, each Fourier argument belongs to the annulus for the corresponding label. Taking lengths and using \cref{eq:perimeter-gradient} gives the three claimed inclusions.

\emph{Identification of the vertices.} Fix one triangle on the list. For each of its $m^3+1$ repetitions $l$, choose a triple of indices as above. If any index lies outside $\Lambda_l$, order the indices so that $i_1\notin\Lambda_l$. Then
\begin{equation*}
  \cos(\gamma_1/2)\in R_l
\end{equation*}
by the inclusion for $j=1$ and the definition of $R_l$ in \cref{prop:choice-of-labels}. The angle $\gamma_1$ is determined by the ordered triple $(x_{i_1},x_{i_2},x_{i_3})\in D^3$, since both $F_D$ and the metric $b$ are common to all the repetitions. By \cref{item:labels-ratios} of \cref{prop:choice-of-labels}, the same ordered triple can occur in this way for at most one repetition.

There are only $m^3$ ordered triples in $D^3$. Hence for some repetition all three indices belong to $\Lambda_l$. Their images are distinct by nondegeneracy, so each of the three labels of that repetition occurs once. The perimeter found for this repetition is therefore the perimeter of the images of the prescribed vertices. This holds for every admissible triangle in $D$ with the same map $F_D$, proving \cref{prop:finite-sets}.\qed

%% file: kernels.tex
\section{Kernel estimates and trace expansions}\label{sec:kernels}

In this \namecref{sec:kernels}, we develop the kernel estimates and the trace expansions on which the proof of \cref{prop:comparison} is based. We also prove two results that were used in the previous sections: the estimates for frequency filters in \cref{prop:filters} and the heat trace expansion in \cref{prop:heat-trace}.

The starting point of the comparison is the equality of the spectral sums of the perturbed metric $g_h$ on $X$ and its isospectral partner $\gamma_h$ on $Y$. We regard these metrics as conformal perturbations of two \emph{background metrics}, namely $g$ on $X$ and the metric $\beta_h$ of \cref{prop:comparison} on $Y$. In \cref{sec:spectral-traces,sec:multilinear}, we expand a spectral sum in the conformal factor while keeping the background Laplacian fixed. Since the perturbations can oscillate on a much smaller scale than the background metrics, we need bounds for the Taylor coefficients that do not involve derivatives of the perturbations.

Each coefficient is expressed in terms of traces of products in which multiplication by a perturbation alternates with a function of the background Laplacian. To determine which products of perturbations can be recovered from these traces, we need the kernels of the operators involved, and we begin with their construction.

\subsection{Background metrics and uniform estimates}\label{sec:background-metrics}

Let $S$ be a closed smooth surface with a smooth Riemannian metric $\beta=\beta_h$, where $0<h\le1$. Write
\begin{equation*}
  P=h^2\Delta_\beta,\qquad Q=\sqrt{P},\qquad
  d=d_\beta,\qquad dA=dA_\beta.
\end{equation*}
All kernels are taken with respect to $dA$. For distance and kernel estimates, we work on each connected component separately. As in \cref{sec:frequencies}, the eigenvalues of $Q$ are called frequencies.

Recall that the size parameter in \cref{eq:perturbed-metric} is $\tau=h^M$. At the end of the proof of \cref{prop:comparison}, we choose one small $h$ for each $M$ in an increasing sequence. Two kinds of estimates enter this choice.
\begin{enumerate}
  \item In the error $O(h^2+h\norm{z}_2)$ in \cref{eq:comparison-products}, the constant must be independent of $M$. For estimates of this kind, we bound a fixed finite number of derivatives of the metric, uniformly for large $M$.
  \item Other errors must be small even after division by $\tau^3=h^{3M}$. We estimate these errors to arbitrarily high order in $h$ for each fixed $M$. The number of metric derivatives needed can then grow with $M$, and we allow the higher derivatives themselves to grow as $h$ decreases.
\end{enumerate}

More precisely, we assume that the metrics $\beta_h$ are uniformly elliptic relative to a fixed smooth metric and that, in a fixed finite atlas,
\begin{equation}\label{eq:metric-bounds}
  \norm{\beta}_{C^j}\le C_{M,j}h^{-\sigma(j-4)_+},
  \qquad j\ge0,\qquad \sigma=0\ \text{or}\ 2/5.
\end{equation}
Here $a_+=\max(a,0)$. We assume \cref{eq:metric-bounds} in \crefrange{sec:kernels}{sec:wave}, and specify $\sigma$ when the choice matters. For a smoothly converging family, we can take $\sigma=0$. For the backgrounds used in the comparison, \cref{eq:metric-bounds} holds with $\sigma=2/5$, as shown in \cref{sec:choosing-background}.

The choice $\sigma=2/5$ comes from the requirement that two exponents be positive. On the one hand, each successive term in the propagator expansion of \cref{sec:kernel-expansion} gains a factor $h$ and may involve two additional derivatives of the metric, so that the net gain is $h^{1-2\sigma}$ by \cref{eq:metric-bounds}. On the other hand, the smoothing in \cref{sec:choosing-background} leaves a perturbation of size $O_M(h^{\sigma M-2})$ in the supremum norm. After expansion through degree seven and division by $\tau^3$, the eighth power of this bound gives a factor $h^{(8\sigma-3)M}$ up to a fixed power of $h^{-1}$. With our choice, the exponents $1-2\sigma$ and $8\sigma-3$ are both equal to $1/5$.

We call an error \emph{rapid} in a specified norm if it is $O_M(h^L)$ in that norm for every $L>0$. Thus, for fixed $M$, we may absorb any fixed power of $h^{-1}$ by requesting a higher order of approximation. For a truncated expansion, we first prescribe $L$ and the norm, and then choose the truncation order.

\subsubsection*{Dependence of the constants.}
At each prescribed order, the estimates below use only finitely many of the bounds in \cref{eq:metric-bounds}. The constants may depend on these bounds, the ellipticity constants, and the fixed data of the estimate. In particular, if an estimate for $\sigma=0$ uses metric derivatives only through order $n$, we can apply it to each metric separately, regarded as a constant family, and obtain the same estimate uniformly over all metrics with the prescribed ellipticity and $C^n$ bounds. This argument does not require the metrics to converge.

\subsubsection*{Frequency exclusions.}
On $Y$, the isospectral partner is written in \cref{sec:choosing-background} as $\gamma=(1+u_<+\tau W)\beta$. The function $u_<$ has very low frequencies but can be much larger than $\tau$, whereas the frequencies of $W$ have no upper bound.

In \cref{sec:taylor}, we subtract the Taylor expansion of a measurement on $X$ from that on $Y$ and first divide the result by $\tau^2$ to compare the quadratic terms. Let $\calT_F^{[k]}$ be the symmetric $k$-linear form associated with the Taylor coefficient of degree $k$ at $\beta$, as in \cref{sec:spectral-traces}. For $2\le k\le7$, the terms on $Y$ after the division have the form
\begin{equation*}
  \binom{k}{m}\tau^{m-2}\calT_F^{[k]}
  (\underbrace{W,\dots,W}_{m},
  \underbrace{u_<,\dots,u_<}_{k-m}).
\end{equation*}
In \cref{prop:taylor-comparison}, we retain the pure quadratic and cubic terms, which correspond to $m=k=2$ and $m=k=3$. The remaining terms must be estimated.

For $m=0,1$, we need rapid decay to offset the negative powers of $\tau$. For $m=2<k$, we split each copy of $W$ at a frequency $A$ chosen for the test, and we need rapid decay whenever either copy has frequencies at most $A$.

All these cases are covered by a single estimate: the coefficient is rapid if one argument is unrestricted, another has frequencies at most $A$, and all the others have very low frequencies. We call an estimate of this kind, which shows that a coefficient is rapid under restrictions on the frequencies of its arguments, a \emph{frequency exclusion}. The exclusion needed here is given by \cref{prop:frequency-exclusions} for the tests $\chi$ of \cref{sec:local-tests} with $A^2/4<\inf\supp\chi$, and by \cref{prop:wave-measurement} for wave tests with $A=1.07$.

When both copies of $W$ have frequencies above $A$, we estimate each of them in $L^2$ and the remaining factors in $L^\infty$. For this reason, two of the arguments in \cref{prop:trace-bound} are estimated in $L^2$. The product of the $L^2$ norms of the two copies is bounded by the squared norm $E(A)$ of the part of $W$ with frequencies at least $A$. The estimation of $E(A)$ is the main task of \crefrange{sec:high-frequencies}{sec:both-cubic}.

For $m=3<k$, the factor $\tau$ is accompanied by at least one copy of $u_<$, whose supremum norm is $O_M(h^{\sigma(M-2)})$ by \cref{eq:two-parts-bounds}, and for $m\ge4$, the power of $\tau$ is at least two. In both cases, the terms are small compared with $\tau$ when $M$ is large and $h$ is small.

\subsection{The common kernel expansion}\label{sec:kernel-expansion}

We need the kernels of three operators: the heat operator, a smooth function of $P$, and the propagator $e^{-itP/h}$ with a smooth energy cutoff. In the plane, the kernel of $f(P)$ is given by Fourier inversion. In normal coordinates on $S$, we correct the Euclidean formula by a sequence of coefficients $U_j$ that is common to all three operators, so that only the Euclidean integrals $K_j^f$ depend on the choice of $f$. For the heat operator, this construction is given in~\cite[pp.~204--215]{BGM71}. For smooth functions of $P$ and the propagator in the semiclassical calculus, see~\cite[Chapters~10 and~14]{Z-2012}.

We use orthonormal coordinates in $T_yS$, and write $x=\exp_y Z$ in a common normal ball, so that $d(x,y)=\pointnorm{Z}$. Let $\Theta_y(Z)\,dZ$ be the area element in these coordinates, and define
\begin{equation}\label{eq:geometric-coefficients}
  \begin{split}
    U_0(x,y)&=\Theta_y(Z)^{-1/2},\\
    U_j(x,y)&=-U_0(x,y)\int_0^1 w^{j-1}
    (U_0^{-1}\Delta_x U_{j-1})(\exp_y(wZ),y)\,dw,\qquad j\ge1.
  \end{split}
\end{equation}
Here the Laplacian acts in the first variable. Fix a smooth cutoff $\psi(d)$ that equals one near zero and is supported inside the normal radius. For a function $f$ of the energy, put
\begin{equation}\label{eq:kernel-expansion}
  \begin{split}
    K_j^f(Z)&=(2\pi h)^{-2}\int_{\R^2}
    e^{iZ\cdot\xi/h}(-h^2)^j f^{(j)}(\pointnorm{\xi}^2)\,d\xi,\\
    H_J^f(x,y)&=\psi(d(x,y))\sum_{j=0}^J U_j(x,y)K_j^f(Z).
  \end{split}
\end{equation}
The second expression is extended by zero. By the radial symmetry of $K_j^f$, it does not depend on the choice of the orthonormal coordinates in $T_yS$.

\begin{lemma}\label{prop:kernel-expansion}
  Let $S,\beta,P$ satisfy the hypotheses of \cref{sec:background-metrics} and define $U_j,K_j^f,H_J^f$ by \cref{eq:geometric-coefficients,eq:kernel-expansion}. Write $R_J^f$ for the kernel of $f(P)$ minus $H_J^f$. \Crefrange{item:kernel-heat}{item:kernel-propagator} specify the functions $f$ for which we give a common remainder estimate in \cref{item:kernel-remainder}.
  \begin{enumerate}
    \item\label{item:kernel-heat} For the heat operator take $f(\lambda)=e^{-zs\lambda}$, where $0<s\le1$ and $0<c_0\le\re z\le c_1$ for fixed $c_0,c_1$. With $u=sh^2$ we have
      \begin{equation}\label{eq:heat-kernel-terms}
        K_j^f(Z)=(zu)^j(4\pi zu)^{-1}
        e^{-\pointnorm{Z}^2/(4zu)}.
      \end{equation}
      The absolute kernel of $e^{-zsP}$ has row and column integrals bounded by $C(1+\abs{z})^C$ and supremum bounded by $C(1+\abs{z})^C/(sh^2)$.
    \item\label{item:kernel-smooth} For a smooth multiplier take $f=\Xi\in \Cc[\big]{\rinterval{0}{\infty}}$. The expansion holds also when the support of $\Xi$ includes zero.
    \item\label{item:kernel-propagator} For the propagator take $f(\lambda)=\Xi(\lambda)e^{-it\lambda/h}$ with $\Xi$ as in \cref{item:kernel-smooth} and $\abs{t}\le t_0$. One may choose $t_0>0$ using only an upper bound on the support of $\Xi$, the cutoff and the ellipticity and $C^2$ bounds on the metric.
    \item\label{item:kernel-remainder} Given an integer $a\ge0$ and $L>0$, there exists $J_0$ such that for every $J\ge J_0$,
      \begin{equation*}
        \norm{R_J^f}_{C^a(S\times S)}
        \le C h^L
        \begin{cases}
          (1+\abs{z})^b &\text{in \cref{item:kernel-heat}},\\
          \norm{\Xi}_{C^b} &\text{in \cref{item:kernel-smooth,item:kernel-propagator}}.
        \end{cases}
      \end{equation*}
      The bound is uniform in $s$ in the heat case and in $\abs{t}\le t_0$, including $t=0$, for the propagator. In \cref{item:kernel-heat} the estimate also holds after any fixed number of $z$ derivatives. For fixed supports and derivative orders, $J_0$ is independent of the metric. For each such $J$, the integer $b$ and the number of bounds needed in \cref{eq:metric-bounds} can be fixed independently of the metric.
    \item\label{item:kernel-coordinates} In fixed local coordinates near the diagonal,
      \begin{equation*}
        Z=A(x,y)(x-y),\qquad
        d(x,y)^2=(x-y)^{\mathsf{T}}A(x,y)^{\mathsf{T}}A(x,y)(x-y).
      \end{equation*}
      Here the frame at $y$ is obtained by orthonormalizing the coordinate frame by the positive inverse square root of the metric matrix. The matrix $A$ is uniformly invertible. For every integer $a\ge0$, with derivatives taken in~$x,y$,
      \begin{equation*}
        \pointnorm{\partial^{a+1}Z}+\pointnorm{\partial^a A}
        \le C_a h^{-\sigma a},\qquad
        \abs{\partial^a U_j}\le C_{a,j}h^{-\sigma(2j+a)}.
      \end{equation*}
    \item\label{item:kernel-amplitude} In \cref{item:kernel-propagator} write the oscillatory factor in \cref{eq:kernel-expansion} as $e^{i(Z\cdot\xi-t\pointnorm{\xi}^2)/h}$. Apart from $(2\pi h)^{-2}$, the amplitude of the term of index $j$ with $a$ spatial derivatives is $O_M(h^{(1-2\sigma)j-\sigma a})$. Any fixed number of $t,\xi$ derivatives of the amplitude preserves this bound. For $\Xi$ supported in a fixed interval the bound is proportional to a finite $C^b$ norm of $\Xi$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  We first estimate the geometric coefficients. We then construct the heat kernel, obtain smooth multipliers by Fourier inversion and use them as initial data for the propagation equation.

  \begin{step}
  \item\label{step:kernel-geometric} \emph{The geometric coefficients satisfy \cref{item:kernel-coordinates}.} Uniform ellipticity and the uniform $C^2$ bounds give a common normal radius. Indeed, on sufficiently small coordinate balls the differential of the exponential map in the initial velocity is uniformly close to its value at zero, by the geodesic equation. Short minimizing segments stay in these balls by ellipticity. We can thus invert the exponential map with uniformly bounded first derivatives near the diagonal.

    For $a\ge1$, derivatives of order $a$ of the short geodesic flow with respect to the initial data are $O_M(h^{-\sigma(a-1)})$. To see this, write the geodesic equation as a first order system on a bounded set of velocities. For $l\ge1$, derivatives of order $l$ of its vector field are $O_M(h^{-\sigma(l-1)})$ by \cref{eq:metric-bounds}. On differentiating the flow equation $a$ times, each term with $l>1$ derivatives of the vector field involves a product of $l$ derivatives of the flow of total order $a$. By induction, this product is $O_M(h^{-\sigma(a-l)})$. Including the differentiated vector field gives $O_M(h^{-\sigma(a-1)})$. The term with $l=1$ is linear in the derivative to be estimated, with bounded coefficient. Gronwall's inequality gives the assertion.

    Differentiating the inverse identity gives the same bounds for the inverse map. The change to the stated orthonormal frame preserves the bounds by \cref{eq:metric-bounds}. Since $Z(y,y)=0$, integrating the first differential of $Z(x,y)$ in $x$ along the coordinate segment from $y$ to $x$ gives the matrix $A$. On the diagonal $A(y,y)$ is the positive square root of the metric matrix. For the invertibility assertion we use the uniform $C^3$ bound in \cref{eq:metric-bounds}, which bounds the second derivatives of the exponential map and its inverse by the same flow argument. Thus $A(x,y)-A(y,y)=O(\pointnorm{x-y})$ uniformly. Decreasing the coordinate radius proves \cref{item:kernel-coordinates} for $A$.

    The density in $U_0$ involves the first differential of the exponential map and the metric at the endpoint. It is uniformly positive, and its derivatives of order $a$ are bounded by $C_a h^{-\sigma a}$. In \cref{eq:geometric-coefficients} each application of $\Delta_x$ adds at most two derivatives. Composition with the maps $(x,y)\mapsto(\exp_y(wZ),y)$ preserves the bounds, since their derivatives of order $l\ge1$ are $O_M(h^{-\sigma(l-1)})$ uniformly in $0\le w\le1$. Induction in \cref{eq:geometric-coefficients} proves the estimate for $U_j$.

  \item\label{step:kernel-heat} \emph{The heat kernel has the expansion in \cref{item:kernel-heat,item:kernel-remainder}.} Gaussian integration in \cref{eq:kernel-expansion} gives \cref{eq:heat-kernel-terms}. Suppress $f$ and write $d=d(x,y)$. On radial functions the nonnegative Laplacian in the first variable is
    \begin{equation*}
      -\partial_d^2-(1/d+\partial_d\log\Theta_y)\partial_d.
    \end{equation*}
    Apply $\partial_u+z\Delta_x$ to the sum in \cref{eq:kernel-expansion} where the cutoff is one. Using $\partial_d K_j=-dK_j/(2zu)$, cancellation of the terms through index $J-1$ requires
    \begin{align*}
      2\partial_d U_0+U_0\partial_d\log\Theta_y&=0,\\
      (j+d\partial_d)(U_j/U_0)&=-U_0^{-1}\Delta_x U_{j-1},
      \qquad j\ge1.
    \end{align*}
    The first equation follows from the definition of $U_0$. Integrating the second along the radial segment gives precisely \cref{eq:geometric-coefficients}. The remaining term is $z(\Delta_x U_J)K_J$. At $u=0$ the approximate kernel has initial value the identity, since $U_0(y,y)=1$, the Gaussian has mass one in the plane and the terms of positive index tend to zero in distributions.

    We estimate the error in the equation before estimating the error in the kernel. The absolute value of the exponential in \cref{eq:heat-kernel-terms} is bounded by
    \begin{equation*}
      \exp\bigl(-c d^2/(u\abs{z}^2)\bigr).
    \end{equation*}
    On the support of derivatives of the cutoff, $d$ is bounded below. There we can gain any power of $u$ at the expense of a polynomial in $\abs{z}$. For the remaining term, \cref{step:kernel-geometric} and differentiation of \cref{eq:heat-kernel-terms} give, in any fixed number of spatial derivatives, the bound
    \begin{equation*}
      C_{M,J}(1+\abs{z})^{C_J} h^{-2\sigma J-C}u^{J-1-C}.
    \end{equation*}
    The loss $C$ is independent of $J$. Indeed, the $J$ applications of the transport recursion account for $h^{-2\sigma J}$, and each derivative of the Gaussian costs at most a fixed power of $u^{-1}$ and $h^{-1}$.

    Let $E_J=(\partial_u+z\Delta_x)H_J^f$ be the error in the heat equation. Since the remainder $R_J^f$ has zero initial value and satisfies the equation with right hand side $-E_J$, Duhamel's formula gives
    \begin{equation*}
      R_J^f(u,\cdot,y)=-\int_0^u e^{-(u-v)z\Delta_\beta}
      E_J(v,\cdot,y)\,dv.
    \end{equation*}
    Here we indicate the dependence on $u$ explicitly. For large $J$ the bound just obtained is integrable at $v=0$. We can also differentiate in $y$ under the integral.

    Fix the desired order $a$ and choose an integer $m$ with $2m>a+1$. In the $x$ variable the heat operator in this integral is a contraction in the norm $\norm{(1+\Delta_\beta)^m\,\cdot\,}_2$. Comparison with the $H^{2m}$ norm in fixed charts costs at most a fixed power of $h^{-1}$ in either direction. Indeed, the $H^2$ elliptic estimate is uniform by the low order bounds. Commuting coordinate derivatives through the equation and using \cref{eq:metric-bounds} gives the higher order estimates by induction. In the reverse direction we simply expand the differential operator.

    Apply this argument to the derivatives in $y$ through order $a$ and use Sobolev embedding in $x$. The number of derivatives required of $E_J$ depends on $a,m$ alone. For $J>C$, integration of $v^{J-1-C}$ gives $u^{J-C}/(J-C)$. Since $u\le h^2$, the resulting $C^a$ bound is
    \begin{equation*}
      C_{M,J}(1+\abs{z})^{C_J} h^{2(1-\sigma)J-C'},
    \end{equation*}
    where $C'$ is independent of $J$. Thus $J_0$ can be chosen from $a,L,\sigma$ before specifying numerical bounds on the metric derivatives. For each fixed $J$, only finitely many such bounds entered the estimates of $U_0,\dots,U_J$, the error in the equation and the Sobolev norms. Applying the estimate on a slightly larger closed strip in the right half-plane and using Cauchy's formula gives the assertion about $z$ derivatives.

    Finally, $u^j h^{-2\sigma j}\le1$. Each of the finitely many terms in \cref{eq:kernel-expansion} is therefore bounded by $C(1+\abs{z})^C u^{-1}$ times the Gaussian bound above. Integration in either spatial variable gives the asserted row and column estimates. The remainder satisfies the same integral and supremum bounds by \cref{item:kernel-remainder}, which we have just proved for the heat operator.

  \item\label{step:kernel-smooth} \emph{Smooth multipliers (\cref{item:kernel-smooth,item:kernel-remainder}).} Extend $e^{\lambda/2}\Xi(\lambda)$ from the half-line to a compactly supported function of $\lambda\in\R$. Fourier inversion expresses $\Xi$ on the half-line as an integral of $e^{-z\lambda}$ with $\re z=1/2$. We apply \cref{step:kernel-heat} at $s=1$. In \cref{eq:heat-kernel-terms} the factor $(zh^2)^j$ corresponds to applying $(-h^2\partial_\lambda)^j$ to $e^{-z\lambda}$. Inverting under the integral thus gives \cref{eq:kernel-expansion} for $\Xi$.

    Only finitely many moments of the Fourier transform are needed, since the bounds in \cref{step:kernel-heat} grow polynomially in $\abs{z}$ at each fixed order. For an absolute moment of order $m$, take an extension through zero of class $C^{m+2}$ by using a cutoff Taylor polynomial on the negative half-line. Integration by parts $m+2$ times then bounds the moment by a constant times $\norm{\Xi}_{C^{m+2}}$ on fixed supports. This gives the dependence asserted in \cref{item:kernel-remainder}.

  \item\label{step:kernel-propagator} \emph{The propagator (\cref{item:kernel-propagator,item:kernel-remainder,item:kernel-amplitude}).} Put $f(\lambda)=\Xi(\lambda)e^{-it\lambda/h}$. In $K_j=K_j^f$, factor out the exponential $e^{i(Z\cdot\xi-t\pointnorm{\xi}^2)/h}$ from the integrand. The remaining factors, apart from the normalization, are sums of multiples of
    \begin{equation*}
      h^{2j-l}t^l\Xi^{(j-l)}(\pointnorm{\xi}^2),
      \qquad 0\le l\le j.
    \end{equation*}
    These have a factor $h^j$ even after any fixed number of derivatives in $t,\xi$. \Cref{step:kernel-geometric} now gives \cref{item:kernel-amplitude}.

    Integration by parts in $\xi$ for the radial derivative and differentiation of $\lambda f(\lambda)$ for the time derivative give, for $j\ge1$,
    \begin{equation}\label{eq:kernel-recursion}
      \partial_d K_j=-\tfrac{d}{2} K_{j-1},\qquad
      (ih\partial_t-h^2\Delta_{\mathrm{flat}})K_j=-jh^2 K_{j-1}.
    \end{equation}
    Here $\Delta_{\mathrm{flat}}$ is the nonnegative Laplacian of $\R^2$ in the variable $Z$. For $j=0$ the second right hand side is zero. In $ih\partial_t-P_x$ applied to \cref{eq:kernel-expansion}, the coefficient of $\partial_d K_0$ vanishes by the first transport equation of \cref{step:kernel-heat}. The coefficient of $K_{j-1}$ vanishes by the second one. This leaves $-h^2(\Delta_x U_J)K_J$ where the cutoff is one.

    Choose $t_0>0$ so small that $2t_0\pointnorm{\xi}$ on the momentum support is less than half the distance from zero to the support of the cutoff derivatives in $d$. On the support of those derivatives $\pointnorm{Z-2t\xi}$ is then bounded below for $\abs{t}\le t_0$. Integration by parts in $\xi$ gives a rapid error. The choice of $t_0$ uses only the common normal radius, the cutoff and the energy range.

    For the other error, $h^2$ cancels the normalization $h^{-2}$ in $K_J$. The differentiated multiplier supplies $h^J$ and the bound on $\Delta_xU_J$ costs $h^{-2\sigma J}$ up to a fixed power of $h^{-1}$. Thus in any fixed number of spatial derivatives the error in the equation is $O_M(h^{(1-2\sigma)J-C})$ with $C$ independent of $J$.

    At $t=0$ \cref{step:kernel-smooth} gives the initial error. Apply Duhamel's formula as in \cref{step:kernel-heat}, using unitarity in the same Sobolev norms. The time integral costs an additional $h^{-1}$. Since $1-2\sigma>0$, increasing $J$ gives every required power of $h$. Only finitely many derivatives of $\Xi$ and of the metric enter at each order. This proves \cref{item:kernel-propagator,item:kernel-remainder} and completes the proof of \cref{prop:kernel-expansion}.\qedhere
  \end{step}
\end{proof}

\subsection{The heat trace expansion}\label{sec:heat-trace}

In this subsection, we prove \cref{prop:heat-trace} together with the following \emph{diagonal formula} for the heat invariants of a closed smooth Riemannian surface $(Y,\gamma)$. If $U_m$ is given by \cref{eq:geometric-coefficients} for $\beta=\gamma$, then
\begin{equation*}
  I_m(\gamma)=\int_Y U_m(x,x)\,dA_\gamma(x),
  \qquad m\ge0.
\end{equation*}

\begin{proof}[Proof of \cref{prop:heat-trace} and the diagonal formula]
  We first recall the heat trace expansion and then identify its coefficients in the notation of \cref{sec:kernel-expansion}.

  \emph{The expansion (\cref{item:heat-trace-volume,item:heat-trace-surface}).} For $n\ge1$ we use Gilkey~\cite[Lemma~1.7.4 and Theorem~4.8.16]{Gil84}; see also~\cite{MR2389636}. For the scalar Laplacian on a closed manifold, with weight one and auxiliary endomorphism zero, integrating the pointwise expansion gives
  \begin{equation*}
    \Tr e^{-t\Delta_\gamma}
    \sim\sum_{m=0}^\infty a_{2m}(1,\Delta_\gamma)t^{m-n/2},
  \end{equation*}
  where
  \begin{align*}
    a_0(1,\Delta_\gamma)&=(4\pi)^{-n/2}\vol_\gamma(Y),\\
    a_2(1,\Delta_\gamma)&=(4\pi)^{-n/2}\tfrac{1}{6}
    \int_Y\Scal_\gamma\,d\vol_\gamma.
  \end{align*}
  In dimension zero the trace is the number of points. Thus in every dimension the leading power of $t$ determines the dimension and its coefficient then determines the volume. This proves \cref{item:heat-trace-volume}. On a surface $I_m(\gamma)=4\pi a_{2m}(1,\Delta_\gamma)$ and the scalar curvature is $2\kappa_\gamma$. This gives \cref{item:heat-trace-surface}.

  \emph{The diagonal formula.} Fix a surface metric $\gamma$. In \cref{item:kernel-heat,item:kernel-remainder} of \cref{prop:kernel-expansion} take $z=1/2$, $s=1$ and $h=\sqrt{2t}$. By \cref{eq:kernel-expansion,eq:heat-kernel-terms}, the term of index $m$ on the diagonal is
  \begin{equation*}
    (4\pi t)^{-1}t^m U_m(x,x).
  \end{equation*}
  Choose $J\ge N$ large enough for the kernel remainder to be $O(t^N)$. Integrating the diagonal and multiplying by $4\pi t$ gives the expansion through $m=N$ with remainder $O(t^{N+1})$. Uniqueness of the coefficients proves the diagonal formula.

  We will also need the first two coefficients pointwise. Along a unit speed geodesic from $y$, the normal Jacobi scalar satisfies $J''+\kappa J=0$ with $J(0)=0$, $J'(0)=1$. Hence for $x=\exp_y Z$, $d=\pointnorm{Z}$,
  \begin{equation*}
    \Theta_y(Z)=J(d)/d=1-\kappa(y)d^2/6+O(d^3),\qquad
    U_0(x,y)=1+\kappa(y)d^2/12+O(d^3).
  \end{equation*}
  At $x=y$ the nonnegative Laplacian of $d^2$ is $-4$. Thus $U_0(y,y)=1$ and \cref{eq:geometric-coefficients} gives $U_1(y,y)=-\Delta_x U_0(y,y)=\kappa(y)/3$.

  \emph{Spectral invariance and continuity (\cref{item:heat-trace-continuity}).} The spectrum determines the heat trace and hence each $I_m$ by uniqueness of the expansion. By \cref{eq:geometric-coefficients}, each Taylor coefficient of $U_m$ at the diagonal depends smoothly on finitely many derivatives of the metric. Indeed, the geodesic equation gives this for the Taylor coefficients of the exponential map, and each transport step uses two more spatial derivatives. The diagonal formula and compactness of $Y$ now give continuity. This proves \cref{item:heat-trace-continuity} and completes the proof of \cref{prop:heat-trace}.
\end{proof}

\subsection{Frequency filters and localization}\label{sec:filters}

The kernel of a smooth frequency filter is concentrated near the diagonal. For a commutator with a Lipschitz function, this localization gives a gain of a factor $h$. In normal coordinates about a given point, we need the more precise comparison with the Euclidean filter in \cref{eq:filter-comparison}. After proving these estimates, we use the phase in \cref{eq:kernel-expansion} to relate frequencies to momenta in local coordinates.

\begin{lemma}\label{prop:smooth-filters}
  Let $S,\beta,P,Q$ be as in \cref{sec:background-metrics}. Fix $R>0$ and let $\Xi\in \Cc[\big]{\rinterval{0}{\infty}}$ be supported in $\interval{0}{R^2}$.
  \begin{enumerate}
    \item\label{item:smooth-kernel} For all integers $a,k\ge0$, the kernel of $\Xi(P)$ satisfies
      \begin{equation*}
        \abs{\partial_{x,y}^a\Xi(P)(x,y)}
        \le C_{a,k}\norm{\Xi}_{C^b}h^{-2-a}(1+d(x,y)/h)^{-k}
      \end{equation*}
      for some finite $b=b(a,k)$, where the derivatives are taken in fixed coordinates. For each $a,k$ only finitely many bounds in \cref{eq:metric-bounds} are needed.
    \item\label{item:smooth-commutator} For a Lipschitz function $v$ acting by multiplication,
      \begin{equation}\label{eq:commutator}
        \norm{[v,\Xi(P)]}_{2\to2}
        \le C h\Lip_\beta(v)\norm{\Xi}_{C^b}
      \end{equation}
      for some finite $b$.
    \item\label{item:smooth-sum} If $e_i$ is an orthonormal eigenbasis of $P$ with eigenvalues $\mu_i$, then
      \begin{equation*}
        \sum_{\mu_i\le R^2}\abs{e_i(x)}^2\le C_R h^{-2}.
      \end{equation*}
      In particular, $\norm{u}_\infty\le C_R h^{-1}\norm{u}_2$ for every $u$ with frequencies in $\interval{0}{R}$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  Use \cref{item:kernel-smooth} of \cref{prop:kernel-expansion}. In \cref{eq:kernel-expansion}, integration by parts in $\xi$ gives any power of $(1+d(x,y)/h)^{-1}$. The factor $h^{2j}$ absorbs the loss $h^{-2\sigma j}$ from $U_j$. Each spatial derivative costs at most $h^{-1}$ by the bounds on the inverse exponential map and \cref{item:kernel-coordinates} of \cref{prop:kernel-expansion}. Since the diameter is uniformly bounded on each component, a sufficiently high order remainder in \cref{item:kernel-remainder} of \cref{prop:kernel-expansion} satisfies the same estimate. This proves \cref{item:smooth-kernel}.

  For the commutator we multiply the kernel in \cref{item:smooth-kernel} by $v(x)-v(y)$. Since $\abs{v(x)-v(y)}\le\Lip_\beta(v)d(x,y)$, we gain a factor $h$ at the expense of one power of $1+d(x,y)/h$. The area of a ball of radius $s$ is at most $Cs^2$ by uniform ellipticity. Integrating in either variable with $k>3$ and applying the Schur test gives \cref{eq:commutator}.

  Choose a fixed nonnegative smooth multiplier of compact support that equals one on $\interval{0}{R^2}$. Its kernel on the diagonal majorizes the sum in \cref{item:smooth-sum} and is bounded by \cref{item:smooth-kernel}. Expanding $u$ in the eigenbasis and applying Cauchy--Schwarz proves the last assertion.
\end{proof}

We now return to \cref{prop:filters}. The coordinates in \cref{eq:kernel-expansion} are based at one argument of the kernel, whereas in \cref{eq:filter-comparison} the chart is fixed at the center of the profile and both arguments of the kernel vary. We must therefore account for the change of coordinates as well as the change of the area density.

\begin{proof}[Proof of \cref{prop:filters}]
  Put $\beta=\eta_h$ and $\Xi(\lambda)=B(\sqrt{\lambda})$, which is smooth since $B$ vanishes near zero. For the smoothly converging family we can take $\sigma=0$ in \cref{eq:metric-bounds}. \Cref{item:filters-kernel} follows from \cref{item:smooth-kernel} of \cref{prop:smooth-filters}.

  \emph{Uniformity in \cref{item:filters-comparison}.} Fix $k\ge0$. We prove \cref{eq:filter-comparison} for a single smooth metric $\beta$, keeping track of the bounds needed to vary it. By linearity, it suffices to take $B$ real. Apply \cref{item:kernel-smooth,item:kernel-remainder} of \cref{prop:kernel-expansion} to the constant family with metric $\beta$, with $a=0$ and $L=k+1$. This gives a kernel remainder $O(h^{k+1})$ in the supremum norm.

  The point of \cref{item:kernel-remainder} of \cref{prop:kernel-expansion} is that we can choose the truncation order $J$ before specifying bounds on the derivatives of $\beta$. For this $J$ only finitely many metric derivatives are needed. Include also the orders needed for the normal coordinates and inverse exponential maps through order three. The flow argument in \cref{step:kernel-geometric} of the proof of \cref{prop:kernel-expansion} bounds these maps on a common ball.

  In \cref{eq:kernel-expansion} use symmetry of the kernel to base the normal coordinates at the output point $x=\Phi_h(Z)$. Choose the orthonormal frame there by applying the inverse square root of the metric matrix to the coordinate frame. Write $V$ for the components in this frame of $\exp_x^{-1}(\Phi_h(Z+hY))$. Decrease $r$ so the distance cutoff in \cref{eq:kernel-expansion} is one for all pairs of points in the chart. Taylor expansion in the displacement $hY$ gives
  \begin{equation*}
    \pointnorm{V/h-Y}\le C\bigl(\pointnorm{Z}^2\pointnorm{Y}
    +h\pointnorm{Z}\pointnorm{Y}^2+h^2\pointnorm{Y}^3\bigr).
  \end{equation*}
  Indeed, the linear term in the inverse exponential map in these coordinates is the square root of the metric matrix, hence $I+O(\pointnorm{Z}^2)$. The quadratic coefficients are $O(\pointnorm{Z})$ since the Christoffel symbols vanish at the chart center, and the third derivatives are uniformly bounded.

  The leading term of $k_h(Z,Y)$ is
  \begin{equation*}
    D_h(Z+hY)U_0(\Phi_h(Z+hY),x)\,k_B(V/h).
  \end{equation*}
  The product of the first two factors is $1+O(\pointnorm{Z}^2+h^2\pointnorm{Y}^2)$ by the normal density estimate and \cref{eq:geometric-coefficients}. Since $h\pointnorm{Y}\le2r$, we may take $r$ small enough that $\pointnorm{V/h-Y}\le\pointnorm{Y}/2$. Every point of the segment joining $Y$ to $V/h$ then has norm at least $\pointnorm{Y}/2$. The mean value formula and Schwartz decay of $\nabla k_B$ absorb the three powers of $\pointnorm{Y}$ in the displacement estimate. The density error is absorbed in the same way using the decay of $k_B$. This proves the bound in \cref{eq:filter-comparison} for the leading term.

  After rescaling, the term of index $j\ge1$ in \cref{eq:kernel-expansion} is a bounded coefficient times $h^{2j}$ times a fixed Schwartz function of $V/h$. Since $\pointnorm{V/h}\ge\pointnorm{Y}/2$, the sum of these terms is bounded by $C_k h^2(1+\pointnorm{Y})^{-k}$. The rescaled remainder satisfies the same bound, since
  \begin{equation*}
    h^{k+3}\le C_k h^2(1+\pointnorm{Y})^{-k}
    \qquad (h\pointnorm{Y}\le2r).
  \end{equation*}
  Taking $n(k)$ to be the largest metric derivative order used in these estimates proves \cref{item:filters-comparison} with the stated uniformity.

  \emph{Operator bounds and profiles (\cref{item:filters-norms,item:filters-profiles}).} By \cref{item:filters-kernel} and the uniform area bound $C s^2$ for balls of radius $s$, each row and column of the kernel has $L^1$ norm $O(1)$ and $L^2$ norm $O(h^{-1})$. Restricting to $d_h(x,y)\ge Rh$ gives any additional power $R^{-k}$ by increasing the decay exponent. Integration, the Schur test and Cauchy--Schwarz give \cref{item:filters-norms}.

  For \cref{item:filters-profiles}, let $X$ range over a fixed compact set. In $h(B(Q_h)u_h)(\Phi_h(hX))$ we may multiply the input by the coordinate cutoff $\zeta$ at a cost tending uniformly to zero by \cref{item:filters-norms}. Changing variables gives
  \begin{equation*}
    \int_{\R^2} k_h(hX,Y-X)(R_hu_h)(Y)\,dY+o(1),
  \end{equation*}
  where the kernel is extended by zero outside the chart. By \cref{eq:filter-comparison} and the decay of $k_B$, the kernel in this integral tends to $k_B(Y-X)$ in $L^2(dY)$ uniformly for such $X$. The translates of $k_B$ over the compact set form a compact subset of $L^2$. Weak convergence of $R_hu_h$ therefore gives the claimed locally uniform limit.

  If $u_h$ has the strong profile $U$, split the input at radius $Rh/2$. \Cref{item:filters-norms} gives
  \begin{equation*}
    \norm{B(Q_h)u_h}_{L^2(S\setminus B_h(x_h,Rh))}
    \le C\norm{u_h}_{L^2(S\setminus B_h(x_h,Rh/2))}+C R^{-1}.
  \end{equation*}
  The right hand side tends to zero as we let first $h\downarrow0$ and then $R\to\infty$. The exterior norm of $T_h(B(\abs{D})U)$ has the same property by \cref{eq:rescaling}. On each fixed rescaled ball, local uniform convergence gives convergence in $L^2$. Thus $B(Q_h)u_h$ has the asserted strong profile, proving \cref{item:filters-profiles} and completing the proof of \cref{prop:filters}.
\end{proof}

The spectral projection of a product is harder to control than that of either factor. In the plane, the Fourier transform turns multiplication into convolution, so that the momenta are added. We now show that the same rule can be used locally on $S$ if a small enlargement of the frequency sets is allowed. The resulting estimate is also needed for projections onto unbounded sets of frequencies.

For a compact set $I\subset\rinterval{0}{\infty}$ and $\varepsilon>0$, write
\begin{equation*}
  I^\varepsilon=\{p\ge0:\dist(p,I)<\varepsilon\}.
\end{equation*}
These enlarged sets allow for the variation of the metric across a coordinate patch. In local coordinates, we write $\pointnorm{\theta}_x$ for the norm of the covector with components $\theta$ at $x$ in the metric $\beta$.

\begin{lemma}\label{prop:frequency-localization}
  Assume the hypotheses of \cref{sec:background-metrics}. Fix a compact frequency set $I\subset\rinterval{0}{\infty}$ and $\varepsilon>0$.
  \begin{enumerate}
    \item\label{item:localization-fourier} Fix a coordinate chart and a compact subset $K$ of its domain. Let $U\subset K$ be an open set of sufficiently small diameter, and let $\phi\in \Cc{U}$ be fixed. If $u$ has frequencies in $I$, then in these coordinates
      \begin{equation*}
        \phi(x)u(x)=\int e^{ix\cdot\theta/h}a_h(\theta)\,d\theta+e_h(x),
        \qquad \norm{a_h}_1\le C h^{-1}\norm{u}_2.
      \end{equation*}
      The momenta in the support of $a_h$ satisfy $\pointnorm{\theta}_x\in I^\varepsilon$ for all $x\in U$. For each $m\ge0$ and $L>0$, $\norm{e_h}_{C^m}\le C_{m,L} h^L\norm{u}_2$.
    \item\label{item:localization-plane-wave} Let $\phi$ be a fixed smooth function with compact support in the domain of a coordinate chart, and suppose $\pointnorm{\theta}_x\in I$ for all $x\in\supp\phi$. Let $\Xi\in \Cc[\big]{\rinterval{0}{\infty}}$ satisfy $\Xi(p^2)=1$ for $p\in I^\varepsilon$. Then
      \begin{equation*}
        (1-\Xi(P))\bigl(\phi(x)e^{ix\cdot\theta/h}\bigr)
      \end{equation*}
      is rapid in every fixed $C^m$ norm, uniformly in these $\theta$. The input is extended by zero outside the chart.
    \item\label{item:localization-products} Let $u_1,\dots,u_k$ have frequencies in fixed compact sets $I_1,\dots,I_k$, respectively. Put
      \begin{equation*}
        I_\Sigma=\bigl\{\pointnorm{\theta_1+\cdots+\theta_k}:
        \theta_j\in\R^2,\ \pointnorm{\theta_j}\in I_j\bigr\}.
      \end{equation*}
      For every $L>0$,
      \begin{equation*}
        \norm[\big]{\mathbf{1}_{\rinterval{0}{\infty}\setminus I_\Sigma^\varepsilon}(Q)
        (u_1\cdots u_k)}_2
        \le C_L h^L \prod_{j=1}^k\norm{u_j}_2.
      \end{equation*}
  \end{enumerate}
\end{lemma}

The projection in \cref{item:localization-products} is onto all the frequencies outside $I_\Sigma^\varepsilon$, including arbitrarily high ones. For example, if $u$ has frequencies at most $A$, then multiplication by $u$ followed by the projection onto the frequencies above $A+B+\varepsilon$ has operator norm $O_M(h^L)\norm{u}_2$, for every $L>0$, on the subspace of functions with frequencies at most $B$.

\begin{proof}[Proof of \cref{prop:frequency-localization}]
  We first put the kernel of a smooth compactly supported multiplier $\Xi(P)$ in a convenient form. We may restrict to a small neighborhood of the diagonal by \cref{item:smooth-kernel} of \cref{prop:smooth-filters}. Use $Z=A(x,y)(x-y)$ from \cref{item:kernel-coordinates} of \cref{prop:kernel-expansion} and change the momentum variable in \cref{eq:kernel-expansion} to $\eta=A(x,y)^{\mathsf{T}}\xi$. Including the area density at $y$, we obtain, up to a rapid error in any prescribed number of derivatives, a kernel in $dy$ of the form
  \begin{equation*}
    (2\pi h)^{-2}\int e^{i(x-y)\cdot\eta/h}b_h(x,y,\eta)\,d\eta.
  \end{equation*}
  The momentum support is bounded. The term of index $j$ in $b_h$ contains the factor
  \begin{equation*}
    (-h^2)^j\Xi^{(j)}
    \bigl(\pointnorm{A(x,y)^{-\mathsf{T}}\eta}^2\bigr).
  \end{equation*}
  Its other factors are independent of $\eta$. At $x=y$ the length in this formula is $\pointnorm{\eta}_x$, and for $j=0$ the other factors have product one there, since the Jacobian of the momentum change cancels the area density. By \cref{item:kernel-coordinates} of \cref{prop:kernel-expansion},
  \begin{equation*}
    \abs{\partial_{x,y}^a\partial_\eta^b b_h}
    \le C_{a,b}h^{-\sigma a}.
  \end{equation*}
  Indeed, $h^{2j}$ absorbs the loss from $U_j$. Differentiating in momentum has no cost in powers of $h$.

  \emph{Local Fourier representation (\cref{item:localization-fourier}).} Choose $\Xi$ equal to one on the energies from $I$ with $\Xi(p^2)$ supported in $I^{\varepsilon/4}$. Then $u=\Xi(P)u$. On a sufficiently small patch, the momentum support of the preceding kernel satisfies $\pointnorm{\eta}_{x'}\in I^{\varepsilon/2}$ for all $x'\in U$. This follows from the diagonal identity and uniform continuity near the diagonal, using the low order metric bounds and shrinking also the neighborhood of the diagonal.

  Extend $\phi u$ by zero and take its Fourier coefficients in the normalization
  \begin{equation*}
    \wt{a}_h(\theta)=(2\pi h)^{-2}
    \int e^{-ix\cdot\theta/h}\phi(x)u(x)\,dx.
  \end{equation*}
  Restrict $\wt{a}_h$ to the momenta with $\dist(\pointnorm{\theta}_{x'},I)\le 3\varepsilon/4$ for every $x'\in U$, calling the result $a_h$. This set has bounded measure. Plancherel and Cauchy--Schwarz give $\norm{a_h}_1\le C h^{-1}\norm{u}_2$.

  On the omitted set, $\pointnorm{\eta-\theta}\ge c(1+\pointnorm{\theta})$ for all momenta in the kernel. Insert $u=\Xi(P)u$ in the coefficient integral. Each integration by parts in $x$ against the phase $x\cdot(\eta-\theta)/h$ gains $h^{1-\sigma}/(1+\pointnorm{\theta})$ up to constants. Hence the omitted coefficients are bounded by $C_{L,N}h^L(1+\pointnorm{\theta})^{-N}\norm{u}_2$ for any $L,N$, taking the kernel error small enough in sufficiently many derivatives. Inversion proves \cref{item:localization-fourier}.

  \emph{Action on one plane wave (\cref{item:localization-plane-wave}).} Apply the same kernel to $\phi(y)e^{iy\cdot\theta/h}$ and factor out $e^{ix\cdot\theta/h}$. The remaining phase is $(x-y)\cdot(\eta-\theta)/h$. Taylor expand $b_h(x,y,\eta)\phi(y)$ in $y$ at $x$ through degree $n-1$. By Fourier inversion, a monomial of degree $l$ gives $l$ momentum derivatives of its coefficient evaluated at $\eta=\theta$, with a factor $h^l$ up to constants.

  The term of degree zero gives $\phi(x)$. Indeed, $\Xi$ is one near the relevant energies and all its derivatives of positive order vanish there. For the same reason the positive degree terms vanish. In each such term at least one momentum derivative falls on the multiplier or its derivatives, since all other factors are independent of momentum.

  To bound the remainder, integrate first in $\eta$. By integration by parts, its absolute kernel is bounded, for any $k$, by
  \begin{equation*}
    C_{n,k}h^{-2-\sigma n}\pointnorm{x-y}^n
    (1+\pointnorm{x-y}/h)^{-k}.
  \end{equation*}
  Integration in $y$ gives $O_M(h^{(1-\sigma)n})$. Fixed output derivatives cost only a fixed power of $h^{-1}$ independent of $n$. Here the amplitudes can be cut off in the chart and extended by zero before Taylor expansion. Away from the support of $\phi$ at a fixed positive distance we use \cref{item:smooth-kernel} of \cref{prop:smooth-filters}. Taking $n$ large proves \cref{item:localization-plane-wave}.

  \emph{Products (\cref{item:localization-products}).} Choose a smooth $\Xi$ with $\Xi(p^2)=1$ on $I_\Sigma^{\varepsilon/2}$ and $\Xi(p^2)=0$ outside $I_\Sigma^\varepsilon$. Use a finite partition of unity in small patches. On the support of each partition function apply \cref{item:localization-fourier} to all factors, using cutoffs equal to one there and enlarging each frequency set by less than $\varepsilon/(4k)$. By the bounds in \cref{item:localization-fourier}, every term that contains at least one of the errors has $L^2$ norm at most $C_L h^L\prod_j\norm{u_j}_2$ for every $L>0$.

  The product of the plane waves has momentum $\sum_j\theta_j$. At each point of the patch, in an orthonormal frame, changing each vector by less than $\varepsilon/(4k)$ suffices to put its length in $I_j$. Thus the length of the sum is within $\varepsilon/4$ of $I_\Sigma$. Apply \cref{item:localization-plane-wave} with $I=\overline{I_\Sigma^{\varepsilon/4}}$, margin $\varepsilon/4$ and the partition function as cutoff. Integrate against the coefficients from \cref{item:localization-fourier}. Their $L^1$ norms cost at most $C h^{-k}\prod_j\norm{u_j}_2$, which is absorbed by taking a higher order in \cref{item:localization-plane-wave}. Hence replacing $u_1\cdots u_k$ by $\Xi(P)(u_1\cdots u_k)$ has the claimed error. The projection in \cref{item:localization-products} annihilates this last expression, proving the lemma.
\end{proof}

\subsection{Spectral traces under conformal changes}\label{sec:spectral-traces}

Let $S,\beta,P$ be as in \cref{sec:background-metrics}. For $F\in \Cc[\big]{\rinterval{0}{\infty}}$ or $F(\lambda)=e^{-\lambda}$, put
\begin{equation*}
  \calT_F(\beta)=4\pi h^2\Tr F(P).
\end{equation*}
The function $F$ may be complex-valued, and it may depend on $h$ but not on the metric. For a real function $v\in C^\infty(S)$, let $\calT_F^{[k]}(v)$ be the coefficient of $t^k$ in the Taylor expansion of $\calT_F((1+tv)\beta)$ at zero, so that the factor $1/k!$ is included. For several arguments, we use the symmetric polarization, extended by complex multilinearity.

On a surface, the Dirichlet integral is invariant under conformal changes of the metric. For the metric $(1+tv)\beta$, the eigenvalue equation at scale $h$ is therefore $Pu=\lambda(1+tv)u$. On a finite-dimensional spectral subspace of the background Laplacian, this equation gives a matrix problem. We compute the Taylor coefficients of the trace directly, and not those of the individual eigenvalues, so that multiple eigenvalues cause no difficulty. For the heat kernel and its trace, perturbation series in terms of the conformal factor and the background metric are derived in~\cite{Mor96}.

To pass to the full space, we write each coefficient as an integral of traces of products in which multiplications by the perturbation alternate with heat operators. In the plane, multiplication by a plane wave translates the momentum, and a product of degree $k$ contributes to the trace only if its $k$ translations have sum zero. The successive momenta are thus the vertices of a closed path of $k$ segments. This is the origin of the segments and triangles in the local measurements of \cref{sec:local-tests}.

\begin{lemma}\label{prop:taylor-coefficients}
  Let $S,\beta,P$ be as in \cref{sec:background-metrics}. Take $F\in \Cc[\big]{\rinterval{0}{\infty}}$ or $F(\lambda)=e^{-\lambda}$, and let $v\in C^\infty(S)$ be real. Let $e_i$ be an orthonormal eigenbasis of $P$ in $L^2(S,dA)$, with eigenvalues $\mu_i$ in nondecreasing order. Write $v_{ij}=\inner{e_i}{v e_j}$, with the inner product linear in its second argument. Fix an integer $k\ge1$ and put $G_k(\lambda)=\lambda^k F'(\lambda)$.
  \begin{enumerate}
    \item\label{item:trace-derivatives} The function $t\mapsto\calT_F((1+tv)\beta)$ is smooth wherever $1+tv>0$, and
      \begin{equation}\label{eq:taylor-coefficient}
        \calT_F^{[k]}(v)=\frac{(-1)^k}{k}\,4\pi h^2
        \sum_{i_1,\dots,i_k}G_k[\mu_{i_1},\dots,\mu_{i_k}]
        v_{i_1 i_2}\cdots v_{i_k i_1}.
      \end{equation}
      The sum is the limit as $N\to\infty$ of the sums with all indices restricted to the first $N$ eigenvectors. The divided difference, including at repeated nodes, is
      \begin{equation}\label{eq:divided-difference}
        \begin{gathered}
          G[x_1,\dots,x_k]=\int_{\Sigma_{k-1}}
          G^{(k-1)}\Bigl(\sum_j s_j x_j\Bigr)\,ds,\\
          \Sigma_{k-1}=\{s_j\ge0:\textstyle\sum_j s_j=1\}.
        \end{gathered}
      \end{equation}
      We integrate in any $k-1$ of the coordinates with ordinary Lebesgue measure. For $k=1$ the right hand side is $G(x_1)$.
    \item\label{item:trace-cyclic} For bounded operators $V_1,\dots,V_k$ on $L^2(S,dA)$, write
      \begin{equation*}
        \calC_k(G;V_1,\dots,V_k)
        =\lim_{N\to\infty}\sum_{i_1,\dots,i_k\le N}
        G[\mu_{i_1},\dots,\mu_{i_k}]
        \prod_{j=1}^k\inner{e_{i_j}}{V_j e_{i_{j+1}}},
      \end{equation*}
      whenever the limit exists, with $i_{k+1}=i_1$. In \cref{eq:taylor-coefficient} each $V_j$ is multiplication by $v$. For $E_z(\lambda)=e^{-z\lambda}$, $\re z=1/2$, the limit exists and
      \begin{equation}\label{eq:cyclic-heat-trace}
        \calC_k(E_z;V_1,\dots,V_k)
        =(-z)^{k-1}\int_{\Sigma_{k-1}}
        \Tr(V_1 e^{-z s_1P}\cdots V_k e^{-z s_kP})\,ds.
      \end{equation}
      If $G$ is an integral of $E_{1/2-i\xi}$ with weight $w(\xi)$ satisfying
      \begin{equation*}
        \int_{\R}(1+\abs{\xi})^{k-1}\abs{w(\xi)}\,d\xi<\infty,
      \end{equation*}
      the limit is given by integrating \cref{eq:cyclic-heat-trace} against that weight. This applies in particular to $G_k$. For $F$ supported in a fixed compact interval, the weight representing $G_k$ can be chosen so that the last integral is at most $C_k\norm{F}_{C^{k+2}}$.
    \item\label{item:trace-remainder} If $\norm{v}_\infty\le1/2$, then
      \begin{equation*}
        \abs*{\calT_F((1+v)\beta)-\calT_F(\beta)
        -\sum_{j=1}^{k-1}\calT_F^{[j]}(v)}
        \le C_{F,k}\norm{v}_\infty^k.
      \end{equation*}
      The constant is uniform in $h$ and in metrics with the given ellipticity bounds. For $F$ supported in a fixed compact interval one can take $C_{F,k}=C_k\norm{F}_{C^{k+2}}$.
  \end{enumerate}
\end{lemma}

The order of the $V_j$ matters in \cref{item:trace-cyclic}, although cyclic permutations leave $\calC_k$ unchanged, as one sees by relabeling the indices. To recover the symmetric form in \cref{item:trace-derivatives} for different arguments, we average over all orderings of the multiplication operators and restore the prefactor in \cref{eq:taylor-coefficient}.

\begin{proof}[Proof of \cref{prop:taylor-coefficients}]
  We first prove the heat representation and the estimates that justify the limiting operations. We then derive \cref{eq:taylor-coefficient} in finite dimension and show that the coefficients converge to the derivatives of the full trace.

  \begin{step}
  \item\label{step:trace-cyclic} \emph{The cyclic sums have the representation in \cref{item:trace-cyclic}.} Let $\Pi_N$ be the orthogonal projection onto the first $N$ eigenvectors. Compress all the operators to its range. Inserting $E_z$ in \cref{eq:divided-difference} gives the factor $(-z)^{k-1}$ and one exponential for each node. Assign the coordinate $s_j$ to the node $i_{j+1}$, which is allowed by symmetry of the simplex measure. The product of matrix entries then has a factor $e^{-zs_j\mu_{i_{j+1}}}$ immediately after the entry of $V_j$. Summing gives \cref{eq:cyclic-heat-trace} for the compressed operators.

    For each $s\in\Sigma_{k-1}$ there is an index $j$ with $s_j\ge1/k$. The corresponding heat factor has trace norm bounded by
    \begin{equation*}
      \Tr e^{-s_jP/2}
      \le \Tr e^{-c_k h^2\Delta_{\beta_0}}\le C_k h^{-2},
    \end{equation*}
    where $\beta_0$ is a fixed smooth metric. The first inequality follows from uniform ellipticity and the min--max principle, and the second from \cref{item:heat-trace-volume} of \cref{prop:heat-trace}. Every other heat factor has operator norm at most one, even when its time is zero.

    For fixed $h,s,z$, the compression of the chosen heat factor converges in trace norm. The other compressed factors and their adjoints converge strongly and are uniformly bounded. Thus the traces converge, as one sees by first replacing the trace class factor by a finite rank approximation. Dominated convergence on the simplex proves \cref{eq:cyclic-heat-trace} and gives, also for the finite sums,
    \begin{equation*}
      \abs{\calC_k(E_z;V_1,\dots,V_k)}
      \le C_k h^{-2}\abs{z}^{k-1}\prod_{j=1}^k\norm{V_j}_{2\to2}.
    \end{equation*}
    This bound justifies integrating \cref{eq:cyclic-heat-trace} with the weights in \cref{item:trace-cyclic}.

    For $G_k$, extend $e^{\lambda/2}G_k(\lambda)$ to the line and use Fourier inversion as in the proof of \cref{prop:kernel-expansion}. We can write
    \begin{equation*}
      G_k(\lambda)=\int_{\R} w_k(\xi)e^{-(1/2-i\xi)\lambda}\,d\xi,
      \qquad
      \int_{\R}(1+\abs{\xi})^{k-1}\abs{w_k(\xi)}\,d\xi
      \le C_k\norm{F}_{C^{k+2}}
    \end{equation*}
    for tests of fixed compact support. Indeed, $k+1$ integrations by parts suffice at large $\abs{\xi}$, and $G_k$ already involves one derivative of $F$. For the heat test, $e^{\lambda/2}G_k(\lambda)=-\lambda^k e^{-\lambda/2}$ on the positive half-line, so the same moment is finite. This proves \cref{item:trace-cyclic}.

  \item\label{step:trace-finite} \emph{Formula~\labelcref{eq:taylor-coefficient} holds for each finite-dimensional problem.} On $\ran\Pi_N$ write $P_N$ for the restriction of $P$ and $V_N$ for the compression of multiplication by $v$. The Dirichlet form of $P_N$ and the mass matrix $B_N(t)=1+tV_N$ give the generalized eigenvalue problem
    \begin{equation*}
      P_N u=\lambda B_N(t)u.
    \end{equation*}
    When $B_N(t)>0$, this problem has the same eigenvalues as the self-adjoint matrix
    \begin{equation*}
      A_N(t)=B_N(t)^{-1/2}P_N B_N(t)^{-1/2}.
    \end{equation*}
    For $\zeta$ off its spectrum, cyclicity of the trace and differentiation of the determinant give
    \begin{align*}
      \Tr(\zeta-A_N(t))^{-1}
      &=\Tr\bigl((\zeta B_N(t)-P_N)^{-1}B_N(t)\bigr)\\
      &=\partial_\zeta\log\det(\zeta B_N(t)-P_N).
    \end{align*}
    For small $t$ we can expand the right hand side on a fixed contour enclosing the spectrum of $P_N$. Factoring out $\zeta-P_N$ and expanding the logarithm at $t=0$, we see that the coefficient of $t^k$ is
    \begin{equation*}
      \frac{(-1)^{k-1}}{k}
      \partial_\zeta\Bigl\{\zeta^k\Tr
      \bigl([(\zeta-P_N)^{-1}V_N]^k\bigr)\Bigr\}.
    \end{equation*}

    First let $F$ be holomorphic in a neighborhood of the closed region bounded by this contour. Integrate the last expression against $F(\zeta)\,d\zeta/(2\pi i)$ and transfer the derivative to $F$. This gives the sign $(-1)^k$ and the numerator $G_k(\zeta)$. In each summand the remaining contour integral is
    \begin{equation*}
      \frac{1}{2\pi i}\int
      \frac{G_k(\zeta)}{\prod_{j=1}^k(\zeta-\mu_{i_j})}\,d\zeta
      =G_k[\mu_{i_1},\dots,\mu_{i_k}].
    \end{equation*}
    To verify the equality, compare the recursions on the two sides. For $k\ge2$ integrate \cref{eq:divided-difference} in $s_1$ keeping $s_1+s_k$ fixed. The endpoints give
    \begin{equation*}
      (x_1-x_k)G[x_1,\dots,x_k]
      =G[x_1,\dots,x_{k-1}]-G[x_2,\dots,x_k].
    \end{equation*}
    The contour integral satisfies the same recursion by cancellation of the first and last denominator factors. For a single node, both sides are equal to the value of $G$ at the node. This proves the identity for distinct nodes by induction and hence for all nodes by continuity. Restoring $4\pi h^2$ proves \cref{eq:taylor-coefficient} for the compressed problem.

    For smooth compactly supported $F$, extend $e^{\lambda/2}F(\lambda)$ to the line as in \cref{step:trace-cyclic}. Fourier inversion expresses $F$ as an integral of the entire functions $E_z$ with $\re z=1/2$. In the self-adjoint matrix representation, differentiating their values $l$ times in $t$ costs at most a polynomial in $\abs{z}$ of degree $l$ on compact parameter intervals with positive mass matrix. This follows by differentiating the matrix exponential by Duhamel's formula, using that the matrices are nonnegative. At fixed $N$ the derivatives of the matrices are bounded there. We may therefore integrate the finite-dimensional identity and its required derivatives using an extension of sufficiently high order. This proves \cref{step:trace-finite} and smoothness of the finite-dimensional trace.

  \item\label{step:trace-convergence} \emph{The trace and its derivatives converge. The remainder is uniform in $h$.} Fix a compact interval of parameters on which $1+tv\ge c>0$. At any $t$ in the interval use $B_N(t)$ as the inner product in the finite problem. In orthonormal coordinates for this inner product the relative change of the mass matrix is
    \begin{equation*}
      B_N(t)^{-1/2}V_N B_N(t)^{-1/2}.
    \end{equation*}
    It has norm at most $\norm{v}_\infty/c$. Put $C=\sup_{t,x}(1+tv(x))$ on this interval. By the min--max principle, the $i$-th eigenvalue of the generalized problem at $t$ lies between $\mu_i/C$ and $\mu_i/c$, uniformly in $N$. Thus the trace norm bound in \cref{step:trace-cyclic} holds also at this parameter.

    Applying \cref{step:trace-finite} at this base point and then the estimate of \cref{step:trace-cyclic} gives
    \begin{equation*}
      \frac{4\pi h^2}{k!}\abs*{\frac{d^k}{dt^k}\Tr F(A_N(t))}
      \le C_{F,k,c,C}\norm{v}_\infty^k.
    \end{equation*}
    The normalization $4\pi h^2$ cancels $h^{-2}$ in \cref{step:trace-cyclic}, so the bound is uniform in $N,h$ and in $t$ on this interval. For $\norm{v}_\infty\le1/2$ we may take the interval $\interval{0}{1}$ with $c=1/2$, $C\le3/2$. Taylor's formula then gives the bound in \cref{item:trace-remainder} for every $N$.

    For each fixed $h,t$, the eigenvalues of the finite problems converge in order to the eigenvalues of $h^2\Delta_{(1+tv)\beta}$ by the min--max principle, since the spectral subspaces of $P$ exhaust a dense subspace of $H^1(S)$. For either choice of $F$ we have $\abs{F(\lambda)}\le C_F e^{-\lambda}$ on the half-line. The eigenvalue bounds thus give the summable majorant $C_F e^{-\mu_i/C}$ at fixed $h$. The finite traces converge pointwise to the full trace. We have uniform bounds on derivatives of every fixed order on compact parameter intervals. By Arzelà--Ascoli, the convergence is therefore in $C^l$ for every $l$, since every subsequential limit must equal the pointwise limit.

    The coefficients of the full trace at zero are consequently the limits computed in \cref{step:trace-cyclic,step:trace-finite}. The remainder estimate passes to the limit as well. This proves \cref{item:trace-derivatives,item:trace-remainder} and completes the proof of \cref{prop:taylor-coefficients}.\qedhere
  \end{step}
\end{proof}

\subsection{Estimates for the multilinear trace coefficients}\label{sec:multilinear}

In \cref{sec:one-comparison}, we control the squared $L^2$ norm of the high frequency part of the perturbation. To use this information in a Taylor coefficient, we need to estimate two of its arguments in $L^2$. The heat representation~\labelcref{eq:cyclic-heat-trace} allows us to choose these two arguments independently of their positions in the cyclic product.

\begin{lemma}\label{prop:trace-bound}
  Under the hypotheses on $S,\beta,P,F$ of \cref{prop:taylor-coefficients}, let $k\ge2$. For bounded functions $v_1,\dots,v_k$, define $\calT_F^{[k]}(v_1,\dots,v_k)$ by polarizing \cref{eq:taylor-coefficient}. Then
  \begin{equation}\label{eq:trace-bound}
    \abs{\calT_F^{[k]}(v_1,\dots,v_k)}
    \le C_{F,k}\norm{v_1}_2\norm{v_2}_2
    \prod_{j=3}^k\norm{v_j}_\infty.
  \end{equation}
  The bound holds with any two arguments in $L^2$, and the form extends continuously in those arguments to all of $L^2(S,dA)$. The constant is uniform in $h$ under~\labelcref{eq:metric-bounds}. On fixed compact supports we may take $C_{F,k}=C_k\norm{F}_{C^{k+2}}$.
\end{lemma}

\begin{proof}
  By polarization, it suffices to estimate each ordering of the multiplication operators in \cref{eq:cyclic-heat-trace}. For $\re z=1/2$, $0<s\le1$ and a bounded function $v$, the Hilbert--Schmidt norm satisfies
  \begin{equation*}
    \norm{v e^{-zsP}}_{\mathrm{HS}}^2
    =\int_S \abs{v(x)}^2 e^{-sP}(x,x)\,dA(x)
    \le C(sh^2)^{-1}\norm{v}_2^2.
  \end{equation*}
  The equality follows by summing in the eigenbasis of $P$, since $2\re z=1$. The inequality follows from \cref{item:kernel-heat} of \cref{prop:kernel-expansion} with real heat parameter $z=1$.

  Pair each of the two chosen multiplication operators with the heat factor immediately following it. If the time coordinates of these factors are $s_i,s_j$, use the two Hilbert--Schmidt norms and the operator norms of all other factors to bound the absolute trace by
  \begin{equation*}
    C h^{-2}(s_i s_j)^{-1/2}
    \norm{v_1}_2\norm{v_2}_2\prod_{l=3}^k\norm{v_l}_\infty.
  \end{equation*}
  Here $i\ne j$, even if the two time coordinates have equal values. The singular factor is integrable on the simplex. Indeed, fixing the other coordinates leaves $s_i+s_j=a$, and $\int_0^a (s(a-s))^{-1/2}\,ds=\pi$ for $a>0$.

  Integrate \cref{eq:cyclic-heat-trace} against the Fourier weight of $G_k$ in \cref{item:trace-cyclic} of \cref{prop:taylor-coefficients}. The weighted integral in that item accounts for the factor $\abs{z}^{k-1}$, and $4\pi h^2$ in \cref{eq:taylor-coefficient} cancels $h^{-2}$. This proves \cref{eq:trace-bound} with the stated dependence on $F$. Density of bounded functions in $L^2$ gives the extension.
\end{proof}

%% file: local-tests.tex
\section{Local measurements}\label{sec:local-tests}

In this \namecref{sec:local-tests}, we study the local measurements introduced in \cref{sec:products}. Their cubic coefficients give the products in \cref{eq:comparison-products}. Their quadratic coefficients are used to estimate the part of the perturbation on $Y$ whose frequencies lie outside the labels and to prove the norm bound in \cref{eq:comparison-representation}. The main difficulty is to separate the two coefficients.

The distinction between the two coefficients can already be seen in a cotangent plane. Multiplication by a perturbation of frequency one changes the momentum by covectors of length one, and the changes in a trace sum to zero. In the quadratic coefficient, two opposite changes give a segment of length one, which fits in a disk of radius $1/2$. In the cubic coefficient, three changes with sum zero give an equilateral triangle, which requires a disk of radius $1/\sqrt{3}$. We choose tests that distinguish these two configurations. Triangles whose side lengths are frequencies also occur in the study of integrals of products of three eigenfunctions; see~\cite{Wym22}.

When we compare the cubic coefficients, the quadratic term is divided by $\tau=h^M$, so that it cannot be discarded on the basis of its leading multiplier alone. In \cref{sec:disk-exclusion}, we show that a coefficient vanishes to every order in $h$ if the momenta in the trace lie in a disk whose radius is smaller, by a fixed margin, than a bound determined by the support of the test. In \cref{sec:cubic-coefficient}, we compute the surviving cubic term with the precision required in \cref{eq:comparison-products}. In \cref{sec:quadratic-coefficient,sec:quadratic-multiplier}, we compute the quadratic term and show how its leading multiplier can be prescribed.

\subsection{Definition and basic estimates}\label{sec:local-measurements}

Let $S,\beta,P,Q$ be as in \cref{sec:background-metrics}. We choose the function $F$ of \cref{sec:spectral-traces} by prescribing $-F'$. For $\chi\in \Cc[\big]{\ointerval{0}{\infty}}$, put
\begin{equation}\label{eq:local-measurement}
  F(x)=\int_x^\infty\chi(u)\,du,\qquad
  \calL_\chi=\calT_F-I_0\int_0^\infty F(x)\,dx-h^2 F(0)I_1.
\end{equation}
Here $I_0$ and $I_1$ are the heat invariants of \cref{prop:heat-trace}, and all three terms are evaluated at the same metric. We call $\chi$ a \emph{local test}. The notation for Taylor coefficients and polarization is that of \cref{sec:spectral-traces}.

For a fixed test $\chi$, the subtractions in \cref{eq:local-measurement} make the measurement and its first variation decay faster than any power of $h$ at a background satisfying \cref{eq:metric-bounds}, and they leave the quadratic and higher coefficients unchanged. In \cref{sec:one-comparison}, we apply this cancellation at the two background metrics. The measurements themselves are equal at the two perturbed metrics. We do not assume \cref{eq:metric-bounds} for these metrics at fixed $M$, so the cancellation cannot be applied to them directly.

Unless otherwise indicated, the support of $\chi$ lies in a fixed compact subset of $\ointerval{0}{\infty}$. We write $O(h^L)\norm{\chi}_{C^b}$ when the order $b$ of the required seminorm may depend on $L$. Since $L$ is arbitrary, such a bound gives a rapid error for every family of tests that satisfies $\norm{\chi}_{C^b}=O_b(h^{-c})$ for all $b$, with an exponent $c$ independent of $b$. As in \cref{sec:background-metrics}, the constants may depend on the bounds in \cref{eq:metric-bounds}.

\begin{lemma}\label{prop:cancellation}
  Let $S,\beta,P$ be as in \cref{sec:background-metrics} and $\chi\in \Cc[\big]{\ointerval{0}{\infty}}$ with support in a fixed compact subset of $\ointerval{0}{\infty}$. The spectrum determines $\calL_\chi$ in \cref{eq:local-measurement}. In \cref{item:cancellation-value,item:cancellation-first}, for every $L>0$ there is a finite $b$ such that the indicated bounds hold.
  \begin{enumerate}
    \item\label{item:cancellation-value} We have $\abs{\calL_\chi(\beta)}\le C_L h^L\norm{\chi}_{C^b}$.
    \item\label{item:cancellation-first} For every real $v\in C^\infty(S)$,
      \begin{equation*}
        \abs{\calL_\chi^{[1]}(v)}
        \le C_L h^L\norm{\chi}_{C^b}\norm{v}_1.
      \end{equation*}
    \item\label{item:cancellation-higher} For every $k\ge2$ the polarized coefficients $\calL_\chi^{[k]}$ and $\calT_F^{[k]}$ agree. Their Taylor remainders after any degree at least one also agree.
  \end{enumerate}
\end{lemma}

\begin{proof}
  The spectral assertion follows from \cref{prop:heat-trace}. For any smooth compactly supported multiplier $H$ constant near zero, the diagonal expansion~\labelcref{eq:kernel-expansion} gives
  \begin{equation*}
    4\pi h^2 H(P)(x,x)=\int_0^\infty H(u)\,du
    +h^2 H(0)U_1(x,x)+O(h^L)\norm{H}_{C^b}.
  \end{equation*}
  Indeed, polar integration in the term of index $j$ gives $(-h^2)^j U_j(x,x)\int_0^\infty H^{(j)}(u)\,du$. The integral vanishes for $j\ge2$. \Cref{item:kernel-remainder} of \cref{prop:kernel-expansion} gives the remainder on fixed supports. Take $H=F$, integrate over $S$ and use the diagonal formula of \cref{sec:heat-trace}. This proves \cref{item:cancellation-value}.

  Under the change $(1+tv)\beta$ the area changes by $t\int_S v\,dA$. The coefficient $I_1$ is constant under conformal changes. Indeed, by \cref{item:heat-trace-surface} of \cref{prop:heat-trace} it is one third of the total Gaussian curvature, and the change in curvature density under $e^{2w}\beta$ is $\Delta_\beta w\,dA$, of integral zero. This proves \cref{item:cancellation-higher}.

  By \cref{eq:taylor-coefficient},
  \begin{equation*}
    \calT_F^{[1]}(v)
    =4\pi h^2\int_S v(x) H(P)(x,x)\,dA(x),
    \qquad H(u)=-uF'(u).
  \end{equation*}
  Here $H$ vanishes near zero and $\int_0^\infty H=\int_0^\infty F$ by integration by parts. The leading term cancels the variation of the area term in \cref{eq:local-measurement}. The uniform diagonal remainder gives \cref{item:cancellation-first}.
\end{proof}

In the heat representation~\labelcref{eq:cyclic-heat-trace} of the remaining coefficients, we need to integrate the errors over a simplex and a Fourier variable. We record here the estimates needed for these two integrations. Since several of the heat times can approach zero independently, the bounds for the spatial integrals must be uniform in the simplex variables.

For $G\in \Cc[\big]{\ointerval{0}{\infty}}$, extended by zero, put
\begin{equation*}
  z=\tfrac{1}{2}-it,\qquad
  g_G(t)=\frac{1}{2\pi}\int_{\R}e^{-itu}e^{u/2}G(u)\,du.
\end{equation*}
Then
\begin{equation*}
  G^{(l)}(u)=\int_{\R}g_G(t)(-z)^l e^{-zu}\,dt.
\end{equation*}
For each integer $n\ge0$, integration by parts $n+2$ times at large $\abs{t}$ gives
\begin{equation*}
  \int_{\R}(1+\abs{z})^n\abs{g_G(t)}\,dt
  \le C_n\norm{G}_{C^{n+2}}
\end{equation*}
on fixed compact supports. Thus, the estimates for the heat kernels may contain a factor that is polynomial in $\abs{z}$, with a degree that depends on the desired order of approximation.

For $0<s\le1$, let $H_s$ be the kernel of $e^{-zsP}$, and write
\begin{equation*}
  p_{zs}(V)=(4\pi zs)^{-1}e^{-\pointnorm{V}^2/(4zs)}
\end{equation*}
for the corresponding Euclidean kernel at scale one. We use the Gaussian moment bound
\begin{equation*}
  \int_{\R^2}
  (1+\pointnorm{V})^p
  \frac{e^{-c\pointnorm{V}^2/(\abs{z}^2s)}}{\abs{z}s}\,dV
  \le C_{c,p}(1+\abs{z})^{p+1}
\end{equation*}
for $c>0$ and $p\ge0$, which is obtained by the substitution $V=\abs{z}\sqrt{s}\,W$. In particular, there is no loss as $s\downarrow0$.

\subsection{The disk exclusion}\label{sec:disk-exclusion}

For $\chi\ne0$, set
\begin{equation*}
  q_*=2\sqrt{\inf\supp\chi}.
\end{equation*}
We call $q_*$ the \emph{threshold} of the test. The factor two is explained by the quadratic case, since a segment of length $p$ fits in a disk of radius strictly less than $q_*/2$ precisely when $p<q_*$.

Fix $k\ge2$. We allow one argument $w$ of $\calL_\chi^{[k]}$ to have arbitrarily high frequencies, and keep the remaining $k-1$ arguments in a specified order. With $M_v$ denoting multiplication by $v$, put
\begin{align*}
  G_k(u)&=-u^k\chi(u),\\
  \calA_{\chi,k}(w;v_1,\dots,v_{k-1})
  &=\frac{(-1)^k}{k}\,4\pi h^2
  \calC_k(G_k;M_w,M_{v_1},\dots,M_{v_{k-1}}).
\end{align*}
Here $\calC_k$ is the cyclic sum in \cref{item:trace-cyclic} of \cref{prop:taylor-coefficients}. By \cref{eq:taylor-coefficient} and \cref{prop:cancellation}, averaging $\calA_{\chi,k}$ over all permutations of $v_1,\dots,v_{k-1}$ gives $\calL_\chi^{[k]}(w,v_1,\dots,v_{k-1})$. Indeed, $w$ can be put first in every term of the polarization by a cyclic permutation.

The disk enters in the following way. In \cref{eq:cyclic-heat-trace}, the multiplication operators correspond to the vertices of a cycle, and the heat operators to its edges. Consider these operators in a single tangent plane. Multiplication by a plane wave translates the Fourier variable by the momentum of the wave. Therefore, once these changes of momentum are prescribed, the momentum on the first edge determines the momenta on all the other edges. The heat operator on each edge multiplies by a Gaussian in the momentum. When we complete the square in the first momentum in the product of these Gaussians, there remains the variance of the momenta, weighted by the simplex coordinates, and this is the quantity that we bound by means of the disk.

For covectors $\theta_1,\dots,\theta_{k-1}$ at $x$, put
\begin{equation*}
  \eta_0=0,\qquad \eta_i=\theta_1+\cdots+\theta_i,
  \qquad 1\le i\le k-1.
\end{equation*}
The covectors $\theta_i$ are the changes of momentum at the successive vertices of the cycle. The $\eta_i$, which we call the \emph{momentum positions}, are the momenta on the intervening edges up to a common translation. We index the simplex coordinates in \cref{eq:divided-difference} by $0,\dots,k-1$, and write
\begin{equation}\label{eq:variance}
  \begin{split}
    D_x(s)&=\sum_i s_i\pointnorm{\eta_i}_x^2
    -\pointnorm*{\sum_i s_i\eta_i}_x^2\\
    &=\min_{\zeta\in T_x^*S}\sum_i s_i\pointnorm{\eta_i-\zeta}_x^2
    =\sum_{i<j}s_i s_j\pointnorm{\eta_i-\eta_j}_x^2.
  \end{split}
\end{equation}
The minimum is attained at $\zeta=\sum_i s_i\eta_i$. If the $\eta_i$ lie in a disk of radius $r$, we can take $\zeta$ to be its center, which gives $D_x(s)\le r^2$ for every $s$.

\begin{figure}[tbp]
  \centering
  \input{momentum-disks.tikz}
  \caption{A segment and an equilateral triangle of side length one with their smallest enclosing disks, whose radius is denoted by~$R$.}
  \label{fig:momentum-disks}
\end{figure}

In the two examples at the beginning of this section (see \cref{fig:momentum-disks}), the maximum of $D_x$ equals the squared radius of the smallest enclosing disk. Indeed, equal weights give $1/4$ for the segment and $1/3$ for the triangle. A test supported near $1/3$ can therefore distinguish the two configurations. The required vanishing to every order in $h$ is given by \cref{item:disk-vanishing} of the following \namecref{prop:disk-exclusion}.

\begin{proposition}\label{prop:disk-exclusion}
  Assume the hypotheses of \cref{sec:background-metrics}, take a nonzero $\chi$ as in \cref{eq:local-measurement} and fix $k\ge2$. In a coordinate patch $U$ let
  \begin{equation*}
    v_j(x)=a_j(x)e^{ix\cdot\theta_j/h},\qquad 1\le j\le k-1,
  \end{equation*}
  where the $a_j\in \Cc{U}$ are fixed and the $\theta_j$ range over a bounded subset of $\R^2$. Extend these inputs by zero. Let $w$ be a bounded function supported in a fixed compact subset of $U$. Interpret the $\theta_j$ as coordinate covectors at $x$ in \cref{eq:variance}.
  \begin{enumerate}
    \item\label{item:disk-multiplier} The leading multiplier for this ordering is
      \begin{equation}\label{eq:local-multiplier}
        m_{\chi,k}(x;\theta_1,\dots,\theta_{k-1})
        =\frac{(-1)^k}{k}\int_{\Sigma_{k-1}}
        \left(\frac{d}{du}\right)^{k-2}
        (u^k\chi(u))\Bigr|_{u=D_x(s)}\,ds.
      \end{equation}
      More precisely,
      \begin{align*}
        \calA_{\chi,k}(w;v_1,\dots,v_{k-1})
        &=\int_U w(x)\prod_{j=1}^{k-1}v_j(x)
        \,m_{\chi,k}(x;\theta_1,\dots,\theta_{k-1})\,dA(x)\\
        &\quad+O(h^{1-\sigma})\norm{\chi}_{C^b}\norm{w}_1.
      \end{align*}
    \item\label{item:disk-vanishing} Suppose that for some fixed $\delta>0$,
      \begin{equation*}
        D_x(s)\le q_*^2/4-\delta
        \qquad (x\in\supp w,\ s\in\Sigma_{k-1}).
      \end{equation*}
      Then for every $L>0$,
      \begin{equation*}
        \abs{\calA_{\chi,k}(w;v_1,\dots,v_{k-1})}
        \le C_L h^L\norm{\chi}_{C^b}\norm{w}_1.
      \end{equation*}
      In particular, this holds if at each such $x$ the $\eta_i$ lie in a disk of radius at most $q_*/2-\varepsilon$ for a fixed $\varepsilon>0$.
    \item\label{item:disk-momentum} Suppose instead that $w(x)=a_0(x)e^{ix\cdot\theta_0/h}$ with $a_0\in \Cc{U}$ fixed, $\theta_0$ bounded and $\pointnorm{\theta_0+\cdots+\theta_{k-1}}\ge\varepsilon>0$ in the coordinate norm. Then the estimate in \cref{item:disk-vanishing} holds for every $L>0$ without the disk condition.
  \end{enumerate}

  The seminorm orders $b$ are finite and may depend on $L$ in \cref{item:disk-vanishing,item:disk-momentum}. In \cref{item:disk-multiplier,item:disk-vanishing} no frequency restriction on $w$ is needed.
\end{proposition}

\begin{proof}
  We keep the vertex carrying $w$ fixed at $x$ until the last integration. We first show that replacing the metric near $x$ by its value at $x$ gives the leading multiplier. For \cref{item:disk-vanishing} we have to go further. We will show that every term in the expansion involves only values of $\chi$ and its derivatives at the same arguments $D_x(s)$.

  \begin{step}
  \item\label{step:disk-reduction} \emph{Reduction to a product of local heat kernels.} Use $H_s$ and $z=1/2-it$ as in \cref{sec:local-measurements}. For $s$ in the interior of $\Sigma_{k-1}$, put $x_0=x_k=x$ and
    \begin{equation*}
      B_{s,z}(x)=4\pi h^2\int_{S^{k-1}}
      \prod_{i=0}^{k-1} H_{s_i}(x_i,x_{i+1})
      \prod_{i=1}^{k-1}v_i(x_i)\,\prod_{i=1}^{k-1}dA(x_i).
    \end{equation*}
    By \cref{eq:cyclic-heat-trace}, $\calA_{\chi,k}$ is the integral against $w(x)\,dA(x)$ of
    \begin{equation*}
      \frac{(-1)^k}{k}\int_{\R}g_{G_k}(t)(-z)^{k-1}
      \int_{\Sigma_{k-1}} B_{s,z}(x)\,ds\,dt.
    \end{equation*}

    Choose an edge $e$ for which $s_e\ge1/k$. By \cref{item:kernel-heat} of \cref{prop:kernel-expansion}, its kernel is bounded by $C(1+\abs{z})^C h^{-2}$. Removing this edge leaves a path. Integrate along the path from its endpoints towards the fixed vertex, using the row and column integral bounds of the same lemma. Thus $B_{s,z}$ is bounded by a polynomial in $\abs{z}$ times $\prod_i\norm{v_i}_\infty$, uniformly up to the faces of the simplex. This also justifies the integrations above for arbitrary bounded $v_i$.

    We may restrict the vertices to a small coordinate ball about $x$. Otherwise some edge has length bounded below by a fixed positive number. On that edge \cref{eq:kernel-expansion,eq:heat-kernel-terms} give a kernel bounded by $C_Lh^L(1+\abs{z})^{C_L}$ for any $L$, uniformly in $0<s_i\le1$. Bound this edge in the supremum norm and integrate along the remaining path as before. The same argument applies when replacing any one heat kernel by the remainder in \cref{item:kernel-remainder} of \cref{prop:kernel-expansion}. Consequently, we may use the finite expansions~\labelcref{eq:kernel-expansion} with all distance cutoffs equal to one, with an error bounded by $C_Lh^L\norm{\chi}_{C^b}$ after integration in $t$. This estimate is pointwise at $x$, before multiplication by $w$.

  \item\label{step:disk-expansion} \emph{Expansion at $x$ with uniform estimates in the time variables.} Set $x_i=x+hY_i$ in the chart, with $Y_0=Y_k=0$, and factor out $e^{ix\cdot\eta_{k-1}/h}$. The remaining plane waves give the factor $e^{i\sum_{j=1}^{k-1}Y_j\cdot\theta_j}$. Put $V_i=Y_{i+1}-Y_i$. By \cref{item:kernel-coordinates} of \cref{prop:kernel-expansion},
    \begin{equation*}
      h^{-2}d(x_i,x_{i+1})^2=V_i^{\mathsf{T}}B(x_i,x_{i+1})V_i
    \end{equation*}
    with $B$ smooth and uniformly positive definite. The powers $h^{-2}$ in the $k$ Gaussians cancel against the $k-1$ rescaled area elements and the factor $h^2$ in $B_{s,z}$.

    For a choice of \emph{heat indices} $j_0,\dots,j_{k-1}$, that is, of one index in \cref{eq:kernel-expansion} for each of the $k$ heat kernels, Taylor expand in the displacements $hY_i$ the coefficients $U_{j_i}$, the area densities, the functions $a_i$ and the Gaussians
    \begin{equation*}
      \exp\left(-\frac{V_i^{\mathsf{T}}B(x_i,x_{i+1})V_i}{4zs_i}\right).
    \end{equation*}
    In this Taylor expansion only the arguments of $B$ vary inside the exponential. Equivalently, replace $x_i$ in the coefficients by $x+\lambda hY_i$, expand in $\lambda$ at zero, and set $\lambda=1$.

    Write $J=\sum_i j_i$ for the total heat index in the product. The factors $(zs_i h^2)^{j_i}$ in \cref{eq:heat-kernel-terms} and the bounds on the $U_{j_i}$ give $h^{2(1-\sigma)J}$ up to a polynomial in $\abs{z}$. A Taylor derivative contributes a factor $hY_i$ and costs at most $h^{-\sigma}$ in the coefficients. Each differentiation of an exponential through its matrix contributes an additional quadratic form in $V_i$ divided by $zs_i$. These denominators cause no loss as $s_i\downarrow0$. Indeed, for any integer $p\ge0$,
    \begin{equation*}
      \left(\frac{\pointnorm{V_i}^2}{\abs{z}s_i}\right)^p
      e^{-c\pointnorm{V_i}^2/(\abs{z}^2s_i)}
      \le C_p\abs{z}^p e^{-c\pointnorm{V_i}^2/(2\abs{z}^2s_i)}.
    \end{equation*}
    This holds also along the segment in Taylor's remainder formula, by uniform positivity of $B$.

    Leaving out the edge $e$ of \cref{step:disk-reduction}, the other $k-1$ differences $V_i$ are independent integration variables with absolute Jacobian one. Each $Y_j$ is a sum of signed differences along the path from the fixed vertex. The Gaussian of edge $e$, including its prefactor, is bounded in the supremum norm. For every other edge use the Gaussian moment bound of \cref{sec:local-measurements}. It follows that a term of Taylor degree $n$, or the remainder after degree $n-1$, is bounded after spatial integration by
    \begin{equation*}
      C h^{(1-\sigma)(2J+n)}(1+\abs{z})^C.
    \end{equation*}
    The bound is uniform in $s$. We may integrate the Taylor terms over all of $\R^{2(k-1)}$, since outside the coordinate region some $\pointnorm{Y_i}$ is at least $c/h$ and the same estimates allow arbitrarily high moments. For the Taylor terms, each further derivative in $x$ after removal of the common phase costs at most $h^{-\sigma}$ and a polynomial in $\abs{z}$, by the same argument. Integrating in $t$ as in \cref{sec:local-measurements} now gives any prescribed order of approximation with a finite seminorm of $\chi$.

  \item\label{step:disk-leading} \emph{Evaluation of the leading term.} Take $J=n=0$. All densities and metric coefficients are evaluated at $x$. Pass to orthonormal coordinates there, absorbing the constant densities into Lebesgue measure. On edge $i$ use the Fourier representation
    \begin{equation*}
      p_{zs_i}(Y_{i+1}-Y_i)
      =\int_{\R^2}e^{i(Y_{i+1}-Y_i)\cdot\xi_i}
      e^{-zs_i\pointnorm{\xi_i}^2}\,d\bar{\xi}_i.
    \end{equation*}
    The factor $e^{iY_i\cdot\theta_i}$ at each moving vertex translates the momentum, giving $\xi_i=\xi_{i-1}+\theta_i$ by Fourier inversion. Thus $\xi_i=\xi+\eta_i$, where $\xi=\xi_0$ is the only remaining integration variable. Equivalently, one can take the Fourier transform on each successive edge of the path in \cref{step:disk-reduction}, using the convolution formula at each integration. Since $4\pi\,d\bar{\xi}=\pi^{-1}d\xi$, the result apart from the common phase and $\prod_{i=1}^{k-1}a_i(x)$ is
    \begin{equation*}
      \frac{1}{\pi}\int_{\R^2}
      e^{-z\sum_i s_i\pointnorm{\xi+\eta_i}^2}\,d\xi
      =z^{-1}e^{-zD_x(s)}.
    \end{equation*}
    The last equality follows by completing the square. Since $(-z)^{k-1}/z=-(-z)^{k-2}$, integration against $g_{G_k}$ gives $-G_k^{(k-2)}(D_x(s))$. This is \cref{eq:local-multiplier} after including the simplex integral and the factor $(-1)^k/k$. \Cref{step:disk-expansion} bounds all other contributions by the error in \cref{item:disk-multiplier} upon integration against $w$.

  \item\label{step:disk-vanishing} \looseness=-1 \emph{Vanishing to every order and the sum of the momenta.} Fix $s$ in the open simplex. The Gaussian integration in \cref{step:disk-leading} gave a factor $z^{-1}$. If further negative powers of $z$ survived, Fourier inversion could involve antiderivatives of $G_k$, which need not vanish where $G_k$ vanishes. We check the powers before integrating in $t$.

    \looseness=-1 After removing the common phase, a Taylor term of \cref{step:disk-expansion} is a sum of monomials in the $Y_i$ times the product of the Gaussians and plane waves in \cref{step:disk-leading}. Each inverse power of $z$ from differentiating a Gaussian occurs with a quadratic form in a displacement $V_i$. Thus a monomial of degree $b$ has at most $\lfloor b/2\rfloor$ such inverse powers. The heat indices contribute only nonnegative powers of $z$.

    Each factor of $Y_i$ acts by a momentum derivative in $\theta_i$, up to a constant. In differentiating $e^{-zD_x(s)}$ a total of $b$ times, each differentiated factor of $D_x(s)$ brings one factor of $z$. Since $D_x(s)$ is quadratic in the momenta, no more than two derivatives can fall on any such factor. We thus obtain at least $\lceil b/2\rceil$ powers of $z$. Together with the factor $(-z)^{k-1}/z$ in \cref{step:disk-leading}, the power left over is at least
    \begin{equation*}
      k-2+\lceil b/2\rceil-\lfloor b/2\rfloor\ge0.
    \end{equation*}

    Consequently, Fourier inversion in each Taylor term uses only derivatives of $G_k$ at $D_x(s)$, including possibly $G_k$ itself. These all vanish under the hypothesis of \cref{item:disk-vanishing} since $G_k(u)=-u^k\chi(u)$. We have performed this calculation at fixed interior $s$. To integrate over the simplex we use the absolute estimates of \cref{step:disk-expansion} before expanding the momentum derivatives, so no separate integrability of the resulting powers of $s_i^{-1}$ is needed. This proves \cref{item:disk-vanishing}.

    For \cref{item:disk-momentum} the common phase including $w$ is $x\cdot\sum_{i=0}^{k-1}\theta_i$ divided by $h$. Integrate each Taylor term by parts in $x$ in the direction of this sum. The derivative estimates in \cref{step:disk-expansion} give a gain $h^{1-\sigma}$ per integration. The remainder can already be taken to be of arbitrarily high order in $h$. Since $a_0$ is fixed, $\norm{w}_1$ is bounded below by a positive constant unless $a_0=0$. This gives \cref{item:disk-momentum} and completes the proof of \cref{prop:disk-exclusion}.\qedhere
  \end{step}
\end{proof}

We now pass from plane waves to spectral subspaces. The disk condition can be used in two ways. In \cref{item:exclusion-one-large} of the following \namecref{prop:frequency-exclusions}, one argument can have arbitrarily high frequencies. For $k=2$, it follows that the quadratic coefficient is rapid as soon as either argument has frequencies below the threshold by a fixed margin. When the frequencies of all arguments are restricted, we can also use the fact that the changes of momentum must sum to zero. This gives \cref{item:exclusion-variance,item:exclusion-cubic}.

\begin{corollary}\label{prop:frequency-exclusions}
  Assume the hypotheses of \cref{sec:background-metrics}, let $\chi\ne0$ be as in \cref{eq:local-measurement} and fix $k\ge2$.
  \begin{enumerate}
    \item\label{item:exclusion-one-large} Let $0<A<q_*$. There is an $\varepsilon>0$, depending only on $k$ and a positive lower bound for $q_*-A$, with the following property. Let $w\in L^2(S,dA)$, let $v_1$ have frequencies at most $A$ and let $v_2,\dots,v_{k-1}$ have frequencies at most $\varepsilon$. Then for every $L>0$,
      \begin{equation*}
        \abs{\calL_\chi^{[k]}(w,v_1,\dots,v_{k-1})}
        \le C_L h^L\norm{\chi}_{C^b}\norm{w}_1
        \prod_{j=1}^{k-1}\norm{v_j}_2.
      \end{equation*}
    \item\label{item:exclusion-variance} Let $v_i$ have frequencies in fixed compact sets $I_i\subset\rinterval{0}{\infty}$, $0\le i\le k-1$. Consider every tuple $\theta_0,\dots,\theta_{k-1}\in\R^2$ with $\pointnorm{\theta_i}\in I_i$ and $\sum_i\theta_i=0$. Suppose that in every ordering of $\theta_1,\dots,\theta_{k-1}$ the Euclidean variance~\labelcref{eq:variance} satisfies $D(s)\le q_*^2/4-\delta$ throughout the simplex for some fixed $\delta>0$ common to all these tuples. Then for every $L>0$,
      \begin{equation*}
        \abs{\calL_\chi^{[k]}(v_0,\dots,v_{k-1})}
        \le C_L h^L\norm{\chi}_{C^b}\prod_{i=0}^{k-1}\norm{v_i}_2.
      \end{equation*}
    \item\label{item:exclusion-cubic} In particular, the estimate in \cref{item:exclusion-variance} holds for $k=3$ if all three arguments have frequencies at most $R$ and $R^2/3<q_*^2/4$ with a fixed positive margin.
  \end{enumerate}

  The orders $b$ are finite and may depend on $L$. The estimates are uniform for fixed frequency sets and margins and the fixed support bounds of \cref{sec:local-measurements}.
\end{corollary}

\begin{proof}
  First take $w$ bounded in \cref{item:exclusion-one-large}. Use a partition of unity on the first argument, $w$ or $v_0$, in small coordinate patches. In each term we may cut off the remaining arguments in the same patch by a function equal to one on a neighborhood of the support of the partition function. Indeed, any discarded contribution contains two vertices whose distance is bounded below by a fixed positive number. Some heat edge then has length bounded below. Bounding this kernel in the supremum norm by \crefrange{eq:kernel-expansion}{eq:heat-kernel-terms} and the others by their row and column integrals gives an error of arbitrary order. The factors $C h^{-1}\norm{v_j}_2$ from \cref{item:smooth-sum} of \cref{prop:smooth-filters} are absorbed by increasing the order.

  Apply \cref{item:localization-fourier} of \cref{prop:frequency-localization} to each spectrally restricted function, using the spatial cutoff in that lemma. In the first assertion leave $w$ unchanged apart from the partition of unity. Multiply each plane representation by a further smooth cutoff equal to one on the support of the localized function and supported in the patch. The rapid errors remain negligible by the row and column argument, keeping the kernel with a largest time coordinate in the supremum norm. The $L^1$ norms of the Fourier coefficients cost at most $C h^{-1}\norm{v_j}_2$ per function. Hence it suffices to prove rapid estimates for the plane waves, allowing a small fixed enlargement of each frequency set.

  For \cref{item:exclusion-one-large}, start at momentum zero and add the $k-1$ changes in any order. If $\theta$ is the change corresponding to $v_1$, every momentum position is within $(k-2)(\varepsilon+\varepsilon')$ of either zero or $\theta$, where $\varepsilon'$ is the width of the enlargement in \cref{prop:frequency-localization}. All positions therefore lie in the disk centered at $\theta/2$ of radius
  \begin{equation*}
    (A+\varepsilon')/2+(k-2)(\varepsilon+\varepsilon').
  \end{equation*}
  Choose $\varepsilon,\varepsilon'$ so that this is strictly less than $q_*/2$ with a fixed margin. \Cref{item:disk-vanishing} of \cref{prop:disk-exclusion} applies in the cotangent metric at each point, without differentiating $w$. Approximation by bounded functions in $L^2$ gives the result for all $w\in L^2$, using \cref{eq:trace-bound} and convergence also in $L^1$.

  For \cref{item:exclusion-variance}, by compactness the variance bound with $\delta/2$ in place of $\delta$ persists for sufficiently small enlargements of the $I_i$ and sufficiently small norm of $\sum_i\theta_i$. Indeed, otherwise a sequence in orthonormal coordinates would have a limit with the prescribed lengths and zero sum for which $D(s)\ge q_*^2/4-\delta/2$ at some $s$. Since the coordinate and cotangent norms are uniformly equivalent, we may split according to whether the coordinate norm of this sum is smaller than a fixed positive number. For small sums use \cref{item:disk-vanishing} of \cref{prop:disk-exclusion}, and for the remaining sums use \cref{item:disk-momentum} of the same proposition. Averaging over the orderings proves the assertion.

  For a triple with sum zero in \cref{item:exclusion-cubic}, the three pairwise distances between the momentum positions are the lengths of the three changes. Hence by \cref{eq:variance},
  \begin{equation*}
    D(s)\le R^2\sum_{i<j}s_i s_j\le R^2/3.
  \end{equation*}
  This proves \cref{item:exclusion-cubic}.
\end{proof}

\subsection{Recovering a product from the cubic coefficient}\label{sec:cubic-coefficient}

We now compute the multiplier in \cref{eq:local-multiplier} for $k=3$. In a cotangent plane identified with $\R^2$, let $\theta_1+\theta_2+\theta_3=0$. The three momentum positions $0,\theta_1,\theta_1+\theta_2$ are the vertices of a triangle with side lengths $q_i=\pointnorm{\theta_i}$. Since a permutation of the $\theta_i$ gives a congruent triangle and permutes the barycentric coordinates in \cref{eq:variance}, the multiplier is the same for every ordering. We use its negative, denoted by $\mathfrak{m}_\chi$, in order to obtain a positive sign in the product formula.

In this case, the integral in \cref{eq:local-multiplier} involves the derivative of $u^3\chi(u)$ at a range of values of $u$. For acute triangles in the frequency range of interest, however, a change to polar coordinates reduces the integral to the value of $u^3\chi(u)$ at the squared circumradius.

\begin{lemma}\label{prop:cubic-multiplier}
  Let $\chi\ne0$ be as in \cref{eq:local-measurement}. Suppose the lengths $q_1,q_2,q_3$ form an acute Euclidean triangle and $\max_i q_i<q_*$. Let $U$ be its squared circumradius and $B$ twice its area. Then the negative of \cref{eq:local-multiplier} for this triangle is
  \begin{equation}\label{eq:cubic-multiplier}
    \mathfrak{m}_\chi(q_1,q_2,q_3)
    =\frac{\pi U^3\chi(U)}{3B}
    =\frac{2\pi U^{7/2}\chi(U)}{3q_1q_2q_3}.
  \end{equation}
\end{lemma}

\begin{proof}
  Let $o$ be the circumcenter and put $p=\sum_i s_i\eta_i$ in the triangle of momentum positions. Since $\pointnorm{\eta_i-o}^2=U$, \cref{eq:variance} gives
  \begin{equation*}
    D(s)=U-\pointnorm{p-o}^2.
  \end{equation*}
  On each side $D$ is at most one quarter of the squared side length, hence strictly below $\inf\supp\chi$. The circumcenter is in the interior since the triangle is acute. Thus if $U\ge\inf\supp\chi$, the closed disk where $U-\pointnorm{p-o}^2\ge\inf\supp\chi$ lies inside the triangle.

  The change from simplex coordinates to $p$ has absolute Jacobian $B$. Set $G(u)=u^3\chi(u)$, extended by zero to the line. The integrand vanishes outside the indicated disk, or everywhere if $U<\inf\supp\chi$. Hence polar integration gives
  \begin{equation*}
    \mathfrak{m}_\chi=\frac{1}{3B}\int_{\R^2}
    G'(U-\pointnorm{p-o}^2)\,dp
    =\frac{\pi}{3B}\int_{-\infty}^U G'(u)\,du.
  \end{equation*}
  This gives the first equality in \cref{eq:cubic-multiplier}. The second follows from $B=q_1q_2q_3/(2\sqrt{U})$.
\end{proof}

For a triple of labels, we take $\chi(u)=3/(2\pi u^{7/2})$ near the corresponding squared circumradii, and keep $q_*$ above all the labels. For all $q_1,q_2,q_3$ in these labels, the multiplier is then $1/(q_1q_2q_3)$, which changes each $A_i$ in \cref{eq:perturbed-metric} into the filter $a_i$ of \cref{eq:comparison-products}. For a distinguished triple, we can also make $\chi$ vanish near the squared circumradii of all the other triples. This calculation explains the choice of the test, but its use on a surface remains to be justified.

For the exclusions in \cref{sec:disk-exclusion}, we superposed plane waves. By the coefficient bound of \cref{prop:frequency-localization}, this costs a factor $h^{-1}$ for each argument, which we absorbed by increasing the order of approximation. Here, however, even for a fixed metric, the error in \cref{item:disk-multiplier} of \cref{prop:disk-exclusion} is only $O(h)$ for fixed plane waves. Superposition would therefore lose the precision needed in \cref{eq:comparison-products}.

Instead, we compare the trilinear kernel of the cubic coefficient with that of the product integral before applying the two kernels to functions with frequencies in prescribed compact sets. In normal coordinates centered at one of the input points, the first derivatives of the metric vanish at the center. Together with the factors $h^{2j}$ in \cref{eq:kernel-expansion}, this gives an error of order $h^2$.

In this subsection and the next, we use \cref{eq:metric-bounds} with $\sigma=0$. As explained in \cref{sec:background-metrics}, an estimate of any fixed order of approximation can then be applied to a single metric, and it requires bounds for only finitely many derivatives of the metric. In \cref{sec:one-comparison}, these bounds hold uniformly once $M$ is sufficiently large.

\begin{proposition}\label{prop:cubic-product}
  Let $S$ be a closed smooth surface and assume \cref{eq:metric-bounds} with $\sigma=0$ and uniform ellipticity. Fix a nonzero test $\chi$ as in \cref{eq:local-measurement} and compact frequency bands $I_1,I_2,I_3\subset\rinterval{0}{\infty}$. Let $v_i\in L^2(S,dA)$ have frequencies in $I_i$.
  \begin{enumerate}
    \item\label{item:cubic-bound} We have
      \begin{equation*}
        h\abs{\calL_\chi^{[3]}(v_1,v_2,v_3)}
        \le C\prod_i\norm{v_i}_2.
      \end{equation*}
    \item\label{item:cubic-formula} Suppose that for some $\varepsilon>0$ all triples $q_i\in I_i^\varepsilon$ form acute triangles with $\max_i q_i<q_*$. Suppose there are smooth functions $m_i$ on $I_i^\varepsilon$ such that
      \begin{equation*}
        \mathfrak{m}_\chi(q_1,q_2,q_3)=\prod_i m_i(q_i)
        \qquad(q_i\in I_i^\varepsilon).
      \end{equation*}
      Then, for all sufficiently small $h$,
      \begin{equation}\label{eq:cubic-product}
        -h\calL_\chi^{[3]}(v_1,v_2,v_3)
        =h\int_S\prod_{i=1}^3\bigl(m_i(Q)v_i\bigr)\,dA
        +O(h^2)\prod_i\norm{v_i}_2.
      \end{equation}
      In particular, if the multiplier $\mathfrak{m}_\chi$ in \cref{eq:cubic-multiplier} vanishes on the enlarged bands, the left hand side is $O(h^2)\prod_i\norm{v_i}_2$.
  \end{enumerate}

  The constants and the upper bound on $h$ depend only on the fixed data, uniform ellipticity and finitely many uniform metric bounds. In \cref{eq:cubic-product} only the values of $m_i$ on $I_i$ enter the operators on the given functions.
\end{proposition}

\begin{proof}
  \Cref{item:cubic-bound} follows from \cref{eq:trace-bound} by estimating one factor in $L^\infty$ using \cref{item:smooth-sum} of \cref{prop:smooth-filters}. To prove \cref{item:cubic-formula}, choose real filters $B_i\in \Cc[\big]{\ointerval{0}{\infty}}$ supported in $I_i^\varepsilon$ and equal to one on $I_i$. Then $B_i(Q)v_i=v_i$. We extend $m_i B_i$ by zero. Consider the two forms
  \begin{align*}
    T(v_1,v_2,v_3)&=-\calL_\chi^{[3]}
    (B_1(Q)v_1,B_2(Q)v_2,B_3(Q)v_3),\\
    T'(v_1,v_2,v_3)&=\int_S\prod_{i=1}^3
    \bigl((m_i B_i)(Q)v_i\bigr)\,dA.
  \end{align*}

  We inserted the filters $B_i$ so that we can estimate the difference of the two kernels on unrestricted inputs. We first specify the kernel estimate we need and deduce \cref{eq:cubic-product} from it. We then prove the estimate by showing that both kernels have the same Euclidean approximation.

  \begin{step}
  \item\label{step:cubic-reduction} \emph{Reduction to a kernel estimate.} Write $K$ and $K'$ for the kernels of $T$ and $T'$ with respect to the three area elements. Fix the third input point $x$, use the normal chart $\Phi_h$ of \cref{eq:rescaling} centered there and put
    \begin{equation*}
      \wt{K}_x(Y,Z)=h^4 D_h(hY)D_h(hZ)
      K(\Phi_h(hY),\Phi_h(hZ),x).
    \end{equation*}
    Use the same notation with a prime for $K'$. The factor $h^4$ and the two densities come from rescaling the first two area elements.

    Our goal is to prove that for every fixed integer $N\ge0$, uniformly for $hY,hZ$ in a sufficiently small fixed normal ball,
    \begin{equation*}
      \abs{\wt{K}_x(Y,Z)-\wt{K}'_x(Y,Z)}
      \le C_N h^2(1+\pointnorm{Y}+\pointnorm{Z})^{-N}.
    \end{equation*}
    We will also show that both kernels in the original coordinates are rapid in the supremum norm when either of the first two points lies outside the ball about $x$.

    Assume these estimates for the moment. To see why $N=8$ suffices, let $\calR_h$ be the integral operator with kernel $h^{-2}(1+d(x,y)/h)^{-4}$. For $a,b\ge0$,
    \begin{equation*}
      (1+a+b)^{-8}\le (1+a)^{-4}(1+b)^{-4}.
    \end{equation*}
    Applying this with $a=\pointnorm{Y}$ and $b=\pointnorm{Z}$, undoing the factor $h^4$ in the rescaling and using the uniform lower bound on the densities gives
    \begin{equation*}
      h\abs{T(v_1,v_2,v_3)-T'(v_1,v_2,v_3)}
      \le C h^3\int_S \abs{v_3}\,(\calR_h\abs{v_1})(\calR_h\abs{v_2})\,dA.
    \end{equation*}
    The same majorant absorbs the exterior error. Indeed, on each connected component the diameter is uniformly bounded, so an exterior bound of order $h^6$ for the original kernels suffices. The kernels vanish when the inputs lie in different components.

    The kernel of $\calR_h$ has bounded row and column integrals, and its rows have $L^2$ norm $O(h^{-1})$. Hence
    \begin{equation*}
      \norm{\calR_h\abs{v_1}}_2\le C\norm{v_1}_2,\qquad
      \norm{\calR_h\abs{v_2}}_\infty\le C h^{-1}\norm{v_2}_2.
    \end{equation*}
    Cauchy--Schwarz now gives the error $O(h^2)\prod_i\norm{v_i}_2$ in \cref{eq:cubic-product}. It remains to prove the kernel estimate.

  \item\label{step:cubic-euclidean} \emph{Identification of the common Euclidean kernel.} We first do the calculation on the Euclidean plane at scale one. For $T$ use the heat representation~\labelcref{eq:cyclic-heat-trace} with $G_3(u)=-u^3\chi(u)$. Replace the heat kernels by the Gaussians $p_{zs}$ of \cref{sec:local-measurements} and the filters by their Euclidean convolution kernels.

    For Schwartz inputs $V_i$ take the Fourier transform of the three filtered functions. Integration in the common translation variable imposes $\theta_1+\theta_2+\theta_3=0$ on their momenta. The three heat momenta then differ by the $\theta_i$. The integration in the first heat momentum is exactly the Gaussian calculation in \cref{step:disk-leading} of the proof of \cref{prop:disk-exclusion}. With the minus sign in $T$, \cref{prop:cubic-multiplier} therefore gives
    \begin{equation*}
      \int_{\R^2\times\R^2}
      \mathfrak{m}_\chi(q_1,q_2,q_3)
      \prod_{i=1}^3 \bigl(B_i(q_i)\widehat{V}_i(\theta_i)\bigr)
      \,d\bar{\theta}_1\,d\bar{\theta}_2,
    \end{equation*}
    where $\theta_3=-\theta_1-\theta_2$, $q_i=\pointnorm{\theta_i}$ and $d\bar{\theta}=(2\pi)^{-2}d\theta$. The Euclidean form for $T'$ has the same expression with $\mathfrak{m}_\chi$ replaced by $\prod_i m_i(q_i)$. By the choice of filters, these multipliers agree wherever the product of the filters is nonzero. Thus the two Euclidean forms coincide. Since the product of the multipliers $m_iB_i$ is smooth and compactly supported in $(\theta_1,\theta_2)$, Fourier inversion gives a Schwartz function $K^0$ such that their common value is
    \begin{equation*}
      \int_{\R^2}\int_{\R^2\times\R^2}
      K^0(Y,Z)V_1(X+Y)V_2(X+Z)V_3(X)\,dY\,dZ\,dX.
    \end{equation*}
    In particular, the variables $Y,Z$ are the displacements from the third input point, as in \cref{step:cubic-reduction}.

  \item\label{step:cubic-rescaling} \emph{Rescaling the filters and heat kernels.} We claim that
    \begin{equation*}
      \abs{\wt{K}_x(Y,Z)-K^0(Y,Z)}
      \le C_N h^2(1+\pointnorm{Y}+\pointnorm{Z})^{-N},
    \end{equation*}
    and that the same estimate holds for $\wt{K}'_x$. We keep $N$ arbitrary to see which decay exponent in \cref{eq:filter-comparison} suffices for each $N$.

    Denote by $b_i$ the kernel of $B_i(Q)$. For one cyclic ordering, the contribution to $K(p_1,p_2,x)$ before integration against $\tfrac{1}{3} g_{G_3}(t)(-z)^2\,dt\,ds$ is
    \begin{equation*}
      4\pi h^2\int_{S^3}
      \prod_{i=1}^3 b_i(x_i,p_i)
      \prod_{i=1}^3 H_{s_i}(x_i,x_{i+1})\,
      dA(x_1)dA(x_2)dA(x_3),
    \end{equation*}
    where $p_3=x$, $x_4=x_1$ and $s_1+s_2+s_3=1$. As in \cref{sec:local-measurements}, $H_s$ is the kernel of $e^{-zsP}$. For $K'$ there is just one integration point and the three kernels are those of $(m_i B_i)(Q)$.

    \emph{Restriction to the normal chart.} If one of the points lies outside a fixed small ball about $x$, then along a path from $x$ to that point some filter or heat kernel joins points whose distance is bounded below by a fixed positive number. For a filter use \cref{item:smooth-kernel} of \cref{prop:smooth-filters} and for a heat kernel use \crefrange{eq:kernel-expansion}{eq:heat-kernel-terms} to gain any power of $h$ there. The remaining heat kernels can be integrated along a path, using one supremum bound at $s_i\ge1/3$ if the cycle is still present. The other filters cost at most $C h^{-2}$ each. This proves the assertion about the exterior and allows us to work inside a single normal chart. All polynomial factors in $\abs{z}$ are integrable against the weight $g_{G_3}$.

    \emph{The filters.} Write the internal positions as $\Phi_h(hX_i)$, and put $Y_1=Y$, $Y_2=Z$, $Y_3=0$. We use \cref{eq:filter-comparison} in \cref{item:filters-comparison} of \cref{prop:filters} on the component of $x$, with a decay exponent $k$ to be chosen in \cref{step:cubic-integration}. The required $C^{n(k)}$ bound follows from \cref{eq:metric-bounds} with $\sigma=0$. Taking the base coordinate to be $hX_i$ and the rescaled displacement to be $Y_i-X_i$ gives
    \begin{align*}
      &h^2 b_i(\Phi_h(hX_i),\Phi_h(hY_i))D_h(hY_i)\\
      &\quad=k_{B_i}(Y_i-X_i)
      +O_k\bigl(h^2(1+\pointnorm{X_i})^2
      (1+\pointnorm{Y_i-X_i})^{-k}\bigr).
    \end{align*}
    Here $D_h(0)=1$. The same estimate applies to the filters $m_i B_i$ in $T'$.

    \emph{The heat kernels.} Write $X,X'$ for two rescaled positions and $V=X-X'$. In these coordinates
    \begin{equation*}
      \abs*{h^{-2}d(\Phi_h(hX),\Phi_h(hX'))^2-\pointnorm{V}^2}
      \le C h^2(\pointnorm{X}+\pointnorm{X'})^2\pointnorm{V}^2.
    \end{equation*}
    Indeed, the metric at the coordinate point $p$ is $I+O(\pointnorm{p}^2)$. Compare the length of the straight coordinate segment with that of the minimizing geodesic, both lying within distance $C h(\pointnorm{X}+\pointnorm{X'})$ of the center.

    In $h^2H_s(\Phi_h(hX),\Phi_h(hX'))D_h(hX')$ the leading Euclidean term is $p_{zs}(V)$. Up to a remainder of arbitrarily high order from \cref{prop:kernel-expansion}, the difference is bounded by
    \begin{equation*}
      C h^2(1+\abs{z})^C(1+\pointnorm{X}+\pointnorm{X'})^4
      \frac{e^{-c\pointnorm{V}^2/(\abs{z}^2s)}}{\abs{z} s}.
    \end{equation*}
    Indeed, the distance estimate in the exponential gives an extra factor $\pointnorm{V}^2/(\abs{z} s)$, absorbed in the Gaussian at polynomial cost in $\abs{z}$. The density differs from one by $O(h^2\pointnorm{X'}^2)$, we have $U_0-1=O(d^2)$, and the terms with positive heat index in \cref{eq:heat-kernel-terms} all have a factor $h^2$. Thus no term of order $h$ occurs.

  \item\label{step:cubic-integration} \emph{Integration in the internal positions.} We first check the normalization. For $T$, the three filters and three heat kernels give $h^{-12}$, the three internal area elements give $h^6$, the rescaling in \cref{step:cubic-reduction} gives $h^4$ and the trace normalization gives the remaining $h^2$. For $T'$ the corresponding powers are $h^{-6},h^2,h^4$. Thus in each case the Euclidean terms give the kernel of \cref{step:cubic-euclidean} once the rescaled integration is extended to the whole plane.

    To estimate the other terms for $T$, bound the Gaussian with largest $s_i$ in the supremum norm. The two remaining heat displacements together with $X_3$ form coordinates of absolute Jacobian one. Each $X_i$ is the sum of $X_3$ and at most two signed heat displacements. Each $Y_i$ is then reached by one further filter displacement.

    More explicitly, let $V,V'$ denote the two remaining heat displacements and let $W_i=Y_i-X_i$. Since $W_3=-X_3$,
    \begin{equation*}
      1+\pointnorm{Y}+\pointnorm{Z}+\sum_i\pointnorm{X_i}
      \le C(1+\pointnorm{V})(1+\pointnorm{V'})
      \prod_{i=1}^3(1+\pointnorm{W_i}).
    \end{equation*}
    This allows us to absorb a power of the left hand side into separate bounds for the five factors on the right.

    We can now choose $k$ in \cref{step:cubic-rescaling}. The three filter errors and the three heat kernel errors contribute polynomial weights of total degree at most $3\cdot 2+3\cdot 4=18$. Including the weight $(1+\pointnorm{Y}+\pointnorm{Z})^N$, we need moments of order at most $N+18$ in the displacements just described. The Gaussian moments are bounded uniformly in $s$ at polynomial cost in $\abs{z}$ by \cref{sec:local-measurements}. For each filter we have decay of order $k$ in $W_i$, both for the Euclidean term and in the error estimate in \cref{step:cubic-rescaling}. Take
    \begin{equation*}
      k=N+18+3=N+21.
    \end{equation*}
    After absorbing the weights, the first two filters are bounded in their displacements, and the third leaves the factor $(1+\pointnorm{X_3})^{-3}$. This is integrable in the remaining variable $X_3\in\R^2$, uniformly in $Y,Z$.

    Each term in the difference from the Euclidean product has at least one error factor from \cref{step:cubic-rescaling} and hence a factor $h^2$. For the Euclidean terms the filters are Schwartz functions, so the same argument gives moments of all orders. We may therefore extend the Euclidean integrals beyond the chart with rapid error. Remainders in the heat expansion may be bounded in the supremum norm to any required order before rescaling, absorbing the fixed power losses from the filters and weights. Integrating in $s,t$ proves the claim for $T$.

    For $T'$ there are no heat displacements. All three $X_i$ coincide, and $W_3=-X_3$ again gives the integrable factor in the common position. The one internal area density differs from one by $O(h^2\pointnorm{X_3}^2)$, which together with the three filter errors uses at most eight powers of the displacements. Thus the same choice of $k$ suffices.

    This proves the estimates of \cref{step:cubic-rescaling} and hence the bound on the difference in \cref{step:cubic-reduction}. For $N=8$ we have used \cref{eq:filter-comparison} only with $k=29$. In particular, we need control of only finitely many metric derivatives for \cref{eq:cubic-product}. Taking one $m_i$ identically zero when the multiplier vanishes proves the last assertion of \cref{prop:cubic-product}.\qedhere
  \end{step}
\end{proof}

\subsection{The quadratic coefficient}\label{sec:quadratic-coefficient}

For two opposite changes of momentum of length $p$, \cref{eq:variance} gives $D(s)=s(1-s)p^2$. Thus, \cref{eq:local-multiplier} gives the leading quadratic multiplier $K(p^2)/2$, where we put
\begin{equation}\label{eq:quadratic-multiplier}
  \begin{gathered}
    f(u)=u^2\chi(u),\qquad K(\lambda)=\int_0^1 f(s(1-s)\lambda)\,ds,\\
    D_K=4K'+2K/\lambda+\lambda K''.
  \end{gathered}
\end{equation}
Here $\lambda$ denotes the energy $p^2$, and the primes denote derivatives with respect to the energy. Since $K$ vanishes near zero, we extend $D_K$ by zero there. The quadratic coefficient is used to locate the frequencies of a function and to bound the norms of the functions that represent it in \cref{eq:comparison-representation}. The latter task requires tests whose seminorms can grow like $h^{-2}$ times powers of $\log(1/h)$. For such tests, an error estimate of order $h^2$ times the seminorm would give no decay.

We therefore compute the correction of order $h^2$, which involves the Gaussian curvature, and estimate the remainder to order $h^4$. The correction depends on the test only through $D_K$, that is, through $K$ and its first two derivatives. In particular, $D_K$ vanishes on every open interval on which $K$ vanishes. Both properties are used in \cref{sec:norm-bound}.

\begin{lemma}\label{prop:quadratic-coefficient}
  Let $S$ be a closed smooth surface with uniformly elliptic metrics $\beta=\beta_h$ satisfying \cref{eq:metric-bounds} with $\sigma=0$. Let $\chi$ be as in \cref{eq:local-measurement}, and let $B_\chi$ be the bounded operator on $L^2(S,dA)$ determined by
  \begin{equation*}
    \calL_\chi^{[2]}(v,w)=\int_S v\,B_\chi w\,dA.
  \end{equation*}
  Write $M_\kappa$ for multiplication by the Gaussian curvature of $\beta$. Then for $K,D_K$ as in \cref{eq:quadratic-multiplier},
  \begin{equation}\label{eq:quadratic-operator}
    \begin{gathered}
      B_\chi=\tfrac{1}{2} K(P)
      -\tfrac{h^2}{12}\bigl(M_\kappa D_K(P)+D_K(P)M_\kappa\bigr)
      +R_{\chi,h},\\
      \norm{R_{\chi,h}}_{2\to2}\le C h^4\norm{\chi}_{C^b}.
    \end{gathered}
  \end{equation}
  Here $b$ is finite. For fixed support bounds on $\chi$, the constant uses only uniform ellipticity and finitely many uniform metric bounds. No frequency restriction is imposed on $v,w$.
\end{lemma}

\begin{proof}
  The bounded operator exists by \cref{eq:trace-bound} and \cref{prop:cancellation}. In the plane, multiplying the heat kernels at times $s$ and $1-s$ gives a multiple of the heat kernel at time $q=s(1-s)$. This accounts for $K$. We will compare the same kernels on $S$. To obtain a symmetric curvature correction we expand the geometric coefficients in terms of the average curvature at the two endpoints.

  \begin{step}
  \item\label{step:quadratic-coefficients} \emph{The geometric coefficients to the required order.} Write $x=\exp_y Z$, $d=\pointnorm{Z}$ and $\bar{\kappa}=(\kappa(x)+\kappa(y))/2$. We claim
    \begin{equation*}
      U_0(x,y)=1+\bar{\kappa}d^2/12+O(d^4),\qquad
      U_1(x,y)=\bar{\kappa}/3+O(d^2).
    \end{equation*}
    In the Jacobi equation used in \cref{sec:heat-trace}, retaining one more term along the radial segment gives
    \begin{equation*}
      U_0(x,y)=1+\kappa(y)d^2/12+
      \mathrm d\kappa_y(Z)d^2/24+O(d^4).
    \end{equation*}
    Indeed, $J''+\kappa J=0$ gives $J'''(0)=-\kappa(y)$ and $J^{(4)}(0)=-2\mathrm d\kappa_y(Z/d)$ along this unit speed segment, and $U_0=(J(d)/d)^{-1/2}$. Since $\kappa(x)=\kappa(y)+\mathrm d\kappa_y(Z)+O(d^2)$, this proves the first assertion. The terms before $O(d^4)$ in the last display form the Taylor polynomial of the smooth function $U_0$ in $Z$ through degree three. Its remainder has derivatives of order $l\le2$ bounded by $C d^{4-l}$ by Taylor's formula applied to those derivatives.

    The nonnegative flat Laplacian of $\mathrm d\kappa_y(Z)d^2$ is $-8\mathrm d\kappa_y(Z)$. Passing to the metric Laplacian changes the Laplacian of the displayed Taylor polynomial by $O(d^2)$, since the second order coefficients in normal coordinates differ from the Euclidean ones by $O(d^2)$ and the first order coefficients are $O(d)$. Thus
    \begin{equation*}
      \Delta_x U_0(x,y)
      =-\tfrac{1}{3}\bigl(\kappa(y)+\mathrm d\kappa_y(Z)\bigr)+O(d^2).
    \end{equation*}
    Substitution in \cref{eq:geometric-coefficients} averages the linear term along the segment and proves the assertion about $U_1$.

  \item\label{step:quadratic-heat} \emph{Comparison of heat kernels.} Fix $0<s<1$, put $q=s(1-s)$ and write
    \begin{equation*}
      H_s^0=(4\pi zsh^2)^{-1}e^{-d^2/(4zsh^2)}.
    \end{equation*}
    By \crefrange{eq:taylor-coefficient}{eq:cyclic-heat-trace}, since $G_2=-f$, the kernel of $2B_\chi$ is obtained by integrating $4\pi h^2 z H_s(x,y)H_{1-s}(y,x)$ against $g_f(t)\,dt\,ds$. For $K(P)$ the corresponding integrand is $H_q(x,y)$, by \cref{eq:quadratic-multiplier} and Fourier inversion of $f(q\lambda)$. Thus we can compare the two kernels at each $s,t$ before either integration.

    In the next computation $O(h^4)$ denotes a kernel whose absolute row and column integrals are at most $C h^4(1+\abs{z})^C$, uniformly in $s$. We suppress the spatial arguments, which are ordered as in the preceding paragraph. We obtain
    \begin{equation}\label{eq:heat-kernel-product}
      \begin{split}
        4\pi h^2 z H_s H_{1-s}-H_q
        &=\bar{\kappa}H_q^0\left(\frac{d^2}{12}+\frac{h^2z(1-q)}{3}\right)+O(h^4)\\
        &=\frac{h^2\bar{\kappa}}{3}\,z(1+q z\partial_z)H_q+O(h^4).
      \end{split}
    \end{equation}
    Indeed, $4\pi h^2 z H_s^0 H_{1-s}^0=H_q^0$. In the product the two factors $U_0$ give the correction $\bar{\kappa}d^2/6$ and the two terms of index one give $\bar{\kappa}h^2 z(s+1-s)/3$. Subtracting the corresponding terms for $H_q$ gives the first line.

    To justify the error, use \crefrange{eq:kernel-expansion}{eq:heat-kernel-terms} to sufficiently high order. A kernel remainder in the product is estimated in the supremum norm, with the other kernel estimated by its absolute row and column integrals. Away from the common normal neighborhood the errors are rapid with polynomial costs in $\abs{z}$. Inside, the terms omitted in the first line of \cref{eq:heat-kernel-product} are bounded by a polynomial in $\abs{z}$ times
    \begin{equation*}
      (d^4+h^2d^2+h^4)\abs{H_q^0}.
    \end{equation*}
    The row and column integrals of $d^j\abs{H_q^0}$ are at most $C_j(1+\abs{z})^{j+1}(h\sqrt{q})^j$ by Gaussian integration. This proves the required uniform bound, including as $q\downarrow0$.

    For the second line use
    \begin{equation*}
      d^2 H_q^0=4h^2zq(1+z\partial_z)H_q^0.
    \end{equation*}
    The term without a derivative from this identity combines with $1-q$ to give one. Replacing $H_q^0$ by $H_q$ in the correction costs $O(h^2)$ in row and column integrals before multiplication by the outer $h^2$, up to a polynomial in $\abs{z}$. This follows from $U_0-1=O(d^2)$ and the same integral bounds. It holds also after one $z$ derivative, by \cref{eq:heat-kernel-terms} for the explicit terms and by \cref{item:kernel-remainder} of \cref{prop:kernel-expansion} for the remainder.

  \item\label{step:quadratic-curvature} \emph{Identification of the curvature correction.} On the eigenspace of energy $\lambda$, the operator with kernel $z(1+qz\partial_z)H_q$ acts by
    \begin{equation*}
      z(1+qz\partial_z)e^{-zq\lambda}
      =(z-\lambda q^2 z^2)e^{-zq\lambda}.
    \end{equation*}
    Integrating against $g_f(t)\,dt$ gives the multiplier
    \begin{equation*}
      -f'(q\lambda)-\lambda q^2 f''(q\lambda).
    \end{equation*}
    The second term integrates in $s$ to $-\lambda K''(\lambda)$. To express the first in terms of $K$, integrate the derivative of $(1-2s)f(q\lambda)$ from zero to one. The endpoint values vanish, so
    \begin{equation*}
      0=-2K(\lambda)+\lambda\int_0^1 (1-4q)f'(q\lambda)\,ds.
    \end{equation*}
    For $\lambda>0$ it follows that $\int_0^1 f'(q\lambda)\,ds=4K'(\lambda)+2K(\lambda)/\lambda$. Thus the integrated multiplier is $-D_K$.

    Multiplication of a kernel by $\bar{\kappa}$ averages multiplication by $\kappa$ on the left and on the right. Dividing by two gives the two terms in \cref{eq:quadratic-operator} with coefficient $-h^2/12$. Finally, the Schur test applied to \cref{eq:heat-kernel-product} and the Fourier moment estimate of \cref{sec:local-measurements} give $C h^4\norm{\chi}_{C^b}$ for the operator norm of the remainder. This proves \cref{prop:quadratic-coefficient}.\qedhere
  \end{step}
\end{proof}

\subsection{Prescribing the quadratic multiplier}\label{sec:quadratic-multiplier}

The map $\chi\mapsto K$ in \cref{eq:quadratic-multiplier} is an Abel transform. Indeed, the change of variables $u=4vs(1-s)$ on the two halves of the unit interval gives
\begin{equation}\label{eq:abel-transform}
  K(4v)=\frac{1}{2\sqrt{v}}\int_0^v
  \frac{f(u)}{\sqrt{v-u}}\,du,\qquad v>0.
\end{equation}
This identity is used in two ways. In \cref{sec:high-frequencies}, we choose $\chi$ nonnegative to estimate the high frequencies of a function. Then $K(p^2)$ is positive for all $p$ above the threshold of the test, even for $p$ well beyond the support of $\chi(p^2/4)$. In \cref{sec:norm-bound}, on the other hand, we need to prescribe the weight $K(p^2)$ on a bounded frequency range. We then solve \cref{eq:abel-transform} for $\chi$, allowing it to change sign. We also need to bound the derivatives of $\chi$ by those of $K$, since the prescribed weights depend on $h$.

For $0<A<B$, we call a nonzero nonnegative $\chi\in \Cc[\big]{\ointerval{A^2/4}{B^2/4}}$ a \emph{test for $\interval{A}{B}$}. Its threshold $q_*$ satisfies $A<q_*<B$.

\begin{lemma}\label{prop:quadratic-multiplier}
  Let $K$ be the multiplier associated with $\chi$ by \cref{eq:quadratic-multiplier}.
  \begin{enumerate}
    \item\label{item:multiplier-positive} If $\chi$ is a test for $\interval{A}{B}$, then $K\ge0$ on $\rinterval{0}{\infty}$, $K=0$ on $\interval{0}{A^2}$ and $K$ has a positive minimum on every compact subinterval of $\rinterval{B^2}{\infty}$.
    \item\label{item:multiplier-prescribed} Let $0<A<R<R'$ and let $K_0\in C^\infty(\rinterval{0}{\infty})$ vanish on $\interval{0}{A^2}$. There is a local test $\chi\in \Cc[\big]{\ointerval{0}{\infty}}$ supported in $\interval{A^2/4}{(R')^2/4}$ such that $K=K_0$ on $\interval{0}{R^2}$. For each integer $n\ge0$ the same choice satisfies
      \begin{equation*}
        \norm{\chi}_{C^n}\le C_n\norm{K_0}_{C^{n+1}(\interval{0}{(R')^2})},
      \end{equation*}
      where $C_n$ depends only on $n,A,R,R'$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  In \cref{item:multiplier-positive}, $f(u)=u^2\chi(u)$ is nonnegative everywhere and positive on an open subinterval of $\ointerval{A^2/4}{B^2/4}$. Formula~\labelcref{eq:abel-transform} gives the support and positivity assertions, and continuity gives the positive minimum.

  For \cref{item:multiplier-prescribed}, put
  \begin{equation*}
    (\calA g)(u)=\int_0^u\frac{g(v)}{\sqrt{u-v}}\,dv.
  \end{equation*}
  Changing the order of integration and using $\int_t^u((v-t)(u-v))^{-1/2}\,dv=\pi$ gives $\calA^2g(u)=\pi\int_0^u g(t)\,dt$. For smooth functions vanishing near zero, $\calA$ commutes with differentiation, as is seen by replacing $v$ by $u-v$. Hence the function
  \begin{equation}\label{eq:abel-inverse}
    f_0(u)=\frac{2}{\pi}\partial_u\int_0^u
    \frac{\sqrt{v}\,K_0(4v)}{\sqrt{u-v}}\,dv
  \end{equation}
  satisfies $\calA f_0(v)=2\sqrt{v}\,K_0(4v)$ and vanishes through $A^2/4$.

  Take $\chi(u)=f_0(u)/u^2$ multiplied by a fixed smooth cutoff equal to one through $R^2/4$ and vanishing beyond $(R')^2/4$. By \cref{eq:abel-transform}, the cutoff has no effect on $K$ through $R^2$. Moving derivatives in \cref{eq:abel-inverse} to the numerator gives the asserted seminorm estimate, since the nonzero part of that numerator stays away from zero and the kernel of $\calA$ is integrable on bounded intervals. This proves \cref{prop:quadratic-multiplier}.
\end{proof}

%% file: momentum-disks.tikz
\begingroup
\begin{tikzpicture}[
  x=3.1cm,
  y=3.1cm,
  line cap=round,
  line join=round,
  every node/.style={font=\small}
]
  \tikzset{
    momentum change/.style={draw=black, line width=0.8pt},
    disk/.style={draw=blue!70!black, fill=blue!6, line width=0.5pt},
    disk radius/.style={draw=blue!70!black, line width=0.8pt, -latex}
  }

  \begin{scope}[shift={(-2.97cm,0)}]
    \draw[disk] (0,0) circle[radius=0.5];
    \draw[momentum change] (-0.5,0) -- (0.5,0);
    \draw[disk radius] (0,0) -- (0,0.5);
    \fill[blue!70!black] (0,0) circle[radius=1.3pt];
    \fill (-0.5,0) circle[radius=1.6pt];
    \fill (0.5,0) circle[radius=1.6pt];
    \node[blue!70!black, anchor=west] at (0.02,0.25) {$R=\frac{1}{2}$};
    \node[anchor=north] at (0,-0.04) {$1$};
    \node[anchor=base] at (0,-0.76) {Two momentum changes};
  \end{scope}

  \begin{scope}[shift={(2.97cm,0)}]
    \draw[disk] (0,0) circle[radius=0.57735];
    \draw[momentum change] (0:0.57735) -- (120:0.57735) -- (240:0.57735) -- cycle;
    \draw[disk radius, shorten >=1.6pt] (0,0) -- (0:0.57735);
    \fill[blue!70!black] (0,0) circle[radius=1.3pt];
    \foreach \angle in {0,120,240} \fill (\angle:0.57735) circle[radius=1.6pt];
    \node[blue!70!black, anchor=south] at (-0.02,0.02) {$R=\frac{1}{\sqrt{3}}$};
    \node[anchor=east] at (-0.30,0) {$1$};
    \node[anchor=base] at (0,-0.76) {Three momentum changes};
  \end{scope}
\end{tikzpicture}
\endgroup

%% file: wave.tex
\section{Wave measurements}\label{sec:wave}

In this \namecref{sec:wave}, we construct the wave forms of \cref{prop:comparison} and prove the estimates for wave measurements that are needed in \cref{sec:one-comparison}. These results are collected in \cref{prop:wave-measurement}. In contrast to the trace formulas of Colin de Verdière~\cite{CdV73} and of Duistermaat and Guillemin~\cite{DG75}, which involve closed geodesics, the closed paths that contribute to our measurements consist of several short geodesic segments, which meet at the points where the perturbation acts.

The cubic coefficient of a wave measurement can be separated from the quadratic coefficient for a geometric reason. The endpoints of a sufficiently short geodesic segment of positive length are distinct, so that a single segment never forms a closed path. Two such segments form a closed path only if the second retraces the first, whereas three segments can form a triangle. Consider a momentum of length $r=1/\sqrt{3}$, the midpoint of the interval $\calR$ of \cref{sec:wave-weights}. A reversal changes the momentum by a covector of length $2r>1.07$, whereas at a vertex of angle $\pi/3$, the change has length $2r\cos(\pi/6)=1$ by \cref{eq:perimeter-gradient}. Thus, frequencies near one allow the turns of a nearly equilateral triangle and exclude reversals.

\subsection{Definition and main estimates}\label{sec:wave-measurement}

Let $S$ be a closed connected smooth surface. For a metric $\beta$ on $S$, we use the notation $P,Q,d,dA$ of \cref{sec:background-metrics}. Given a wave test $(T,\omega)$ as in \cref{sec:wave-weights}, put
\begin{equation}\label{eq:wave-measurement}
  \calS=\calT_{F_h},\qquad
  F_h(\mu)=h^{1/2}\omega(\sqrt{\mu})e^{-iT\sqrt{\mu}/h}.
\end{equation}
Thus, $\calS(\beta)=4\pi h^2\Tr F_h(P)$. We use the polarized Taylor coefficients at $\beta$ as in \cref{sec:spectral-traces}. By \cref{item:trace-cyclic} of \cref{prop:taylor-coefficients}, they are defined on bounded arguments by formula~\labelcref{eq:taylor-coefficient}. For each integer $a\ge0$, we have $\norm{F_h}_{C^a}\le C_a h^{1/2-a}$.

The factor $h^{1/2}$ in \cref{eq:wave-measurement} is chosen so that the cubic kernel has the normalization $h^{-3}$ in \cref{eq:wave-kernel}, as shown in \cref{sec:proof-wave}. Since each of the three localized functions in \cref{sec:proof-finite-sets} has $L^1$ norm of order at most $h$, the integral of the kernel against their product can have a nonzero limit with this normalization.

\begin{proposition}\label{prop:wave-measurement}
  Let $(S,\beta_0)$ be a closed connected smooth Riemannian surface. There exists $T_0>0$, depending only on $(S,\beta_0)$, with the following property. Given $0<T<T_0$ and $\omega\in \Cc{\calR}$, one can choose a $C^2$ neighborhood $\calU$ of $\beta_0$ among smooth metrics, a number $\varepsilon>0$ and symmetric trilinear forms $\calW^\beta_{T,\omega}$ on $L^2(S,dA_\beta)$ for $\beta\in\calU$.

  The kernels of these forms satisfy \cref{eq:wave-kernel} and \crefrange{cond:wave-support}{cond:wave-metric} following it. For every family $\beta=\beta_h\in\calU$ satisfying \cref{eq:metric-bounds} with either choice of $\sigma$, the following three estimates hold. All frequencies and norms refer to $\beta$.
  \begin{enumerate}
    \item\label{item:wave-exclusions} \emph{Frequency exclusions.} For every $L>0$ we have $\abs{\calS(\beta)}\le C_{M,L}h^L$. Let $1\le k\le7$, $w\in L^\infty(S)$ and $v_1,\dots,v_{k-1}\in L^2(S,dA)$. Suppose that $v_1$, when present, has frequencies at most $1.07$ and that $v_j$ has frequencies at most $\varepsilon$ for $2\le j<k$. Then for every $L>0$,
      \begin{equation*}
        \abs{\calS^{[k]}(w,v_1,\dots,v_{k-1})}
        \le C_{M,L}h^L\norm{w}_\infty\prod_{j=1}^{k-1}\norm{v_j}_2.
      \end{equation*}
      There is no frequency restriction on $w$. For $k=1$ only $w$ occurs.
    \item\label{item:wave-quadratic} \emph{Quadratic coefficient.} For all $v_1,v_2\in L^2(S,dA)$,
      \begin{equation*}
        \abs{\calS^{[2]}(v_1,v_2)}
        \le C h^{-1/2}\norm{v_1}_2\norm{v_2}_2.
      \end{equation*}
    \item\label{item:wave-cubic} \emph{Cubic coefficient.} If $v_1,v_2,v_3\in L^2(S,dA)$ have frequencies at most $1.02$, then for every $L>0$,
      \begin{equation*}
        \abs{\calS^{[3]}(v_1,v_2,v_3)
        -\calW^\beta_{T,\omega}(v_1,v_2,v_3)}
        \le C_{M,L}h^L\prod_{j=1}^3\norm{v_j}_2.
      \end{equation*}
      If in addition one argument has frequencies at most $\varepsilon$, each of the two terms satisfies this bound separately.
  \end{enumerate}

  The choices of $T_0,\calU,\varepsilon$ and the wave forms are independent of $M$. In \cref{item:wave-quadratic} the constant $C$ is independent of $M$ for $h$ sufficiently small at each fixed $M$. In \cref{item:wave-exclusions,item:wave-cubic} the rapid errors have the meaning of \cref{sec:background-metrics}. The uniform derivative bounds in \cref{cond:wave-metric} following \cref{eq:wave-kernel} concern smoothly converging metrics.
\end{proposition}

The proof is given in \cref{sec:proof-wave}. We begin by expressing the Taylor coefficients as integrals over closed paths. The phase of these integrals determines which paths can contribute. In \cref{sec:stationary,sec:wave-localization}, we describe these paths and use the description to discard some of the integrals and to restrict the others to paths on which every edge has positive length. In \cref{sec:fixed-vertices}, we evaluate the remaining integrals at fixed vertices.

\subsection{Restricting the internal frequencies}\label{sec:internal-frequencies}

Fix the reference surface $(S,\beta_0)$ of \cref{prop:wave-measurement}. We first choose the time bound $T_0$. Let $r_-,r_+$ be the endpoints of $\calR$, and fix a smooth cutoff $0\le\Xi\le1$ such that
\begin{equation*}
  \Xi(p^2)=1\quad(0\le p\le5),\qquad
  \Xi(p^2)=0\quad(p\ge6).
\end{equation*}
Choose a preliminary $C^2$ neighborhood of $\beta_0$ with uniform ellipticity and a common normal radius. We may choose $\rho>0$ so small that balls of radius $2\rho$ are convex normal neighborhoods for all these metrics. Indeed, the argument in \cref{step:kernel-geometric} of the proof of \cref{prop:kernel-expansion} gives uniform control of the exponential map and its first derivatives. By the first variation formula, the gradient of $d(x,y)^2/2$ in $x$ is $-\exp_x^{-1}y$. Thus, if the neighborhood of $\beta_0$ is small enough, the Hessian of this function is positive definite on sufficiently small balls, uniformly in the metric. For small $\rho$, the minimizing segment between two points of a ball of radius $2\rho$ lies in a larger normal ball with the same center, where this bound for the Hessian holds. Since the squared distance to the center is convex along the segment, the segment stays inside the ball of radius $2\rho$.

In \cref{eq:kernel-expansion}, take $\psi=1$ for $d\le\rho$, with support in $d<2\rho$. Let $t_0$ be the common time in \cref{item:kernel-propagator} of \cref{prop:kernel-expansion} for this cutoff and $\Xi$, and choose $T_0$ so that
\begin{equation*}
  2T_0<\rho,\qquad T_0/r_-<t_0.
\end{equation*}
This choice depends only on $\beta_0$. Fix a wave test with $0<T<T_0$ and a nonnegative function $\chi_T\in \Cc[\big]{\ointerval{T/2}{2T}}$ that equals one near $T$. The metric neighborhood is decreased further for this test in \cref{sec:wave-localization}.

In a cyclic product in \cref{eq:taylor-coefficient}, we call the numbers $\sqrt{\mu_{i_j}}$ the \emph{internal frequencies}. They belong to the eigenfunctions occurring in the trace, whereas the frequency restrictions in \cref{prop:wave-measurement} concern the functions multiplying these eigenfunctions. \Cref{prop:frequency-localization} limits how much a multiplication can change the internal frequency.

Restricting the internal frequencies to a bounded interval allows us to use the short-time propagators of \cref{prop:kernel-expansion}. By \cref{item:smooth-sum} of \cref{prop:smooth-filters}, it also limits the number of eigenfunctions in the sum to $O_M(h^{-2})$. We estimate the error caused by this restriction separately for the different frequency assumptions in \cref{prop:wave-measurement}.

For $1\le k\le7$, let $\calS_\Xi^{[k]}$ be the polarized coefficient obtained by inserting the factors $\Xi(\mu_{i_1}),\dots,\Xi(\mu_{i_k})$, which we call the \emph{internal cutoffs}, in the sum in \cref{eq:taylor-coefficient} for $F=F_h$. The resulting sum is finite. For the integral representation, we use the kernels $K_t(x,y)$ of $\Xi(P)e^{-itP/h}$ with respect to $dA$. Given $t_1,\dots,t_k\ge0$, put $t=\sum_j t_j$, and let $\calJ_k(t_1,\dots,t_k;u_1,\dots,u_k)$ be the average over the $k!$ permutations of the arguments $u_1,\dots,u_k$ of
\begin{equation}\label{eq:propagator-cycle}
  \int_{S^k}\prod_{j=1}^k
  K_{t_j}(x_j,x_{j-1})u_j(x_j)\,dA(x_j),\qquad x_0=x_k.
\end{equation}

\begin{lemma}\label{prop:wave-coefficients}
  Fix $T,\omega,\Xi,\chi_T$ as above. Let $\beta=\beta_h$ belong to the preliminary neighborhood of $\beta_0$ and satisfy \cref{eq:metric-bounds} with either choice of $\sigma$. Let $1\le k\le7$ and $u_1,\dots,u_k\in L^2(S,dA)$. The following statements hold for every $L>0$.
  \begin{enumerate}
    \item\label{item:wave-integral} Up to an error bounded by $C_{M,L}h^L\prod_j\norm{u_j}_2$, the coefficient $\calS_\Xi^{[k]}(u_1,\dots,u_k)$ is the integral of $\calJ_k$ over $r\in\calR$ and $t_j\ge0$ against
      \begin{equation}\label{eq:wave-coefficient-integral}
        \begin{split}
          &\frac{2(-1)^k(-i)^{k-1}}{k} h^{3/2-k}
          e^{i(tr^2-rT)/h}\chi_T(2rt)\\
          &\qquad\qquad{}\times r^{2k}\bigl(-iT\omega(r)+h\omega'(r)\bigr)\,
          dr\,dt_1\cdots dt_k.
        \end{split}
      \end{equation}
    \item\label{item:wave-cutoff-exclusions} Suppose $u_1=w\in L^\infty(S)$ and $u_{j+1}=v_j$ for $1\le j<k$. If $v_1$, when present, has frequencies at most $1.07$ and the remaining $v_j$ have frequencies at most $1/10$, then
      \begin{equation*}
        \abs{(\calS^{[k]}-\calS_\Xi^{[k]})(w,v_1,\dots,v_{k-1})}
        \le C_{M,L}h^L\norm{w}_\infty\prod_{j=1}^{k-1}\norm{v_j}_2.
      \end{equation*}
    \item\label{item:wave-cutoff-cubic} If $k=3$ and all three arguments have frequencies at most $1.02$, then
      \begin{equation*}
        \abs{(\calS^{[3]}-\calS_\Xi^{[3]})(u_1,u_2,u_3)}
        \le C_{M,L}h^L\prod_{j=1}^3\norm{u_j}_2.
      \end{equation*}
    \item\label{item:wave-background} For the background trace we have
      \begin{equation*}
        \calS(\beta)=
        4 h^{3/2}\int_{\calR}\int_0^\infty
        e^{i(tr^2-rT)/h}\chi_T(2rt)\,r\omega(r)
        \int_S K_t(x,x)\,dA(x)\,dt\,dr+O_M(h^L).
      \end{equation*}
  \end{enumerate}
\end{lemma}

For the quadratic coefficient with two unrestricted arguments, we estimate the difference $\calS^{[2]}-\calS_\Xi^{[2]}$ separately in \cref{sec:proof-wave}.

\begin{proof}[Proof of \cref{prop:wave-coefficients}]
  We first show that the cutoff changes the coefficients in \cref{item:wave-cutoff-exclusions,item:wave-cutoff-cubic} only by rapid errors. Put $G_k(\mu)=\mu^k F'_h(\mu)$. The divided difference of $G_k$ vanishes unless at least one node has frequency in $\calR$. For distinct nodes this follows by induction from the recursion in \cref{step:trace-finite} of the proof of \cref{prop:taylor-coefficients}. It follows at repeated nodes by continuity since $G_k$ vanishes near every node whose frequency lies outside $\calR$. In particular, for $k=1$ the cutoff in \cref{item:wave-cutoff-exclusions} makes no change to the coefficient.

  For $k\ge2$ regard the nodes as arranged in a cycle, in which consecutive nodes are linked by the multiplications in \cref{eq:taylor-coefficient}. Start at a node whose frequency lies in $\calR$ and is therefore less than one. Delete the link corresponding to multiplication by $w$ in \cref{item:wave-cutoff-exclusions}, or any one link in \cref{item:wave-cutoff-cubic}. Every other node is still reachable along the remaining path. The sum of the frequency bounds of the remaining factors is at most $1.07+5/10$ in \cref{item:wave-cutoff-exclusions} and $2\cdot1.02$ in \cref{item:wave-cutoff-cubic}. In either case the sum plus the starting frequency is less than four.

  Divide $\interval{0}{6}$ into intervals of width at most $1/20$, splitting at $1$ and $5$, and add the interval $\ointerval{6}{\infty}$. Assign each endpoint to just one interval and insert the corresponding spectral projections at the nodes. If the cutoff changes a term, a path from the starting node must reach a frequency above $5$. We show that at least one multiplication along this path changes the frequency by more than the frequency bound of the multiplying factor, with a fixed margin.

  Indeed, follow the path until it first reaches a frequency above $5$. At a step from an interval $I$ to $I'$, write $A$ for the frequency bound of the factor. If at every step we had
  \begin{equation*}
    \inf I'<\sup I+A+1/20,
  \end{equation*}
  then at each step between bounded intervals the frequency could increase by at most $A+3/20$, including the widths of both intervals. There are at most six steps and $6\cdot3/20<1$. Together with the preceding bound of four this gives a final frequency less than five. If the last interval is unbounded, the same argument bounds its lower endpoint by five, also a contradiction.

  Thus at some step $\inf I'\ge\sup I+A+1/20$. By \cref{item:localization-products} of \cref{prop:frequency-localization}, multiplication by the factor between these two projections has $L^2$ operator norm bounded by $C_{M,L}h^L$ times the $L^2$ norm of the factor for every $L>0$. For a step in the reverse direction use the adjoint, since conjugation preserves the frequency bounds.

  For each tuple of intervals that can contribute to the difference, apply \cref{eq:cyclic-heat-trace} both with and without the factors $\Xi(P)$. Since the projections commute with the heat operators and are idempotent, we may place them on both sides of each multiplication operator. The heat factor with $s_j\ge1/k$ has trace norm $O(h^{-2})$ and the others have operator norm at most one. For each remaining restricted multiplication use \cref{item:smooth-sum} of \cref{prop:smooth-filters}, and for $w$ use $\norm{w}_\infty$. The Fourier weight in \cref{item:trace-cyclic} of \cref{prop:taylor-coefficients} costs at most a fixed power of $h^{-1}$ by \cref{eq:wave-measurement}. This proves the claimed error, since there are finitely many interval choices. The argument applies first to finite spectral sums and passes to the limit by \cref{prop:taylor-coefficients}, including for the unbounded interval.

  \emph{The time variables (\cref{item:wave-integral,item:wave-background}).} The prescribed time $T$ occurs in the phase of $F_h$. To use the propagators of \cref{prop:kernel-expansion} we introduce a second time $t$, dual to the energy. On the remaining bounded range Fourier inversion gives
  \begin{equation*}
    G_k(\lambda)=\frac{1}{2\pi h}\int_{\R}
    \int_0^\infty e^{it(r^2-\lambda)/h}
    G_k(r^2)\,2r\,dr\,dt.
  \end{equation*}
  Since
  \begin{equation*}
    G_k(r^2)=\tfrac{1}{2} h^{-1/2}r^{2k-1}
    \bigl(-iT\omega(r)+h\omega'(r)\bigr)e^{-irT/h},
  \end{equation*}
  we may insert $\chi_T(2rt)$ with a rapid error in any fixed number of $\lambda$ derivatives. Indeed, the phase depending on $r$ is $tr^2-rT$ before division by $h$. On the support of $1-\chi_T(2rt)$ with $r\in\calR$, $\abs{2rt-T}\ge c_T(1+\abs{t})$. Successive integrations by parts in $r$ absorb all powers of $t/h$ from these derivatives and give integrable decay in $t$. By \cref{eq:divided-difference}, the divided differences have the same error bound.

  Summation over the remaining nodes costs only a fixed power of $h^{-1}$ by \cref{item:smooth-sum} of \cref{prop:smooth-filters}. For each $L^2$ argument use $\abs{(u_l)_{ij}}\le C_M h^{-1}\norm{u_l}_2$ on this range, by the same lemma.

  On the support of $\chi_T(2rt)$ we have $t>0$. Put $t_j=s_jt$ in \cref{eq:divided-difference}, so that
  \begin{equation*}
    t=\sum_{j=1}^k t_j,\qquad t^{k-1}dt\,ds=dt_1\cdots dt_k.
  \end{equation*}

  Expanding the trace in the eigenbasis and then averaging over the orderings gives the spatial integral~\labelcref{eq:propagator-cycle} with the indicated symmetrization. Indeed, the kernels $K_{t_j}$ are symmetric in their spatial arguments, as one sees in a real eigenbasis, and the time variables may be cyclically relabeled. The factor $(-it/h)^{k-1}$ from \cref{eq:divided-difference} cancels the Jacobian factor $t^{1-k}$ up to $(-i/h)^{k-1}$. Combining the scalar factors gives
  \begin{equation*}
    \frac{(-1)^k}{k}\,4\pi h^2
    \left(\frac{-i}{h}\right)^{k-1}
    \frac{2r}{2\pi h}\,\frac{r^{2k-1}}{2\sqrt{h}}
    =\frac{2(-1)^k(-i)^{k-1}}{k} h^{3/2-k} r^{2k}.
  \end{equation*}
  This proves \cref{eq:wave-coefficient-integral} and \cref{item:wave-integral}.

  For \cref{item:wave-background} the internal cutoff makes no change since $\Xi=1$ on the support of $F_h$. Apply the same Fourier inversion directly to $F_h$ and take the trace. The factors $4\pi h^2$, $2r/(2\pi h)$ and $h^{1/2}$ give $4 h^{3/2}r$. This proves \cref{item:wave-background} and completes the proof of \cref{prop:wave-coefficients}.
\end{proof}

In both integral representations, we have $t<T/r_-<t_0$ on the support of the integrand. Thus, \cref{item:kernel-propagator} of \cref{prop:kernel-expansion} applies to each of the propagators.

\subsection{Stationary configurations}\label{sec:stationary}

We now describe the stationary points of the full phase in \cref{item:wave-integral,item:wave-background} of \cref{prop:wave-coefficients}, which includes the phases of the propagators. We keep $r$ fixed, since the final integral in $r$ is the one in \cref{eq:wave-kernel}. The variables $t_j$ divide the time $t$ among the edges of a closed path, and an edge of positive time $t_j$ has length $2rt_j$ at a stationary point. We must also consider the faces $t_j=0$, where consecutive vertices can coincide.

We use \cref{eq:kernel-expansion} for each propagator. For each argument with a frequency restriction, we use \cref{item:localization-fourier} of \cref{prop:frequency-localization} to write the argument locally as a superposition of plane waves, which enlarges the frequency range by an arbitrarily small fixed amount. In the phase calculation, we can then vary the corresponding vertex, including the phase of its plane wave. At an unrestricted argument, we keep the vertex fixed, so that this argument is never differentiated.

Let $J$ be the set of vertices that we vary, and let $\theta_j$ be the momentum of the plane wave at the vertex $j\in J$. The three choices of $J$ in \cref{prop:stationary-paths} correspond to the three estimates in \cref{prop:wave-measurement}: one vertex is fixed for the frequency exclusions, both vertices are fixed for the quadratic bound, and no vertex is fixed for the cubic comparison.

In the frame of \cref{eq:kernel-expansion}, put $Z_j=\exp_{x_{j-1}}^{-1}x_j$. Including the plane waves, the phase before division by $h$ is
\begin{equation*}
  \Phi=-rT+\sum_{j=1}^k
  \bigl(Z_j\cdot\xi_j+t_j(r^2-\pointnorm{\xi_j}^2)\bigr)
  +\sum_{j\in J} x_j\cdot\theta_j.
\end{equation*}
Here the product $x_j\cdot\theta_j$ is taken in the local coordinates at the vertex. For the background trace, we use a single edge with coincident endpoints and $J=\emptyset$.

We call a configuration of the variables $x_j,\xi_j,t_j$ \emph{stationary} if the following derivatives of $\Phi$ vanish: those in $\xi_j$ for all $j$, those in $x_j$ for $j\in J$, and those in $t_j$ for each $j$ with $t_j>0$. At $t_j=0$, integration by parts in $t_j$ would give a boundary term, and we therefore impose no condition on this derivative. The momentum and time equations are
\begin{equation*}
  Z_j=2t_j\xi_j\quad\text{for all }j,\qquad
  \pointnorm{\xi_j}=r\quad\text{if }t_j>0.
\end{equation*}

\begin{lemma}\label{prop:stationary-paths}
  Fix $T,\rho$ as in \cref{sec:internal-frequencies} and use the phase $\Phi$ and the notion of stationarity just defined, with $r\in\overline{\calR}$, $T/2\le2rt\le2T$ and all edges in the support of the distance cutoff. Let $\beta$ be any metric in the preliminary neighborhood of $\beta_0$.
  \begin{enumerate}
    \item\label{item:stationary-none} There is no stationary configuration for the background trace. For $1\le k\le7$, keep one vertex fixed and vary all the others. If at most one varying vertex has a nonzero momentum $\theta_j$, of norm at most $1.07$, there is no stationary configuration.
    \item\label{item:stationary-segment} For $k=2$ with both vertices fixed, every stationary path traverses the same segment in opposite directions, with $t_1=t_2=d(x_1,x_2)/(2r)>0$.
    \item\label{item:stationary-triangle} For $k=3$ vary all three vertices and suppose $\pointnorm{\theta_j}_{x_j}\le1.03$ for each $j$. Every stationary path is a short nondegenerate triangle with positive times $t_j$ and
      \begin{equation*}
        \pointnorm{\theta_j}_{x_j}
        =r\pointnorm{d_{x_j}\calP_\beta}_\beta
        =2r\cos(\alpha_j/2)>0.
      \end{equation*}
  \end{enumerate}
\end{lemma}

\begin{proof}
  We first determine the change of momentum at a vertex. If $t_j>0$, the edge is a geodesic segment of length $d_j=d(x_j,x_{j-1})=2rt_j$. Its momentum at either endpoint is $r$ times the covector dual to its unit tangent, oriented from $x_{j-1}$ to $x_j$. The derivatives of $Z_j\cdot\xi_j$ at the terminal and initial points are respectively the terminal momentum and the negative of the initial momentum. Indeed, at stationarity any variation of the endpoints with $\xi_j$ held fixed gives
  \begin{equation*}
    \xi_j\cdot\delta Z_j
    =\frac{1}{4t_j}\,\delta(d_j^2)=r\,\delta d_j,
  \end{equation*}
  and the claim follows by first variation of length.

  If $t_j=0$, then $x_{j-1}=x_j$. The two endpoint derivatives are opposite since the differential of $\exp_y^{-1}x$ on the diagonal is the identity in $x$ and its negative in $y$. Their common norm need not be $r$.

  We eliminate the unknown momenta on the edges of time zero. Take a maximal chain of consecutive vertices joined by edges of time zero, allowing a single vertex. If all the vertices of the chain belong to $J$, add their position equations. The contributions from the intervening edges cancel at the common point. Thus
  \begin{equation*}
    p_{\mathrm{out}}-p_{\mathrm{in}}
    =\sum_{j\text{ in the chain}}\theta_j,
  \end{equation*}
  where the two momenta refer to the outgoing and incoming edges of positive time. The $\theta_j$ are read as covectors at the common point. At a chain containing a fixed vertex we use no such relation.

  \emph{The possible paths.} The edges of positive time form a closed broken geodesic of length $2rt\in\interval{T/2}{2T}$. This length is less than $\rho$, so the entire path lies in a convex normal ball about any one of its vertices. In particular, whenever successive edges have matching momenta, their concatenation is the unique minimizing segment between its endpoints.
  \begin{enumerate}
    \item In \cref{item:stationary-none} the path can change direction only at the chain containing the fixed vertex and possibly at the chain containing a vertex with nonzero $\theta_j$. With at most one such chain we obtain a geodesic of positive length returning to its starting point, which is impossible. This also excludes the background trace and the first variation. With two such chains the two segments between them must retrace one another. The nonzero $\theta_j$ must then have norm $2r$. But
      \begin{equation*}
        2r\ge 2r_-=2/\sqrt{3}-.005>1.14>1.07.
      \end{equation*}
      This excludes the second possibility as well.
    \item For \cref{item:stationary-segment} the two edges must both have positive time, since otherwise the edge of positive length would have coincident endpoints. They trace the same segment in opposite directions. Thus $2d(x_1,x_2)=2rt$ and $t_1=t_2=d(x_1,x_2)/(2r)$.
    \item In \cref{item:stationary-triangle} we have allowed $1.03$ in place of $1.02$ to accommodate the enlargement in \cref{prop:frequency-localization}. If two of the $t_j$ vanish, the remaining segment has coincident endpoints, which is impossible. If just one vanishes, the other two segments retrace one another. At the vertex outside the collapsed edge the change of momentum then has length $2r>1.03$. Thus all times are positive and the vertices are distinct.

      Let $\alpha_j$ be the angle between the two sides directed away from $x_j$. The momentum equation gives
      \begin{equation*}
        \pointnorm{\theta_j}_{x_j}
        =r\pointnorm{d_{x_j}\calP_\beta}_\beta
        =2r\cos(\alpha_j/2).
      \end{equation*}
      An angle zero would give a reversal. At an angle $\pi$ the two adjacent sides would concatenate to the minimizing segment between the other vertices, forcing a reversal there. Both are impossible. Hence the triangle is nondegenerate and all three partial differentials of its perimeter are nonzero.
  \end{enumerate}

  This proves \cref{prop:stationary-paths}.
\end{proof}

\subsection{Localization of the wave coefficients}\label{sec:wave-localization}

We use \cref{prop:stationary-paths} to discard the integrals with no stationary configurations and to localize the others away from the faces $t_j=0$. In the latter integrals, we insert two cutoffs: the first restricts the positions of the vertices, and the second keeps every $t_j$ bounded away from zero.

There is a difference between the quadratic and cubic cases. In the quadratic case, both vertices are fixed, and we obtain a pointwise kernel estimate for the discarded part of the integral with the internal cutoffs. In the cubic case, we must vary all three vertices to rule out a collapsed edge. We therefore obtain an estimate only after applying the kernel to functions with the prescribed frequency restrictions.

For $k=2,3$, put $d_j=d(x_j,x_{j-1})$, with $x_0=x_k$. Given a spatial cutoff $\zeta_k(\mathbf{x})$ and a time cutoff $\nu\in \Cc[\big]{\ointerval{0}{\infty}}$, let
\begin{equation*}
  \calK_{k,h}(r,\mathbf{x})
  =\zeta_k(\mathbf{x})
  \int_{\rinterval{0}{\infty}^k} a_{k,h}(r,t)
  \prod_{j=1}^k\bigl(\nu(t_j)K_{t_j}(x_j,x_{j-1})\bigr)
  \,dt_1\cdots dt_k,
\end{equation*}
where $t=\sum_jt_j$ and $a_{k,h}(r,t)$ is the density in \cref{eq:wave-coefficient-integral} with respect to $dr\,dt_1\cdots dt_k$, including the exponential. Thus, $\calK_{k,h}$ is the kernel for one ordering of the arguments, before integration in $r$. Let $\calB_{k,h}$ be the symmetric form obtained by integrating this kernel in $r$ and averaging over the orderings as in \cref{eq:propagator-cycle}.

\begin{lemma}\label{prop:wave-localization}
  Fix $(S,\beta_0)$, $T,\omega$ and the cutoffs of \cref{sec:internal-frequencies}. There are a $C^2$ neighborhood $\calU$ of $\beta_0$, a number $0<\varepsilon\le1/10$, smooth symmetric cutoffs $\zeta_k$ on $S^k$ for $k=2,3$ and a time cutoff $\nu$ as above with the following properties.
  \begin{enumerate}
    \item\label{item:cutoffs-support} The functions $\zeta_2,\zeta_3,\nu$ take values in $\interval{0}{1}$. For all $\beta\in\calU$, on $\supp\zeta_k$ we have $0<d_j<\rho$ with uniform margins. The function $\nu$ equals one near every $d_j/(2r)$ there for $r\in\overline{\calR}$. The support of $\zeta_3$ consists of short nondegenerate triangles with all three partial differentials of the perimeter bounded away from zero uniformly in $\beta$. Moreover, $\zeta_3$ equals one near each triangle of perimeter $T$ satisfying \cref{eq:perimeter-gradient} for some $r\in\calR$.
    \item\label{item:cutoffs-exclusions} For every family $\beta=\beta_h\in\calU$ satisfying \cref{eq:metric-bounds}, the background trace $\calS(\beta)$ is rapid. Let $1\le k\le7$ and take $w,v_1,\dots,v_{k-1}$ as in \cref{item:wave-cutoff-exclusions} of \cref{prop:wave-coefficients} with $1/10$ replaced by $\varepsilon$. For each $L>0$ we have
      \begin{equation*}
        \abs{\calS^{[k]}(w,v_1,\dots,v_{k-1})}
        \le C_{M,L}h^L\norm{w}_\infty\prod_{j=1}^{k-1}\norm{v_j}_2.
      \end{equation*}
    \item\label{item:cutoffs-quadratic} For the same families, all $u_1,u_2\in L^2(S,dA)$ and every $L>0$,
      \begin{equation*}
        \abs{(\calS_\Xi^{[2]}-\calB_{2,h})(u_1,u_2)}
        \le C_{M,L}h^L\norm{u_1}_2\norm{u_2}_2.
      \end{equation*}
    \item\label{item:cutoffs-cubic} For the same families, all $u_1,u_2,u_3$ with frequencies at most $1.02$ and every $L>0$,
      \begin{equation*}
        \abs{(\calS^{[3]}-\calB_{3,h})(u_1,u_2,u_3)}
        \le C_{M,L}h^L\prod_{j=1}^3\norm{u_j}_2.
      \end{equation*}
  \end{enumerate}
\end{lemma}

\begin{proof}
  We work with the integrals in \cref{item:wave-integral,item:wave-background} of \cref{prop:wave-coefficients}. We will first choose the cutoffs, then estimate the discarded terms by integration by parts. The choice must work for all metrics sufficiently close to $\beta_0$ in $C^2$, including when some of the positive times approach zero.

  \emph{Uniform choices of cutoffs.} We apply \cref{prop:stationary-paths} first at $\beta_0$. Use $r\in\overline{\calR}$, $T/2\le2rt\le2T$, $\pointnorm{\xi_j}\le6$ and the closed supports of the distance cutoffs in \cref{eq:kernel-expansion}. Together with the bounds on the $\theta_j$ in \cref{prop:stationary-paths}, these restrictions put all the variables in compact sets. Stationarity is a closed condition. Indeed, a time which is positive in the limit is eventually positive. At a time which vanishes in the limit only the momentum and position equations need to pass to the limit, and these are continuous down to time zero.

  Consequently, in the case of one fixed vertex there is still no stationary configuration if the zero momenta in \cref{item:stationary-none} of \cref{prop:stationary-paths} are replaced by momenta of sufficiently small norm and the upper bound $1.07$ is slightly increased. Otherwise a sequence with bounds tending to the original ones would give an excluded configuration. Choose $0<\varepsilon\le1/10$ and the enlargements of the frequency sets in \cref{prop:frequency-localization} small enough for these conclusions, simultaneously for $k\le7$ and all orderings.

  For $k=2$ choose a smooth symmetric cutoff $0\le\zeta_2\le1$ on $S\times S$ equal to one near all the stationary pairs and supported where the distance is positive and less than $\rho$. For $k=3$ choose a smooth symmetric cutoff $0\le\zeta_3\le1$ on $S^3$ equal to one near all the stationary triples of \cref{item:stationary-triangle} of \cref{prop:stationary-paths}. We can take its support to be a compact subset of the set of short nondegenerate triangles with sides less than $\rho$, with all three partial differentials of the perimeter bounded away from zero. Indeed, projection of the compact set of stationary configurations onto the vertex variables gives a compact set. We include all orderings when choosing the cutoffs.

  To check the last assertion of \cref{item:cutoffs-support}, we show that the triangles required in \cref{cond:wave-phase} following \cref{eq:wave-kernel} occur among these stationary triples. In fact, for any triangle of perimeter $T$ satisfying \cref{eq:perimeter-gradient}, take
  \begin{equation*}
    t_j=d_j/(2r),\qquad \xi_j=Z_j/(2t_j),\qquad
    \theta_j=-r\,d_{x_j}\calP_{\beta_0}.
  \end{equation*}
  This gives a stationary configuration with $\pointnorm{\theta_j}_{x_j}<1.005$. Here we have used the whole of $\overline{\calR}$ in choosing $\zeta_3$, including points outside the support of $\omega$.

  All these conclusions persist in a sufficiently small $C^2$ neighborhood $\calU$ of $\beta_0$, with the same cutoffs. Indeed, the exponential maps and their inverses on the chosen sets vary continuously in $C^1$ by the geodesic equation. If, for instance, stationary triples lay outside the open set where $\zeta_3$ is identically one for metrics tending to $\beta_0$, a subsequence would converge to such a triple at $\beta_0$, contradicting the choice of $\zeta_3$. The same compactness argument applies to the other requirements. In the cubic case we enlarge the frequency bounds in \cref{prop:frequency-localization} by less than $0.01$, so the momenta still have norms at most $1.03$.

  On both spatial supports the distances $d_j$ are now uniformly bounded below. Choose $0\le\nu\le1$ smooth and compactly supported in $\ointerval{0}{\infty}$, equal to one on a neighborhood of all the values $d_j/(2r)$ there. This proves \cref{item:cutoffs-support}.

  \emph{The regions to be discarded.} For \cref{item:cutoffs-exclusions} there are no stationary configurations anywhere on the support of the integrals. For \cref{item:cutoffs-quadratic,item:cutoffs-cubic}, every stationary configuration satisfies $t_j=d_j/(2r)$ for all $j$. Our cutoffs therefore give
  \begin{equation*}
    \zeta_k(\mathbf{x})\prod_j\nu(t_j)=1
  \end{equation*}
  on a neighborhood of the stationary set. In these two cases we discard the integral with the complementary factor $1-\zeta_k\prod_j\nu(t_j)$.

  \emph{Integration by parts.} Use a finite partition of unity in the vertex coordinates. At the vertices in $J$ apply \cref{item:localization-fourier} of \cref{prop:frequency-localization} with a further cutoff equal to one on each relevant support. For a restricted input $v$, the $L^1$ norm of its plane wave coefficients is at most $C_M h^{-1}\norm{v}_2$. The errors in this representation and in replacing the propagators by \cref{eq:kernel-expansion} are rapid by \cref{prop:frequency-localization} and \cref{prop:kernel-expansion}. Indeed, all remaining factors cost at most fixed powers of $h^{-1}$, using \cref{item:smooth-sum} of \cref{prop:smooth-filters} for the restricted inputs and estimating any arguments at the remaining vertices in $L^1$.

  At each point of the region to be discarded, one of the derivatives of $\Phi$ in the definition of stationarity in \cref{sec:stationary} is nonzero. We may choose a neighborhood on which this derivative is bounded away from zero. When we use $\partial_{t_j}\Phi$ we have $t_j>0$ at the point, so we may also require $t_j$ to be bounded away from zero on the neighborhood. Choose a finite cover with these properties at $\beta_0$. By the same compactness argument, it works throughout $\calU$ after decreasing the neighborhood. In particular, we may use a fixed smooth partition of unity. In each piece use the corresponding variable $y$ and the identity
  \begin{equation*}
    e^{i\Phi/h}=\frac{h}{i\partial_y\Phi}
    \partial_y e^{i\Phi/h}.
  \end{equation*}
  This never differentiates an unrestricted argument or produces a boundary term at time zero.

  By \cref{item:kernel-coordinates,item:kernel-amplitude} of \cref{prop:kernel-expansion}, derivatives of order $a$ of $(\partial_y\Phi)^{-1}$ cost $O_M(h^{-\sigma a})$. Apart from the common normalization, the amplitude of index $l$ with $a$ derivatives is $O_M(h^{(1-2\sigma)l-\sigma a})$. The area densities obey the same derivative bounds with $l=0$ by \cref{eq:metric-bounds}. Thus each integration gains $h^{1-\sigma}$. Taking sufficiently many powers of this gain absorbs the normalizations and the norms of the plane wave coefficients. This gives the rapid bounds for the background trace and the coefficients $\calS_\Xi^{[k]}$ in the case of one unrestricted vertex. Since $\varepsilon\le1/10$, \cref{item:wave-cutoff-exclusions} of \cref{prop:wave-coefficients} allows us to remove the internal cutoffs. This proves \cref{item:cutoffs-exclusions} of the present lemma.

  For $k=2$ the integral we discarded is rapid pointwise in the two fixed positions. Integration against the inputs costs at most $C\norm{u_1}_2\norm{u_2}_2$ by Cauchy--Schwarz. This proves \cref{item:cutoffs-quadratic} for the coefficient with the internal cutoffs still in place.

  For $k=3$ superposition of the plane waves gives the bound for arguments with frequencies at most $1.02$. \Cref{item:wave-cutoff-cubic} of \cref{prop:wave-coefficients} now allows us to remove the internal cutoffs. This proves \cref{item:cutoffs-cubic} and completes the proof of \cref{prop:wave-localization}.
\end{proof}

\subsection{Evaluation at fixed vertices}\label{sec:fixed-vertices}

In \cref{sec:wave-localization}, we varied the vertices carrying plane waves to estimate the discarded integrals. In the remaining integral, all the times are bounded away from zero. We now hold the vertices fixed, also in the cubic case, and integrate in the momentum and time of each edge. Each edge contributes a factor of order $h^{-1/2}$ with phase $rd_j/h$, and the wave test contributes the remaining phase $-rT/h$.

We also need to differentiate the amplitude left after factoring out this phase. For the quadratic bound, we differentiate in $r$ to exploit the cancellation away from $2d_1=T$. For the cubic comparison on smoothly converging metrics, we need the derivative bounds in \cref{cond:wave-metric} following \cref{eq:wave-kernel}.

\begin{lemma}\label{prop:positive-times}
  Use the cutoffs of \cref{prop:wave-localization} and the kernels $\calK_{k,h}$ defined in \cref{sec:wave-localization}. Let $\beta=\beta_h\in\calU$ satisfy \cref{eq:metric-bounds}. Let $k=2,3$ and put $D=\sum_{j=1}^k d_j$. Write
  \begin{equation*}
    \calK_{k,h}(r,\mathbf{x})
    =h^{3(1-k)/2} e^{ir(D-T)/h} A_{k,h}(r,\mathbf{x})
  \end{equation*}
  on the support of $\zeta_k$ and extend $A_{k,h}$ by zero. Define
  \begin{align*}
    A_{k,0}(r,\mathbf{x})
    &=\frac{2(-1)^k(-i)^{k-1}}{k}
    (-iT)\omega(r)r^{2k}\zeta_k(\mathbf{x})\chi_T(D)\\
    &\qquad{}\times\prod_{j=1}^k
    \frac{c\,U_0(x_j,x_{j-1})}{\sqrt{r d_j}},
    \qquad c=\frac{e^{-i\pi/4}}{2\sqrt{2\pi}},
  \end{align*}
  with the same convention. Here $A_{k,0}$ is evaluated at the metric $\beta_h$.
  \begin{enumerate}
    \item\label{item:positive-times-leading} We have $A_{k,h}-A_{k,0}=O_M(h^{1-2\sigma})$ uniformly in $r,\mathbf{x}$ and after any fixed number of $r$ derivatives.
    \item\label{item:positive-times-smooth} With $\sigma=0$ the difference is $O(h)$ also after any fixed number of derivatives in both $r$ and $\mathbf{x}$, with constants depending on finitely many of the uniform metric bounds.
  \end{enumerate}
\end{lemma}

\begin{proof}
  We first replace the propagators by their expansions~\labelcref{eq:kernel-expansion}. We then make the phase quadratic by changes of variables on the individual edges. Once we factor out $e^{ir(D-T)/h}$, the new phase is independent of $r,\mathbf{x}$.

  \emph{Replacement of the propagators.} Fix the number of derivatives in the conclusion. In the original variables $r,\mathbf{x},t_1,\dots,t_k$ the times are independent of $r,\mathbf{x}$. Thus in using \cref{item:kernel-remainder} of \cref{prop:kernel-expansion} we need only spatial derivatives of the kernel remainder. Differentiating the exponential in \cref{eq:wave-coefficient-integral} and the phase factored out in the definition of $A_{k,h}$ costs at most one power of $h^{-1}$ per derivative. The remaining factors cost at most fixed powers of $h^{-1}$ by \cref{eq:kernel-expansion} and \cref{item:kernel-amplitude} of \cref{prop:kernel-expansion}. Choosing the truncation order sufficiently large makes the error in $A_{k,h}$, with the prescribed derivatives, smaller than any prescribed power of $h$.

  \emph{Reduction to quadratic phases.} Since $t_j$ is bounded away from zero on the support of $\nu$, we can complete the square on each edge and obtain
  \begin{equation*}
    Z_j\cdot\xi_j-t_j\pointnorm{\xi_j}^2
    =\frac{d_j^2}{4t_j}
    -t_j\pointnorm*{\xi_j-\frac{Z_j}{2t_j}}^2.
  \end{equation*}
  The remaining phase for this segment, its stationary time and the second derivative there are
  \begin{equation*}
    f_j(t_j)=t_j r^2+\frac{d_j^2}{4t_j},\qquad
    t_j^*=\frac{d_j}{2r},\qquad f_j''(t_j^*)=\frac{4r^3}{d_j}.
  \end{equation*}
  Put
  \begin{equation*}
    \eta_j=\sqrt{t_j}\left(\xi_j-\frac{Z_j}{2t_j}\right),\qquad
    y_j=r\sqrt{t_j}-\frac{d_j}{2\sqrt{t_j}}.
  \end{equation*}
  The function $y_j$ is strictly increasing in $t_j$, and $f_j(t_j)-rd_j=y_j^2$. Thus the phase of the product in \cref{eq:wave-coefficient-integral}, before division by $h$, is
  \begin{equation*}
    r(D-T)+\sum_{j=1}^k(y_j^2-\pointnorm{\eta_j}^2).
  \end{equation*}
  The stationary point in the new variables is the origin. The changes of variables and their inverses are smooth with bounded Jacobians on the supports under consideration, since $d_j,r,t_j$ are bounded above and bounded away from zero. After removing the first term in the phase, the remaining quadratic form is independent of $r,\mathbf{x}$.

  For $a\in \Cc{\R^m}$ we have
  \begin{equation*}
    \frac{e^{\mp i\pi m/4}}{(\pi h)^{m/2}}\int e^{\pm i\pointnorm{y}^2/h}a(y)\,dy
    =(2\pi)^{-m}\int e^{\mp i h\pointnorm{\theta}^2/4}\widehat{a}(\theta)\,d\theta.
  \end{equation*}
  This follows by inserting Gaussian damping and letting the damping tend to zero. Replacing the last exponential by one gives $a(0)$ by Fourier inversion. The error is bounded by
  \begin{equation*}
    C h\int_{\R^m}\pointnorm{\theta}^2\abs{\widehat{a}(\theta)}\,d\theta,
  \end{equation*}
  hence by $Ch$ times finitely many derivative bounds on a fixed compact support. Applying the formula with the upper sign in the variables $y_j$ and with the lower sign in the variables $\eta_j$ gives the same estimate for the quadratic form above. In particular, we may estimate parameter derivatives by applying the formula to derivatives of the transformed amplitude.

  \emph{Leading term.} Take index zero in \cref{eq:kernel-expansion} on every edge and the term $-iT\omega(r)$ in \cref{eq:wave-coefficient-integral}. At the stationary point $t_j=t_j^*$ the momentum has norm $r$, so $\Xi=1$. The distance and individual time cutoffs are also one there. The change to $\eta_j$ gives $d\xi_j=(t_j^*)^{-1}d\eta_j$ at this point, and the change to $y_j$ gives $dt_j/dy_j=\sqrt{2/f_j''(t_j^*)}$. Including $(2\pi h)^{-2}$ in \cref{eq:kernel-expansion}, the two momentum variables therefore give $1/(4\pi i h t_j^*)$ and the time variable gives $e^{i\pi/4}\sqrt{2\pi h/f_j''(t_j^*)}$. Restoring the geometric factor and the phase of the edge gives
  \begin{equation}\label{eq:edge-contribution}
    h^{-1/2} e^{ir d_j/h}\,
    c\,\frac{U_0(x_j,x_{j-1})}{\sqrt{r d_j}},
    \qquad c=\frac{e^{-i\pi/4}}{2\sqrt{2\pi}}.
  \end{equation}
  The common cutoff $\chi_T(2rt)$ is evaluated at $2r\sum_jt_j^*=D$. Multiplying \cref{eq:edge-contribution} over the edges and inserting the result in \cref{eq:wave-coefficient-integral} gives $A_{k,0}$, since
  \begin{equation*}
    h^{3/2-k}(h^{-1/2})^k=h^{3(1-k)/2}.
  \end{equation*}

  \emph{Error estimates.} For index zero the quadratic integral estimate just proved gives an $O_M(h)$ error in $A_{k,h}$, also after any fixed number of $r$ derivatives. Indeed, all derivatives of the changes of variables in $r$ and in the integration variables are bounded on the fixed supports. The time cutoff $\chi_T(2rt)$ couples the different edges but is a smooth factor with the same bounds. The term in \cref{eq:wave-coefficient-integral} involving $\omega'$ has the extra factor $h$.

  For an index $l\ge1$ on any edge, \cref{item:kernel-amplitude} of \cref{prop:kernel-expansion} gives a factor $O_M(h^{(1-2\sigma)l})$ with all needed time and momentum derivatives. The same integral estimate therefore gives \cref{item:positive-times-leading}. If $\sigma=0$, this factor is $O(h^l)$, and the changes of variables and amplitudes also have bounded spatial derivatives of every prescribed order by \cref{item:kernel-coordinates} of \cref{prop:kernel-expansion} and \cref{eq:metric-bounds}. Only finitely many metric derivatives are needed at each order. This proves \cref{item:positive-times-smooth} and completes the proof of \cref{prop:positive-times}.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{prop:wave-measurement}}{the wave measurement}}\label{sec:proof-wave}

Use the time bound $T_0$ from \cref{sec:internal-frequencies} and the neighborhood $\calU$, cutoffs and $\varepsilon$ from \cref{prop:wave-localization}. \Cref{item:cutoffs-exclusions} of that lemma proves \cref{item:wave-exclusions} of the proposition. It remains to estimate the quadratic coefficient and to construct the form in \cref{item:wave-cubic}.

\emph{The quadratic coefficient (\cref{item:wave-quadratic}).} We first estimate $\calB_{2,h}$. By \cref{item:cutoffs-quadratic} of \cref{prop:wave-localization}, this accounts for the part of $\calS^{[2]}$ with the internal cutoffs, up to a rapid error. For $k=2$ we have $D=2d(x,y)$ in \cref{prop:positive-times}. Thus the kernel of $\calB_{2,h}$ is
\begin{equation*}
  h^{-3/2}\int_{\calR} e^{ir(2d(x,y)-T)/h}C_h(r,x,y)\,dr.
\end{equation*}
Here $C_h$ is the symmetrization of $A_{2,h}$. Both $C_h$ and its first two $r$ derivatives are bounded independently of $M$ for sufficiently small $h$ at each $M$. Indeed, the leading term has this bound by \cref{eq:edge-contribution} and the uniform bounds for $U_0$ on the chosen neighborhood. By \cref{item:positive-times-leading} of \cref{prop:positive-times}, the error is $O_M(h^{1-2\sigma})$ with $1-2\sigma>0$. Two integrations by parts in $r$, together with the direct estimate, bound the absolute value of this kernel by
\begin{equation*}
  C h^{-3/2}(1+\abs{2d(x,y)-T}/h)^{-2}.
\end{equation*}
On the support of the spatial cutoff, annuli of width $h$ have area $O(h)$ uniformly by normal coordinates. Summing the bound over the annuli $nh\le\abs{2d(x,y)-T}<(n+1)h$ costs the convergent sum of $(1+n)^{-2}$. Thus the row and column integrals of the absolute kernel are $O(h^{-1/2})$, giving the asserted bound for this part by the Schur test.

The same bound holds for $\calS_\Xi^{[2]}$ after absorbing the rapid error for small $h$ at each $M$.

It remains to estimate the part omitted by the factors $\Xi(\mu_i)\Xi(\mu_j)$ in \cref{eq:taylor-coefficient}. Put $G_2(\mu)=\mu^2 F_h'(\mu)$. In any nonzero summand of the difference one frequency, say $\sqrt{\mu_i}$, belongs to $\calR$ and the other is at least $5$. Thus
\begin{equation*}
  \abs{G_2[\mu_i,\mu_j]}
  =\frac{\abs{G_2(\mu_i)}}{\mu_j-\mu_i}\le C h^{-1/2}.
\end{equation*}
Use a real orthonormal eigenbasis. For each $i$, Cauchy--Schwarz and Parseval give
\begin{equation*}
  \sum_j\abs{(v_1)_{ij}(v_2)_{ji}}
  \le\norm{v_1 e_i}_2\norm{v_2 e_i}_2.
\end{equation*}
By \cref{item:smooth-sum} of \cref{prop:smooth-filters},
\begin{equation*}
  \sum_{\mu_i\le1}\norm{v e_i}_2^2\le C h^{-2}\norm{v}_2^2.
\end{equation*}
Here the constant can again be taken independent of $M$ for small $h$, since the spectral sum on the diagonal is bounded by $e\,e^{-P}(x,x)$ and \crefrange{eq:kernel-expansion}{eq:heat-kernel-terms} give $4\pi h^2 e^{-P}(x,x)=1+O_M(h^{2-2\sigma})$. Apply Cauchy--Schwarz in $i$ and restore the factor $2\pi h^2$ in \cref{eq:taylor-coefficient}. This gives $C h^{-1/2}\norm{v_1}_2\norm{v_2}_2$, also for the other ordering of the frequencies. By density and \cref{prop:trace-bound}, this proves \cref{item:wave-quadratic} on all of $L^2$.

\emph{The cubic coefficient (\cref{item:wave-cubic}).} For $k=3$ the factor in \cref{prop:positive-times} is $h^{-3}$ and $D$ is the perimeter. We take $\calW^\beta_{T,\omega}=\calB_{3,h}$. Write $\calP=\calP_\beta$ and $\zeta=\zeta_3$. For one ordering define $B_0$ by
\begin{equation}\label{eq:leading-amplitude}
  B_0=-\frac{2iT c^3}{3}\,
  \zeta\,\chi_T(\calP)\,r^{9/2}
  \prod_{j=1}^3
  \frac{U_0(x_j,x_{j-1})}{\sqrt{d_j}}.
\end{equation}
Thus $A_{3,0}=\omega(r)B_0$. Indeed, the three factors $r^{-1/2}$ in \cref{eq:edge-contribution} multiply $r^6$ in \cref{eq:wave-coefficient-integral}, and the leading term in the parentheses in \cref{eq:wave-coefficient-integral} is $-iT\omega(r)$. Put
\begin{equation*}
  B_h=\frac{1}{h}\left(
    h^3 e^{-ir(\calP-T)/h}\calK_{3,h}
  -\omega(r)B_0\right)
\end{equation*}
on the region of short nondegenerate triangles and extend both amplitudes by zero off this region. Average over the six orderings to obtain the amplitudes in \cref{eq:wave-kernel}. This definition uses the exact kernels $K_{t_j}$ in $\calK_{3,h}$, so it makes sense for each smooth $\beta\in\calU$ independently of the choice of $M$ or any truncation order. \Cref{item:cutoffs-cubic} of \cref{prop:wave-localization} gives the claimed rapid estimate for the difference from $\calS^{[3]}$ on functions with frequencies at most $1.02$.

We verify \crefrange{cond:wave-support}{cond:wave-metric} following \cref{eq:wave-kernel}.
\begin{cond}
\item Both amplitudes are smooth and supported in the spatial region chosen in \cref{sec:wave-localization}, where all three partial differentials are bounded away from zero. The $r$-support of $B_h$ is included in $\supp\omega$ by \cref{eq:wave-coefficient-integral}.
\item In \cref{eq:leading-amplitude} the constant $-2iTc^3/3$ is nonzero and the same for every ordering. All remaining factors are nonnegative, since $U_0>0$ by \cref{eq:geometric-coefficients}. At a triangle of perimeter $T$ satisfying \cref{eq:perimeter-gradient}, both cutoffs equal one on a neighborhood by \cref{sec:wave-localization}. This proves the required strict positivity after averaging.
\item The supports and lower bounds were chosen uniformly on $\calU$. Under smooth convergence of the metrics, the distances on these supports and the coefficients $U_0$ converge smoothly by the geodesic equation and \cref{eq:geometric-coefficients}. This gives uniform convergence of $B_0$. Since $B_h=(A_{3,h}-A_{3,0})/h$ before averaging, \cref{item:positive-times-smooth} of \cref{prop:positive-times} gives the required uniform derivative bounds for $B_h$.
\end{cond}

Finally, if one argument has frequencies at most $\varepsilon$, take it as $v_2$ in the already proved \cref{item:wave-exclusions} and either of the other two as $w$. \Cref{item:smooth-sum} of \cref{prop:smooth-filters} gives $\norm{w}_\infty\le C_M h^{-1}\norm{w}_2$. Taking one additional power of $h$ in \cref{item:wave-exclusions} proves the rapid bound for $\calS^{[3]}$, hence also for the wave form. This proves \cref{item:wave-cubic} and completes the proof of \cref{prop:wave-measurement}.\qed

%% file: one-comparison.tex
\section{Proof of the simultaneous comparison}\label{sec:one-comparison}

In this \namecref{sec:one-comparison}, we prove \cref{prop:comparison}, whose hypotheses are assumed throughout. We apply \cref{prop:wave-measurement} with the reference metrics $g$ and $b$, and let $T_0$ be the smaller of the two time bounds that it gives. For the given finite list of wave tests, we fix the forms on $X$ and $Y$ supplied by that proposition, and let $\calU$ be the intersection of the corresponding $C^2$ neighborhoods of $b$. We then fix the labels, filters, and trial functions in \cref{eq:perturbed-metric}.

By isospectrality, the measurements at $g_h$ and its partner $\gamma=\gamma_h$ are equal. Since the partner may change irregularly with $g_h$, we cannot differentiate this equality. Instead, we compare the Taylor expansions at $g$ and at a metric $\beta=\beta_h$ obtained by smoothing the conformal factor of $\gamma$, keeping the same partner for all measurements at given $M$ and $h$.

On $X$, the perturbation of the conformal factor is $\tau V_h$, with all frequencies in the labels. On $Y$, we write the perturbation as the sum of a low frequency part and a term $\tau W$, where the function $W$ may have arbitrarily high frequencies. Let $E(A)$ be the squared $L^2$ norm of the part of $W$ with frequencies at least $A$.

The wave measurements show how small $E(1.07)$ must be. To recover the cubic coefficient, we divide the difference of the two Taylor expansions by $\tau^3$. On $Y$, the term quadratic in $\tau W$ then gives $\calS^{[2]}(W,W)/\tau$. By \cref{item:wave-exclusions,item:wave-quadratic} of \cref{prop:wave-measurement}, its absolute value is bounded, up to errors estimated below, by
\begin{equation*}
  C h^{-1/2} E(1.07)/\tau.
\end{equation*}
Thus, the estimate $E(1.07)\le C\tau h$ would give precisely the error in \cref{eq:comparison-waves}.

We obtain this estimate in two stages. In \cref{sec:high-frequencies}, we use local measurements with a nonnegative leading quadratic multiplier to prove that $E(1.015)\le C\tau/h$. This suffices to discard the high frequencies in the cubic terms, but it gives only a bound of order $h^{-3/2}$ for the expression in the preceding display.

The second stage is based on locating the remaining frequencies. In \cref{sec:norm-bound}, we show that, after the low frequencies have been removed, the part of the resulting function with frequencies outside any fixed neighborhood of the labels has $L^2$ norm $O(h^2)$. We also obtain the norm bound in \cref{eq:comparison-representation}. In \cref{sec:both-cubic}, we use one more local measurement, whose leading cubic multiplier vanishes on all triples of labels. Its quadratic term then gives the stronger bound for $E(1.07)$, which allows us to compare the cubic coefficients of both the local and the wave measurements.

\subsubsection*{Order of the choices.}
With the preceding data fixed, step $j$ of the proof consists of the following.
\begin{enumerate}
  \item We choose $M=M_j$ so large that, for all sufficiently small $h$, the metric $g_h$ has an isospectral partner close to $b$ in $C^j$. \Cref{sec:choosing-background} gives estimates for any such partner and for the background obtained by smoothing it.
  \item For each local test, we choose a cutoff frequency $A$ and a lower bound for the margin $q_*-A$ between $A$ and the threshold $q_*$ of the test. In \cref{sec:taylor}, these choices and the wave tests determine a single cutoff function, independent of $h$, that separates $W$ from the low frequencies.
  \item We prove the estimates for all sufficiently small $h$ at this $M$. Only in \cref{sec:proof-comparison} do we choose one such $h$ for each sufficiently large $j$.
\end{enumerate}

In \cref{sec:high-frequencies}, we also evaluate local measurements at scales smaller than $h$. The metrics $g_h$ and $\gamma$ are the same at all these scales.

\subsection{Choosing the background}\label{sec:choosing-background}

\subsubsection*{The isospectral partner.}
At step $j$, take the neighborhood $\norm{\gamma-b}_{C^j}<2^{-j}$ of $b$. By the hypothesis of \cref{prop:comparison}, there are an integer $r_j$ and a number $\epsilon_j>0$ such that every $g'\in[g]$ with $\norm{g'-g}_{C^{r_j}}<\epsilon_j$ has an isospectral partner in this neighborhood belonging to $\calG$. Choose strictly increasing even integers
\begin{equation*}
  M_j>\max\{r_j+3,j+2,6\}.
\end{equation*}
Write $M=M_j$ and $\tau=h^M$. By the estimate following \cref{eq:perturbed-metric},
\begin{equation*}
  \norm{g_h-g}_{C^{r_j}}\le C_j h^{M-r_j-2}.
\end{equation*}
Thus, for each fixed $M$ and all sufficiently small $h$, we can choose a metric $\gamma=\rho b_*$ that satisfies \cref{eq:comparison-class}, is isospectral to $g_h$, and has $\norm{\gamma-b}_{C^j}<2^{-j}$.

At the end of each step, we choose one such $h$. Constants denoted by $C_M$ may grow arbitrarily with $M$. However, since $h$ is chosen after $M$, a factor $h^\delta$ with $\delta>0$ in an estimate allows us to make $C_M h^\delta$ as small as needed at that step. We write $C$ for constants that are independent of the step, provided that $j$ is sufficiently large and $h$ is sufficiently small at that $j$.

\subsubsection*{Smoothing the conformal factor.}
We need a background that satisfies \cref{eq:metric-bounds} and a remainder whose part with frequencies bounded away from zero has size $O_M(h^M)$ in $L^2$. This precision comes from the heat invariant of order $M$, which bounds the $H^M$ norm of $\rho$. To control the derivatives of the background of order higher than $M$ as well, we smooth at the length scale $h^\sigma$, which is larger than $h$.

Fix a real function $\zeta\in \Cc[\big]{\rinterval{0}{\infty}}$ that equals one near zero, and put
\begin{equation*}
  \sigma=2/5,\qquad
  \bar{\rho}=\zeta(h^{2\sigma}\Delta_{b_*})\rho,\qquad
  \beta=\bar{\rho}b_*,\qquad u=\frac{\rho-\bar{\rho}}{\bar{\rho}}.
\end{equation*}
Here $\bar{\rho}$ is positive for sufficiently small $h$ by \cref{prop:background-bounds} below, and we have $\gamma=(1+u)\beta$.

\subsubsection*{The two parts of the perturbation.}
Write $P=P_\beta$ and $Q=Q_\beta$ at scale $h$. Although $\rho$ was smoothed using $\Delta_{b_*}$, we decompose the remaining perturbation $u$ using $\Delta_\beta$, since the measurements are expanded at $\beta$. For now, let $0\le\theta\le1$ be any smooth function of compact support on $\rinterval{0}{\infty}$ that equals one near zero. Its support is chosen in \cref{sec:taylor}; it may depend on $M$ and is fixed before $h$ is chosen. Put
\begin{equation}\label{eq:two-parts}
  \gamma=(1+u_<+\tau W)\beta,\qquad
  u_<=\theta(Q)u,\qquad W=\tau^{-1}(1-\theta(Q))u.
\end{equation}
We measure the high frequency part of $W$ using $Q$. For $A>0$, put
\begin{equation*}
  E(A)=\norm{\mathbf{1}_{\rinterval{A}{\infty}}(Q)W}_2^2.
\end{equation*}

\begin{lemma}\label{prop:background-bounds}
  At step $j$ let $M=M_j$ and take any partner $\gamma=\rho b_*\in\calG$ of $g_h$ with $\norm{\gamma-b}_{C^j}<2^{-j}$. Define $\bar{\rho},\beta,u$ by the smoothing above and $u_<,W$ by \cref{eq:two-parts} with any of the indicated cutoffs $\theta$ fixed at this step. For all sufficiently large $j$ and all sufficiently small $h$ at that step the following hold.
  \begin{enumerate}
    \item\label{item:background-factor} We have $\norm{\rho}_{H^M}\le C_M$, and $\bar{\rho}$ is bounded away from zero uniformly in $j,h$.
    \item\label{item:background-metric} The metric $\beta$ belongs to $\calU$, satisfies \cref{eq:metric-bounds} with $\sigma=2/5$ and obeys $\norm{\beta-\gamma}_{C^l}\le2^{-j}$ for $0\le l\le j$.
    \item\label{item:background-parts} The two parts in \cref{eq:two-parts} satisfy
      \begin{equation}\label{eq:two-parts-bounds}
        \norm{(1+P)^{M/2}W}_2\le C_M,\qquad
        \norm{u_<}_\infty\le C_M h^{\sigma(M-2)}.
      \end{equation}
      The constant in \cref{eq:two-parts-bounds} may depend on the cutoff $\theta$ chosen at that step.
  \end{enumerate}
\end{lemma}

\begin{proof}
  We first bound $\rho$ by comparing the heat invariants on the two surfaces. By \cref{eq:perturbed-metric}, $g_h$ belongs to a fixed comparison class on $X$ with background family $\{g\}$, since $1+\tau V_h\to1$ in $C^1$. Also $\norm{V_h}_{H^M}\le C_M h^{-M}$ by spectral support. Apply the upper estimate of \cref{prop:heat-bound} to $g_h$ and the lower estimate to $\gamma$. \Cref{prop:heat-trace} and the evenness of $M$ give
  \begin{equation*}
    c_M\norm{\rho}_{H^M}^2-C_M
    \le I_M(\gamma)=I_M(g_h)
    \le C_M\bigl(1+\norm{1+\tau V_h}_{H^M}^2\bigr)\le C'_M.
  \end{equation*}

  The Sobolev norms defined by $1+\Delta_{b_*}$ are uniformly equivalent at each order to the fixed ones by ellipticity and compactness of $\calK$ in \cref{eq:comparison-class}. We use integer orders throughout. The spectral theorem gives
  \begin{equation*}
    \norm{\rho-\bar{\rho}}_{H^a}\le C_M h^{\sigma(M-a)}
    \qquad(0\le a\le M),
  \end{equation*}
  since $\rho-\bar{\rho}$ contains only eigenfunctions of $\Delta_{b_*}$ with eigenvalues at least $c h^{-2\sigma}$. In particular, $\bar{\rho}$ is bounded away from zero by \cref{eq:comparison-class} and Sobolev embedding with $a=2$. This proves \cref{item:background-factor} and justifies the division by $\bar{\rho}$.

  We record the two kinds of bounds of \cref{sec:background-metrics} for $\beta$. First, for each integer $l\ge0$, the upper frequency cutoff gives
  \begin{equation*}
    \norm{\bar{\rho}}_{C^l}\le C_l\norm{\bar{\rho}}_{H^{l+2}}
    \le C_l h^{-\sigma(l-4)_+}\norm{\rho}_{H^6}.
  \end{equation*}
  Here we used $M>6$ to bound $\norm{\rho}_{H^6}$ and the upper frequency cutoff for the additional $l-4$ derivatives when $l>4$. Since $b_*$ varies in the compact set $\calK$, this proves \cref{eq:metric-bounds}, even for $l>M$. Second, for $j\ge2$ the tail estimate with $a=4$ gives
  \begin{equation*}
    \norm{\beta-b}_{C^2}\le\norm{\gamma-b}_{C^2}+\norm{(\bar{\rho}-\rho)b_*}_{C^2}
    \le 2^{-j}+C_M h^{\sigma(M-4)}.
  \end{equation*}
  Thus $\beta\in\calU$ for large $j$ and then small $h$ at that step. This verifies the neighborhood hypothesis of \cref{prop:wave-measurement} with $T_0$ already fixed. Using $a=l+2$ for $0\le l\le j$, we may likewise require
  \begin{equation*}
    \norm{\beta-\gamma}_{C^l}\le2^{-j}
    \qquad(0\le l\le j),
  \end{equation*}
  since $M_j>j+2$. This proves \cref{item:background-metric}. In particular, any choice of $h$ satisfying these bounds at successive steps gives smooth convergence of $\beta$ to $b$.

  To prove \cref{item:background-parts}, observe that a derivative of order $d$ of $1/\bar{\rho}$ is bounded by $C_{M,d}h^{-\sigma d}$. Leibniz's rule and the tail estimate therefore give
  \begin{equation*}
    \norm{u}_{H^a}\le C_M h^{\sigma(M-a)}
    \qquad(0\le a\le M).
  \end{equation*}
  Since $\theta(Q)$ is bounded in the $H^2$ norm defined by $1+\Delta_\beta$, uniform elliptic estimates and Sobolev embedding give the bound for $u_<$.

  To estimate $W$ we must recover the full factor $h^M$ before dividing by $\tau$. Since $M$ is even we can expand $P^{M/2}u$ as a differential operator applied to $u$. Each term has a factor $h^M$. If $a$ derivatives fall on $u$, at most $M-a$ derivatives fall on metric coefficients. Thus by \cref{eq:metric-bounds} the $L^2$ norm of this term is at most
  \begin{equation*}
    C_M h^{M-\sigma(M-a)}\norm{u}_{H^a}\le C'_M h^M.
  \end{equation*}

  On the support of $1-\theta(p)$ we have $(1+p^2)^{M/2}\le C_M p^M$. Dividing by $\tau$ gives \cref{eq:two-parts-bounds} and completes the proof of \cref{prop:background-bounds}.
\end{proof}

\subsubsection*{Bounds for the arguments of the Taylor coefficients.}
By \cref{prop:background-bounds}, any spectral projection $W'$ of $W$ satisfies
\begin{equation*}
  \norm{W'}_2+\norm{PW'}_2\le C_M,\qquad
  \norm{W'}_\infty\le C\norm{W'}_{H^2}\le C_M h^{-2}.
\end{equation*}
The first two bounds follow from \cref{eq:two-parts-bounds}, and the last uses $\Delta_\beta=h^{-2}P$ and the uniform $H^2$ elliptic estimate. The same bounds hold for $V_h$ with $P_g$ in place of $P$.

\subsubsection*{Uniformity in $M$.}
We need constants that are independent of $M$ in \cref{eq:commutator}, in \cref{eq:trace-bound} for $2\le k\le7$, in both items of \cref{prop:cubic-product}, and in \cref{eq:quadratic-operator}. In each case, we use the version with $\sigma=0$ at a fixed order of approximation. Let $d$ be the largest of the finitely many metric derivative orders required. In particular, $d$ must be at least $n(29)$ from \cref{item:filters-comparison} of \cref{prop:filters}. Indeed, \cref{step:cubic-reduction} of the proof of \cref{prop:cubic-product} uses $N=8$, and \cref{step:cubic-rescaling,step:cubic-integration} require \cref{eq:filter-comparison} with $k=N+21$. As the proofs in \cref{sec:kernels,sec:local-tests} show, the required orders depend on a local test only through a compact subset of $\ointerval{0}{\infty}$ containing its support. One such subset, independent of $M$ and $h$, contains the supports of all the local tests used below.

For every $j\ge d$, \cref{item:background-metric} of \cref{prop:background-bounds} and the choice of the partner give
\begin{equation*}
  \norm{\beta-b}_{C^d}
  \le \norm{\beta-\gamma}_{C^d}+\norm{\gamma-b}_{C^d}
  \le 2^{1-j}
\end{equation*}
for all sufficiently small $h$ at this step. Thus, the estimates listed above hold for all sufficiently small $h$ at each step, with constants that are independent of $j$ and depend on the tests as stated. For errors whose required order increases with $M$, we use \cref{eq:metric-bounds} with $\sigma=2/5$, and the constants may depend on $M$.

\subsection{Taylor comparison}\label{sec:taylor}

In this subsection, we compare the Taylor expansions of a measurement at $g$ and $\beta$. The measurement is either a local measurement~\labelcref{eq:local-measurement} or a wave measurement~\labelcref{eq:wave-measurement}. A local measurement is sometimes evaluated at a scale $s$ with
\begin{equation*}
  h^2/2\le s\le h.
\end{equation*}
We then replace $h$ by $s$ in the measurement alone, and keep $g_h,\gamma,\beta,V_h,W$, and $\tau=h^M$ fixed. A frequency $p$ at scale $h$ becomes $(s/h)p$ at scale $s$. The smaller scales are used to bring successive parts of the high frequency range of $W$ into a fixed interval on which a quadratic multiplier is positive. For a wave measurement, we always take $s=h$.

Let $\calB_s^\eta$ and $\calC_s^\eta$ be the quadratic and cubic Taylor coefficients of the measurement at $\eta$, without the change of sign made in \cref{eq:cubic-product}. The test is suppressed from the notation, and a single argument denotes evaluation on the diagonal. For a local test, for instance, $\calB_h^\beta(W)=\calL_\chi^{[2]}(W,W)$ at the background $\beta$. Put
\begin{align*}
  \Delta\calB_s&=\calB_s^\beta(W)-\calB_s^g(V_h),\\
  \Delta\calC_s&=\calC_s^\beta(W)-\calC_s^g(V_h).
\end{align*}

For a local test with threshold $q_*=2\sqrt{\inf\supp\chi}$, choose a cutoff frequency $0<A<q_*$. For a wave test, take $A=1.07$. The frequencies in the definition of $E(A)$ are always taken at the original scale $h$.

\begin{lemma}\label{prop:taylor-comparison}
  Use the metrics, perturbations and exponents of \cref{sec:choosing-background}. At each step take a finite list of nonzero local tests with their cutoff frequencies $A$, in addition to the fixed list of wave tests. We allow families $\chi=\chi_h$ supported in a fixed compact subset of $\ointerval{0}{\infty}$ such that $A$ is independent of $h$, the difference $q_*-A$ has a positive lower bound at that $M$, and
  \begin{equation*}
    \norm{\chi_h}_{C^a}\le C_{M,a}h^{-3}
  \end{equation*}
  for every fixed integer $a\ge0$. For all sufficiently large $M$, one can choose a single cutoff $\theta$ in \cref{eq:two-parts}, independently of $h$, such that for all sufficiently small $h$ at that~$M$,
  \begin{equation}\label{eq:taylor-comparison}
    \abs{\Delta\calB_s+\tau\Delta\calC_s}
    \le h^{M/8}\bigl(E(A)+\tau\bigr).
  \end{equation}
  This holds simultaneously for the local tests at every scale $h^2/2\le s\le h$ and the wave tests at $s=h$. For the local tests the required upper bound on the support of $\theta$ depends only on positive lower bounds for $A$ and $q_*-A$.
\end{lemma}

The estimate~\labelcref{eq:taylor-comparison} is used in two ways. For nonnegative local tests, we first use the cubic term to bound the quadratic term from above. Once the resulting estimates for $E(A)$ are strong enough, we divide by $\tau$ to compare the cubic coefficients.

\begin{proof}[Proof of \cref{prop:taylor-comparison}]
  We first choose $\theta$ so that most of the terms involving $u_<$ have rapid decay.

  \looseness=-1 By \cref{item:exclusion-one-large} of \cref{prop:frequency-exclusions}, there is an $\varepsilon>0$ such that for $2\le k\le7$ the local coefficient of degree $k$ is rapid under the following frequency restrictions. One argument is unrestricted, a second has frequencies at most $A$, and the other $k-2$ arguments have frequencies at most $\varepsilon$. Here we use the norm bounds of \cref{sec:choosing-background}. The choice of $\varepsilon$ requires only a lower bound for $q_*-A$. For the wave tests use \cref{item:wave-exclusions} of \cref{prop:wave-measurement} in the same way. We take $\supp\theta\subset[0,\min\{A,\varepsilon\}]$ for every test on the list.

  These choices work at all the indicated scales. Indeed, the upper frequency bounds persist, and \cref{eq:metric-bounds} holds with $s$ in place of $h$ since $s\le h$. An error of order $s^L$ is at most of order $h^L$, and a fixed power of $s^{-1}$ costs at most the corresponding power of $2h^{-2}$. The loss $h^{-3}$ in the local tests is independent of the order of the seminorm required by the exclusions.

  \emph{Expansion through degree seven.} For each test the values at $g_h$ and $\gamma$ agree by isospectrality, using \cref{prop:cancellation} for the local measurements. We expand at $g$ and $\beta$, respectively. Although we seek the cubic coefficients, we must expand further because $u_<$ can be much larger than $\tau$. By \cref{eq:two-parts-bounds}, each copy of $u_<$ gives a factor $h^{\sigma M}$ at a cost of $C_M h^{-2\sigma}$. With $\sigma=2/5$ we have $7\sigma<3<8\sigma$. Thus the remainder of degree eight will be small even in comparison with $\tau^3$.

  Fix $2\le k\le7$. At the chosen scale $s$ write $\calT_F^{[k]}$ for the trace coefficient at $\beta$ with the function $F$ of \cref{eq:local-measurement} or $F=F_h$ of \cref{eq:wave-measurement}. By \cref{item:cancellation-higher} of \cref{prop:cancellation}, this is also the coefficient of the local measurement in the first case. On $Y$ the contribution of degree $k$ is
  \begin{equation*}
    \calT_F^{[k]}(u_<+\tau W)
    =\sum_{m=0}^k\binom{k}{m}\tau^m
    \calT_F^{[k]}(\underbrace{W,\dots,W}_{m},
    \underbrace{u_<,\dots,u_<}_{k-m}).
  \end{equation*}
  On $X$ we have only the term with $m=k$, with $g,V_h$ in place of $\beta,W$.

  The background values and first variations are rapid by \cref{prop:cancellation} and \cref{item:wave-exclusions} of \cref{prop:wave-measurement}. For $2\le k\le7$ every term with $m\le1$ is rapid as well. In fact each $u_<$ satisfies both upper frequency bounds in the exclusion, so the possible copy of $W$ takes the unrestricted position.

  For $m=2$ and $k>2$, split each $W$ at frequency $A$. Any term with a factor $\mathbf{1}_{\interval{0}{A}}(Q)W$ is rapid by the same exclusion, with the other copy unrestricted. We are left with two copies of $\mathbf{1}_{\ointerval{A}{\infty}}(Q)W$. Each has squared $L^2$ norm at most $E(A)$.

  \emph{Remaining errors.} After division by $\tau^2$, the pure quadratic and cubic terms give exactly $\Delta\calB_s+\tau\Delta\calC_s$ on subtracting the expansion on $X$ from that on $Y$. We estimate what remains.
  \begin{enumerate}
    \item With two copies of $\tau W$ and at least one $u_<$, use \cref{eq:trace-bound} on the two restricted copies in $L^2$ and \cref{eq:two-parts-bounds} on the other factors in $L^\infty$. The bound is $C_M h^{\sigma M-c} E(A)$.
    \item With three copies of $\tau W$ and at least one $u_<$, the same estimate with the third $W$ in $L^\infty$ gives $C_M\tau h^{\sigma M-c}$.
    \item With at least four copies of $\tau W$ or $\tau V_h$, we have the bound $C_M\tau^2 h^{-c}$ on either surface.
    \item Both perturbations have supremum norm at most $C_M h^{\sigma M-2}$. By \cref{item:trace-remainder} of \cref{prop:taylor-coefficients} and \cref{item:cancellation-higher} of \cref{prop:cancellation}, the remainders after division are bounded by
      \begin{equation*}
        C_M h^{-10}\tau^{-2}(h^{\sigma M-2})^8
        =C_M\tau h^{M/5-26},
      \end{equation*}
      since $8\sigma-3=1/5$.
  \end{enumerate}

  Here we may take $c=26$ throughout. Indeed, the required test seminorms through order ten cost at most $C_M h^{-10}$ by \cref{eq:local-measurement}, \cref{eq:wave-measurement} and the assumption on $\chi_h$. In \cref{eq:trace-bound} there are at most five supremum norms, each costing at most $C_M h^{-2}$ in addition to the powers of $\tau$ or $h^{\sigma M}$. We take the rapid errors before division to be $O_M(h^{10M})$. Thus the total error after division is at most
  \begin{equation*}
    C_M\bigl(h^{M/5-26}(E(A)+\tau)+h^{8M}\bigr).
  \end{equation*}
  Since $M/5-26>M/8$ for sufficiently large $M$ and $\tau=h^M$, we can absorb $C_M$ by taking $h$ small at each such $M$. This proves \cref{eq:taylor-comparison}.
\end{proof}

\subsubsection*{A common cutoff for all the tests.}
Since the function $W$ in \cref{eq:two-parts} depends on $\theta$, we must choose $\theta$ before using any measurement to estimate $W$. \Cref{prop:taylor-comparison} allows us to make this choice using only positive lower bounds for $A$ and for the margins $q_*-A$, even for the tests that depend on $h$.

Recall from \cref{sec:quadratic-multiplier} that a test for $\interval{A}{B}$ is nonnegative, nonzero, and supported in $\ointerval{A^2/4}{B^2/4}$. For such a test, we use this $A$ in \cref{eq:taylor-comparison}. By \cref{prop:quadratic-multiplier}, the leading quadratic multiplier vanishes at frequencies up to $A$ and is positive at frequencies from $B$ onward.

We first fix a test for $\interval{1.010}{1.015}$, which we use in \cref{sec:high-frequencies} to prove that $E(1.015)\le C\tau/h$ with $C$ independent of $M$. To estimate its cubic coefficient, and later the cubic coefficients in \cref{sec:both-cubic}, we need to discard very low frequencies. Choose $0<p_0<1/4$ so small that, in each of the following cases, a cubic coefficient is rapid if one of its arguments has frequencies at most $2p_0$.
\begin{enumerate}
  \item For this fixed test, the other two arguments may have frequencies up to $1.010$.
  \item For local tests with $q_*\ge1.03$, the other two arguments may have frequencies up to $1.015$.
  \item For each of the given wave tests, the other two arguments may have frequencies up to $1.015$.
\end{enumerate}

\looseness=-1 In the first two cases, we apply \cref{item:exclusion-one-large} of \cref{prop:frequency-exclusions} with the indicated upper bound on one argument and the small bound on another. In the third case, we use \cref{item:wave-cubic} of \cref{prop:wave-measurement}, taking $2p_0$ smaller than the minimum of the finitely many positive bounds $\varepsilon$ when the list is nonempty. In particular, $p_0$ is independent of $M$.

For the remaining local measurements, we make the following choices.
\begin{enumerate}
  \item \emph{Iteration above the labels.} At each $M$, divide $\interval{1.006}{1.010}$ into $M$ equal subintervals, and take a test for each of them. Each step of the iteration in \cref{sec:high-frequencies} reduces the contribution of the initial bound $E(1.006)\le C_M$ by a factor of order $h^2$.
  \item \emph{Uniform norm bound.} Fix a test for $\interval{p_0/4}{p_0/2}$. Together with the iteration, it gives $E(p_0/2)\le C$, which is the bound needed to use the fixed test for $\interval{1.010}{1.015}$.
  \item \emph{Location of the frequencies and the norm bound in \cref{eq:comparison-representation}.} In \cref{sec:norm-bound}, we prescribe the quadratic multipliers by \cref{item:multiplier-prescribed} of \cref{prop:quadratic-multiplier}. For these measurements, we use $A=p_0/2$ and $q_*\ge3p_0/4$.
  \item \emph{Improved high frequency estimate.} Fix a test for $\interval{1.03}{1.07}$. The upper endpoint is the frequency above which we need to control the quadratic term of the wave measurement. The support of this test lies below all squared circumradii of triples of labels, as we now show.
\end{enumerate}

Finally, fix $q_0$ with
\begin{equation*}
  1.07<q_0<2\cdot .995/\sqrt{3}.
\end{equation*}
Every triangle with side lengths in the labels has circumradius greater than $q_0/2$. Indeed, its smallest angle is at most $\pi/3$, and the opposite side has length greater than $.995$. By the sine rule, the circumradius is therefore greater than $.995/\sqrt{3}$. In particular, the test for $\interval{1.03}{1.07}$ vanishes at every such squared circumradius.

For the products in \cref{eq:comparison-products}, we use tests with $A=1.07$ and $q_*\ge q_0$. The choice of $\theta$ requires only the positive margin $q_0-1.07$.

At each $M$, take the minimum of the finitely many bounds on $\supp\theta$ from \cref{prop:taylor-comparison}, including those for the given wave tests, and fix $\theta$ supported below this minimum. Only the subdivision requires margins that may decrease with $M$. Adding finitely many local tests with the same margins may require taking $h$ smaller, but it leaves $\theta$, and hence the definition of $W$, unchanged.

\subsection{Controlling the high frequencies}\label{sec:high-frequencies}

Let $1.005<A<B$, and take a test $\chi$ for $\interval{A}{B}$ from the list in \cref{sec:taylor}. Since the frequencies of $V_h$ are below $A$, the quadratic coefficient on $X$ is rapid by \cref{item:exclusion-one-large} of \cref{prop:frequency-exclusions}. On $Y$, the leading quadratic multiplier is nonnegative by \cref{prop:quadratic-multiplier}, and we use its strict positivity on successive frequency intervals to bound $E(B)$. The resulting estimate involves $E(A)$ and a difference of cubic coefficients. We keep this difference in the estimate, since the test in \cref{sec:both-cubic} is chosen to make it particularly small.

Write $W_{\le A}=\mathbf{1}_{\interval{0}{A}}(Q)W$. For the cubic coefficient of this test at the original scale, put
\begin{equation*}
  D_\chi(A)=h\bigl(\calC_h^g(V_h)
  -\calC_h^\beta(W_{\le A})\bigr).
\end{equation*}

\begin{lemma}\label{prop:frequency-threshold}
  For each sufficiently large $M$, let $\chi$ be any of the tests for $\interval{A}{B}$ chosen at that step in \cref{sec:taylor} with $1.005<A<B$. There are constants $c_\chi,C_\chi>0$ such that for all sufficiently small $h$ at that step,
  \begin{equation}\label{eq:frequency-threshold}
    c_\chi E(B)\le C_\chi h^2 E(A)+\tau h^{-1}D_\chi(A)+\tau h^2.
  \end{equation}
  For a fixed test $c_\chi,C_\chi$ are independent of $M$.
\end{lemma}

In \cref{eq:frequency-threshold}, the first term on the right is smaller than the available bound for $E(A)$ by a factor of order $h^2$, and the second term measures the difference of the two cubic coefficients after the frequencies above $A$ have been discarded.

\begin{proof}[Proof of \cref{prop:frequency-threshold}]
  We prove a lower bound for the quadratic coefficients, sum over scales, and then estimate the cubic coefficients.

  \emph{Lower bound on a frequency interval.} By \cref{item:multiplier-positive} of \cref{prop:quadratic-multiplier}, the multiplier $K$ has a positive minimum on $\interval{B^2}{4B^2}$. This controls the part of $W$ with frequencies in $\interval{B}{2B}$. To control the whole tail we apply the same bound to successive intervals $\interval{2^\nu B}{2^{\nu+1}B}$ by changing the measurement scale. Use \cref{eq:taylor-comparison} for the same test at the scales
  \begin{equation*}
    s=h_\nu=2^{-\nu}h,\qquad
    0\le \nu\le L=\lceil\log_2(1/h)\rceil.
  \end{equation*}
  Then $h^2/2\le h_\nu\le h$. A frequency $p$ at the original scale becomes $2^{-\nu}p$ at the scale $h_\nu$. In particular, all original frequencies at most $A$ still lie below $q_*$. By \cref{item:exclusion-one-large} of \cref{prop:frequency-exclusions}, we may discard the original frequencies at most $A$ in both arguments of the quadratic form on $Y$, up to a rapid error. On $X$ this discards the entire quadratic term. At scale $h_\nu$ the operator in \cref{eq:quadratic-operator} has leading term $K(4^{-\nu}P)/2$. Thus we may take
  \begin{equation*}
    c_\chi=\tfrac{1}{2}\min_{\interval{B^2}{4B^2}}K>0.
  \end{equation*}
  The multiplier $D_K$ in \cref{eq:quadratic-multiplier} is bounded on the whole half-line. Indeed, $K$ vanishes near zero, and in the integral for $\lambda K''(\lambda)$ the factor $\lambda t(1-t)$ stays bounded on the support of $f''(t(1-t)\lambda)$. The part of $W$ retained in the quadratic form has squared norm at most $E(A)$. The curvature term in \cref{eq:quadratic-operator} therefore costs $C_\chi h_\nu^2 E(A)$, and the remainder costs $C_\chi h_\nu^4 E(A)$. Using nonnegativity of $K$ off the interval as well, we obtain
  \begin{align*}
    \Delta\calB_{h_\nu}
    \ge {}& c_\chi
    \norm{\mathbf{1}_{\interval{2^\nu B}{2^{\nu+1}B}}(Q)W}_2^2\\
    &{}-C_\chi h_\nu^2 E(A)-O_M(h^{4M}).
  \end{align*}

  \emph{Summing over scales.} The intervals cover $\interval{B}{2^{L+1}B}$. Overlap at the endpoints only increases the sum of the squared norms. Above their union the squared norm is at most $C_M(2^{L+1}B)^{-2M}=O_M(h^{2M})$ by \cref{eq:two-parts-bounds}. Also $\sum_\nu h_\nu^2\le4h^2/3$.

  At each scale \cref{eq:taylor-comparison} bounds $\Delta\calB_{h_\nu}$ from above by $-\tau\Delta\calC_{h_\nu}$ plus the error in \cref{eq:taylor-comparison}. Summing these inequalities and applying the preceding lower bound gives
  \begin{align*}
    c_\chi E(B)\le {}& C_\chi h^2 E(A)-\tau\sum_{\nu=0}^L
    \Delta\calC_{h_\nu}\\
    &{}+(1+L)h^{M/8}\bigl(E(A)+\tau\bigr)+O_M(h^{2M}).
  \end{align*}

  \emph{Reduction to one cubic difference.} In the cubic coefficient on $Y$ at each scale replace $W$ by $W_{\le A}$. For every term in the difference use \cref{eq:trace-bound} with a removed part and one other argument in $L^2$, and the last argument in $L^\infty$. By \cref{eq:two-parts-bounds} and the bounds following it, the total error including the factor $\tau$ is at most
  \begin{equation*}
    C_M(1+L)\tau h^{-2}\sqrt{E(A)}
    \le h^2 E(A)+C'_M(1+L)^2\tau^2 h^{-6}.
  \end{equation*}

  For $\nu\ge1$ every remaining cubic argument on either surface has frequency at most $A/2$ at scale $h_\nu$. Since $(A/2)^2/3<A^2/4<q_*^2/4$, \cref{item:exclusion-cubic} of \cref{prop:frequency-exclusions} makes all these terms rapid. For $\nu=0$ the remaining difference with its factor $-\tau$ is exactly $\tau h^{-1}D_\chi(A)$.

  For the coefficient of $E(A)$ we have $(1+L)h^{M/8}\le h^2$ for large $M$ and small $h$. The other errors, divided by $\tau h^2$, are bounded by
  \begin{equation*}
    (1+L)h^{M/8-2}+C_M\bigl(h^{M-2}+(1+L)^2 h^{M-8}\bigr).
  \end{equation*}
  Since $L=O(\ell)$, this tends to zero at each sufficiently large $M$. Thus the accumulated errors fit in $C_\chi h^2 E(A)+\tau h^2$. This proves \cref{eq:frequency-threshold}.
\end{proof}

The tests in the subdivision of $\interval{1.006}{1.010}$ depend on $M$. To pass from the resulting estimate to a uniform bound at $1.015$, we use two fixed tests: one bounds the norms of the arguments in the cubic difference, and the other estimates the high frequencies.

\begin{lemma}\label{prop:high-frequencies}
  With $p_0$ and the tests of \cref{sec:taylor}, the following estimates hold for all sufficiently large $M$ and then sufficiently small $h$, with $C$ independent of~$M$.
  \begin{enumerate}
    \item\label{item:high-iteration} $E(1.010)\le\tau h^{-2}$.
    \item\label{item:high-uniform} $E(p_0/2)\le C$.
    \item\label{item:high-improved} We have
      \begin{equation}\label{eq:preliminary-bound}
        E(1.015)\le C\tau h^{-1}.
      \end{equation}
  \end{enumerate}
\end{lemma}

\begin{proof}
  Let $R_0=1.006<\cdots<R_M=1.010$ be the subdivision chosen in \cref{sec:taylor}. We chose $M$ subintervals so that the initial bound in \cref{eq:two-parts-bounds}, multiplied by $h^2$ at each step, contributes at most $C'_M h^{2M}$. For the test on each $\interval{R_i}{R_{i+1}}$ we have $\abs{D_\chi(R_i)}\le C_M$. Indeed, all three arguments have bounded frequencies and $L^2$ norm at most $C_M$, so we can use \cref{item:cubic-bound} of \cref{prop:cubic-product}. Thus \cref{eq:frequency-threshold} gives
  \begin{equation*}
    E(R_{i+1})\le C_M h^2 E(R_i)+C_M\tau h^{-1}.
  \end{equation*}
  Starting with $E(R_0)\le C_M$ by \cref{eq:two-parts-bounds}, iteration yields
  \begin{equation*}
    E(1.010)\le C'_M\bigl(h^{2M}+\tau h^{-1}\bigr)\le\tau h^{-2}.
  \end{equation*}
  Indeed, all products of constants in the iteration are finite at fixed $M$. Dividing the middle expression by $\tau h^{-2}$ gives $C'_M(h^{M+2}+h)$, which tends to zero. This proves \cref{item:high-iteration}.

  \emph{Obtaining a uniform bound.} To use the fixed test for $\interval{1.010}{1.015}$ we need a bound on $D_\chi(1.010)$ independent of $M$. We first show
  \begin{equation*}
    E(p_0/2)\le C.
  \end{equation*}
  Use the test for $\interval{p_0/4}{p_0/2}$ at scale $h$. Here the quadratic coefficient on $X$ is bounded by \cref{eq:trace-bound} and the uniform bound on $\norm{V_h}_2$. By \cref{eq:trace-bound,eq:two-parts-bounds}, the two cubic coefficients cost at most $C_M h^{-2}$ before multiplication by $\tau$. Since $E(p_0/4)\le C_M$, \cref{eq:taylor-comparison} now gives $\calB_h^\beta(W)\le C$. By \cref{eq:quadratic-operator}, it follows that
  \begin{equation*}
    \tfrac{1}{2}\inner{W}{K(P)W}\le C+C_M h^2.
  \end{equation*}
  By \cref{item:multiplier-positive} of \cref{prop:quadratic-multiplier}, this $K$ is nonnegative everywhere and has a positive minimum on $\interval{(p_0/2)^2}{1.010^2}$. Together with the bound on $E(1.010)$ this proves \cref{item:high-uniform}, after taking $h$ small enough to have $C_Mh^2\le1$.

  \emph{The bound at $1.015$.} Return to the fixed test for $\interval{1.010}{1.015}$. In its cubic coefficient evaluated on $W_{\le1.010}$ we can remove all frequencies below $p_0/2$ with a rapid error by the choice of $p_0$. The remaining part has uniformly bounded $L^2$ norm. Since the test and the bands are fixed, \cref{item:cubic-bound} of \cref{prop:cubic-product} and the uniform bounds of \cref{sec:choosing-background} give $\abs{D_\chi(1.010)}\le C$. Substituting this and $E(1.010)\le\tau h^{-2}$ in \cref{eq:frequency-threshold} gives \cref{eq:preliminary-bound}, proving \cref{item:high-improved} and completing the proof of \cref{prop:high-frequencies}.
\end{proof}

By \cref{eq:preliminary-bound}, the part of $W$ with frequencies above $1.015$ has norm $O(\sqrt{\tau/h})$. This allows us to discard it in the cubic terms, since $\sqrt{\tau/h}=h^{(M-1)/2}$ absorbs any fixed power of $h^{-1}$ for large $M$. In the quadratic term of the wave measurement, however, we must still divide by $\tau$. To improve the estimate, we first locate the remaining frequencies more precisely.

\subsection{Localization and the norm bound\texorpdfstring{ in \cref{eq:comparison-representation}}{}}\label{sec:norm-bound}

We first restrict $W$ to a fixed frequency interval. Put
\begin{equation*}
  W_0=\mathbf{1}_{\interval{p_0/2}{1.015}}(Q)W,\qquad
  w=\psi(Q)W_0,
\end{equation*}
where $0\le\psi\le1$ is smooth, supported in $\interval{p_0}{1.02}$, and equal to one on $\interval{2p_0}{1.015}$. We take $\psi$ positive in the interior of its support, with the same exponential behavior at the endpoints as the filters $A_i$ in \cref{sec:frequencies}. By \cref{item:high-uniform} of \cref{prop:high-frequencies}, we have $\norm{w}_2\le\norm{W_0}_2\le C$. The two cutoffs have different roles. The projection defining $W_0$ allows us to prescribe a quadratic multiplier on a fixed bounded frequency interval, whereas the smooth factor $\psi$ removes the lowest frequencies of $W_0$ and enters the prescribed multiplier.

The quadratic comparison~\labelcref{eq:quadratic-comparison}, which is proved below, is used twice, with different choices of the leading multiplier in \cref{eq:quadratic-operator}.
\begin{enumerate}
  \item In \cref{prop:quadratic-comparison}, we bound the $L^2$ norm of the part of $w$ with frequencies outside any fixed neighborhood of the labels by $O(h^2)$. This estimate is used directly in \cref{prop:high-frequencies-cubic} to improve the bound for $E(1.07)$ and to compare the cubic coefficients. The argument requires no representation of $w$ by the filters $A_i$.
  \item In \cref{prop:weighted-quadratic,prop:filtered-representation}, we use \cref{eq:quadratic-comparison} to estimate the smallest possible value of $\sum_i\norm{z_i}_2^2+\norm{z}_2^2$ when the same $w$ is represented as in \cref{eq:comparison-representation}.
\end{enumerate}

In \cref{sec:proof-comparison}, we insert the resulting representation into the local cubic comparison to recover the individual products in \cref{eq:comparison-products}.

\begin{lemma}\label{prop:quadratic-comparison}
  Use $p_0$ and the common cutoff $\theta$ of \cref{sec:taylor}, and put $W_0=\mathbf{1}_{\interval{p_0/2}{1.015}}(Q)W$ and $w=\psi(Q)W_0$ with $\psi$ as above. The following hold for the backgrounds and partners of \cref{sec:choosing-background}.
  \begin{enumerate}
    \item\label{item:quadratic-equality} Let $\chi$ be a local test with $q_*\ge3p_0/4$, allowing the dependence on $h$ in \cref{prop:taylor-comparison}. At the original scale $h$ we have
      \begin{equation}\label{eq:quadratic-comparison}
        \calB_h^\beta(W_0)=\calB_h^g(V_h)+O(h^k)
      \end{equation}
      for each fixed $k$, with a constant independent of $M$, provided $M$ is sufficiently large and $h$ sufficiently small at that $M$.
    \item\label{item:quadratic-localization} Let $I\subset\ointerval{.99}{1.02}$ be a fixed open neighborhood of the union of the labels. For all sufficiently large $M$ and then sufficiently small $h$,
      \begin{equation*}
        \norm{\mathbf{1}_{\rinterval{0}{\infty}\setminus I}(Q)w}_2
        \le C_I h^2,
      \end{equation*}
      where $C_I$ is independent of $M$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  For \cref{item:quadratic-equality} use \cref{eq:taylor-comparison} with $A=p_0/2$. The right hand side is $O_M(h^{M/8})$, and $\tau\abs{\Delta\calC_h}\le C_M\tau h^{-5}$ by \cref{eq:trace-bound}, \cref{eq:two-parts-bounds} and the allowed cost $C_M h^{-3}$ of the test. This gives \cref{eq:quadratic-comparison} with $W$ in place of $W_0$. Frequencies below $p_0/2$ can be removed with a rapid error by \cref{item:exclusion-one-large} of \cref{prop:frequency-exclusions}. Removing the frequencies above $1.015$ costs at most
  \begin{equation*}
    C_M h^{-3}\sqrt{E(1.015)}\le C'_M h^{-3}\sqrt{\tau/h}
  \end{equation*}
  by \cref{eq:trace-bound,eq:preliminary-bound}. Given $k$, take $M$ large enough that $M/8$, $M-5$ and $(M-1)/2-3$ are all greater than $k$. Then taking $h$ small absorbs the constants depending on $M$. This proves \cref{eq:quadratic-comparison}.

  For \cref{item:quadratic-localization} we want the leading quadratic term to bound the squared norm off the labels. If we estimated the curvature correction merely by $O(h^2)$, this would give only $O(h)$ for the norm. Instead, we choose a fourth power so that two derivatives still leave a factor of the square root of the multiplier.

  Choose a smooth function $0\le\xi\le1$ of the energy, zero through $(3p_0/4)^2$ and on a neighborhood of the squared labels, with $\xi(p^2)=1$ for $p\in\interval{p_0}{1.015}\setminus I$. By \cref{item:multiplier-prescribed} of \cref{prop:quadratic-multiplier}, we may prescribe $K=\xi^4$ through $1.03^2$ with $q_*\ge3p_0/4$. By \cref{eq:quadratic-multiplier}, $\abs{D_K}\le C\xi^2$ on this range, since at most two derivatives fall on $\xi^4$ and $\xi$ vanishes near zero.

  Both explicit terms of \cref{eq:quadratic-operator} vanish in the quadratic form on $V_h$, by its spectral support. On $Y$ put $Z=\norm{\xi^2(P)W_0}_2$. The leading term of \cref{eq:quadratic-operator} gives $Z^2/2$ and the curvature term is bounded in absolute value by $C h^2\norm{W_0}_2 Z$. Thus \cref{eq:quadratic-comparison} with $k=4$ gives
  \begin{equation*}
    Z^2\le C h^2 Z+C h^4.
  \end{equation*}

  It follows that $Z\le C h^2$. The choice of $\xi$ and the support of $w$ give \cref{item:quadratic-localization}, completing the proof of \cref{prop:quadratic-comparison}.
\end{proof}

\subsubsection*{The least norm in \cref{eq:comparison-representation}.}
We now return to \cref{eq:quadratic-comparison} to estimate the smallest possible value of $\sum_i\norm{z_i}_2^2+\norm{z}_2^2$ over all representations $w=\sum_i A_i(Q)z_i+hz$. The bound in \cref{eq:comparison-representation} alone would give only $\norm{hz}_2=O(h)$, and hence only $O(h)$ for the norm of the part with frequencies outside the labels. For this reason, the stronger estimate away from the labels was proved separately in \cref{prop:quadratic-comparison}.

Consider first a single frequency $p$ of $Q$, and let $w_p$ be the orthogonal projection of $w$ onto the corresponding eigenspace. We seek vectors $v_1,\dots,v_N,v$ in this eigenspace satisfying
\begin{equation*}
  w_p=\sum_i A_i(p)v_i+h v.
\end{equation*}
By the Cauchy--Schwarz inequality, the least possible value of $\sum_i\norm{v_i}_2^2+\norm{v}_2^2$ is
\begin{equation*}
  \frac{\norm{w_p}_2^2}{\sum_i A_i(p)^2+h^2}.
\end{equation*}
Indeed, equality is attained by taking $v_i=A_i(p)v_*$ and $v=hv_*$, where $v_*=w_p/(\sum_i A_i(p)^2+h^2)$. Because of the term $hv$, the representation is possible even at frequencies where all the filters vanish.

Write $A_\Sigma=\sum_i A_i$. Since the labels are disjoint, we have $\sum_i A_i^2=A_\Sigma^2$. We want to estimate the sum of these least values over all frequencies $p$ of $Q$. Since $w=\psi(Q)W_0$, this leads us to prescribe the multiplier $K_h$ given by
\begin{equation}\label{eq:least-norm-multiplier}
  K_h(p^2)=\frac{\psi(p)^2}{A_\Sigma(p)^2+h^2},\qquad
  S_h=\sqrt{1+K_h}.
\end{equation}
The sum of the least values is then $\inner{W_0}{K_h(P)W_0}$.

The weight $K_h(p^2)$ equals $h^{-2}$ at the frequencies $p$ outside the labels with $\psi(p)=1$, and it is of the same order close to the endpoints of the labels. A direct estimate of the curvature term in \cref{eq:quadratic-operator} by the supremum of the multiplier and its derivatives could therefore lose the entire factor $h^2$. Instead, we estimate the error for an argument $v$ relative to the weighted norm $\norm{S_h(P)v}_2$. The square root $S_h$ allows us to put half the weight on each argument of the quadratic form.

\begin{lemma}\label{prop:weighted-quadratic}
  Let $S,\beta,P,Q$ satisfy the hypotheses of \cref{sec:background-metrics} with $\sigma=0$. Fix disjoint labels and filters $A_i$ as in \cref{sec:frequencies} and $p_0,\psi$ as in the definition of $w$ above. Define $K_h,S_h$ by \cref{eq:least-norm-multiplier} and put
  \begin{equation*}
    H(v)=\inner{v}{K_h(P)v}.
  \end{equation*}
  There are real tests $\chi_h$ in \cref{eq:local-measurement}, independent of the metric, with the following properties for all sufficiently small $h>0$.
  \begin{enumerate}
    \item\label{item:weighted-tests} They have support in a fixed compact subset of $\ointerval{0}{\infty}$ and threshold $q_*\ge3p_0/4$, and they satisfy $\norm{\chi_h}_{C^a}\le C_a h^{-2}\ell^{C_a}$ for each fixed integer $a\ge0$. The multiplier $K$ of \cref{eq:quadratic-multiplier} agrees with $K_h$ on $\interval{0}{1.03^2}$.
    \item\label{item:weighted-estimate} For every real $v\in L^2(S,dA)$ with frequencies at most $1.015$,
      \begin{equation*}
        \abs{\calL_{\chi_h}^{[2]}(v)-\tfrac{1}{2} H(v)}
        \le C h^2\ell^C\bigl(\norm{v}_2^2+H(v)\bigr).
      \end{equation*}
      The constant uses only the fixed data, ellipticity and finitely many uniform metric bounds.
  \end{enumerate}
\end{lemma}

\begin{proof}
  We use \cref{item:multiplier-prescribed} of \cref{prop:quadratic-multiplier} with lower frequency $3p_0/4$, $R=1.03$ and a fixed $R'>R$ to obtain $\chi_h$ with $K=K_h$ through $R^2$. The construction~\labelcref{eq:abel-inverse} is real since $K_h$ is real. We first estimate the derivatives of the prescribed weight and then use these bounds in the curvature correction in \cref{eq:quadratic-operator}.

  Recall that $\ell=\log(1/h)$. For each integer $a\ge0$,
  \begin{equation*}
    \abs{\partial_\lambda^a K_h}\le C_a\ell^{C_a}(1+K_h),\qquad
    \abs{\partial_\lambda^a S_h}\le C_a\ell^{C_a} S_h.
  \end{equation*}
  Indeed, for $B=A_\Sigma$ or $\psi$, the endpoint condition gives
  \begin{equation*}
    \abs{\partial_p^a B(p)}\le C_a\ell^{C_a}(B(p)+h).
  \end{equation*}
  To see this, write $B=e^{-c/u}\varphi(u)$ near the endpoint as in \cref{sec:frequencies}. Where $e^{-c/u}\ge h$, we have $u^{-1}\le\ell/c$. Where $e^{-c/u}<h$, each factor $u^{-m}e^{-c/u}$ is at most $C_m h\ell^m$ for small $h$, by taking the supremum over $c/u>\ell$. Away from the endpoints the bound follows from smoothness and positivity on the interiors.

  It follows that each derivative of $A_\Sigma^2+h^2$ is bounded by the function itself times a power of $\ell$ and a constant. The same holds for its reciprocal. On the support of $A_\Sigma$ we have $\psi=1$, and where $\psi$ varies the denominator is $h^2$. These facts give the bounds for $K_h$ and then $S_h$ by differentiation, since $p$ stays away from zero on the support of $\psi$.

  Since $0\le K_h\le h^{-2}$, \cref{item:multiplier-prescribed} of \cref{prop:quadratic-multiplier} gives the seminorm bounds in \cref{item:weighted-tests}. In particular, the remainder in \cref{eq:quadratic-operator} has operator norm $O(h^2\ell^C)$.

  \emph{The curvature term.} The function $S_h-1$ has support in a fixed compact interval and seminorms of each fixed order bounded by $C h^{-1}\ell^C$. Hence \cref{eq:commutator} gives
  \begin{equation*}
    \norm{[M_\kappa,S_h(P)]}_{2\to2}\le C\ell^C.
  \end{equation*}
  Here we use the uniform Lipschitz bound on $\kappa$, which follows from ellipticity and the $C^3$ metric bound. On the frequency range of $v$ the identity $K=K_h$ and \cref{eq:quadratic-multiplier} give $\abs{D_K}\le C\ell^C S_h^2$. Consequently,
  \begin{align*}
    \abs{\inner{\kappa v}{D_K(P)v}}
    &\le \norm{S_h(P)(\kappa v)}_2\,\norm{(D_K/S_h)(P)v}_2\\
    &\le C\ell^C\norm{S_h(P)v}_2^2.
  \end{align*}
  For the first factor commute $S_h(P)$ past $M_\kappa$ and use $\norm{v}_2\le\norm{S_h(P)v}_2$. For the second use the pointwise bound on $D_K$ in the spectral representation. The same estimate applies to the other ordering of the two operators in \cref{eq:quadratic-operator}. Since
  \begin{equation*}
    \norm{S_h(P)v}_2^2=\norm{v}_2^2+H(v),
  \end{equation*}
  formula~\labelcref{eq:quadratic-operator} now gives \cref{item:weighted-estimate}.
\end{proof}

\begin{lemma}\label{prop:filtered-representation}
  \looseness=-1 Under the hypotheses of \cref{prop:quadratic-comparison} let $w=\psi(Q)W_0$. For all sufficiently large $M$ and then sufficiently small $h$ there exist real functions $z,z_1,\dots,z_N\in L^2(Y,dA_\beta)$ satisfying \cref{eq:comparison-representation} with constants independent of $M$. The functions $w,z$ have frequencies in $\interval{p_0}{1.015}$, and $z_i$ has frequencies in $\calI_i$ for each $i$.
\end{lemma}

\begin{proof}
  Apply \cref{prop:weighted-quadratic} with the same test to $W_0$ on $Y$ and $V_h$ on $X$. Both have frequencies at most $1.015$ and uniformly bounded $L^2$ norms. \Cref{sec:choosing-background} supplies the bounds for the finitely many metric derivatives required in \cref{prop:weighted-quadratic}. The cost $h^{-2}\ell^{C_a}$ is at most $C_a' h^{-3}$ for every fixed $a$. Thus the tests satisfy the hypotheses of \cref{item:quadratic-equality} of \cref{prop:quadratic-comparison} and we can use \cref{eq:quadratic-comparison}.

  On $X$ the labels are disjoint and $K_h(p^2)A_i(p)^2\le1$. Hence
  \begin{equation*}
    H(V_h)\le\sum_i\norm{u_{i,h}}_2^2\le N+O(h^2).
  \end{equation*}
  Applying \cref{eq:quadratic-comparison} with $k=2$ and using \cref{item:weighted-estimate} of \cref{prop:weighted-quadratic} on both sides gives
  \begin{equation*}
    \tfrac{1}{2} H(W_0)\le \tfrac{1}{2} H(V_h)
    +C h^2\ell^C\bigl(1+H(W_0)+H(V_h)\bigr).
  \end{equation*}
  Since $h^2\ell^C\to0$, we may absorb the term involving $H(W_0)$ on the right. Dividing by $\tfrac{1}{2}-C h^2\ell^C$ and using \cref{eq:least-norm-multiplier}, we obtain
  \begin{equation*}
    H(W_0)=\norm{(A_\Sigma^2+h^2)^{-1/2}(Q)w}_2^2
    \le N+O(h^2\ell^C).
  \end{equation*}

  Finally, set
  \begin{equation}\label{eq:representation-functions}
    z_i=\left(\frac{A_i}{A_\Sigma^2+h^2}\right)(Q)w,\qquad
    z=\left(\frac{h}{A_\Sigma^2+h^2}\right)(Q)w.
  \end{equation}
  Since $\sum_i A_i^2=A_\Sigma^2$, the spectral theorem gives
  \begin{equation*}
    \sum_i A_i(Q)z_i+hz=w,\qquad
    \sum_i\norm{z_i}_2^2+\norm{z}_2^2=H(W_0).
  \end{equation*}

  The functions $w,z,z_1,\dots,z_N$ are real. Each $z_i$ has frequencies in $\calI_i$, and $w,z$ have frequencies in $\interval{p_0}{1.015}$. This proves \cref{prop:filtered-representation}.
\end{proof}

\subsection{Comparison of the cubic coefficients}\label{sec:both-cubic}

We now use the localization in \cref{item:quadratic-localization} of \cref{prop:quadratic-comparison} to compare the cubic coefficients at $w$ and $V_h$. In \cref{eq:frequency-threshold} with $A=1.03$ and $B=1.07$, the estimate~\labelcref{eq:preliminary-bound} gives $h^2 E(A)=O(\tau h)$. To obtain the same bound for the cubic contribution $\tau h^{-1}D_\chi(A)$, we need $D_\chi(A)=O(h^2)$. For this reason, the test for $\interval{1.03}{1.07}$ was chosen to vanish at the squared circumradii of all triples of labels.

\begin{lemma}\label{prop:high-frequencies-cubic}
  With the tests and thresholds of \cref{sec:taylor} and $w=\psi(Q)W_0$ as in \cref{sec:norm-bound}, the following estimates hold for large $M$ and then small $h$, with constants independent of $M$.
  \begin{enumerate}
    \item\label{item:both-cubic-high} The high frequencies of $W$ satisfy
      \begin{equation}\label{eq:high-frequency-bound}
        E(1.07)\le C\tau h.
      \end{equation}
    \item\label{item:both-cubic-local} For each fixed local test with $q_*\ge q_0$,
      \begin{equation*}
        h\calC_h^\beta(w)=h\calC_h^g(V_h)+O(h^2).
      \end{equation*}
    \item\label{item:both-cubic-waves} For each wave test on the list,
      \begin{equation*}
        \calC_h^\beta(w)=\calC_h^g(V_h)+O(h^{1/2}).
      \end{equation*}
  \end{enumerate}
\end{lemma}

\begin{proof}
  We first justify using $w$ in the cubic terms. Consider any of the fixed local tests with $q_*\ge1.03$, or any of the given wave tests. At scale $h$ we may replace $W$ by $w$ in $\calC_h^\beta$ with an error $O(h^k)$ for any fixed $k$ once $M$ is sufficiently large. The same holds starting with $W_{\le1.03}$. Indeed, removing the frequencies above $1.015$ costs at most
  \begin{equation*}
    C_M h^{-c}\sqrt{E(1.015)}
    \le C'_M h^{-c}\sqrt{\tau/h}
  \end{equation*}
  by \cref{eq:trace-bound,eq:two-parts-bounds,eq:preliminary-bound}, with $c$ independent of $M$. In \cref{eq:trace-bound} we put the removed part and one other factor in $L^2$. The last factor costs $C_Mh^{-2}$ in $L^\infty$, and the $C^5$ norm of the wave test costs at most $Ch^{-5}$ by \cref{eq:wave-measurement}. Thus $c=7$ suffices and we can take $(M-1)/2-7>k$. The difference $W_{\le1.015}-w$ has frequencies at most $2p_0$. Since the other two arguments now have frequencies at most $1.015$, the choice of $p_0$ in \cref{sec:taylor} gives a rapid error.

  \emph{The improved estimate.} Use the test for $\interval{1.03}{1.07}$. We claim that $D_\chi(1.03)=O(h^2)$. By the preceding paragraph, it suffices to show
  \begin{equation*}
    h\abs{\calC_h^\beta(w)}
    +h\abs{\calC_h^g(V_h)}\le C h^2.
  \end{equation*}
  For any three frequencies $q_1,q_2,q_3$ in the labels the Euclidean triangle with these side lengths is acute. Its squared circumradius $U$ satisfies
  \begin{equation*}
    \sqrt{U}\ge .995/\sqrt{3}>q_0/2>1.07/2
  \end{equation*}
  by the sine rule estimate in \cref{sec:taylor}. By compactness, on small fixed enlargements of the labels the triangles are still acute, and we have $\sqrt{U}>1.07/2$ and $\max_i q_i<1.03<q_*$. Thus $\chi(U)=0$ there.

  Choose an open neighborhood $I\subset\ointerval{.99}{1.02}$ of the union of the labels so small that these conclusions hold on $(\overline{I})^\varepsilon$ for some $\varepsilon>0$. By \cref{eq:cubic-multiplier}, the multiplier vanishes on the enlarged bands. Apply \cref{eq:cubic-product} with the compact band $\overline{I}$ in all three arguments. This gives the desired estimate for $V_h$ and for $\mathbf{1}_I(Q)w$. The remaining part of $w$ has norm $O(h^2)$ by \cref{item:quadratic-localization} of \cref{prop:quadratic-comparison}. Every term containing this part satisfies the same estimate by \cref{item:cubic-bound} of \cref{prop:cubic-product}, since $\norm{w}_2\le C$ and all frequencies are bounded. This proves the claim.

  We now use \cref{eq:frequency-threshold} with $A=1.03$ and $B=1.07$. By \cref{eq:preliminary-bound}, $E(1.03)\le E(1.015)\le C\tau h^{-1}$. Thus $h^2 E(1.03)=O(\tau h)$, and the claim just proved gives $\tau h^{-1}D_\chi(1.03)=O(\tau h)$. This proves \cref{item:both-cubic-high}.

  \emph{Comparison after division by $\tau$.} For a fixed local test with $q_*\ge q_0$ or a wave test, divide \cref{eq:taylor-comparison} with $A=1.07$ by $\tau$. By \cref{eq:high-frequency-bound},
  \begin{equation*}
    \abs{\Delta\calC_h+\tau^{-1}\Delta\calB_h}
    \le h^{M/8}(1+C h).
  \end{equation*}
  The quadratic coefficient on $X$ is rapid. On $Y$ we may restrict both arguments to frequencies above $1.07$, with a rapid error, by \cref{item:exclusion-one-large} of \cref{prop:frequency-exclusions} or \cref{item:wave-exclusions} of \cref{prop:wave-measurement}. Take these errors to be $O_M(h^{4M})$ before division. Since $h^{4M}/\tau=h^{3M}$, the discarded terms are negligible in both comparisons. For the local measurement we multiply the comparison by $h$, as in \cref{eq:cubic-product}. For the wave measurement we keep the normalization in \cref{eq:wave-measurement}. By \cref{eq:trace-bound} and \cref{item:wave-quadratic} of \cref{prop:wave-measurement}, respectively, the remaining quadratic terms in these comparisons are bounded by
  \begin{equation*}
    C h\, E(1.07)/\tau=O(h^2),\qquad
    C h^{-1/2} E(1.07)/\tau=O(h^{1/2}).
  \end{equation*}

  Replacing $W$ by $w$ in the cubic coefficients, as at the beginning of the proof, gives \cref{item:both-cubic-local,item:both-cubic-waves}. This completes the proof of \cref{prop:high-frequencies-cubic}.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{prop:comparison}}{the simultaneous comparison}}\label{sec:proof-comparison}

Keep $T_0,\calU$, the wave forms and the data in \cref{eq:perturbed-metric} fixed as at the beginning of \cref{sec:one-comparison}. For each sufficiently large $M=M_j$ and sufficiently small $h$ take the partner $\gamma$ and the background $\beta$ of \cref{sec:choosing-background}. In \cref{eq:two-parts} use the common cutoff $\theta$ chosen in \cref{sec:taylor}. \Cref{prop:filtered-representation} gives the functions required in \cref{item:comparison-representation}, with $z,z_i$ given by \cref{eq:representation-functions}. We apply \cref{item:both-cubic-local,item:both-cubic-waves} of \cref{prop:high-frequencies-cubic} to this same $w$.

\emph{Products at a point (\cref{item:comparison-products}).} Fix a distinguished triple $J$. Its interval of squared circumradii is disjoint from all the others by definition, and lies strictly above $q_0^2/4$ by the sine rule estimate. Choose a smooth compactly supported function $\zeta_J$ on $\ointerval{q_0^2/4}{\infty}$ equal to one near this interval and zero near all the others. Take
\begin{equation*}
  \chi_J(u)=\frac{3}{2\pi}u^{-7/2}\zeta_J(u).
\end{equation*}
Then $q_*>q_0$, as required for the local comparison. By \cref{eq:cubic-multiplier}, the multiplier for the negative of the cubic coefficient is
\begin{equation*}
  \mathfrak{m}_{\chi_J}(q_1,q_2,q_3)
  =\frac{\zeta_J(U)}{q_1q_2q_3}.
\end{equation*}
It equals $1/(q_1q_2q_3)$ on every ordering of $J$ and zero on every other triple of labels. By continuity and finiteness of the list, these assertions persist if we enlarge each label by a sufficiently small fixed amount.

Use \cref{eq:comparison-representation} to expand $-h\calC_h^\beta(w)$. The terms containing $hz$ are $O(h\norm{z}_2)$ by \cref{item:cubic-bound} of \cref{prop:cubic-product} and the norm bound in \cref{eq:comparison-representation}. For every other term use \cref{eq:cubic-product} on the three arguments $A_i(Q)z_i$. For the selected triple the factor $1/q_i$ changes $A_i$ into $a_i$. For any other triple the leading term vanishes. The comparison is between coefficients evaluated on the whole perturbations, so we add the contributions of all orderings. Thus if $m_J$ is the number of distinct orderings of $J$, we have
\begin{equation*}
  -h\calC_h^\beta(w)
  =m_J h\int_Y\prod_{i\in J}\bigl(a_i(Q)z_i\bigr)\,dA_\beta
  +O(h^2+h\norm{z}_2).
\end{equation*}
On $X$ the expansion of $V_h$ in \cref{eq:perturbed-metric} gives
\begin{equation*}
  -h\calC_h^g(V_h)
  =m_J h\int_X\prod_{i\in J}\bigl(a_i(Q_g)u_{i,h}\bigr)\,dA_g
  +O(h^2).
\end{equation*}

Here \cref{eq:cubic-product} applies to $A_i(Q_g)u_{i,h}$ regardless of the frequency support of $u_{i,h}$. The multiplicity $m_J$ is $1,3$ or $6$ according as $J$ has one, two or three distinct labels. Comparing the last two identities by \cref{item:both-cubic-local} of \cref{prop:high-frequencies-cubic} and dividing by $m_J$ proves \cref{eq:comparison-products}.

\emph{Waves around triangles (\cref{item:comparison-waves}).} The frequencies of $w$ and $V_h$ are at most $1.015$, and their norms are uniformly bounded. By \cref{item:wave-cubic} of \cref{prop:wave-measurement}, their cubic wave coefficients agree with the corresponding wave forms up to rapid errors. \Cref{item:both-cubic-waves} of \cref{prop:high-frequencies-cubic} therefore gives
\begin{equation*}
  \calW^\beta_{T,\omega}(w)
  =\calW^g_{T,\omega}(V_h)+O(h^{1/2}),
\end{equation*}
which is \cref{eq:comparison-waves}.

\emph{Choice of the sequence.} The estimates so far apply to all sufficiently small $h$ at each sufficiently large $M=M_j$. To see that we can meet all the requirements together, first fix the wave tests, the labels and the tests $\chi_J$ for the finitely many distinguished triples. Take $j$ large enough for the finite derivative bounds in \cref{sec:choosing-background} and for the powers of $h$ required in the estimates. In particular, $k=4$ suffices in \cref{eq:quadratic-comparison} and in the replacement of $W$ by $w$ in the proof of \cref{prop:high-frequencies-cubic}.

At this step the subdivision in \cref{sec:taylor} is finite. The test $\chi_h$ of \cref{prop:weighted-quadratic} varies with $h$, but its support and threshold satisfy the fixed requirements of \cref{sec:taylor} and its seminorm estimates hold for all small $h$. Thus a single choice of $\theta$ works throughout. The estimates used to prove \cref{eq:frequency-threshold} hold uniformly over $h^2/2\le s\le h$, so the increasing number of scales in that proof imposes no further condition on the choice of $\theta$.

Discard finitely many initial steps and choose $h=h_{M_j}$ successively to satisfy these estimates and $h_{M_j}<h_{M_{j-1}}/2$ after the first choice. By \cref{sec:choosing-background}, the metric $\gamma_h\in\calG$ is isospectral to $g_h$, and $\gamma_h,\beta_h$ converge smoothly to $b$. Every measurement uses the same pair of metrics at each step, and all the functions in \cref{eq:representation-functions} come from a single $w$. Thus \crefrange{eq:comparison-representation}{eq:comparison-waves} hold simultaneously with constants independent of $j$. This completes the proof of \cref{prop:comparison}.\qed

%% file: countable-cover.tex
\section{Comparison classes and the countable cover}\label{sec:proof-countable-cover}

It remains to prove two results used in the reduction in \cref{sec:reduction}. In this \namecref{sec:proof-countable-cover}, we prove \cref{prop:countable-cover}, which provides the countable cover by comparison classes. The other result, \cref{prop:heat-bound}, is proved in \cref{sec:proof-heat-bound}. Recall from \cref{eq:comparison-class} that a comparison class on a fixed surface consists of conformal multiples of a compact family of smooth metrics, with a uniform positive lower bound and a uniform $C^1$ bound for the conformal factors. That finitely many parameters suffice locally to describe a metric up to diffeomorphisms and conformal changes is well known from Teichmüller theory; for orientable surfaces of genus greater than one, see~\cite{FT84}.

\begin{proof}[Proof of \cref{prop:countable-cover}]
  We first show that there are at most countably many diffeomorphism types of closed connected surfaces. On each fixed surface we then show that, locally, only finitely many parameters are needed to describe a metric up to diffeomorphisms and conformal changes.

  \emph{The underlying surfaces.} Every closed smooth surface embeds in some Euclidean space. Indeed, take finitely many charts with coordinate maps $\varphi_i$ and smooth nonnegative cutoffs $\chi_i$ supported in the charts, with the sets $\{\chi_i>0\}$ covering the surface. The map with components $(\chi_i,\chi_i\varphi_i)$, extended by zero outside each chart, separates points and is an immersion since one recovers $\varphi_i$ wherever $\chi_i>0$. Compactness makes this injective immersion an embedding.

  We will use the tangent planes of an embedded surface to compare it with nearby surfaces by a covering map. Recording the area as well will ensure that the covering has just one sheet.

  For each fixed ambient dimension $N$, associate to a closed connected embedded surface $S$ the compact set
  \begin{equation*}
    \{(x,T_xS):x\in S\}\subset\R^N\times\Gr_2(\R^N)
  \end{equation*}
  and the Euclidean area of $S$. Here $\Gr_2(\R^N)$ is the space of unoriented two-planes. With the Hausdorff metric on compact sets and the usual metric on areas, these data form a second countable space. Indeed, finite subsets of a countable dense set approximate compact sets in Hausdorff distance.

  If the data of a surface $S'$ are sufficiently close to those of $S$, then $S'$ lies in a tubular neighborhood of $S$. Closeness of the tangent planes makes the nearest point projection $\pi\colon S'\to S$ a local diffeomorphism whose area Jacobian is uniformly close to one. Since $S'$ is compact and $S$ is connected, $\pi$ is a finite covering. If it has $k$ sheets, then
  \begin{equation*}
    k\area(S)=\int_{S'}\Jac\pi\,dA.
  \end{equation*}
  The right hand side is close to $\area(S)$ since the areas are close. Thus $k=1$ and the surfaces are diffeomorphic. Each diffeomorphism type therefore gives an open subset of the space of realized data. Every family of disjoint nonempty open subsets of a second countable space is at most countable, and there are only countably many choices of $N$.

  \emph{Metrics on a fixed surface.} Fix $b_0\in\Met(Y)$. We will show that for all smooth metrics $\gamma$ sufficiently close to $b_0$ there is a diffeomorphism $F\colon Y\to Y$ such that $F^*\gamma=\rho b_*$, where $\rho$ is a smooth positive function and $b_*$ belongs to a fixed compact family. To find the family, we first determine which infinitesimal changes of the metric cannot be obtained by varying $F$ and $\rho$.

  Normalize a metric $b$ by replacing it with $2b/\trace_{b_0}b$. This removes the conformal factor. Differentiating the normalized pullback of $b_0$ along the flow of a vector field $Z$ gives the trace-free Lie derivative
  \begin{equation*}
    DZ=\calL_Z b_0-(\Div_{b_0}Z)b_0.
  \end{equation*}
  This operator maps vector fields to trace-free symmetric two-tensors. In an orthonormal frame its principal symbol at the first unit covector, up to $i$, is
  \begin{equation*}
    (Z_1,Z_2)\longmapsto
    \begin{pmatrix}Z_1&Z_2\\ Z_2&-Z_1
    \end{pmatrix}.
  \end{equation*}
  The displayed map is an isomorphism. As we may take the first covector in the frame to be any unit covector, $D$ is elliptic. Write $D^*$ for its $L^2(b_0)$ adjoint. The kernels of $D$ and $D^*$ are finite-dimensional and consist of smooth sections. The trace-free variations orthogonal to the range of $D$ are precisely the elements of $\ker D^*$. We will take $b_*=b_0+q$ with $q$ in this space.

  Fix an integer $s\ge5$. For $Z$ small in $H^{s+1}(TY)$, the map $F_Z\colon Y\to Y$ given by $F_Z(y)=\exp_y^{b_0}Z(y)$ is a $C^1$ diffeomorphism by $C^1$ closeness to the identity. For a metric $\gamma$ near $b_0$ in $H^{s+1}$, we seek $Z\in H^{s+1}(TY)$ orthogonal to $\ker D$ in $L^2(b_0)$ and $q\in\ker D^*$ solving
  \begin{equation*}
    \Phi(\gamma,Z,q)
    :=\frac{2F_Z^*\gamma}{\trace_{b_0}(F_Z^*\gamma)}-b_0-q=0.
  \end{equation*}
  The target is the space of trace-free symmetric two-tensors in $H^s$. The derivative in $(Z,q)$ at $(b_0,0,0)$ is the map
  \begin{equation*}
    (\dot{Z},\dot{q})\longmapsto D\dot{Z}-\dot{q}.
  \end{equation*}
  It is an isomorphism onto the target. Indeed, given a tensor in the target, its orthogonal projection onto $\ker D^*$ determines $-\dot{q}$. By elliptic theory, the remaining part lies in the range of $D$ and determines a unique $\dot{Z}\perp\ker D$ with the required $H^{s+1}$ estimate.

  \emph{Differentiability of the pullback.} To apply the implicit function theorem we check that $\Phi$ is $C^1$ with the indicated loss of one derivative. In local coordinates, composition with $F_Z$ is locally uniformly bounded on $H^l$ for $0\le l\le s$. This follows by change of variables for $l=0$ and then by the chain rule and multiplication by $dF_Z\in H^s$. Approximation by smooth functions gives continuity in $Z$ for each fixed input.

  For a coefficient $v\in H^{s+1}$ and maps $F,G$ close to the identity in $H^{s+1}$, we have in local coordinates
  \begin{equation*}
    v\circ F-v\circ G
    =\int_0^1 \bigl(dv\circ(G+t(F-G))\bigr)(F-G)\,dt.
  \end{equation*}
  The identity holds in $H^s$, first for smooth $v$ and then by approximation. Since $dv\circ F$ depends continuously on $(v,F)$ in $H^s$, the derivative in the map variable is $H\mapsto(dv\circ F)H$. The same identity gives
  \begin{equation*}
    \norm{v\circ F-v\circ G}_{H^s}
    \le C\norm{v}_{H^{s+1}}\norm{F-G}_{H^{s+1}}.
  \end{equation*}
  Thus the derivative in $v$ is continuous in operator norm as well. The other factors in the pullback are first derivatives of $F_Z$. The map $Z\mapsto F_Z$ is smooth in $H^{s+1}$ by smoothness of the exponential map, and $H^s$ is an algebra. The trace in the denominator stays bounded away from zero. This proves the claimed differentiability.

  \emph{Smoothness and compactness.} The implicit function theorem now gives $Z$ and $q$ near zero. Suppose $\gamma$ is smooth. Applying $D^*$ to the equation for $Z$ gives a quasilinear second-order system. Its linearization at $(b_0,0,0)$ in $Z$ is $D^*D$, so the system is strongly elliptic in a sufficiently small neighborhood. Sobolev embedding gives $Z\in C^{2,\alpha}$ for some $\alpha>0$. Elliptic regularity then gives smoothness. Thus
  \begin{equation*}
    F_Z^*\gamma=\rho(b_0+q),\qquad
    \rho=\tfrac{1}{2}\trace_{b_0}(F_Z^*\gamma)>0.
  \end{equation*}
  After shrinking the neighborhood, we can take $q$ in a fixed small closed ball in $\ker D^*$ on which $b_0+q$ is positive definite. The corresponding metrics form a compact family $\calK$ in the smooth topology.

  \emph{The countable cover.} The resulting neighborhoods of $b_0$ are open in the smooth topology and cover $\Met(Y)$ as $b_0$ varies. By second countability of $\Met(Y)$ (\cref{sec:countable-cover}), we can take a countable subcover. For each of its compact families $\calK$ use all positive integers $j_*$ in \cref{eq:comparison-class}, since every smooth positive $\rho$ satisfies those bounds for some $j_*$. The map $F_Z$ is an isometry from $(Y,F_Z^*\gamma)$ onto $(Y,\gamma)$. Taking the union over the countably many diffeomorphism types proves \cref{prop:countable-cover}.
\end{proof}

%% file: heat-bound.tex
\section{Heat invariants and Sobolev norms of conformal factors}\label{sec:proof-heat-bound}

In this \namecref{sec:proof-heat-bound}, we prove the heat bound~\labelcref{eq:heat-bound} of \cref{prop:heat-bound}. In \cref{sec:exceptional-sets}, this bound is used to extract a convergent subsequence from the isospectral partners of a convergent sequence of metrics on $X$. In \cref{sec:choosing-background}, it is used to control the $H^M$ norm of the conformal factor of an isospectral partner. The proof is independent of the local and wave measurements of \cref{sec:local-tests,sec:wave}. Derivative estimates based on the heat invariants are also used in the proofs of the compactness theorems for isospectral metrics in~\cite{OPS88,MR1491040}.

\begin{proof}[Proof of \cref{prop:heat-bound}]
  Fix $m\ge3$ and a comparison class~\labelcref{eq:comparison-class}. Write $\gamma=\rho b_*$. We will separate from $(-1)^m I_m(\gamma)$ a positive quadratic expression in the derivatives of order $m$ of $\rho$. We will then show that every remaining term grows more slowly than $\norm{\rho}_{H^m}^2$. This is where we use the $C^1$ bound in \cref{eq:comparison-class}.

  \begin{step}
  \item\label{step:heat-leading} \emph{The leading term of the heat invariant.} We use Gilkey's formula for the integrated heat invariant in the form given by Zhou~\cite[Theorem~2.1, p.~189]{MR1491040}. The formula applies to each smooth metric on a closed manifold. With the factor $(4\pi t)^{-1}$ taken out of the heat trace on a surface, Zhou's $a_m$ is $I_m$ in \cref{item:heat-trace-surface} of \cref{prop:heat-trace}.

    The two leading terms in $(-1)^m I_m$ are positive multiples of the squared $L^2$ norms of the covariant derivatives of order $m-2$ of the curvature tensor and the scalar curvature. On a surface the curvature tensor is $\kappa_\gamma$ times a parallel tensor of constant norm and the scalar curvature is $2\kappa_\gamma$. Thus for a constant $d_m>0$ depending only on $m$,
    \begin{equation*}
      (-1)^m I_m(\gamma)
      =d_m\int_Y\pointnorm{\nabla_\gamma^{m-2}\kappa_\gamma}_\gamma^2\,dA_\gamma
      +\int_Y E_m(\gamma)\,dA_\gamma.
    \end{equation*}
    Here $E_m$ includes the sign $(-1)^m$. It is a universal sum of contractions of products of $\nabla_\gamma^j\kappa_\gamma$ with $0\le j\le m-3$. In each product the sum of $j+2$ over the factors is~$2m$.

    Write $\nabla_*,\Delta_*,\kappa_*,dA_*$ for the corresponding objects of $b_*$. With our sign of the Laplacian the conformal change of curvature gives
    \begin{equation*}
      \kappa_\gamma
      =\rho^{-1}\left(\kappa_*+\tfrac{1}{2}\Delta_*\log\rho\right)
      =\rho^{-1}\kappa_*+\frac{1}{2\rho^2}\Delta_*\rho
      +\frac{1}{2\rho^3}\pointnorm{\nabla_*\rho}_{b_*}^2.
    \end{equation*}
    In local coordinates, every product in $\nabla_\gamma^j\kappa_\gamma$ has total derivative order at most $j+2$ in $\rho$. Indeed, each differentiation adds at most one to the order, and the difference of the two connections is linear in $\rho^{-1}d\rho$. The coefficients depend smoothly on $\rho$ and on finitely many derivatives of $b_*$.

    To obtain a derivative of order $m$ in $\nabla_\gamma^{m-2}\kappa_\gamma$, all $m-2$ derivatives must fall on $\Delta_*\rho$. This gives the term
    \begin{equation*}
      \frac{1}{2\rho^2}\nabla_*^{m-2}\Delta_*\rho.
    \end{equation*}
    For a covariant tensor of order $m-2$, the squared norm acquires a factor $\rho^{-(m-2)}$ under the change from $b_*$ to $\gamma$. Since $dA_\gamma=\rho\,dA_*$, the square of the displayed term contributes
    \begin{equation}\label{eq:heat-quadratic-form}
      Q_m(\rho)=\frac{d_m}{4}\int_Y
      \rho^{-m-1}\pointnorm{\nabla_*^{m-2}\Delta_*\rho}_{b_*}^2
      \,dA_*.
    \end{equation}
    Every other product in the squared norm has at most one factor of order $m$ in $\rho$. In $E_m$ each factor uses at most $m-1$ derivatives of $\rho$. Thus the remainder
    \begin{equation*}
      R_m=(-1)^m I_m(\gamma)-Q_m(\rho)
    \end{equation*}
    is a sum of integrals of products of total derivative order at most $2m$ in $\rho$. Each product has at most one factor of order $m$ and none of higher order. We use both restrictions in \cref{step:heat-remainder}.

  \item\label{step:heat-quadratic} \emph{Uniform bounds for $Q_m$.} Put $D_*=\nabla_*^{m-2}\Delta_*$. We claim that
    \begin{equation*}
      \norm{u}_{H^m}\le C\bigl(\norm{D_*u}_{L^2(b_*)}+\norm{u}_2\bigr),
      \qquad u\in C^\infty(Y),
    \end{equation*}
    uniformly for $b_*\in\calK$. For fixed $b_*$ the elliptic estimate for $\Delta_*$ gives
    \begin{align*}
      \norm{u}_{H^m}
      &\le C\bigl(\norm{\Delta_*u}_{H^{m-2}}+\norm{u}_2\bigr)\\
      &\le C'\bigl(\norm{D_*u}_{L^2(b_*)}+\norm{u}_{H^{m-1}}\bigr).
    \end{align*}
    Interpolation gives the claim for this metric. With fixed norms on functions and tensors, $D_*$ depends continuously on $b_*$ in the operator norm from $H^m$ to $L^2$. For nearby metrics the difference of the operators therefore contributes a term that can be absorbed on the left. Compactness of $\calK$ gives the uniform estimate and uniform equivalence of the tensor norms.

    By \cref{eq:comparison-class}, the weight in \cref{eq:heat-quadratic-form} is bounded above and below by positive constants and $\norm{\rho}_2$ is bounded. Applying the estimate to $\rho$ and using the uniform upper bound for the operator norm of $D_*$ gives
    \begin{equation*}
      c\norm{\rho}_{H^m}^2-C\le Q_m(\rho)\le C\norm{\rho}_{H^m}^2.
    \end{equation*}

  \item\label{step:heat-remainder} \emph{Estimating the remainder.} All derivatives of $b_*$ of the required orders are bounded by compactness of $\calK$. Also $\rho$ and its first derivatives are uniformly bounded. We estimate each higher derivative by interpolating between this first derivative bound and the $H^m$ norm. For $2\le l\le m$ put $\alpha_l=(l-1)/(m-1)$. In local coordinates we have
    \begin{equation*}
      \norm{D^l\rho}_{2/\alpha_l}
      \le C(1+\norm{\rho}_{H^m}^{\alpha_l}).
    \end{equation*}
    To verify the estimate, take a compactly supported localization $v$ of a first derivative of $\rho$ and set $p_0=\infty$, $p_i=2(m-1)/i$ for $1\le i\le m-1$ and $b_i=\norm{D^iv}_{p_i}$. For $0<i<m-1$, integration by parts in $\int\pointnorm{D^iv}^{p_i}$ and Hölder's inequality give
    \begin{equation*}
      b_i^{p_i}\le C b_{i-1}b_{i+1}b_i^{p_i-2},
      \qquad 2/p_i=1/p_{i-1}+1/p_{i+1}.
    \end{equation*}
    Indeed, transfer one derivative from a factor $D^iv$ onto $\pointnorm{D^iv}^{p_i-2}D^iv$. Thus $b_i^2\le C b_{i-1}b_{i+1}$ with a common $C\ge1$. The sequence $C^{i^2/2}b_i$ is logarithmically convex when $v\ne0$. Comparing with its endpoint values gives
    \begin{equation*}
      b_i\le C^{i(m-1-i)/2} b_0^{1-i/(m-1)}b_{m-1}^{i/(m-1)}.
    \end{equation*}
    Taking $i=l-1$ and using \cref{eq:comparison-class} to bound $b_0$ proves the interpolation estimate on a finite covering.

    In a monomial of $R_m$ let $l_1,\dots,l_r$ be the orders of those derivatives of $\rho$ that have order greater than one. If $r\ge3$, then
    \begin{equation*}
      \sum_{i=1}^r\alpha_{l_i}
      \le\frac{2m-r}{m-1}<2.
    \end{equation*}
    For $r\le2$ the sum is again strictly below two, since each $\alpha_{l_i}\le1$ and at most one equals one by \cref{step:heat-leading}. The exponents $2/\alpha_{l_i}$ thus have reciprocal sum less than one. The coefficients and first derivatives are bounded, so Hölder's inequality and the interpolation estimates bound the integral of each term by $C(1+\norm{\rho}_{H^m}^\alpha)$ for some $\alpha<2$. Summing these bounds, we obtain for every $\varepsilon>0$
    \begin{equation*}
      \abs{R_m}\le\varepsilon\norm{\rho}_{H^m}^2+C_\varepsilon.
    \end{equation*}
    Choose $\varepsilon<c$, where $c$ is the lower bound constant in \cref{step:heat-quadratic}. Adding $R_m$ to $Q_m(\rho)$ now gives both inequalities in \cref{eq:heat-bound} and completes the proof of \cref{prop:heat-bound}.\qedhere
  \end{step}
\end{proof}